\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{xcolor}
\usepackage[margin=1.08in]{geometry}
\usepackage{enumitem}
\usepackage{fvextra}
\usepackage[
  colorlinks=true,
  linkcolor=magenta,
  citecolor=cyan,
  urlcolor=magenta,
  pdftitle={The fifteenth cohomology of moduli spaces of stable curves},
  pdfauthor={}
]{hyperref}

\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]            
\newtheorem{proposition}[theorem]{Proposition}    
\newtheorem{lemma}[theorem]{Lemma}                
\newtheorem{corollary}[theorem]{Corollary}        

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}      
\newtheorem{notation}[theorem]{Notation}          
\newtheorem{setup}[theorem]{Set-up}               

\theoremstyle{remark}

\providecommand{\Mbar}{\overline{\mathcal M}}
\providecommand{\Mopen}{\mathcal M}
\providecommand{\Lmot}{\mathsf L}
\providecommand{\Soneone}{{\mathsf S_{12}}}
\providecommand{\Sonesix}{{\mathsf S_{16}}}
\providecommand{\Pmot}{\mathsf P}
\providecommand{\En}{\mathcal E}

\providecommand{\Khook}{K^{15}}
\providecommand{\Sn}{\mathfrak S}
\providecommand{\ch}{\operatorname{ch}}
\providecommand{\Aut}{\operatorname{Aut}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\OpenSerre}{\mathfrak a} 
\providecommand{\CompactSerre}{\mathfrak b} 

\title{The fifteenth cohomology of moduli spaces of stable curves}
\author{Zeming Sun}
\address{Beijing
International Center for Mathematical Research, Peking University,
Beijing 100871, China}
\email{zeming@kurims.kyoto-u.ac.jp}

\begin{document}
\maketitle

\begin{abstract}
We determine the fifteenth cohomology of the moduli stack of stable curves $\Mbar_{g,n}$
in every genus $g$ and number of markings $n$, with its symmetric-group action, by providing explicit
multiplicity formulas for its simple constituents. We also prove the generalized Hodge conjecture in this case.
The main result of this paper was obtained using the Pharos system. The author has reviewed the arguments and developed an understanding of the proof. On the basis of this review, the author believes the paper to be correct.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:01-introduction}
The Hodge conjecture and Tate conjecture are two central conjectures connecting algebraic topology of algebraic varieties, properties of algebraic cycles and categories of motives. These conjectures are still wide open in general, and only known in some special cases. 

Let $X=\Mbar_{g,n}$ be the smooth proper moduli stack of stable curves
of genus $g$ with $n$ ordered marked points, where $g,n\ge0$ and
$2g-2+n>0$. For $r\ge0$, let $N^rH^{k}(X)$ be the geometric coniveau
filtration (classes supported on closed algebraic subsets of
codimension at least $r$) and $N_H^rH^{k}(X)$ the Hodge coniveau
filtration (the largest rational sub-Hodge structure of Hodge types
$(p,q)$ with $p,q\ge r$); the precise definitions are recalled at the
beginning of Section~\ref{sec:17-geometric-coniveau}. The generalized
Hodge conjecture asserts that these two filtrations agree.

Payne~\cite{payne2026} surveys recent progress on these conjectures on $\Mbar_{g,n}$. In particular, it is known that the generalized Hodge conjecture holds for $H^{k}(\Mbar_{g,n})$ for all odd $k\leq 13$. In this paper, we prove that the generalized Hodge conjecture holds for $H^{15}(\Mbar_{g,n})$, answering Payne's question (Problem 6.2 of that survey).

\begin{theorem}
\label{thm:introduction-ghc}
The generalized Hodge conjecture holds for $H^{15}(\Mbar_{g,n})$. 
\end{theorem}

Theorem~\ref{thm:introduction-ghc} is proved as
Corollary~\ref{cor:degree-fifteen-ghc} in
Section~\ref{sec:17-geometric-coniveau}.

Put
\[
 \Lmot=H^2(\mathbb P^1),\qquad
 \Soneone=H^{11}(\Mbar_{1,11}),\qquad
 \Pmot=\Lmot^2\otimes\Soneone,
\]
and let $\Sonesix$ be the rank-two Hodge structure attached to the
normalized level-one cusp form of weight sixteen. The Hodge types of
$\Pmot$ are $(13,2)$ and $(2,13)$, whereas those of $\Sonesix$ are
$(15,0)$ and $(0,15)$. Previous work identifies these as the only
possible simple constituents of $H^{15}(\Mbar_{g,n})$, with $\Sonesix$ occurring only in genus
one~\cite{canning2024a,canning2024b}; we recall the precise statements
in Theorem~\ref{thm:motivic-types}. We use the same symbols for their
compatible $\ell$-adic realizations, and refer to these compatible
realizations as motives.

Write $H^{15}(\Mbar_{g,n})_{\Pmot}$ for the canonical $\Pmot$-isotypic
sub-Hodge structure, namely the sum of all sub-Hodge structures
isomorphic to $\Pmot$.

\begin{theorem}[The geometric coniveau filtration]
\label{thm:introduction-coniveau}
We have that
\[
 N^1H^{15}(\Mbar_{g,n})=N^2H^{15}(\Mbar_{g,n})=H^{15}(\Mbar_{g,n})_{\Pmot},
 \qquad N^rH^{15}(\Mbar_{g,n})=0\quad(r\ge3).
\]
The subspace $H^{15}(\Mbar_{g,n})_{\Pmot}$ is supported on a single closed
algebraic subset of the boundary of codimension at least two in $\Mbar_{g,n}$.
For $g\ge2$, this subspace is all of $H^{15}(\Mbar_{g,n})$.
If $g\ge2$ and $H^{15}(\Mbar_{g,n})\ne0$, its geometric coniveau is exactly two.
\end{theorem}

Theorem~\ref{thm:introduction-coniveau} is proved as
Theorem~\ref{thm:degree-fifteen-coniveau} in
Section~\ref{sec:17-geometric-coniveau}.
The geometric input is the identification of $H^{15}(\Mbar_{g,n})_{\Pmot}$ with the sum of the boundary Gysin images.
The Hodge types of $\Pmot$ and $\Sonesix$ give
$N_H^1H^{15}(X)=N_H^2H^{15}(X)=H^{15}(X)_{\Pmot}$ and
$N_H^rH^{15}(X)=0$ for $r\ge3$; comparing with
Theorem~\ref{thm:introduction-coniveau} proves
Theorem~\ref{thm:introduction-ghc}.

We also determine the $\Sn_n$-equivariant multiplicity spaces of
these Hodge constituents. The action of $\Sn_n$ is induced by
relabelling the marked points. For a partition $\lambda\vdash n$, let $V_\lambda$
denote the rational Specht module. Set $\Khook_n=V_{(n-14,1^{14})}$ for
$n\ge15$ and $\Khook_n=0$ for $n<15$, and let $\delta_{g,1}$ be one for
$g=1$ and zero otherwise.

\begin{theorem}
\label{thm:introduction-degree-fifteen}
There is a rational $\Sn_n$-module
$\En_{g,n}$, unique up to isomorphism, and an $\Sn_n$-equivariant
isomorphism of pure Hodge structures
\[
 H^{15}(\Mbar_{g,n})\cong
 \En_{g,n}\otimes\Pmot
 \;\oplus\;\delta_{g,1}\Khook_n\otimes\Sonesix.
\]
The multiplicity modules carry Hodge type $(0,0)$. After scalar
extension of these modules to $\mathbb Q_\ell$, the same decomposition
holds for the $\ell$-adic Galois representations before
semisimplification, for every prime $\ell$. The exact nonvanishing
range is
\[
\begin{array}{c|ccccc}
 g&0&1&2&3&g\geq4\\ \hline
 H^{15}(\Mbar_{g,n})\ne0
 &\varnothing&n\geq13&n\geq11&n\geq10&n\geq9.
\end{array}
\]
\end{theorem}

Theorem~\ref{thm:introduction-degree-fifteen} is proved as
Theorem~\ref{thm:main} in Section~\ref{sec:16-main-proof}.
The module $\En_{g,n}$ records the $\Sn_n$-equivariant multiplicities
of $\Pmot$. We determine these modules by computing the series
\[
 F_g=\sum_{\substack{n\ge0\\2g-2+n>0}}\ch_n(\En_{g,n})
 \in\widehat\Lambda=\prod_{n\ge0}\Lambda_n,
\]
where $\Lambda_n$ is the space of rational symmetric functions
homogeneous of degree $n$, and $\ch_n$ is the Frobenius characteristic;
the conventions are given in Notations~\ref{not:symmetric-functions} and~\ref{not:characters}.

One has $F_0=0$. We give formulas for $F_1$ and $F_2$ in
Theorems~\ref{thm:genus-one} and~\ref{thm:genus-two}. In genus three,
Definition~\ref{def:genus-three-character} and
Theorem~\ref{thm:genus-three} give a finite rational intersection
algorithm for every coefficient of $F_3$. For $g\ge4$,
Theorem~\ref{thm:uniform-high-genus} gives a uniform Schur-positive
formula for $F_g$. These calculations establish the decomposition
and nonvanishing range in Theorem~\ref{thm:main}.

\begin{samepage}
Writing $e_{g,n}=\dim\En_{g,n}$, the decomposition also gives
\[
 h^{13,2}=h^{2,13}=e_{g,n},\qquad
 h^{15,0}=h^{0,15}=\delta_{g,1}\binom{n-1}{14},
\]
with all other degree-fifteen Hodge numbers zero and the binomial
coefficient taken to be zero for $n<15$; see
Corollary~\ref{cor:expert-questions}.
\end{samepage}

\subsection{Related work to the determination of $H^{15}(\Mbar_{g,n})$}\label{subsec:introduction-related-work}

The relation between modular forms and boundary geometry has a long
history. Keel's presentation identifies the Chow ring of $\Mbar_{0,n}$
with cohomology, so odd cohomology vanishes in genus
zero~\cite{keel1992}. In positive genus, Pikaart used elliptic cusp-form
classes and boundary strata to construct nonzero odd cohomology in
sufficiently large genus~\cite{pikaart1995}.
Graber--Pandharipande subsequently used odd K\"unneth components on
elliptic boundary products to detect non-tautological algebraic
cycles~\cite{graberpandharipande2003}.

Arbarello--Cornalba introduced boundary restriction as an inductive
method for studying the cohomology of $\Mbar_{g,n}$ and proved vanishing
in degrees one, three, and five~\cite{arbarello1998}.
Bergstr\"om--Faber--Payne established the additional base cases by
point counting and extended the vanishing to degrees seven and
nine~\cite{bergstrom2024}. Canning--Larson--Payne then determined
degree eleven: it is nonzero precisely for $g=1$, $n\geq11$, where
\[
 H^{11}(\Mbar_{1,n})\cong V_{(n-10,1^{10})}\otimes\Soneone
\]
equivariantly~\cite[Theorem 1.1 and Proposition 2.3]{canning2023}.
The genus-one calculations build on Getzler's equivariant Serre
series and the correction of
Consani--Faber~\cite{getzler1998,consani2006}, which also supply the
generating-series input for our genus-one formula. Consani--Faber
also realized level-one cusp-form motives as alternating summands in
the cohomology of $\Mbar_{1,n}$.

In degree thirteen, Canning--Larson--Payne--Willwacher prove that
every class is obtained by gluing an elliptic degree-eleven class to
a second component carrying the unit class in $H^0$.
For $g\geq2$, the direct sum of these Gysin maps is an isomorphism,
giving the complete equivariant
decomposition~\cite[Theorem 1.7]{canning2026}.
Earlier, Canning--Larson--Payne had attached components of distinct
positive genera to an elliptic component to construct classes in
higher odd degrees.
Their nonvanishing theorem already implies
$H^{15}(\Mbar_{g,n})\ne0$ for every $g\geq4$, $n\geq9$:
take the genera of the two attached components to be $1$ and
$g-2$~\cite[Theorem 1.5]{canning2023}.
Thus the positive direction of our high-genus nonvanishing range
is known independently of the multiplicity calculation.

The possible degree-fifteen constituents are also known.
Canning--Larson--Payne prove that, for $g\geq2$,
$H^{15}(\Mbar_{g,n})$ is a direct sum of copies of $\Pmot$ as a
Hodge structure, and has the same form after Galois
semisimplification~\cite[Theorem 1.1]{canning2024a}.
Their framework of semi-tautological extensions supplies general
finite-generation results and a generation theorem for
$H_{15}(\Mbar_{g,n})$~\cite[Theorems 1.3 and 1.7]{canning2024a}.
This generation statement does not give a multiplicity formula or a
presentation of $H^{15}$ by the boundary Gysin maps considered here.
They also isolated the primitive $\Sonesix$ in
$H^{15}(\Mbar_{1,15})$~\cite[Lemma 8.3]{canning2024a}.
In genus one, Canning--Larson--Payne--Willwacher identify the
$\Sonesix$ summand as $\Khook_n\otimes\Sonesix$, with a complement
whose semisimplification consists of copies of
$\Pmot$~\cite[Theorem 1.3]{canning2024b}.
Their study of these cusp structures in the weight-graded compactly
supported cohomology of the open spaces $\Mopen_{g,n}$ addresses a
related problem; the present calculation concerns the pure group
$H^{15}$ of the compactification.
Their subsequent work places holomorphic forms, including the
degree-fifteen contribution, in a uniform framework of functors on
finite marking sets, or $\mathbf{FA}$-modules~\cite{canning2025}.

Explicit multiplicity calculations are available in finite ranges.
Petersen computed the cohomology of symplectic local systems on the
moduli space of principally polarized abelian surfaces in terms of
Tate structures and elliptic and Siegel modular forms, up to
semisimplification~\cite{petersen2015}. These results provide inputs
for our genus-two calculation.
Bergstr\"om--Faber computed equivariant Euler characteristics in genus
three through $n=14$, conditionally for $n\geq9$ on the predicted
Galois constituents~\cite{bergstromfaber2023}.
Canning--Larson--Payne subsequently confirmed the cases $n=9,10,11$
unconditionally~\cite[Theorem 1.9]{canning2024a}.

Payne asks for the generalized Hodge conjecture for
$H^{15}(\Mbar_{g,n})$~\cite[Problem 6.2]{payne2026}.
Theorem~\ref{thm:introduction-coniveau} answers it.
The semisimplicity statement in~\cite[Theorem C]{payne2026}, applied
in degree $2d-15$ with $d=3g-3+n$, also gives Galois semisimplicity
in degree fifteen by Poincar\'e duality.

We have become aware of recent work by Bradford, Iribar L\'opez,
Kretschmer, and Larson~\cite{BIKL26}, whose results overlap in part
with those of this paper. To clarify the chronology, Pharos completed
the mathematical body of this manuscript on 23 September 2026, before
their preprint appeared on arXiv on 9 October 2026. The intervening
period was devoted to the author's study and checking of the arguments.

More precisely, they study the semi-tautological extension generated by
$H^{11}(\Mbar_{1,11})$ and give explicit generators, complete relations,
and bases for its degree-fifteen part in every genus $g\geq2$. They also
show that this part equals the full cohomology in genus two, and in
genus three under a conjectural dimension assumption
\cite[Theorems 1.1--1.3]{BIKL26}. This gives a concrete and systematic
description of the relevant boundary classes and their relations.

We use a similar approach based on boundary classes, gluing maps, and
restrictions to boundary strata. Our calculations also address generation
of the full cohomology in higher genus and its symmetric-group
multiplicities. In low genus, some technical arguments differ: we use
local-system cohomology to study generation, including an unconditional
argument in genus three, and intersection pairings to compute the
genus-three multiplicities.

The overlap provides useful opportunities to check the calculations in
both papers. In particular, our genus-two dimension formula agrees with
theirs for all numbers of markings, and the higher-genus dimension checks
carried out so far are also consistent with their presentation. Their
explicit bases and relations make these comparisons particularly
accessible, and we find their treatment a valuable complement to the
calculations presented here.

\subsection*{Acknowledgements}

The author thanks Qizheng Yin for suggesting the problem studied in this paper and providing a detailed formulation of it.

The main result of this paper was obtained using the Pharos system. Pharos is an automated mathematical reasoning system that inherits selected design principles from Rethlas~\cite{Ju26} and Danus~\cite{Liu26}, especially the fact graph and multi-agent architecture, while substantially redesigning and extending the remaining system components. The author would like to express their sincere gratitude to Bin Dong, Guoxiong Gao, Jiedong Jiang, Shurui Liu, and Bin Wu for their substantial contributions to the development and refinement of Pharos. The details of the use of generative AI are documented in
Appendix~\ref{app:ai} for transparency. 

\section{Notation and preliminaries}\label{sec:02-notation}
\begin{setup}\label{setup:standing}
Throughout the paper, $g,n\geq0$ satisfy $2g-2+n>0$, and we call such $(g,n)$ a stable pair. Let $\Mbar_{g,n}$ denote the
smooth proper moduli stack of stable curves with ordered markings. The
symmetric group $\Sn_n$ acts by relabelling.
Rational cohomology of a finite quotient stack is the invariant part
of the rational cohomology of its cover, and averaging makes
finite-group invariants exact; in particular the multiplicity functors
$\operatorname{Hom}_{\mathbb Q[\Sn_n]}(V_\lambda,-)$ are exact.

All tensor products of multiplicity spaces are over $\mathbb Q$, followed by scalar
extension to $\mathbb Q_\ell$ in an $\ell$-adic realization.
\end{setup}
\begin{notation}\label{def:motivic-pieces}
The objects $\Lmot,\Soneone,\Pmot,\Sonesix$, their Hodge types, and the
modules $\Khook_n$ and $V_\lambda$ are as in Section~\ref{sec:01-introduction}.
\end{notation}
\begin{notation}\label{not:symmetric-functions}
Let $\Lambda$ be the ring of symmetric functions over $\mathbb Q$, with
the power-sum, complete homogeneous and elementary symmetric functions
$p_d,h_d,e_d$ ($d\ge1$).
Set $h_0=e_0=1$ and $h_d=0$ for $d<0$.
One has $\Lambda=\mathbb Q[p_1,p_2,\ldots]$, graded by $\deg p_d=d$.
If $\Lambda_n$ denotes its degree-$n$ component, write
$\widehat\Lambda=\prod_{n\ge0}\Lambda_n$ for the completion by degree,
and $[F]_n$ for the degree-$n$ component of $F\in\widehat\Lambda$.
All infinite symmetric-function sums below are interpreted in this
completion. In particular, set
\[
 E=\sum_{d\ge0}h_d,\qquad E_{\ge j}=\sum_{d\ge j}h_d\quad(j\ge0).
\]
\end{notation}
\begin{notation}\label{not:characters}
For a partition $\lambda=(\lambda_1\ge\cdots\ge\lambda_\ell>0)$ of $n$,
let $V_\lambda$ be the corresponding rational Specht module and
let $s_\lambda\in\Lambda_n$ be the Schur function.
It is homogeneous of degree $n$; in particular,
$s_{(d)}=h_d$ and $s_{(1^d)}=e_d$ for $d\ge1$.
Write $p_\lambda=\prod_{j=1}^{\ell}p_{\lambda_j}$, with
$p_{\varnothing}=1$. For $\sigma\in\Sn_n$, the partition
$\operatorname{type}(\sigma)$ records its cycle lengths.
For a symmetric function $f$, write $f^\perp$ for the adjoint of
multiplication by $f$ under the Hall inner product, in which the
Schur functions are orthonormal.
\end{notation}
The Frobenius characteristic of a rational $\Sn_n$-module $V$ is
\[
\ch_n(V)=\frac1{n!}\sum_{\sigma\in\Sn_n}
\tr(\sigma\mid V)p_{\operatorname{type}(\sigma)}.
\]
It satisfies $\ch_n(V_\lambda)=s_\lambda$. Thus the coefficient
$[s_\lambda]\ch_n(V)$ is the multiplicity of $V_\lambda$ in $V$.

For convenience, we set $s_{(a,1^r)}=0$ when $a\le0$.
Plethysm uses $\Psi_r(p_i)=p_{ri}$ and $\Psi_r(\Lmot)=\Lmot^r$;
$\partial$ denotes $\partial/\partial p_1$.

\begin{notation}\label{def:common-series}
Set
\[
\begin{aligned}
H&=\sum_{a\geq10}\bigl(s_{(a-10,1^{10})}+s_{(a-9,1^9)}\bigr),\\
G&=\sum_{a\geq9}\bigl(s_{(a-9,1^9)}+s_{(a-8,1^8)}\bigr),\\
U&=Es_{(2,1^{10})}+E_{\geq3}H.
\end{aligned}
\]
We use $h_2[E]=(E^2+\Psi_2(E))/2$ and
$e_2[E]=(E^2-\Psi_2(E))/2$.
\end{notation}
\begin{setup}\label{setup:intersection-conventions}
For a finite marking set $I$, we write $\Sn_I$ for its permutation
group and $\Mbar_{h,I}$ for the moduli stack with those markings.
For a stable pair $(h,|I|)$, let
\(\pi:\mathcal C_{h,I}\to\Mbar_{h,I}\)
be the universal curve, with sections $s_i$ and section divisors $D_i$,
and with $\omega_\pi$ the relative dualizing sheaf.
We use
\[
 \psi_i=c_1(s_i^*\omega_\pi),\qquad
 \kappa_1=\pi_*c_1\left(\omega_\pi\left(\sum_{i\in I}D_i\right)\right)^2.
\]
We assign polynomial degree one to each of $\psi_i$ and $\kappa_1$.
A homogeneous polynomial of degree $d$ therefore represents a class in
$H^{2d}(\Mbar_{h,I};\mathbb Q)$.
Integration means evaluation on the fundamental class of the relevant
proper moduli stack, with the normalization
$\int_{[\mathrm{pt}/A]}1=1/|A|$ for a finite group $A$.

Write $S=\Soneone$ and put
\[
 J(u,v)=\int_{\Mbar_{1,[11]}}u\smile v.
\]
The form $J$ is alternating and nondegenerate. In formulas for underlying
rational vector spaces we suppress the common Tate factor of a Gysin map.
\end{setup}

\begin{definition}[Stable graphs and clutching classes]\label{def:stable-graphs}
Recall that the strata correspond to stable graphs $\Gamma$: a vertex
set $V$ with genus function $g:V\to\mathbb Z_{\ge0}$, a half-edge set
$H$ with vertex map $v:H\to V$ and involution $\iota$; the edges $E$
are the $2$-cycles of $\iota$ (self-edges allowed), the legs $L$ its
fixed points, in bijection with the markings; $(V,E)$ is connected,
and $2g(v)-2+|F(v)|>0$ for every vertex, $F(v)$ being the flags at $v$.
The total genus of $\Gamma$ is
$
 \sum_vg(v)+|E(\Gamma)|-|V(\Gamma)|+1.
$
Graph automorphisms fix each ordinary leg label. Set
$$
 X_\Gamma=\prod_{v\in V(\Gamma)}\Mbar_{g(v),F(v)},\qquad
 \xi_\Gamma:X_\Gamma\longrightarrow\Mbar_{g,n},\qquad
 [\Gamma,\alpha]=\frac{\xi_{\Gamma*}\alpha}{|\Aut(\Gamma)|}.
$$
Here $\xi_\Gamma$ is the labelled clutching map. This normalization
agrees with integration from the quotient stack for invariant classes:
on an invariant class $\alpha$, quotient-stack pushforward is
$\xi_{\Gamma*}\alpha/|\Aut(\Gamma)|$, so that half-edge exchanges and
vertex exchanges are already incorporated and there is no further
factor of two, and the ordinary pushforward uses the complex normal
orientation, not an edge-order determinant.
Let $\mathcal G^{(1)}_{g,n}$ denote the isomorphism classes of stable
graphs of type $(g,n)$ with one unordered edge.
\end{definition}

\begin{definition}[Contractions and common refinements]\label{def:graph-contractions}\label{def:common-refinements}
For a stable graph $\Gamma$ and a subset $S\subseteq E(\Gamma)$, let
$\Gamma/S$ be the graph obtained by contracting the edges in $S$.
Each connected component $C$ of the spanning subgraph $(V(\Gamma),S)$
is replaced by a vertex of genus
\[
 \sum_{v\in V(C)}g(v)+b_1(C),\qquad
 b_1(C)=|E(C)|-|V(C)|+1.
\]
The remaining edges and labelled legs are attached to the corresponding
vertices of $\Gamma/S$.

A contraction $f:\Gamma\to\Gamma_0$ consists of a subset
$S_f\subseteq E(\Gamma)$ together with a specified isomorphism
\[
 \phi_f:\Gamma/S_f\xrightarrow{\sim}\Gamma_0
\]
of stable graphs, preserving incidence, vertex genus labels, and leg
labels. An edge is \emph{retained by $f$} if it does not belong to $S_f$.

Fix stable graphs $A$ and $B$ of the same type. A \emph{common refinement}
is a stable graph $\Gamma$ equipped with contractions
\[
 A\xleftarrow{f}\Gamma\xrightarrow{g}B.
\]
We call $(\Gamma,f,g)$ \emph{generic} if
$S_f\cap S_g=\varnothing$. The set of edges retained by both maps is
\[
 H(f,g)=E(\Gamma)\setminus(S_f\cup S_g).
\]

Two common refinements $(\Gamma,f,g)$ and $(\Gamma',f',g')$ are
isomorphic if there is an isomorphism of stable graphs
$\alpha:\Gamma\xrightarrow{\sim}\Gamma'$ such that
\[
 f=f'\circ\alpha,\qquad g=g'\circ\alpha.
\]
We write $\mathcal R(A,B)$ for the set of isomorphism classes of
generic common refinements.
\end{definition}

\section{Motivic types and boundary Gysin maps}\label{sec:03-motivic-types}

We retain the notation of Section~\ref{sec:02-notation}.

\begin{setup}\label{setup:motivic-types-realizations}
Fix an embedding $\overline{\mathbb Q}\hookrightarrow\mathbb C$, and
put $G_{\mathbb Q}=\Gal(\overline{\mathbb Q}/\mathbb Q)$. For a smooth
proper Deligne--Mumford stack $X$ over $\mathbb Q$ and a prime $\ell$,
write
\[
 H^j_{\mathrm B}(X)=H^j(X(\mathbb C);\mathbb Q),\qquad
 H^j_\ell(X)=H^j_{\mathrm{et}}(X_{\overline{\mathbb Q}};\mathbb Q_\ell).
\]
Subscripts $\mathrm B$ and $\ell$ on the fixed motivic pieces denote
these realizations. In particular, $\Lmot_\ell=\mathbb Q_\ell(-1)$.
For commuting $\Sn_n$- and $G_{\mathbb Q}$-actions, Galois
semisimplification is taken on each Specht multiplicity space, with
the Specht factor unchanged.
\end{setup}

By \cite[Theorem (2.3)]{ribet1977}, for a normalized cuspidal Hecke
eigenform of weight at least two and a number field $K$ containing its
eigenvalues, the attached two-dimensional $K_\lambda$-representation
of $G_{\mathbb Q}$ is simple for every finite place $\lambda$ of $K$.
Applied to the two level-one eigenforms defining our cusp objects,
this gives simplicity of $\Soneone_\ell$ and $\Sonesix_\ell$ over
$\mathbb Q_\ell$ for every prime $\ell$. Taking a dual, if required
by the cohomological convention, and Tate twisting both preserve
simplicity. Thus $\Pmot_\ell$ is simple as well.

\begin{theorem}[Keel {\cite[Section 2, Theorem 1]{keel1992}}]
\label{thm:cited-genus-zero-cycles}
Let $n\geq3$. The cycle map identifies the Chow groups of
$\Mbar_{0,n}$ with its integral homology. In particular,
$H^{2j+1}(\Mbar_{0,n};\mathbb Q)=0$ for every $j\geq0$, and
$H^{2j}(\Mbar_{0,n};\mathbb Q)$ is spanned by algebraic cycle classes.
\end{theorem}

\begin{theorem}[Bergstr\"om--Faber--Payne {\cite[Theorem 1.1]{bergstrom2024}}]
\label{thm:cited-low-odd-vanishing}
Let $g,n\geq0$ satisfy $2g-2+n>0$. Then
\[
H^j(\Mbar_{g,n};\mathbb Q)=0\qquad(j=1,3,5,7,9).
\]
\end{theorem}

Artin comparison gives the same vanishings in every $\ell$-adic
realization.

\begin{definition}\label{def:chow-kunneth-generation}
A smooth algebraic stack $X$ of finite type, stratified by quotient
stacks, has the \emph{Chow--K\"unneth generation property} if, for every
algebraic stack $Y$ of finite type stratified by quotient stacks,
the exterior product of rational Chow groups
\[
A_*(X)\otimes A_*(Y)\longrightarrow A_*(X\times Y)
\]
is surjective.
\end{definition}

\begin{proposition}[Canning--Larson--Payne
{\cite[Proposition 4.2 and Lemma 4.3]{canning2024a}}]
\label{prop:cited-chow-kunneth-operations}
For smooth finite-type algebraic stacks stratified by quotient stacks,
the Chow--K\"unneth generation property passes to open substacks, to
proper surjective images under maps representable by Deligne--Mumford
stacks, and from a finite stratification to its union. An affine bundle
has the property if and only if its base does. A Grassmann bundle over
a base with the property has the property. The stacks
$B\mathrm{GL}_r$, $B\mathrm{SL}_r$, and $B\mathrm{PGL}_r$ have the property.
If $X$ is an open substack of a smooth proper complex
Deligne--Mumford stack and has this property, its cycle class map
surjects onto $\bigoplus_k W_kH^k(X)$. Thus $W_kH^k(X)=0$ for odd $k$.
\end{proposition}

\begin{proposition}[Canning--Larson--Payne
{\cite[Table 1, Proposition 4.5, and Lemma 7.3]{canning2024a}}]
\label{prop:cited-chow-kunneth-bases}
For $3\leq g\leq7$ and $0\leq n\leq c(g)$, where
\[
c(3)=11,\qquad c(4)=11,\qquad c(5)=7,\qquad c(6)=5,\qquad c(7)=3,
\]
$\Mopen_{g,n}$ has the Chow--K\"unneth generation property, and
$W_kH^k(\Mopen_{g,n})=0$ for every odd $k$.
For $g=2$ and $0\leq n\leq10$, $W_kH^k(\Mopen_{2,n})=0$ for every odd $k\geq1$.
The group $H^{15}(\Mbar_{2,12})$ is generated by boundary
pushforwards and is contained in the semi-tautological extension
generated by $H^{11}(\Mbar_{1,11})$.
\end{proposition}

In genus one with fifteen markings, the additional constituent is the image of the natural
map from compactly supported cohomology of the open moduli stack to
cohomology of its compactification: by \cite[Lemma 8.3]{canning2024a},
if $V\subset H^{15}(\Mbar_{1,15})$ is the image of boundary Gysin maps
and $W$ is that image, then, in both realization categories,
$H^{15}(\Mbar_{1,15})=V\oplus W$ and $W\cong\Sonesix$.

\begin{theorem}[Canning--Larson--Payne--Willwacher {\cite[Theorem 1.3]{canning2024b}}]
\label{thm:cited-primitive-hook}
Let $n\geq1$. In both realization categories there is an
$\Sn_n$-equivariant decomposition
\[
H^{15}(\Mbar_{1,n})\cong
(\Khook_n\otimes\Sonesix)\oplus V_n,
\qquad V_n^{\mathrm{ss}}\cong\bigoplus\Pmot.
\]
The primitive $\Sonesix\subset H^{15}(\Mbar_{1,15})$ is the image of
$H_c^{15}(\Mopen_{1,15})\to H^{15}(\Mbar_{1,15})$.
For every ordered $15$-subset $A\subset[n]$, the line of the hook
generated by $k_A$, tensored with $\Sonesix$, maps to its forgetful
pullback from $\Mbar_{1,A}$. For each permutation $\sigma$ of an
ordered $15$-subset $A$ and each ordered $16$-subset
$(a_0,\ldots,a_{15})$, their relations are precisely
\[
k_{\sigma(A)}=\operatorname{sgn}(\sigma)k_A,
\qquad
\sum_{j=0}^{15}(-1)^j
k_{(a_0,\ldots,\widehat a_j,\ldots,a_{15})}=0.
\]
\end{theorem}

\begin{theorem}[Motivic type reduction]\label{thm:motivic-types}
For every stable $(g,n)$ there is a rational $\Sn_n$-module $\En_{g,n}$,
unique up to isomorphism, with
\[
H^{15}(\Mbar_{g,n})\cong \En_{g,n}\otimes\Pmot
\oplus\delta_{g,1}\,\Khook_n\otimes\Sonesix.
\]
This is an $\Sn_n$-equivariant isomorphism of pure Hodge structures,
with $\En_{g,n}$ and $\Khook_n$ given Hodge type $(0,0)$.
The same decomposition
holds after Galois semisimplification of the compatible $\ell$-adic
realizations.
For $g=0$ the cohomology group is zero, so $\En_{0,n}=0$.
\end{theorem}

\begin{proof}
\smallskip\noindent\emph{The Hodge multiplicities.}
Fix a stable pair $(g,n)$ and, for $\lambda\vdash n$, put
\[
 T_\lambda=
 \operatorname{Hom}_{\mathbb Q[\Sn_n]}
 (V_\lambda,H^{15}_{\mathrm B}(\Mbar_{g,n})),\qquad
 a_\lambda=\dim_{\mathbb Q}
 \operatorname{Hom}_{\mathbb Q[\Sn_n]}(V_\lambda,\Khook_n).
\]
The split semisimplicity of $\mathbb Q[\Sn_n]$ gives an isomorphism
of Hodge structures
\[
 H^{15}_{\mathrm B}(\Mbar_{g,n})
 \cong\bigoplus_{\lambda\vdash n}V_\lambda\otimes T_\lambda.
\]
Each $T_\lambda$ is a polarizable pure Hodge structure. The rank-two
objects $\Pmot_{\mathrm B}$ and $\Sonesix_{\mathrm B}$ are simple:
a proper nonzero rational sub-Hodge structure would have rank one
and odd weight, whereas complex conjugation forces a rank-one pure
rational Hodge structure to have type $(p,p)$. Their different
Hodge types also show that they are not isomorphic.

For $g\ge2$, the rational Hodge structure $H^{15}(\Mbar_{g,n})$ is a
direct sum of copies of $\Pmot$ \cite[Theorem 1.1]{canning2024a}, so
every $T_\lambda$ is a direct sum of copies of $\Pmot_{\mathrm B}$. For $g=1$,
Theorem~\ref{thm:cited-primitive-hook} gives exactly $a_\lambda$
copies of $\Sonesix_{\mathrm B}$ and leaves only copies of
$\Pmot_{\mathrm B}$. For $g=0$, Theorem~\ref{thm:cited-genus-zero-cycles}
gives zero. Thus unique nonnegative integers $m_\lambda$ satisfy
\[
 T_\lambda\cong
 \Pmot_{\mathrm B}^{\oplus m_\lambda}
 \oplus\Sonesix_{\mathrm B}^{\oplus\delta_{g,1}a_\lambda}.
\]
Taking
$\En_{g,n}=\bigoplus_{\lambda\vdash n}V_\lambda^{\oplus m_\lambda}$
and regrouping proves the Hodge formula.

\smallskip\noindent\emph{The Galois multiplicities.}
For a prime $\ell$, put
\[
 T_{\lambda,\ell}=
 \operatorname{Hom}_{\mathbb Q_\ell[\Sn_n]}
 \left(V_\lambda\otimes_{\mathbb Q}\mathbb Q_\ell,
 H^{15}_\ell(\Mbar_{g,n})\right).
\]
Theorem 1.1 of \cite{canning2024a} for $g\ge2$ and
Theorem~\ref{thm:cited-primitive-hook} for $g=1$ describe its
semisimplification as
copies of $\Pmot_\ell$ together with
$\delta_{g,1}a_\lambda$ copies of $\Sonesix_\ell$. Let $m_{\lambda,\ell}$
be the number of copies of $\Pmot_\ell$ in this description.
Comparison commutes with the rational $\Sn_n$-action and therefore
with passage to each multiplicity space. Since both cusp objects
have rank two, it gives
\[
 2m_{\lambda,\ell}+2\delta_{g,1}a_\lambda
 =\dim_{\mathbb Q_\ell}T_{\lambda,\ell}
 =\dim_{\mathbb Q}T_\lambda
 =2m_\lambda+2\delta_{g,1}a_\lambda.
\]
Hence $m_{\lambda,\ell}=m_\lambda$. The genus-zero vanishing
transfers by the same comparison. Regrouping the Specht factors
proves the semisimplified Galois formula in every genus.
\end{proof}

\begin{definition}[Multiplicity modules and characteristic series]
\label{def:character-module}
For each stable $(g,n)$ let $\En_{g,n}$ be the rational $\Sn_n$-module of
Theorem~\ref{thm:motivic-types} and $m^\lambda_{g,n}$ the multiplicity of
$V_\lambda$ in it.
We call $\En_{g,n}$ the $\Pmot$-multiplicity module. For fixed $g$, define
its Frobenius characteristic series by
\[
 F_g=\sum_{\substack{n\ge0\\2g-2+n>0}}
 \ch_n(\En_{g,n})\in\widehat\Lambda.
\]
\end{definition}

\begin{definition}\label{def:low-genus-eleven-hook}
For a finite set $I$, write $K_I=K_I^{11}$. Set $K_I=0$ if $|I|<11$.
Otherwise $K_I$ is generated over $\mathbb Q$ by ordered eleven-tuples
of distinct elements, with relations
\[
 [a_{\sigma(1)},\ldots,a_{\sigma(11)}]
 =\operatorname{sgn}(\sigma)[a_1,\ldots,a_{11}],\qquad
 \sum_{j=0}^{11}(-1)^j
 [a_0,\ldots,\widehat{a_j},\ldots,a_{11}]=0.
\]
Choose an ordering of $I$ and an anchor $a\in I$. The symbols $[B,a]$,
with $B$ an increasing ten-element subset of $I\setminus\{a\}$,
give a basis. Relabelling acts on the tuple presentation.
For an ordered tuple $P$, let $f_P:\Mbar_{1,I}\to\Mbar_{1,[11]}$
forget all other markings and label the retained markings in the order
of $P$. Write $\omega_I([P],u)=f_P^*u$ for $u\in\Soneone$, extended linearly.
\end{definition}

\begin{definition}\label{def:rational-tail-hook-map}
For $T\subseteq I$ with $|T|\geq2$ and a new flag $p$, put $A=I\setminus T$.
The rational-tail map $r_T:K_I\to K_{A\cup\{p\}}$ retains a tuple with
no entry in $T$, replaces its unique entry in $T$ by $p$ when there is
one, and is zero when there are at least two. Replacement preserves
the tuple order.
\end{definition}

The anchor basis and the rational-tail rule can be checked on an
exterior power. For $|I|\ge11$, let $\mathbb Q^I$ have basis
$(e_i)_{i\in I}$, and let
$\varepsilon_I(e_i)=1$. Contraction by $\varepsilon_I$ induces
\[
 K_I\cong\bigwedge^{10}\ker(\varepsilon_I),\qquad
 [i_1,\ldots,i_{10},a]\longmapsto
 \bigwedge_{j=1}^{10}(e_{i_j}-e_a).
\]
Indeed, the image of contraction on $\bigwedge^{12}\mathbb Q^I$
is $\bigwedge^{11}\ker(\varepsilon_I)$, and its kernel on
$\bigwedge^{11}\mathbb Q^I$ is the same space. This proves the
quotient description and the anchor basis. The linear map that
sends $e_i$ to itself for $i\notin T$ and to $e_p$ for $i\in T$
preserves augmentation. Its exterior power gives $r_T$: a tuple
with two entries in $T$ acquires a repeated $p$ and vanishes.
Thus the rule respects all hook relations.

\begin{proposition}[Canning--Larson--Payne {\cite[Theorem 1.1 and Proposition 2.3]{canning2023}}]
\label{prop:low-genus-threshold}
Let $g,n\geq0$ satisfy $2g-2+n>0$. Then $H^{11}(\Mbar_{g,n})=0$
unless $g=1$ and $n\geq11$. For $n\geq11$, the pullbacks of the
weight-twelve cusp form identify
\[
H^{11,0}(\Mbar_{1,n})\cong K_n^{11}\otimes_{\mathbb Q}\mathbb C.
\]
Those indexed by $11$-subsets containing a fixed marking form a basis.
\end{proposition}

\begin{lemma}[Canning--Larson--Payne {\cite[Lemma 2.2]{canning2023}}]
\label{lem:cited-eleven-hook-pullback}
Let $n\geq11$, let $A\subset[n]$ be ordered with $|A|=11$, and let
\[
\iota_B:D_B=\Mbar_{1,B\cup p}\times\Mbar_{0,B^c\cup p'}
\longrightarrow\Mbar_{1,n}
\]
be a stable separating gluing map. Let $\omega_A$ be the forgetful
pullback of the cusp form. If $A\subset B$, put $\epsilon_B(A)=A$;
if $|A\cap B|=10$, replace the unique element of $A\setminus B$ by
$p$, retaining its position in the ordering. Then
\[
\iota_B^*\omega_A=
\begin{cases}
\operatorname{pr}_1^*\omega_{\epsilon_B(A)},&|A\cap B|\geq10,\\
0,&|A\cap B|\leq9.
\end{cases}
\]
\end{lemma}

\begin{lemma}\label{lem:motivic-types-hook-injection}
Let $I$ be a finite marking set with $|I|\ge11$, and let $R$ be the
Betti realization or the $\ell$-adic realization for a prime $\ell$.
The maps in Definition~\ref{def:low-genus-eleven-hook} induce an
actual $\Sn_I$-equivariant injection
\[
 \omega_{I,R}:K_I\otimes\Soneone_R
 \longrightarrow H^{11}_R(\Mbar_{1,I}).
\]
For $R=\mathrm B$, its complex image is
$H^{11,0}(\Mbar_{1,I})\oplus H^{0,11}(\Mbar_{1,I})$.
The injections commute with forgetful pullback and with the
rational-tail maps of Definition~\ref{def:rational-tail-hook-map}.
\end{lemma}

\begin{proof}
The source $\Soneone_{\mathrm B}$ has only Hodge types $(11,0)$
and $(0,11)$. On its $(11,0)$ line, the forgetful maps satisfy the
tuple relations and send the anchor basis to the basis in
Proposition~\ref{prop:low-genus-threshold}. The same assertions
hold on its conjugate line. The rational maps therefore descend
through the tuple relations, and their complexification is an
isomorphism onto the two displayed Hodge summands. This proves
injectivity over $\mathbb Q$.

Forgetting markings acts on tuples by retaining their labels, so
compatibility with forgetful pullback follows from composition of
the forgetful morphisms. Lemma~\ref{lem:cited-eleven-hook-pullback}
gives the rational-tail formula on the $(11,0)$ line and, by
conjugation, on the $(0,11)$ line. It therefore gives an identity
of rational cohomology maps on the whole source. All the forgetful
and clutching morphisms are defined over $\mathbb Q$. Comparison
transfers these identities, the relations, and injectivity to
$\ell$-adic cohomology. The resulting maps commute with
$G_{\mathbb Q}$ and with relabelling.
\end{proof}

\begin{proposition}\label{prop:eleven-hook-realizations}
Let $(g,n)$ be stable and let $R$ be the Betti realization or the
$\ell$-adic realization for any prime $\ell$. Then
\[
H^{11}_R(\Mbar_{g,n})\cong
\begin{cases}
K_n^{11}\otimes\Soneone_R,&g=1,\\
0,&g\neq1.
\end{cases}
\]
These are actual equivariant isomorphisms, compatible with forgetful
pullback and with the boundary formula in
Lemma~\ref{lem:cited-eleven-hook-pullback}.
\end{proposition}

We prove this proposition after the degree-thirteen theorem.

\begin{proposition}[Stable forgetting identities
  {\cite[Proposition 3.10 and the paragraph after Proposition 3.11]{bae2022}}]
\label{prop:external-stable-forgetting}
Let \(2g-2+n>0\), let
\(\pi:\overline{\mathcal M}_{g,n+1}\to\overline{\mathcal M}_{g,n}\)
forget marking \(n+1\), and let \(D_{i,n+1}\) be the image of the
\(i\)-th section, the rational tail carrying \(i,n+1\).
In rational Chow groups,
\[
 \pi^*\psi_i=\psi_i-D_{i,n+1},\qquad
 \pi^*\kappa_r=\kappa_r-\psi_{n+1}^{r}\quad(r\ge0),
\]
\[
 \pi_*\psi_{n+1}^{r+1}=\kappa_r\quad(r\ge0),\qquad
 \kappa_0=(2g-2+n)\,1
 \quad\text{on }\overline{\mathcal M}_{g,n}.
\]
\end{proposition}

\begin{theorem}[Arbarello--Cornalba {\cite[Theorem 2.2]{arbarello1998}}]
\label{thm:cited-divisor-generation}
Let $(g,n)$ be stable. Then $H^2(\Mbar_{g,n};\mathbb Q)$ is generated
by $\kappa_1$, the cotangent classes $\psi_i$, the nonseparating boundary
class $\delta_{\mathrm{irr}}$, and the classes $\delta_{a,A}$ with
$0\leq a\leq g$, $A\subset[n]$, $2a-2+|A|\geq0$, and
$2(g-a)-2+|A^c|\geq0$.
Let $t\ge3$ and let $L$ be a finite marking set. Let $\mathcal D_{t,L}$
contain one representative of each stable separating divisor modulo
$(a,A)\sim(t-a,L\setminus A)$. Then
\[
 \{\kappa_1\}\ \cup\ \{\psi_i:i\in L\}\ \cup\
 \{\delta_{\mathrm{irr}}\}\ \cup\
 \{\delta_{a,A}:(a,A)\in\mathcal D_{t,L}\}
\]
is a basis of $H^2(\Mbar_{t,L};\mathbb Q)$.
\end{theorem}

Here $\delta_\Gamma=[\Gamma,1]=\xi_{\Gamma*}1/|\Aut(\Gamma)|$ for a
one-edge graph $\Gamma$, in the normalization of
Definition~\ref{def:stable-graphs}. Thus
$\delta_{\mathrm{irr}}=\tfrac12\xi_{\mathrm{irr}*}1$ in positive genus,
and it is zero in genus zero. An unstable symbol $\delta_{a,A}$ is
zero. Complementary descriptions satisfy
$\delta_{a,A}=\delta_{g-a,A^c}$ and represent one divisor.
For a separating graph the normalization factor is one, except when
$n=0$ and $g=2a$, when it is $1/2$.
For a root $q\in L$, one may take $\mathcal D_{t,L}$ to consist of
exactly the stable representatives with $q\in A$, allowing every
$0\le a\le t$ subject to stability. For $L=\varnothing$, take
$(a,\varnothing)$ with $1\le a\le\lfloor t/2\rfloor$; the equal-genus
divisor occurs once.

Each displayed generator is the class of a rational algebraic
cycle defined over $\mathbb Q$. Consequently degree-two cohomology
is a direct sum of Tate structures in both realization categories.
More explicitly, take the rational vector
space on these generators and its cycle-class map. The Betti map
is surjective, and comparison identifies its scalar extension with
the $\ell$-adic cycle-class map after the common Tate twist. Its
kernel therefore extends from the same rational relation space.
This realizes the rational divisor multiplicity module itself,
including its relabelling action, in every realization.

\begin{proposition}[Divisor identities in genera at most two {\cite[Theorem 2.2]{arbarello1998}}]
\label{prop:genus-three-picard-input}
Let $(h,|L|)$ be stable with $0\le h\le2$.
Write $\delta_{c,A}$ for the divisor with one side of genus $c$ carrying
$A$, require both sides with their attaching flags to be stable, and
identify $\delta_{c,A}=\delta_{h-c,L\setminus A}$.
Let $\delta_c$ sum distinct divisors of that type, counting complementary
pairs once, and put $\delta_{\mathrm{irr}}=\tfrac12\xi_{\mathrm{irr}*}1$
when the labelled nonseparating normalization exists, and zero otherwise.
Then $H^2(\Mbar_{h,L};\mathbb Q)$ is generated by $\kappa_1$, all $\psi_i$,
and the stable boundary divisors.
For genus zero and distinct $x,y,z\in L$ one has
\[
 \psi_z=\sum_{\substack{A\subset L, z\in A, x,y\notin A\\
 |A|,|L\setminus A|\ge2}}\delta_{0,A},\qquad
 \kappa_1=\sum_{\substack{A\subset L, x,y\notin A\\
 |A|,|L\setminus A|\ge2}}(|A|-1)\delta_{0,A}.
\]
For genus one one has
\[
 \psi_i=\frac{\delta_{\mathrm{irr}}}{12}
 +\sum_{\substack{T\subseteq L, i\in T\\|T|\ge2}}\delta_{0,T},
 \qquad \kappa_1=\sum_{i\in L}\psi_i-\delta_0.
\]
For genus two one has
\[
 5\kappa_1=5\sum_{i\in L}\psi_i+\delta_{\mathrm{irr}}
 -5\delta_0+7\delta_1,
\]
with node flags treated as markings.
\end{proposition}

\begin{theorem}[Nonseparating divisor pullbacks
  {\cite[Lemma 3.2]{arbarello1998}}]
\label{thm:cited-nonseparating-divisor-pullbacks}
Let $h\ge1$, let $L$ be finite with $2h-2+|L|>0$, and let $u,v$
be distinct labels outside $L$. Let
\[
 \xi_{uv}:\Mbar_{h-1,L\cup\{u,v\}}\longrightarrow\Mbar_{h,L}
\]
identify the markings $u,v$, and define
\[
 \mathscr A_{h,L}^{u|v}=\left\{(b,S):
 \begin{array}{l}
 0\le b\le h-1,\quad S\subseteq L,\\
 2b-1+|S|\ge0,\quad
 2(h-1-b)-1+|L\setminus S|\ge0
 \end{array}\right\}.
\]
Then, with every right-hand class taken in genus $h-1$,
\begin{align*}
 \xi_{uv}^*\kappa_1&=\kappa_1,\\
 \xi_{uv}^*\psi_i&=\psi_i\qquad(i\in L),\\
 \xi_{uv}^*\delta_{\mathrm{irr}}
 &=\delta_{\mathrm{irr}}-\psi_u-\psi_v
   +\sum_{(b,S)\in\mathscr A_{h,L}^{u|v}}\delta_{b,S\cup\{u\}}.
\end{align*}
For every stable separating divisor $\delta_{a,A}$ on $\Mbar_{h,L}$,
\[
 \xi_{uv}^*\delta_{a,A}=
 \begin{cases}
  \delta_{a,\varnothing},&h=2a,\ A=L=\varnothing,\\
  \delta_{a,A}+\delta_{a-1,A\cup\{u,v\}},&\text{otherwise}.
 \end{cases}
\]
\end{theorem}

\begin{theorem}[Clutching intersections with tautological decorations
  {\cite[Propositions 2.14 and 2.19, Lemma 2.27, Theorem 2.29 of arXiv:1808.05817v1]{schmitt2018}}]
\label{thm:genus-three-excess-cited}
Let $A,B$ be stable graphs of the same type and let $\alpha,\beta$ be
tautological decorations on their vertex products. For each flag $h$,
write $L_h$ for its cotangent line bundle. Then
\[
 [A,\alpha][B,\beta]=
 \frac1{|\Aut(A)||\Aut(B)|}
 \sum_{[\Gamma,f,g]\in\mathcal R(A,B)}\xi_{\Gamma*}
 \left(f^*\alpha\,g^*\beta
 \prod_{\{h,h'\}\in H(f,g)}(-\psi_h-\psi_{h'})\right).
\]
The fibre product of the labelled clutching maps has components
$X_\Gamma$ indexed by these generic structures. Its excess bundle on
such a component is the direct sum of the node smoothing lines
$L_h^\vee\otimes L_{h'}^\vee$ over $\{h,h'\}\in H(f,g)$.
Cotangent classes at retained flags pull back to those flags, and a
logarithmic kappa class pulls back to the sum over its inverse vertices.
\end{theorem}

\begin{lemma}[Ordered cohomological excess identity]
\label{lem:genus-three-formula-odd-excess}
Let $A,B$ be stable graphs of the same type, and let
$\alpha\in H^*(X_A;\mathbb Q)$ and $\beta\in H^*(X_B;\mathbb Q)$ be
homogeneous classes. Then the product identity of
Theorem~\ref{thm:genus-three-excess-cited} holds for $\alpha,\beta$,
with $f^*\alpha$ preceding $g^*\beta$, including when both classes have
odd degree. The sum over $\mathcal R(A,B)$ has no additional graph
automorphism factor.
\end{lemma}

\begin{proof}
The fibre-product components and their excess bundles are those of
Theorem~\ref{thm:genus-three-excess-cited}. On a normal-crossing chart,
the Thom identity for a component with excess bundle $\mathcal N$
multiplies the restricted coefficient classes by $c_{\rm top}(\mathcal N)$.
This is an identity of cohomological Gysin maps: tensoring the Thom
classes with $\alpha$ and $\beta$ does not require these coefficients
to be algebraic. Each Thom class has even degree. Keeping the coefficients
in the order $\alpha,\beta$ therefore gives
\[
 f^*\alpha\,g^*\beta\,c_{\rm top}(\mathcal N)
 =f^*\alpha\,g^*\beta
   \prod_{\{h,h'\}\in H(f,g)}(-\psi_h-\psi_{h'}).
\]
Proper pushforward and descent from the charts give the asserted
identity. The factors $1/|\Aut(A)|$ and $1/|\Aut(B)|$ come from the
normalizations of the two input classes.

An automorphism of $\Gamma$ preserving both specified contractions fixes
every half-edge retained by either contraction. Genericity says that
these are all the half-edges. It also fixes the labelled legs and hence
every vertex of a connected graph with an edge. An edgeless connected
graph has just one vertex, which is fixed as well. Thus the action on
specified generic structures is free. Summing structures on a fixed
representative and dividing by $|\Aut(\Gamma)|$ is consequently the
same as summing their isomorphism classes once.
\end{proof}

\begin{definition}\label{def:low-genus-thirteen-modules}
For a finite marking set $J$ of cardinality $m$, define $U_{0,J}=0$.
For $h\geq2$, define
\[
U_{h,[m]}=
\bigoplus_{a=10}^{m}\operatorname{Ind}_{\Sn_a\times\Sn_{m-a}}^{\Sn_m}
\left(\operatorname{Res}_{\Sn_a}^{\Sn_{a+1}}K_{a+1}^{11}
\boxtimes\mathbf1\right).
\]
Define
\[
\begin{split}
U_{1,[m]}={}&
\mathbf1_{m\geq12}\operatorname{Ind}_{\Sn_{12}\times\Sn_{m-12}}^{\Sn_m}
(V_{(2,1^{10})}\boxtimes\mathbf1)\\
&\oplus\bigoplus_{a=10}^{m-3}
\operatorname{Ind}_{\Sn_a\times\Sn_{m-a}}^{\Sn_m}
\left((V_{(a-10,1^{10})}\oplus V_{(a-9,1^9)})\boxtimes\mathbf1\right).
\end{split}
\]
The first term is omitted when $m<12$; empty sums and Specht symbols
with nonpositive first part are zero. Transport these modules by
bijections from $[m]$ to $J$; each restriction fixes the node flag.
\end{definition}

\begin{theorem}[Canning--Larson--Payne--Willwacher {\cite[Theorem 1.7 and Corollary 4.9]{canning2026}}]
\label{thm:cited-thirteen-cohomology}
Let $(g,n)$ be stable. Then
\[
H^{13}(\Mbar_{g,n})\cong U_{g,[n]}\otimes\Lmot\Soneone
\]
as an $\Sn_n$-equivariant Hodge structure and as an actual
$\ell$-adic Galois representation. For all stable elliptic-tail gluing
maps $\iota_A$, the map
\[
\bigoplus_A
H^{11}(\Mbar_{1,A\cup p})\otimes
H^0(\Mbar_{g-1,A^c\cup p'})\otimes\Lmot
\xrightarrow{\ \sum_A\iota_{A*}\ }H^{13}(\Mbar_{g,n})
\]
is surjective. For $g\geq2$ it is also injective.
\end{theorem}

\begin{proof}[Proof of Proposition~\ref{prop:eleven-hook-realizations}]
The vanishing for $g\neq1$ and for $g=1$, $n<11$ follows from
Proposition~\ref{prop:low-genus-threshold} and comparison. Let
$g=1$ and $n\ge11$, and put $q=n-1$. By
Lemma~\ref{lem:motivic-types-hook-injection}, for every $m\ge11$,
\[
 \dim_{\mathbb Q}H^{11}_{\mathrm B}(\Mbar_{1,m})
 \ge 2\binom{m-1}{10}.
\]
We obtain equality for $m=n$ from
Theorem~\ref{thm:cited-thirteen-cohomology} at $(2,q)$.
In genus two, both factors in every elliptic-tail gluing map are
stable for every subset $A\subseteq[q]$. The theorem makes the
direct sum of these Gysin maps an isomorphism, and each degree-zero
factor has dimension one. On the other hand, the explicit formula
for $U_{2,[q]}$ in Definition~\ref{def:low-genus-thirteen-modules}
gives
\[
 \begin{aligned}
 \sum_{a=10}^{q}\binom qa
 \dim_{\mathbb Q}H^{11}_{\mathrm B}(\Mbar_{1,a+1})
 &=\dim_{\mathbb Q}H^{13}_{\mathrm B}(\Mbar_{2,q})\\
 &=2\sum_{a=10}^{q}\binom qa\binom a{10}.
 \end{aligned}
\]
Here restriction to $\Sn_a$ preserves the dimension
$\dim K_{a+1}^{11}=\binom a{10}$, and induction multiplies it by
$\binom qa$. Every summand in
\[
 \sum_{a=10}^{q}\binom qa
 \left(\dim_{\mathbb Q}H^{11}_{\mathrm B}(\Mbar_{1,a+1})
       -2\binom a{10}\right)=0
\]
is nonnegative by the hook injection. In particular, the term
$a=q$ vanishes. Thus
$\dim_{\mathbb Q}H^{11}_{\mathrm B}(\Mbar_{1,n})
=2\binom{n-1}{10}$, and the injection $\omega_{[n],\mathrm B}$
is an isomorphism of Hodge structures.

Comparison, as in Lemma~\ref{lem:motivic-types-hook-injection},
makes $\omega_{[n],\ell}$ bijective. Its relabelling,
forgetful, and boundary compatibilities are those already proved
in Lemma~\ref{lem:motivic-types-hook-injection}.
\end{proof}

\begin{definition}\label{def:degree-thirteen-boundary-source}
For $\Gamma$ of type $(g,n)$ with one edge, with $X_\Gamma$ as in
Definition~\ref{def:stable-graphs} and $A_\Gamma=\Aut(\Gamma)$, define
\[
\mathcal D^{13}_{g,n,R}=
\bigoplus_{[\Gamma]}H^{13}_R([X_\Gamma/A_\Gamma])\otimes\Lmot_R,
\qquad
\Phi^{15}_{g,n,R}=\sum_{[\Gamma]}\xi_{\Gamma*},
\]
for $R=\mathrm B$ or $R=\ell$ (normalization of Definition~\ref{def:stable-graphs}).
The Tate factor is the codimension-one Gysin twist.
\end{definition}

\begin{definition}\label{def:complete-thirteen-multiplicity}
For a stable $(h,J)$ let $\Pi_{h,J}$ be the rational
relabelling module underlying $H^2(\Mbar_{h,J})\otimes\Lmot^{-1}$.
For a stable one-edge graph $\Gamma$ with separating vertices $v,w$,
write $J_v=F_\Gamma(v)$, $h_v=g(v)$, and set
\[
\begin{split}
M_\Gamma={}&(U_{h_v,J_v}\boxtimes\mathbf1)
\oplus(\mathbf1\boxtimes U_{h_w,J_w})\\
&\oplus\mathbf1_{h_v=1}(K_{J_v}^{11}\boxtimes\Pi_{h_w,J_w})
\oplus\mathbf1_{h_w=1}(\Pi_{h_v,J_v}\boxtimes K_{J_w}^{11}).
\end{split}
\]
For a nonseparating graph put
$M_\Gamma=U_{g-1,[n]\sqcup\{p,p'\}}$. In each case graph
automorphisms act through all flag bijections and vertex exchanges.
Put $B^{(1)}_{g,n}=\bigoplus_{[\Gamma]}M_\Gamma^{A_\Gamma}$.
\end{definition}

\begin{proposition}[Degree-thirteen boundary input]\label{prop:h13-input}
Let $(g,n)$ be stable and let $R$ be the Betti realization or any
$\ell$-adic realization. Then
\[
\mathcal D^{13}_{g,n,R}\cong B^{(1)}_{g,n}\otimes\Pmot_R.
\]
Under this identification $\Phi^{15}_{g,n,R}$ is the sum of the
ordinary quotient-stack clutching Gysin maps, with no edge-order
determinant. The maps are equivariant under relabelling and, for
$R=\ell$, under $G_{\mathbb Q}$. Comparison commutes with every
Specht projection and these maps. If
\[
\operatorname{im}\Phi^{15}_{g,n,\mathrm B}
=\En_{g,n}\otimes\Pmot_{\mathrm B},
\]
then for every prime $\ell$ there is an actual isomorphism
\[
\operatorname{im}\Phi^{15}_{g,n,\ell}
\cong(\En_{g,n}\otimes_{\mathbb Q}\mathbb Q_\ell)\otimes\Pmot_\ell.
\]
If the Betti map is surjective onto the full target, the same is true
of the $\ell$-adic map, and this is an actual decomposition of the target.
\end{proposition}

\begin{proof}
\smallskip\noindent\emph{The complete source.}
Consider a separating one-edge graph $\Gamma$. Put
$Y_v=\Mbar_{h_v,J_v}$ and $Y_w=\Mbar_{h_w,J_w}$.
Theorem~\ref{thm:cited-low-odd-vanishing} and comparison give the
vanishing of odd cohomology through degree nine in both
realizations. In a K\"unneth summand of degree thirteen, exactly one
factor has odd degree. It must have degree eleven or thirteen.
Consequently
\[
\begin{split}
 H^{13}_R(Y_v\times Y_w)\cong{}&
 (H^{13}_R(Y_v)\otimes H^0_R(Y_w))
 \oplus(H^0_R(Y_v)\otimes H^{13}_R(Y_w))\\
 &\oplus(H^{11}_R(Y_v)\otimes H^2_R(Y_w))
 \oplus(H^2_R(Y_v)\otimes H^{11}_R(Y_w)).
\end{split}
\]
The degree-zero factors are trivial. Substitute
Theorem~\ref{thm:cited-thirteen-cohomology},
Proposition~\ref{prop:eleven-hook-realizations}, and the divisor
cycle-class comparison following
Theorem~\ref{thm:cited-divisor-generation}. This identifies the
displayed sum with
$M_\Gamma\otimes\Lmot_R\otimes\Soneone_R$.
For a nonseparating graph, its sole factor is
$\Mbar_{g-1,[n]\sqcup\{p,p'\}}$, and
Theorem~\ref{thm:cited-thirteen-cohomology} gives the same
identification with the prescribed $M_\Gamma$.

All these identifications respect flag bijections. A vertex
exchange has no K\"unneth sign here: in each summand the two degrees
have opposite parity, so their product is even. Passing to the
invariant parts by Set-up~\ref{setup:standing}, tensoring
with the Gysin factor $\Lmot_R$, and summing therefore gives
\[
 \mathcal D^{13}_{g,n,R}
 \cong\bigoplus_{[\Gamma]}M_\Gamma^{A_\Gamma}\otimes\Pmot_R
 =B^{(1)}_{g,n}\otimes\Pmot_R.
\]

\smallskip\noindent\emph{The geometric maps.}
The Gysin maps are the quotient-stack pushforwards normalized as in
Definition~\ref{def:stable-graphs}.

The stacks, clutching morphisms, forgetful morphisms, and divisor
cycles are defined over $\mathbb Q$. The hook realizations come
from the forgetful maps, the degree-thirteen realizations from
their elliptic-tail Gysin images in
Theorem~\ref{thm:cited-thirteen-cohomology}, and the degree-two
realizations from the cycle-class maps. Artin comparison respects
these operations, K\"unneth, and finite-group invariants. It
therefore identifies the Betti and \'etale Gysin maps and
commutes with relabelling and every rational Specht projector.
The algebraic maps also commute with $G_{\mathbb Q}$ in their
$\ell$-adic realizations.

\smallskip\noindent\emph{The actual image.}
Assume the stated Betti image equality. For $\lambda\vdash n$, put
\[
 C_\lambda=
 \operatorname{Hom}_{\mathbb Q[\Sn_n]}(V_\lambda,B^{(1)}_{g,n}),
 \qquad
 m_\lambda=\dim_{\mathbb Q}
 \operatorname{Hom}_{\mathbb Q[\Sn_n]}(V_\lambda,\En_{g,n}).
\]
Apply
$\operatorname{Hom}_{\mathbb Q_\ell[\Sn_n]}
 (V_\lambda\otimes_{\mathbb Q}\mathbb Q_\ell,-)$
to $\Phi^{15}_{g,n,\ell}$. Its source is
\[
 (C_\lambda\otimes_{\mathbb Q}\mathbb Q_\ell)\otimes\Pmot_\ell.
\]
This multiplicity functor is exact by Set-up~\ref{setup:standing}.
Since $\Pmot_\ell$ is simple, the image in this multiplicity space
is a quotient of a direct sum of copies of $\Pmot_\ell$, and hence is
$\Pmot_\ell^{\oplus r_\lambda}$ for an integer $r_\lambda\ge0$.
Comparison with the Betti multiplicity map gives
\[
 2r_\lambda=2m_\lambda.
\]
Thus $r_\lambda=m_\lambda$ for every partition, and regrouping the
Specht factors gives the claimed actual image isomorphism.

\smallskip\noindent\emph{Surjectivity onto the target.}
If the Betti map is surjective, comparison gives
\[
 \rank_{\mathbb Q_\ell}\Phi^{15}_{g,n,\ell}
 =\rank_{\mathbb Q}\Phi^{15}_{g,n,\mathrm B}
 =\dim_{\mathbb Q}H^{15}_{\mathrm B}(\Mbar_{g,n})
 =\dim_{\mathbb Q_\ell}H^{15}_\ell(\Mbar_{g,n}).
\]
The $\ell$-adic map is therefore surjective.
\end{proof}

\begin{lemma}[Row-bound calculus]\label{lem:row-bound-calculus}
Say a representation of a symmetric group has row bound $r$ if every
Specht constituent has at least $r$ rows.
\begin{enumerate}
\item Restriction fixing one flag lowers a row bound by at most one.
Fixing two flags and taking their ordinary exchange invariants also
lowers it by at most one. Littlewood--Richardson induction preserves
the row bound of either factor. Subrepresentations, quotients, and
finite-group invariants preserve row bounds.
\item The hooks $K^{11}_J$ have eleven rows. Each nonzero $U_{h,J}$
of Definition~\ref{def:low-genus-thirteen-modules} has row bound ten,
and hence, by Theorem~\ref{thm:cited-thirteen-cohomology},
$H^{13}(\Mbar_{h,J})$ has row bound ten for every stable $(h,J)$.
\item For every stable $(g,n)$, including genus one, $B^{(1)}_{g,n}$
of Definition~\ref{def:complete-thirteen-multiplicity} has row bound
nine, and so does every ordinary one-edge image in degree fifteen.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Restriction of a Specht module with one flag fixed removes one
corner and lowers the number of rows by at most one. With two flags,
ordinary invariants under their exchange satisfy
\[
\begin{gathered}
\operatorname{Hom}_{\Sn_m}\!\left(
V_\mu,
\left(\operatorname{Res}^{\Sn_{m+2}}_{\Sn_m\times\Sn_2}
V_\nu\right)^{\Sn_2}\right)
\neq0\\
\quad\Longrightarrow\quad
\nu/\mu\text{ is a horizontal two-strip}.
\end{gathered}
\]
This is the Pieri rule. A horizontal strip meets the first column
in at most one box, so taking these invariants also decreases the
number of rows by at most one. Finally, every constituent of
$\operatorname{Ind}_{\Sn_a\times\Sn_b}^{\Sn_{a+b}}
(V_\rho\boxtimes V_\sigma)$ contains both diagrams $\rho,\sigma$.
Thus induction preserves the lower row bound of either factor.
Subrepresentations and quotients preserve such bounds as well, and
finite invariants are direct summands.

(2) The formulas of Definition~\ref{def:low-genus-thirteen-modules}
give at least ten rows for each nonzero $U_{h,J}$. For $h\geq2$ they
fix one flag of an eleven-row hook and induce; for $h=1$ all the
displayed hooks have ten or eleven rows.

(3) In the separating terms of
Definition~\ref{def:complete-thirteen-multiplicity}, fixing the node
therefore leaves at least nine rows in a $U$ factor, or at least
ten in a $K^{11}$ factor. Tensoring externally with the divisor
module on the other vertex and inducing in the ordinary labels
preserves these bounds. In the nonseparating term, taking ordinary
invariants under the two node flags leaves at least nine rows.
There is no determinant character for this exchange in the ordinary
Gysin source. If a graph symmetry exchanges vertices, its invariant
summand is a direct summand of the representation induced from the
subgroup preserving the vertices. Such symmetries cannot introduce
new Specht constituents. This proves the bound for $B^{(1)}_{g,n}$,
including genus one. By Proposition~\ref{prop:h13-input}, the same
bound holds for every ordinary one-edge image in degree fifteen.
\end{proof}
\section{The genus-one and genus-two formulas}\label{sec:04-low-genus}

\begin{definition}\label{def:symplectic-coefficients-and-forgetful-spans}
For $g\geq2$, let $\mathbb H_g=R^1\pi_*\mathbb Q$ be the weight-one
variation associated with the universal smooth curve over $\Mopen_g$.
For a partition $\lambda$ of length at most $g$, let
$\mathbb V_\lambda$ be its irreducible symplectic variation, normalized
to weight $|\lambda|$; for $g=2$ we also write
$\mathbb V_{a,b}=\mathbb V_{(a,b)}$ for $a\geq b\geq0$. For $n>0$, let $\pi_i:\Mopen_{g,n}\to
\Mopen_{g,n-1}$ forget the $i$th marking, and put
\[
\mathcal F^k_{g,n}=\sum_{i=1}^n\pi_i^*W_kH^k(\Mopen_{g,n-1}),
\qquad
\Psi^k_{g,n}=\sum_{i=1}^n\psi_i\mathcal F^{k-2}_{g,n}.
\]
Set both spans to zero for $n=0$, and write
$\mathcal O_{g,n}=W_{15}H^{15}(\Mopen_{g,n})$.
\end{definition}

\begin{theorem}[Deligne {\cite[Section 3.2]{deligne1971}}]
\label{thm:cited-ordinary-weight-sequence}
Let $X$ be a smooth proper complex algebraic variety, let $D\subset X$
be a normal-crossings divisor, and put $U=X\setminus D$. Let
$D^{[p]}$ be the normalized locus of $p$ distinct local branches,
with the orientation local system $\epsilon_p$, and set $D^{[0]}=X$.
Then the ordinary weight spectral sequence is
\[
E_1^{-p,q}=H^{q-2p}(D^{[p]},\epsilon_p)\otimes\Lmot^p
\Longrightarrow H^{q-p}(U).
\]
Its first differential is alternating Gysin pushforward. It
degenerates at $E_2$, and $E_2^{-p,q}=\operatorname{Gr}_q^W H^{q-p}(U)$.
\end{theorem}

\begin{proposition}[The primitive degree-fifteen quotient]
\label{prop:primitive-degree-fifteen-quotient}
For $g\geq2$ and $n\geq0$, the restriction to the open moduli space gives
a right-exact sequence
\[
B^{(1)}_{g,n}\otimes\Pmot
\xrightarrow{\ \Phi^{15}_{g,n,\mathrm B}\ }
H^{15}(\Mbar_{g,n})\longrightarrow\mathcal O_{g,n}\longrightarrow0.
\]
Moreover, $W_{13}H^{13}(\Mopen_{g,n})=0$ and
\[
\mathcal O_{g,n}/\mathcal F^{15}_{g,n}
\cong\bigoplus_{\substack{\lambda\vdash n\\\ell(\lambda)\leq g}}
W_{15}H^{15-n}(\Mopen_g,\mathbb V_\lambda)\otimes V_{\lambda^T}.
\]
For $n\geq15$ one has $\mathcal O_{g,n}=\mathcal F^{15}_{g,n}$.
Consequently, the maps $\Phi^{15}_{g,n,\mathrm B}$ are surjective for
all $n$ if and only if
$W_{15}H^{15-n}(\Mopen_g,\mathbb V_\lambda)=0$ for all
$0\leq n\leq14$ and all $\lambda\vdash n$ of length at most $g$.
\end{proposition}
\begin{proof}
\smallskip\noindent\emph{The boundary quotient.}
Apply Theorem~\ref{thm:cited-ordinary-weight-sequence} to local
normal-crossings charts for the boundary of $\Mbar_{g,n}$.
The branch complex is invariant under changes of chart. Descending its
ordered branch covers and taking the alternating part gives the
orientation local system; finite stabilizer invariants are exact over
$\mathbb Q$ (Set-up~\ref{setup:standing}). Thus the same complex
computes the stack cohomology.
Its terms are pure of the indicated weight, so its higher differentials
vanish as in the variety theorem. At the right end of the weight-fifteen
row this gives
\[
H^{13}(\widetilde{\partial\Mopen_{g,n}})\otimes\Lmot
\longrightarrow H^{15}(\Mbar_{g,n})
\longrightarrow W_{15}H^{15}(\Mopen_{g,n})\longrightarrow0,
\]
where the normalization is taken with its quotient-stack stabilizers.
Proposition~\ref{prop:h13-input} identifies the first term and its map
with $B^{(1)}_{g,n}\otimes\Pmot$ and $\Phi^{15}_{g,n,\mathrm B}$.

\smallskip\noindent\emph{The marking quotient.}
By Theorem~\ref{thm:cited-thirteen-cohomology},
$H^{13}(\Mbar_{g,n})$ is spanned by boundary Gysin images. These restrict to zero
on the open stack, whereas restriction surjects onto its lowest-weight
cohomology. Hence $W_{13}H^{13}(\Mopen_{g,n})=0$ for every $n$.
It follows that $\mathcal F^{13}_{g,n}=0$ and
$\Psi^{15}_{g,n}=\sum_i\psi_i\mathcal F^{13}_{g,n}=0$.
By \cite[Lemma 3.1]{canning2024a}, for $g\geq2$ and $n,k\geq0$ the
quotient $W_kH^k(\Mopen_{g,n})/(\mathcal F^k_{g,n}+\Psi^k_{g,n})$ is
$\Sn_n$-equivariantly isomorphic to
$\bigoplus_{\lambda\vdash n,\ \ell(\lambda)\leq g}
W_kH^{k-n}(\Mopen_g,\mathbb V_\lambda)\otimes V_{\lambda^T}$, and
$W_kH^k(\Mopen_{g,n})=\mathcal F^k_{g,n}$ if $n>0$ and $n\geq k$.
With $k=15$ this gives
the asserted quotient and the equality
$\mathcal O_{g,n}=\mathcal F^{15}_{g,n}$ for $n\geq15$.

\smallskip\noindent\emph{The finite reduction.}
Surjectivity of the sum of the boundary Gysin maps in every arity is equivalent to
$\mathcal O_{g,n}=0$ for all $n$. This implies the listed coefficient
vanishings by the quotient formula. Conversely, assume those
vanishings. At $n=0$ the forgetful span is zero. If
$\mathcal O_{g,n-1}=0$, every summand defining
$\mathcal F^{15}_{g,n}$ is zero. The quotient formula therefore gives
$\mathcal O_{g,n}=0$ successively for $n\leq14$.
For $n\geq15$ the equality with the forgetful span continues the same induction.
\end{proof}

The function $\mu$ below is the number-theoretic M\"obius function.

\begin{definition}\label{def:low-genus-series}\label{def:low-genus-serre-series}
Work over $\widehat\Lambda\otimes\mathbb Q(\Lmot)$. Put
\[
\OpenSerre_0=\frac{\prod_{r\geq1}(1+p_r)^{\frac1r\sum_{d\mid r}
\mu(r/d)(1+\Lmot^d)}-1}{\Lmot^3-\Lmot}
-\frac{h_1}{\Lmot^2-\Lmot}-\frac{h_2}{\Lmot+1}.
\]
Let $\mathcal T=h_1+$ terms of arity at least two be the unique series with
$\mathcal T\circ(h_1-\partial\OpenSerre_0)=h_1$. For a Laurent variable
$w$, let
\[
\mathcal P(w)=\prod_{r\geq1}(1+p_r)^{\frac1r\sum_{d\mid r}\mu(r/d)
(1-w^d-\Lmot^dw^{-d}+\Lmot^d)}
\]
and define
\[
\mathcal C_{12}=\operatorname*{Res}_{w=0}
\left[\frac{\mathcal P(w)-1}{(1-w)(1-\Lmot/w)}
\frac{w^{10}}{\Lmot^{11}}\left(w-\frac{\Lmot}{w}\right)dw\right].
\]
Expand the products in the $p_r$, with $\deg p_r=r$. At each arity take
the ordinary Laurent residue at $w=0$ over $\mathbb Q(\Lmot)$; in
particular,
\[
\frac1{1-w}=\sum_{a\geq0}w^a,
\qquad
\frac1{1-\Lmot/w}=-\sum_{b\geq1}\frac{w^b}{\Lmot^b}.
\]

Let $\OpenSerre_1$ be the arity sum of the equivariant Serre
characteristics of $\Mopen_{1,n}$, and for $g=0,1$ let
$\CompactSerre_g$ be the corresponding sum for $\Mbar_{g,n}$, in each
case over stable arities. Serre
characteristics use compactly supported cohomology with sign $(-1)^i$.
Write $f'=\partial f$ and $\dot f=\partial f/\partial p_2$, with
$\partial$ and $\Psi_r$ as in Section~\ref{sec:02-notation}. For $k\geq2$ let
$\mathsf S_k$ denote the sum of the pure Hodge structures of weight
$k-1$ attached to cusp forms for $\mathrm{SL}_2(\mathbb Z)$; it is zero when the cusp space
is zero, in particular for odd $k$; thus $\mathsf S_{12}=\Soneone$
and $\mathsf S_{16}=\Sonesix$. The operator $[\Soneone]$ retains
all Tate powers. Let $\phi$ denote Euler's totient function.
\end{definition}

\begin{theorem}[Getzler; correction of Consani--Faber
{\cite[Section 3]{getzler1998}, \cite[Section 4]{consani2006}}]
\label{thm:cited-genus-one-serre}
With the arity expansions of Definition~\ref{def:low-genus-series},
$\OpenSerre_0$ is the arity sum of the equivariant Serre
characteristics of $\Mopen_{0,n}$, $\mathcal T=h_1+\CompactSerre_0'$, and
\[
\begin{split}
\OpenSerre_1=\operatorname*{Res}_{w=0}\Bigg[
&\frac{\mathcal P(w)-1}{(1-w)(1-\Lmot/w)}
\left(\sum_{k\geq1}\frac{\mathsf S_{2k+2}+1}{\Lmot^{2k+1}}w^{2k}-1\right)
\left(w-\frac{\Lmot}{w}\right)dw\Bigg],\\
\CompactSerre_1=\Bigg(&\OpenSerre_1-
\frac12\sum_{r\geq1}\frac{\phi(r)}r\log(1-\Psi_r(\OpenSerre_0''))
+\frac{\dot{\OpenSerre}_0^2+\dot{\OpenSerre}_0+
\tfrac14\Psi_2(\OpenSerre_0'')}{1-\Psi_2(\OpenSerre_0'')}
\Bigg)\circ\mathcal T.
\end{split}
\]
These are identities in the arity-completed Grothendieck ring of
equivariant Hodge structures.
\end{theorem}

\begin{proposition}[Genus-one coefficient extraction]
\label{prop:genus-one-coefficient}
For $n\geq1$, the genus-one Serre series satisfies
\[
[\Soneone]\CompactSerre_1=\mathcal C_{12}\circ\mathcal T,
\qquad
\ch(\En_{1,n})=
\bigl[-[\Lmot^2](\mathcal C_{12}\circ\mathcal T)\bigr]_n.
\]
Each homogeneous arity component of the first identity is a Laurent
polynomial in $\Lmot$, so the second formula is finite in each arity.
\end{proposition}
\begin{proof}
In the residue of Theorem~\ref{thm:cited-genus-one-serre}, the only term containing
$\Soneone$ is the $k=5$ term
\[
\Soneone\,\Lmot^{-11}w^{10}.
\]
The other factors contain no cusp structures. Taking this coefficient
inside the residue gives $[\Soneone]\OpenSerre_1=\mathcal C_{12}$.
The remaining terms in the compactification identity are genus-zero
terms. Genus-zero compact cohomology is Tate by
Theorem~\ref{thm:cited-genus-zero-cycles}, and the explicit
$\OpenSerre_0$ has only Tate coefficients. Differentiation, Adams
operations, products, and the displayed formal expansions preserve
this property. These terms have no $\Soneone$ coefficient. Since
$\mathcal T=h_1+\CompactSerre_0'$ also has Tate coefficients, the
compactification identity gives
\[
[\Soneone]\CompactSerre_1
=([\Soneone]\OpenSerre_1)\circ\mathcal T
=\mathcal C_{12}\circ\mathcal T.
\]

The coefficient of $\Lmot^2\Soneone$ in the equivariant Serre
characteristic of $\Mbar_{1,n}$ comes only from $H^{15}$, by purity.
It occurs with a negative sign in the Serre characteristic.
Theorem~\ref{thm:motivic-types} identifies
its multiplicity module with $\En_{1,n}$, giving the second formula.

The residue is finite with the stated convention.
In fixed arity the numerator is a Laurent polynomial in $w$ and
$\Lmot$, and its negative $w$ powers have a lower bound. Both denominator
expansions in Definition~\ref{def:low-genus-series} have nonnegative
$w$ powers, so only finitely many terms contribute to the coefficient of $w^{-1}dw$.
Their coefficients are Laurent polynomials in $\Lmot$.
The series $\mathcal T$ has no constant term and has polynomial Tate
coefficients. Composition therefore uses finitely many terms at each
arity and preserves Laurent-polynomial coefficients.
\end{proof}

\begin{theorem}[Genus one]\label{thm:genus-one}
With the series of Definition~\ref{def:low-genus-series}, one has
\[
F_1=-[\Lmot^2](\mathcal C_{12}\circ\mathcal T),\qquad
\ch_n(\En_{1,n})=[F_1]_n.
\]
This module vanishes for $n<13$ and
is nonzero for $n\geq13$. Together with the primitive term in
Theorem~\ref{thm:motivic-types}, this gives decompositions of Hodge
structures and $\ell$-adic Galois representations before semisimplification
in every stable genus-one arity.
The ordinary one-edge Gysin image is exactly
$\En_{1,n}\otimes\Pmot$.
\end{theorem}

\begin{proof}
The coefficient assertion is Proposition~\ref{prop:genus-one-coefficient}.

\smallskip\noindent\emph{The threshold.}
Equivariant Poincar\'e duality with $\dim_{\mathbb C}\Mbar_{1,n}=n$ gives
\[
H^{15}(\Mbar_{1,n})
\cong H^{2n-15}(\Mbar_{1,n})^\vee\otimes\Lmot^n.
\]
For $1\leq n\leq7$ the degree on the right is negative.
For $8\leq n\leq12$ it is one of $1,3,5,7,9$, so
Theorem~\ref{thm:cited-low-odd-vanishing} gives zero.
At $n=13$, Proposition~\ref{prop:eleven-hook-realizations} gives
\[
H^{11}(\Mbar_{1,13})\cong V_{(3,1^{10})}\otimes\Soneone.
\]
Specht self-duality and
$\Soneone^\vee\otimes\Lmot^{11}\cong\Soneone$ therefore give
\[
H^{15}(\Mbar_{1,13})\cong V_{(3,1^{10})}\otimes\Pmot.
\]

For $n\ge13$ the forgetful map $\pi_n:\Mbar_{1,n+1}\to\Mbar_{1,n}$ has
a section, so $\pi_n^*$ is injective.
The nonzero $\Pmot$ substructure at $n=13$ persists under these Hodge
morphisms. Theorem~\ref{thm:motivic-types} and the distinct Hodge types
in Notation~\ref{def:motivic-pieces} place it in the $\Pmot$ summand.

\smallskip\noindent\emph{The ordinary boundary image.}
The lowest-weight boundary sequence, obtained by the same branch
localization used in Proposition~\ref{prop:primitive-degree-fifteen-quotient},
is $\mathcal D^{13}_{1,n,\mathrm B}
\xrightarrow{\Phi^{15}_{1,n,\mathrm B}} H^{15}(\Mbar_{1,n})
\longrightarrow W_{15}H^{15}(\Mopen_{1,n})\longrightarrow0$.
By \cite[Proposition 2.2]{canning2024a},
$W_{15}H^{15}(\Mopen_{1,n})\cong\mathsf S_{16}\otimes V_{(n-14,1^{14})}$
for $n\geq15$ and $W_{15}H^{15}(\Mopen_{1,n})=0$ for $n<15$; this
identifies the last term
with $\Khook_n\otimes\Sonesix$. By Proposition~\ref{prop:h13-input}
the first term is entirely of type $\Pmot$.
The two simple Hodge structures are nonisomorphic. Hence the map to the open term
vanishes on the $\Pmot$ summand and is an isomorphism on the primitive
summand. Exactness proves
\[
\operatorname{im}\Phi^{15}_{1,n,\mathrm B}
=\En_{1,n}\otimes\Pmot.
\]

\smallskip\noindent\emph{The actual Galois realization.}
The boundary-image calculation satisfies the hypothesis of
Proposition~\ref{prop:h13-input}. The $\ell$-adic boundary image is
\[
(\En_{1,n}\otimes\mathbb Q_\ell)\otimes\Pmot_\ell.
\]
Lemma 8.3 of \cite{canning2024a} (recalled before
Theorem~\ref{thm:cited-primitive-hook}) and that theorem identify the
primitive summand $(\Khook_n\otimes\mathbb Q_\ell)\otimes\Sonesix_\ell$
via algebraic forgetful maps, with the stated hook relations.
The direct sum of the primitive inclusion and the boundary Gysin map
is surjective in the Betti realization by the preceding decomposition.
Comparison, compatible with these maps and the relabelling action,
makes its $\ell$-adic realization surjective. The dimensions of its
two images add to the target dimension, so their intersection is zero.
Consequently
\[
H^{15}_{\mathrm{et}}(\Mbar_{1,n,\overline{\mathbb Q}},\mathbb Q_\ell)
\cong
(\En_{1,n}\otimes\mathbb Q_\ell)\otimes\Pmot_\ell
\oplus(\Khook_n\otimes\mathbb Q_\ell)\otimes\Sonesix_\ell.
\]
The Hodge decomposition is the one in Theorem~\ref{thm:motivic-types}.
\end{proof}

\begin{theorem}[Saito {\cite[Section 4.5]{saito1990}}]
\label{thm:cited-geometric-weight-bound}
Let $X$ be a smooth complex algebraic variety and let $\mathbb V$ be
a geometric polarizable variation of pure Hodge structures of weight $w$.
Then $H^p(X,\mathbb V)$ has weights at least $p+w$ for every $p\geq0$.
\end{theorem}

\begin{definition}\label{def:low-genus-symplectic-coefficients}
Let $\mathcal A_2$ be the moduli stack of principally polarized abelian
surfaces, and put $D=\mathcal A_{1,1}=[\mathcal A_1^2/\Sn_2]$, whose
complement is $\Mopen_2$. For $a\geq b\geq0$, the irreducible
symplectic variation of highest weight $(a,b)$ on $\mathcal A_2$,
normalized to weight $a+b$, restricts on $\Mopen_2$ to the variation
$\mathbb V_{a,b}$ of
Definition~\ref{def:symplectic-coefficients-and-forgetful-spans}; we
use the same symbol on $\mathcal A_2$.
Let $s_k=\dim S_k(\mathrm{SL}_2(\mathbb Z))$, let $s_{j,k}$ be the
dimension of Siegel cusp forms of type $\operatorname{Sym}^j\otimes\det^k$
for $\operatorname{Sp}_4(\mathbb Z)$, and let $\overline{\mathsf S}_{j,k}$
be the weight-$(j+2k-3)$ part of their attached cohomological structure.
\end{definition}

\begin{theorem}[Petersen {\cite[Theorem 2.1 and Remark 2.2]{petersen2015}}]
\label{thm:cited-abelian-surface-coefficients}
Let $a\geq b\geq0$, assume $(a,b)\neq(0,0)$ and $a+b$ even.
Then $H_c^i(\mathcal A_2,\mathbb V_{a,b})=0$ for $i\notin\{2,3,4\}$,
and
\[
H_c^4(\mathcal A_2,\mathbb V_{a,b})=
\begin{cases}s_{a+b+4}\Lmot^{b+2},&a=b\text{ even},\\0,&\text{otherwise}.
\end{cases}
\]
The odd-weight part in degree two is
$\bigoplus_{r\ {\rm odd}}\operatorname{Gr}_r^W
H_c^2(\mathcal A_2,\mathbb V_{a,b})\cong\mathsf S_{b+2}$.
Moreover,
\[
\bigoplus_{r\ \mathrm{odd}}\operatorname{Gr}_r^W
H_c^3(\mathcal A_2,\mathbb V_{a,b})
\cong\overline{\mathsf S}_{a-b,b+3}
\oplus\mathsf S_{a-b+2}^{\oplus s_{a+b+4}}\otimes\Lmot^{b+1}
\oplus\mathsf S_{a+3}.
\]
The last formula is an isomorphism of weight-graded rational Hodge
structures and an isomorphism after semisimplification in the
$\ell$-adic category.
\end{theorem}

\begin{proposition}[Petersen {\cite[Proposition 3.4]{petersen2013}}]
\label{prop:cited-symplectic-branching}\label{def:low-genus-wreath-modules}
Write $V_r=\operatorname{Sym}^r\mathbb Q^2$ for the irreducible
$\operatorname{Sp}_2$-representation. On
$(\operatorname{Sp}_2\times\operatorname{Sp}_2)\rtimes\Sn_2$, let
$U_{r,s}$ restrict to $(V_r\boxtimes V_s)\oplus(V_s\boxtimes V_r)$
with exchanged summands, and let $U_r^\pm$ restrict to
$V_r\boxtimes V_r$ with positive or negative interchange of factors.
Let $a\geq b\geq0$ with $a+b$ even, and let the superscript
$(-1)^b$ mean $+$ for even $b$ and $-$ for odd $b$. For the irreducible
$\operatorname{Sp}_4$-representation $V_{a,b}$ one has
\[
\operatorname{Res}_{\operatorname{Sp}_2\wr\Sn_2}^{\operatorname{Sp}_4}V_{a,b}
=\bigoplus_{i=0}^b\left(
U_{(a-b)/2+i}^{(-1)^b}
\oplus\bigoplus_{0\leq j<(a-b)/2}U_{a-b+i-j,i+j}\right).
\]
\end{proposition}

\begin{proposition}\label{prop:genus-two-gysin-surjectivity}
For every $n\geq0$, the complete ordinary one-edge Gysin map
\[
\Phi^{15}_{2,n,\mathrm B}:\mathcal D^{13}_{2,n,\mathrm B}
\longrightarrow H^{15}(\Mbar_{2,n})
\]
is surjective, and $W_{15}H^{15}(\Mopen_{2,n})=0$.
\end{proposition}
\begin{proof}
The genus-two clauses of Proposition~\ref{prop:cited-chow-kunneth-bases} give
$\mathcal O_{2,n}=0$ for $n\leq10$.
At $n=12$, their compact boundary-generation statement makes
$\Phi^{15}_{2,12,\mathrm B}$ surjective. The right-exact sequence in
Proposition~\ref{prop:primitive-degree-fifteen-quotient} therefore gives
$\mathcal O_{2,12}=0$.

For an odd-weight symplectic variation on $\Mopen_2$, the central
hyperelliptic involution acts by $-1$. Rigidification by this order-two
automorphism computes its rational invariants
(Set-up~\ref{setup:standing}), which are zero.
All cohomology with coefficients in such a local system therefore vanishes.
The quotient in Proposition~\ref{prop:primitive-degree-fifteen-quotient},
first at $n=11$ and then at $n=13$, gives
$\mathcal O_{2,11}=\mathcal O_{2,13}=0$.

For $a+b=14$, localization along $D$ gives
\[
H^1(\mathcal A_2,\mathbb V_{a,b})
\longrightarrow H^1(\Mopen_2,\mathbb V_{a,b})
\longrightarrow H^0(D,\mathbb V_{a,b}|_D)\otimes\Lmot.
\]
The first term vanishes by
Theorem~\ref{thm:cited-abelian-surface-coefficients} and duality
from $H_c^5(\mathcal A_2,\mathbb V_{a,b})=0$.
In Proposition~\ref{prop:cited-symplectic-branching}, a trivial
representation of the wreath product can occur only when $a=b$,
in the $i=0$ equal-factor term. Interchange acts there by $(-1)^b$,
so it is invariant only for even $b$.
Here $a=b$ would force $a=b=7$. Thus the last term is also zero,
and $H^1(\Mopen_2,\mathbb V_{a,b})=0$ for every $a+b=14$.
Proposition~\ref{prop:primitive-degree-fifteen-quotient} now gives
$\mathcal O_{2,14}=0$.

Proposition~\ref{prop:primitive-degree-fifteen-quotient} (its induction
from $n=14$) now gives $\mathcal O_{2,n}=0$ and surjectivity in every arity.
\end{proof}

\begin{proposition}\label{prop:genus-two-eleven-one-gysin}
For $D=\mathcal A_{1,1}\subset\mathcal A_2$, the localization Gysin map
\[
\operatorname{Gr}_{15}^W
\bigl(H^1(D,\mathbb V_{11,1}|_D)\otimes\Lmot\bigr)
\longrightarrow
\operatorname{Gr}_{15}^W H^3(\mathcal A_2,\mathbb V_{11,1})
\]
is an isomorphism. Both its source and target are isomorphic to $\Pmot$.
\end{proposition}
\begin{proof}
\smallskip\noindent\emph{A sign-projected configuration space.}
Let $f:\Mopen_{2,12}\to\Mopen_{2,1}$ retain marking $12$, let
$\rho:\Mopen_{2,1}\to\Mopen_2$ be the universal proper curve, and put
$\mathbb V=\rho^*\mathbb H_2$.
The fiber of $f$ over $(C,p)$ is the ordered configuration space of
eleven points on $C\setminus\{p\}$.
Filter its complement in $(C\setminus\{p\})^{11}$ by collision
partitions. Each proper collision partition has a block of size at
least two, and a transposition in that block acts trivially on the
stratum. Its sign-isotypic compactly supported cohomology is therefore
zero. Localization for this finite stratification, followed by
relative duality, identifies the sign parts for the configuration
space and the product. This argument is functorial in $(C,p)$.

Since $H^\bullet(C\setminus\{p\})=\mathbb Q\oplus H^1(C)[-1]$,
the Koszul action gives
\[
\operatorname{Hom}_{\Sn_{11}}(\operatorname{sgn}_{11},R^qf_*\mathbb Q)
=
\begin{cases}
\operatorname{Sym}^{10}\mathbb V,&q=10,\\
\operatorname{Sym}^{11}\mathbb V,&q=11,\\
0,&\text{otherwise}.
\end{cases}
\]
Indeed, the alternating projection permits at most one degree-zero
factor and symmetrizes the odd factors.

In the sign-isotypic part of the Leray spectral sequence, the term
$E_2^{4,11}=H^4(\Mopen_{2,1},\operatorname{Sym}^{11}\mathbb V)$
has no incoming differential. Its only possible outgoing differential
has target $H^6(\Mopen_{2,1},\operatorname{Sym}^{10}\mathbb V)$.
Theorem~\ref{thm:cited-geometric-weight-bound} puts the target in
weights at least sixteen. To apply the variety statement, take a
finite level cover of the smooth moduli stack and then
finite-group invariants (Set-up~\ref{setup:standing}). Strictness
makes the differential zero on
weight fifteen. Thus the weight-fifteen part of $E_2^{4,11}$ survives.
It is a subquotient of $W_{15}H^{15}(\Mopen_{2,12})$, which is zero
by Proposition~\ref{prop:genus-two-gysin-surjectivity}. Hence
\[
\operatorname{Gr}_{15}^W
H^4(\Mopen_{2,1},\operatorname{Sym}^{11}\mathbb V)=0.
\]

\smallskip\noindent\emph{The $(11,1)$ coefficient.}
For $\rho$, the direct-image rows have coefficients
$\operatorname{Sym}^{11}\mathbb H_2$,
$\operatorname{Sym}^{11}\mathbb H_2\otimes\mathbb H_2$, and
$\Lmot\operatorname{Sym}^{11}\mathbb H_2$.
The hyperelliptic involution acts by minus the identity on the first
and last, so their base cohomology is zero. Leray therefore identifies
\[
H^4(\Mopen_{2,1},\operatorname{Sym}^{11}\mathbb V)
\cong H^3(\Mopen_2,\operatorname{Sym}^{11}\mathbb H_2\otimes\mathbb H_2).
\]
Symplectic Pieri gives the decomposition of variations
\[
\operatorname{Sym}^{11}\mathbb H_2\otimes\mathbb H_2
=\mathbb V_{12,0}\oplus\mathbb V_{11,1}
 \oplus\Lmot\mathbb V_{10,0}.
\]
All summands have weight twelve.
It follows that $\operatorname{Gr}_{15}^W
H^3(\Mopen_2,\mathbb V_{11,1})=0$.
Localization now makes the map in the statement surjective.

\smallskip\noindent\emph{The two rank-two objects.}
In the restriction of $\mathbb V_{11,1}$ to $D$, only the
unequal-factor term with one trivial factor contributes to $H^1$.
Here $H^1(\mathcal A_1,\mathbb Q)=0$, since the coarse space is the
$j$-line (Set-up~\ref{setup:standing}).
Proposition~\ref{prop:cited-symplectic-branching} gives that term as
$\Lmot$ times the two exchanged coefficients of degrees $(10,0)$.
The Tate factor restores the weight of the variation.
By Eichler--Shimura \cite[Section 5]{petersen2013}, for even $r>0$ and
the standard weight-one variation $\mathbb H_1$ on $\mathcal A_1$,
$H^i(\mathcal A_1,\operatorname{Sym}^r\mathbb H_1)=0$ for $i\neq1$, and
$H^1(\mathcal A_1,\operatorname{Sym}^r\mathbb H_1)$ has weights $r+1$
and $2r+2$, with
$\operatorname{Gr}_{r+1}^WH^1(\mathcal A_1,\operatorname{Sym}^r\mathbb H_1)
=\mathsf S_{r+2}$ and Eisenstein weight-$(2r+2)$ piece.
With $r=10$ this identifies
the weight-fifteen part after the localization twist with
$\Lmot^2\Soneone=\Pmot$.

Theorem~\ref{thm:cited-abelian-surface-coefficients} exhibits
$s_{16}\mathsf S_{12}\otimes\Lmot^2=\Pmot$ in
$\operatorname{Gr}_{15}^W H_c^3(\mathcal A_2,\mathbb V_{11,1})$;
here $s_{16}=1$. Duality on the three-dimensional stack has twist
$\Lmot^{15}$ for this weight-twelve coefficient, so it exhibits
$\Pmot^\vee\otimes\Lmot^{15}\cong\Pmot$ in the target of our map.
The target thus has dimension at least two, and surjectivity from
$\Pmot$ makes its dimension at most two. The map is an isomorphism.
\end{proof}

\begin{definition}\label{def:low-genus-ordinary-row}
For a stable $(g,n)$, let
\[
G_p^{15}(g,n)=\bigoplus_{[\Gamma],\,|E(\Gamma)|=p}
\left(H^{15-2p}(X_\Gamma)\otimes
\det(\mathbb Q^{E(\Gamma)})\right)^{A_\Gamma}\otimes\Lmot^p.
\]
The face map $d_p^{\mathrm{face}}$ is alternating Gysin contraction
of distinct ordered branches, descended by quotient-stack pushforward.
For an incidence stabilizer map $H\to K$, its transfer on a pushed
forward class $z$ is $|H|^{-1}\sum_{k\in K}k^*z$.
For a rational $\Sn_d$-module $W$ and $n\geq d$, write $I_n(W)$ for
the induced module
$\operatorname{Ind}_{\Sn_d\times\Sn_{n-d}}^{\Sn_n}(W\boxtimes\mathbf1)$
of Definition~\ref{def:low-genus-thirteen-modules}, and put $I_n(W)=0$
for $n<d$.
\end{definition}

\begin{proposition}[The genus-two ordinary row]
\label{prop:low-genus-boundary-rows}
Let $n\geq0$. Then $G_p^{15}(2,n)=0$ for $p\geq3$, and the row
\[
G_2^{15}(2,n)\xrightarrow{d_2^{\mathrm{face}}}
G_1^{15}(2,n)\xrightarrow{\Phi^{15}_{2,n,\mathrm B}}
H^{15}(\Mbar_{2,n})\longrightarrow0
\]
has canonical homology identifications
\[
\begin{split}
R_n=\ker d_2^{\mathrm{face}}
&\cong\operatorname{Gr}_{15}^W H^{13}(\Mopen_{2,n})
\cong\left(I_n(V_{(2,1^8)})\oplus I_n(V_{(3,1^8)})\right)\otimes\Pmot,\\
Q_n=\ker\Phi^{15}_{2,n,\mathrm B}/\operatorname{im}d_2^{\mathrm{face}}
&\cong\operatorname{Gr}_{15}^W H^{14}(\Mopen_{2,n})
\cong\bigwedge^{11}\mathbb Q^n\otimes\Pmot.
\end{split}
\]
The first decomposition into induced modules need not be canonical.
The map $d_2^{\mathrm{face}}$ is injective exactly for $n\leq9$;
the row is exact at $G_1^{15}(2,n)$ exactly for $n\leq10$.
\end{proposition}
\begin{proof}
\smallskip\noindent\emph{The ordinary boundary row.}
Apply Theorem~\ref{thm:cited-ordinary-weight-sequence} with the branch
descent described in Proposition~\ref{prop:primitive-degree-fifteen-quotient}.
Ordering the branches gives the determinant of the edge set.
On quotient charts, summing over the ordered branches gives the
finite transfer in Definition~\ref{def:low-genus-ordinary-row}.
Thus its weight-fifteen row is exactly the complex in the statement.
For $p\geq3$, a nonnegative degree $15-2p$ is one of $9,7,5,3,1$.
Every odd K\"unneth factor of such a degree vanishes by
Theorem~\ref{thm:cited-low-odd-vanishing}; negative degrees vanish as
well. Hence $G_p^{15}(2,n)=0$ for $p\geq3$.
Degeneration at $E_2$ identifies the kernel and middle homology with
\[
\operatorname{Gr}_{15}^W H^{13}(\Mopen_{2,n}),
\qquad
\operatorname{Gr}_{15}^W H^{14}(\Mopen_{2,n}),
\]
respectively. The last map is surjective by
Proposition~\ref{prop:genus-two-gysin-surjectivity}.

\smallskip\noindent\emph{Localization along the collision locus.}
The calculation uses cohomology with supports, since the collision
divisors need not have normal crossings.
Let $\mathcal C_2\to\Mopen_2$ be the universal proper curve, and put
$Y_n=\mathcal C_2^{\,n}$, with fiber products over $\Mopen_2$ and
$Y_0=\Mopen_2$. The open substack $\Mopen_{2,n}\subset Y_n$ is the
locus of pairwise distinct points. Write
$\Delta_{ij}\cong Y_{n-1}$ for a collision divisor and
$Z_n=\bigcup_{i<j}\Delta_{ij}$. A collision stratum is indexed by a
partition of $[n]$ into $k$ blocks; it is $\Mopen_{2,k}$ of codimension
$c=n-k$.

In genus two,
$W_mH^m(\Mopen_{2,k})=0$ for every odd $m\leq13$.
For $m\leq9$ this follows from
Theorem~\ref{thm:cited-low-odd-vanishing}, for $m=11$ from
Proposition~\ref{prop:eleven-hook-realizations}, and for $m=13$ from
Theorem~\ref{thm:cited-thirteen-cohomology} and restriction.
The same ordinary boundary sequence gives
\[
\begin{array}{ll}
\operatorname{Gr}_{m+2}^W H^m(\Mopen_{2,k})=0,
 &m\leq11\text{ odd},\\
\operatorname{Gr}_{m+1}^W H^m(\Mopen_{2,k})=0,
 &m\leq10\text{ even}.
\end{array}
\]
Indeed, the possible $E_1$ terms are respectively in column $-2$
with compact degree $m-2$, and column $-1$ with compact degree $m-1$.
Their odd degrees are at most nine.

Purity for a smooth collision stratum expresses its contribution to
degree-$r$ cohomology with supports as
$H^{r-2c}(\Mopen_{2,k})\otimes\Lmot^c$.
Filter a union of strata by codimension and use the localization exact
sequences. The preceding vanishings give
\[
\operatorname{Gr}_{15}^W H^{15}_{Z_n}(Y_n)=
\operatorname{Gr}_{15}^W H^{13}_{Z_n}(Y_n)=0.
\]
For a union of strata of codimension at least two they also give
vanishing of cohomology with supports in degree fourteen and weight fifteen.
The Mayer--Vietoris sequence for cohomology with supports, applied one
divisor at a time, consequently
gives
\[
\operatorname{Gr}_{15}^W H^{14}_{Z_n}(Y_n)
=\bigoplus_{i<j}\operatorname{Gr}_{13}^W H^{12}(\Delta_{ij})
 \otimes\Lmot.
\]
Localization is now the exact sequence
\begin{equation}\label{eq:low-genus-collision-sequence}
\begin{split}
0\longrightarrow \operatorname{Gr}_{15}^W H^{13}(Y_n)
&\longrightarrow R_n\\
&\longrightarrow
\bigoplus_{i<j}\operatorname{Gr}_{13}^W H^{12}(Y_{n-1})\otimes\Lmot\\
&\longrightarrow\operatorname{Gr}_{15}^W H^{14}(Y_n)
\longrightarrow Q_n\longrightarrow0.
\end{split}
\end{equation}

\smallskip\noindent\emph{Cohomology on the unmarked base.}
The rigidification of $\Mopen_2$ by the hyperelliptic involution is
$[\Mopen_{0,6}/\Sn_6]$.
Odd-weight coefficients have zero cohomology (proof of
Proposition~\ref{prop:genus-two-gysin-surjectivity}); for even
coefficients rational cohomology is the $\Sn_6$-invariant part.
The three forgetful fibrations
\[
\Mopen_{0,6}\longrightarrow\Mopen_{0,5}
\longrightarrow\Mopen_{0,4}\longrightarrow\Mopen_{0,3}
\]
have punctured projective lines as fibers. Each fiber has
cohomological dimension one for local systems, so the base has
cohomological dimension at most three.
After fixing three points at $0,1,\infty$,
$\Mopen_{0,6}$ is the complement of
$x_i=0$, $x_i=1$, and $x_i=x_j$ in affine three-space.
Deletion and restriction of these hyperplanes, whose intersections
are affine spaces, show that its cohomology is Hodge--Tate.
The same holds for the trivial coefficient on $\Mopen_2$.

For later use, we compute the relevant groups for
$\Lmot^t\mathbb V_{a,b}$, where $t\geq0$ and $w=a+b+2t$.
For $w=10$ or $12$ one has
\begin{equation}\label{eq:low-genus-base-degree-two}
\operatorname{Gr}_{w+3}^W
H^2(\Mopen_2,\Lmot^t\mathbb V_{a,b})
=
\begin{cases}
\Lmot\Soneone,&(a,b,t)=(10,0,0),\\
\Pmot,&(a,b,t)=(10,0,1),\\
0,&\text{otherwise}.
\end{cases}
\end{equation}
Here and below equalities between cohomology objects mean isomorphisms.
To prove this formula, first suppose $(a,b)\ne(0,0)$.
By Theorem~\ref{thm:cited-abelian-surface-coefficients} and duality,
$H^2(\mathcal A_2,\mathbb V_{a,b})$ is zero unless $a=b$ is even;
in that case it is $s_{2a+4}\Lmot^{a+1}$.
After the twist it has weight $w+2$, not $w+3$.
In $H^1(D,\mathbb V_{a,b}|_D)$,
Proposition~\ref{prop:cited-symplectic-branching} and
Eichler--Shimura (as recalled in the proof of
Proposition~\ref{prop:genus-two-eleven-one-gysin}), together
with K\"unneth, leave only the
unequal-factor term of degrees $(a-b,0)$, with twist $\Lmot^b$.
Terms with two positive symmetric degrees have zero $H^0$ on either
factor, and the equal trivial term has $H^1(\mathcal A_1)=0$.
After the localization twist, the cusp contribution is
\[
\Lmot^{t+b+1}\mathsf S_{a-b+2},
\]
of weight $w+3$. The Eisenstein contribution has even weight.
In the indicated range, a nonzero cusp contribution requires $a-b=10$:
the cusp spaces below weight twelve and in weight fourteen vanish.
Thus only $(a,b)=(10,0)$ and $(11,1)$ remain.
For $(10,0)$ the weight-thirteen part of
$H^3(\mathcal A_2,\mathbb V_{10,0})$ is zero:
the scalar coefficient is $s_{14}=0$, the odd elliptic coefficient is
$\mathsf S_{13}=0$, and $s_{10,3}=0$ since by
\cite[Section 2.1]{petersen2015} the level-one Siegel cusp dimensions
satisfy $\sum_{j\geq0}s_{j,3}x^j
=x^{36}/\bigl((1-x^6)(1-x^8)(1-x^{10})(1-x^{12})\bigr)$.
The same conclusion after a Tate twist shows that this boundary cusp
contribution lies in the kernel of the localization Gysin map.
For $(11,1)$ that kernel vanishes by the isomorphism in
Proposition~\ref{prop:genus-two-eleven-one-gysin}.
This proves \eqref{eq:low-genus-base-degree-two}; the trivial
coefficient was treated separately above.

Two further degrees enter the calculation of $R_n$. For $w=12$,
\[
\operatorname{Gr}_{15}^W H^1(\Mopen_2,\Lmot^t\mathbb V_{a,b})=0.
\]
For nontrivial coefficients, $H^1(\mathcal A_2,\mathbb V_{a,b})=0$
by duality from $H_c^5=0$; localization embeds $H^1$ of the complement
in $H^0(D,\Lmot^{t+1}\mathbb V_{a,b})$, which is pure of weight
fourteen. The trivial case is Hodge--Tate.
For $w=10$ one has
\begin{equation}\label{eq:low-genus-base-degree-three}
\operatorname{Gr}_{15}^W
H^3(\Mopen_2,\Lmot^t\mathbb V_{a,b})
=
\begin{cases}
\Pmot,&(a,b,t)=(9,1,0),\\
0,&\text{otherwise}.
\end{cases}
\end{equation}
In the localization sequence the $H^1(D)$ cusp contribution, including
the Gysin twist, has weight thirteen. Its Eisenstein contribution has
even weight. In $H^2(D)$, a cusp would require one symmetric degree at
least ten. Since the total symmetric degree is at most ten, the other
factor would be trivial and have zero $H^1$. All remaining
contributions have even weight. Thus the weight-fifteen group equals
that on $\mathcal A_2$.
Set $u=a+b=10-2t$. Duality identifies the desired part with weight
$u+1$ in $H_c^3(\mathcal A_2,\mathbb V_{a,b})$, followed by duality
and twist $\Lmot^{u+3+t}$.
The Siegel and endoscopic terms in
Theorem~\ref{thm:cited-abelian-surface-coefficients} have weight $u+3$.
The term $\mathsf S_{a+3}$ has weight $a+2=u+1$ exactly when $b=1$.
Then $a=9-2t$, and $\mathsf S_{12-2t}$ is nonzero only for $t=0$.
It gives $\Soneone^\vee\otimes\Lmot^{13}=\Pmot$, proving
\eqref{eq:low-genus-base-degree-three}.

\smallskip\noindent\emph{The universal-curve powers.}
The direct image $R^q(Y_n\to\Mopen_2)_*\mathbb Q$ is pure of weight
$q$. It is a direct sum of tensor products of $\mathbb H_2$ and
$\Lmot$, and its irreducible summands have the form just considered.
Odd $q$ gives zero base cohomology by the involution.
The cohomological dimension bound leaves only base degree two in
total degrees twelve and fourteen at weights thirteen and fifteen,
respectively. A base-degree-zero term has the weight of its fiber
degree and does not contribute. These degree-two terms survive Leray:
an incoming $d_2$ has an odd fiber row, higher incoming differentials
have negative base degree, and outgoing differentials exceed degree
three on the base.
For total degree thirteen and weight fifteen, the base-degree-one
term vanishes by the preceding calculation, leaving base degree
three and fiber degree ten. Its possible incoming $d_2$ has an odd
row; an incoming $d_3$ originates in base degree zero and pure weight
twelve, so is zero at weight fifteen.

Write $\mathbb Q^m$ with its permutation basis indexed by $[m]$.
Formula~\eqref{eq:low-genus-base-degree-two} gives
\[
\operatorname{Gr}_{13}^W H^{12}(Y_m)
=\bigwedge^{10}\mathbb Q^m\otimes\Lmot\Soneone.
\]
The ten degree-one factors are symmetrized as symplectic tensors.
Their Koszul action makes their marking action alternating.
Formula~\eqref{eq:low-genus-base-degree-three} similarly gives
\[
\operatorname{Gr}_{15}^W H^{13}(Y_n)
=I_n\bigl(V_{(2,1^8)}\bigr)\otimes\Pmot.
\]
Indeed, $\mathbb V_{9,1}$ first occurs in tensor degree ten, with
ordinary Schur--Weyl multiplicity $V_{(9,1)}$; tensoring by the
Koszul sign conjugates this partition.

Let $M_n$ be the multiplicity space in
$\operatorname{Gr}_{15}^W H^{14}(Y_n)=M_n\otimes\Pmot$.
There are two types of generators. For an oriented ten-subset $T$ and
$i\notin T$, let $B_{T;i}$ denote ten degree-one factors and the
degree-two class in slot $i$. For an unordered pair $\{i,j\}$ disjoint
from $T$, let $A_{T;ij}$ denote twelve degree-one factors, with the
symplectic tensor inserted in slots $i,j$.
These generators are independent and exhaustive.
To check the latter assertion for twelve degree-one slots, the
multiplicity of $\Lmot\operatorname{Sym}^{10}\mathbb H_2$ is
$\binom{12}{2}$. In the symplectic tensor rule, a path from the empty
partition to $(10)$ in twelve moves has eleven additions and one
removal. There are eleven paths staying in one row. The other paths
add a second-row box at a time $i$ and remove it at a time $j$, with
$2\leq i<j\leq12$, giving $\binom{11}{2}$ paths. A third row cannot
be removed in the single removal. The total is $11+55=66$.
The corresponding $66$ insertion maps are independent: in a
symplectic basis $x,y,z,w$, the coefficient with $z,w$ in a prescribed
pair and $x$ in every other slot detects just that pair.
Before the Koszul sign their permutation module is induced from
$\mathbf1_{10}\boxtimes\operatorname{sgn}_2$; after it, the module is
induced from $\operatorname{sgn}_{10}\boxtimes\mathbf1_2$.
This is precisely the orientation and symmetry specified for $A$.

\smallskip\noindent\emph{The collision Gysin map.}
Normalize the fiber point class $\nu_i$ by $\int_C\nu_i=1$.
Put $\Omega_{ij}=[\Delta_{ij}]-\nu_i-\nu_j$. The two diagonal identities are
\[
\Delta_*1=\nu_i+\nu_j+\Omega_{ij},
\qquad
\Delta_*h=h_i\nu_j+\nu_i h_j\quad(h\in H^1(C)).
\]
Choose the insertion generators $A$ using $\Omega_{ij}$.
These identities determine the middle map in
\eqref{eq:low-genus-collision-sequence}, since the Leray pieces
identified above are its only weight-fifteen pieces.

A source generator is an oriented ten-subset of the labels after
merging $i,j$ to a label $*$. If it excludes $*$, its image is
\[
A_{T;ij}+B_{T;i}+B_{T;j}.
\]
If it contains $*$, put $*$ last and write $T$ for the preceding
oriented nine-subset. Its image is
\[
B_{(T,i);j}+B_{(T,j);i}.
\]
The two signs agree because the point class has even degree.
Each $A$ occurs once in the first family, with coefficient one.
Eliminating all these generators leaves the second family of
relations among the $B$'s.
The map
\[
B_{T;i}\longmapsto
\left(\bigwedge_{t\in T}e_t\right)\wedge e_i
\]
annihilates these relations. For a fixed eleven-element support the
relations identify the eleven distinguished-slot choices with their
exterior signs, leaving one alternating line. Hence
\[
Q_n\cong\bigwedge^{11}\mathbb Q^n\otimes\Pmot.
\]

The kernel can be read from the same presentation. The projection of
the first source family onto the $A$ generators is an isomorphism,
so a kernel vector uses only the second family. On each
eleven-element support its source and target characters are
\[
e_9h_2=s_{(3,1^8)}+s_{(2,1^9)},\qquad
e_{10}h_1=s_{(2,1^9)}+e_{11}.
\]
The cokernel is the alternating line just found. Thus the image is
$V_{(2,1^9)}$ and the kernel is $V_{(3,1^8)}$.
Inducing over the support gives
$I_n(V_{(3,1^8)})\otimes\Pmot$.
The left term of \eqref{eq:low-genus-collision-sequence} contributes
$I_n(V_{(2,1^8)})\otimes\Pmot$.
Pure polarizable Hodge structures are semisimple, and averaging over
$\Sn_n$ makes a splitting equivariant (Set-up~\ref{setup:standing}).
Consequently $R_n$ is their
direct sum, with no preferred splitting.

Its left homology first occurs on ten markings, and its
middle homology first occurs on eleven. Both induced modules remain
nonzero in every larger arity. This proves the two exactness
thresholds.
\end{proof}

\begin{lemma}\label{lem:low-genus-pointed-elliptic-divisors}
Let $B$ be a finite set and let $q\notin B$. Put
$\lambda_1=\delta_{\mathrm{irr}}/12$ on $\Mbar_{1,B\cup\{q\}}$.
Then $\lambda_1$ and the classes $\delta_{0,T}$ for
$T\subseteq B\cup\{q\}$, $|T|\geq2$, form a basis of
$H^2(\Mbar_{1,B\cup\{q\}};\mathbb Q)$.
As $B$ varies, the Frobenius characteristic of this permutation basis is
\[
E+E E_{\geq2}+E E_{\geq1}=E(2E-1-h_1).
\]
\end{lemma}

\begin{proof}
Proposition~\ref{prop:genus-three-picard-input} expresses all generators
in Theorem~\ref{thm:cited-divisor-generation} in the displayed classes.
We prove independence by showing that
$H^1(\Mopen_{1,B\cup\{q\}};\mathbb Q)=0$.

Let $\mathcal C_1\to\Mopen_{1,1}$ be the universal elliptic curve with
origin $q$, and let $m=|B|$. Inside $\mathcal C_1^m$, the open moduli
stack removes the zero sections in each slot and all pair diagonals.
The base has zero rational $H^1$ (as at
Proposition~\ref{prop:genus-two-eleven-one-gysin}). The invariant part
of $R^1(\mathcal C_1^m\to\Mopen_{1,1})_*\mathbb Q$ is zero: inversion
acts by $-1$. Leray gives $H^1(\mathcal C_1^m)=0$.
Intersections of distinct removed divisors have codimension at least
two. The localization exact sequence therefore injects $H^1$ of the
complement into the span of the divisor classes, with image equal to
the kernel of their map to $H^2(\mathcal C_1^m)$.
These classes are independent already after restriction to one smooth
fiber $C^m$. The zero sections give the independent point classes
$\nu_i$. Each diagonal has, in addition to $\nu_i+\nu_j$, a nonzero
component in the distinct K\"unneth summand
$H^1(C)_i\otimes H^1(C)_j$. These components first force every diagonal
coefficient to vanish, and the point classes then force the remaining
coefficients to vanish. Thus the open $H^1$ is zero.

Localization for $\Mopen_{1,B\cup\{q\}}\subset
\Mbar_{1,B\cup\{q\}}$ now injects the span of its irreducible boundary
divisors into compact $H^2$. They are $\delta_{\mathrm{irr}}$ and the
listed $\delta_{0,T}$, proving independence.
The basis element $\lambda_1$ contributes $E$.
A tail not containing $q$ contributes $E E_{\geq2}$; a tail containing
$q$ contributes $E E_{\geq1}$. Their sum is the stated characteristic.
\end{proof}

\begin{proposition}\label{prop:genus-two-character-row}
Let $D_+=\tfrac12\partial^2+\partial/\partial p_2$.
Let $B_2$ and $C_2$ be the arity sums of the rational multiplicity
characters of $G_1^{15}(2,n)$ and $G_2^{15}(2,n)$ after removing
$\Pmot$. Then
\[
\begin{split}
B_2={}&D_+U+E_{\geq2}\partial(EH)+E\partial U+HE(2E-1-h_1),\\
C_2={}&(2H+G)EE_{\geq2}+HEE_{\geq1}+HE
 +(H+G)E_{\geq2}+GE_{\geq1},\\
\sum_{n\geq0}\ch(\En_{2,n})={}&B_2-C_2
 +E\bigl(s_{(2,1^8)}+s_{(3,1^8)}\bigr)-Ee_{11}.
\end{split}
\]
\end{proposition}
\begin{proof}
\smallskip\noindent\emph{One edge.}
Proposition~\ref{prop:h13-input} requires both K\"unneth families in the
degree-thirteen source. A nonseparating genus-one normalization
contributes $D_+U$: the two gluing flags are unordered and invariant,
so their operator is
$h_2^\perp=\frac12\partial^2+\partial/\partial p_2=D_+$.
A separating divisor of genera zero and two contributes
$E_{\geq2}\partial(EH)$, since the rational vertex needs at least two
ordinary markings. For a divisor of genera one and one, the
$H^{13}\otimes H^0$ family contributes $E\partial U$.
The $H^{11}\otimes H^2$ family contributes
$H E(2E-1-h_1)$ by
Lemma~\ref{lem:low-genus-pointed-elliptic-divisors}.
Here $H$ is the hook module with one distinguished attaching flag,
by Proposition~\ref{prop:eleven-hook-realizations}.
The odd decoration distinguishes the two elliptic vertices, so no
further symmetric-square operation occurs. This gives
$B_2$.

\smallskip\noindent\emph{Two edges.}
The compact degree is eleven. By
Proposition~\ref{prop:eleven-hook-realizations}, precisely one vertex
has genus one and carries $H^{11}$; all other factors are units.
Let
\[
\mathcal K^{11}=\sum_{m\geq11}s_{(m-10,1^{10})}.
\]
Restriction of the exterior hook gives
\[
\partial\mathcal K^{11}=H,\qquad
\partial H=H+G,\qquad
h_2^\perp\mathcal K^{11}=H,\qquad
e_2^\perp\mathcal K^{11}=G.
\]

First consider a path with three vertices. If the decorated vertex
is central, the remaining genera are zero and one, giving
$(H+G)E E_{\geq2}$. If it is an endpoint, a genus-one central vertex
and a rational endpoint give $H E E_{\geq2}$; a rational central
vertex and a genus-one endpoint give $H E_{\geq1}E$.
Together these are
\[
(2H+G)E E_{\geq2}+H E E_{\geq1}.
\]
For a loop joined by a bridge, a loop on the rational unit vertex
gives $HE$. That vertex has three flags and needs no ordinary marking.
A loop on the decorated elliptic vertex gives
$(H+G)E_{\geq2}$.
The flip of a loop fixes its edge and hence acts trivially on the
edge determinant; its two half-edges take invariants.
Finally, two parallel edges between the decorated elliptic vertex
and a rational vertex contribute $G E_{\geq1}$.
The rational vertex needs one ordinary marking, and interchanging
the two edges acts by $-1$ on their determinant, so the hook takes
anti-invariants. A single vertex with two loops has genus zero and
has no odd cohomology. This exhausts the connected two-edge graphs
of total genus two, and gives $C_2$.

\smallskip\noindent\emph{The Euler characteristic.}
For a surjection at the right end,
\[
[H^{15}(\Mbar_{2,n})]
=[G_1^{15}(2,n)]-[G_2^{15}(2,n)]+[R_n]-[Q_n].
\]
All four source and homology terms have common Hodge factor $\Pmot$.
Proposition~\ref{prop:low-genus-boundary-rows} gives their left and
middle homology multiplicity series, respectively, as
\[
E\bigl(s_{(2,1^8)}+s_{(3,1^8)}\bigr),\qquad E e_{11}.
\]
Taking Frobenius characteristics proves the asserted formula.
\end{proof}

\begin{theorem}[Genus two]\label{thm:genus-two}
With the series of Definition~\ref{def:common-series},
\[
F_2=E(1+E)s_{(2,1^{10})}+E^2(e_{11}+s_{(2,1^9)})
 +H(E_{\geq1}+(E+1)E_{\geq3}+2EE_{\geq2})+EGE_{\geq3}.
\]
The homogeneous degree-$n$ part is $\ch(\En_{2,n})$, it is nonzero exactly
for $n\geq11$, and it gives the Hodge and $\ell$-adic
realizations before Galois semisimplification.
\end{theorem}
\begin{proof}
\smallskip\noindent\emph{A positive expression.}
Put $Z=s_{(2,1^{10})}$, $V=s_{(2,1^9)}$,
$X=s_{(2,1^8)}$, and $Y=s_{(3,1^8)}$ for this calculation.
Definition~\ref{def:common-series} and Pieri's rule give
$U=EZ+E_{\geq3}H$, $H=Ee_{10}$, and $G=Ee_9$.
First use $\partial(EH)=E(2H+G)$ in
Proposition~\ref{prop:genus-two-character-row}. Cancellation gives
\[
F_2=D_+U+E\partial U+H(E-1)E_{\geq2}
 -G(E_{\geq2}+E_{\geq1})+E(X+Y-e_{11}).
\]
The necessary differentiation identities are
\[
\begin{gathered}
\partial Z=e_{11}+V,\qquad D_+Z=e_{10},\\
D_+E=E,\qquad \partial E=E,\qquad D_+H=H+G,\\
\partial E_{\geq3}=E_{\geq2},\qquad D_+E_{\geq3}=E_{\geq1}.
\end{gathered}
\]
They follow by deleting one or two boxes, with horizontal two-strips
for $D_+=h_2^\perp$.
Its product rule is
$D_+(fg)=(D_+f)g+(\partial f)(\partial g)+fD_+g$.
Consequently
\[
\begin{split}
D_+U={}&E(Z+e_{11}+V+e_{10})
 +H(E_{\geq1}+E_{\geq2}+E_{\geq3})
 +G(E_{\geq2}+E_{\geq3}),\\
E\partial U={}&E^2(Z+e_{11}+V)
 +E E_{\geq2}H+E E_{\geq3}(H+G).
\end{split}
\]
Substitution makes the $H$ coefficient
\[
E_{\geq1}+(E+1)E_{\geq3}+2E E_{\geq2}
\]
and the remaining $G$ coefficient
$(E+1)E_{\geq3}-E_{\geq1}$.
The terms not yet included in these two groups are
\[
E(Z+V+e_{10}+X+Y)+E^2(Z+e_{11}+V).
\]
Pieri gives
$e_9h_1=e_{10}+X$ and $e_9h_2=V+Y$. Thus
\[
G E_{\geq1}
=E(e_{10}+X+V+Y)+G E_{\geq3}.
\]

\smallskip\noindent\emph{The threshold.}
Every factor in that expression is Schur-positive.
The series $H$ starts in degree ten, $G$ in degree nine, and $Z$ in
degree twelve. It follows that every term starts in degree at least
eleven. The degree-eleven part is
$2(e_{11}+V)$, so it is nonzero.
For every $n\geq11$, the summand $E^2e_{11}$ contains
$e_{11}h_{n-11}$, a nonzero Schur-positive character.
Hence no later arity vanishes.

\smallskip\noindent\emph{The actual realizations.}
The Hodge decomposition follows from Theorem~\ref{thm:motivic-types}
and the multiplicity character just computed.
Proposition~\ref{prop:genus-two-gysin-surjectivity} proves that the
ordinary boundary image is the whole Betti target.
Proposition~\ref{prop:h13-input} therefore identifies its actual
$\ell$-adic image with
$(\En_{2,n}\otimes\mathbb Q_\ell)\otimes\Pmot_\ell$ and makes this
image the whole target.
\end{proof}

\section{Boundary generation in genus three}\label{sec:05-genus-three-generation}
We prove that ordinary boundary Gysin classes generate genus-three
cohomology in degree fifteen. Reduction in the number of markings leaves
twelve symplectic local systems of weight thirteen. The corresponding
degree-two obstruction groups inject into cohomology on the elliptic
Satake stratum, where restriction to a proper collision curve detects
the relevant hypercohomology with its full derived coefficients.

\begin{proposition}[Bergstr\"om--Faber--Payne
{\cite[Proposition 2.1]{bergstrom2024}}]
\label{prop:cited-compact-support-bound}
For every stable $(g,n)$ with $g\geq1$,
\[
H_c^k(\Mopen_{g,n})=0\quad\text{if}\quad
\begin{cases}
k<2g,&n=0,1,\\
k<2g-2+n,&n\geq2.
\end{cases}
\]
\end{proposition}

\begin{definition}\label{def:compact-boundary-row}
For a stable $(g,F)$ and $r=0,1,2$, put
\[
C^r_{g,F}=
\bigoplus_{[\Gamma],\,|E(\Gamma)|=r}
\left(H^{15}(X_\Gamma)\otimes
\det(\mathbb Q^{E(\Gamma)})\right)^{\Aut_F(\Gamma)}.
\]
Let $\alpha:C^0_{g,F}\to C^1_{g,F}$ be boundary pullback.
On a labelled two-edge graph with ordered edges $(e_1,e_2)$, set
\[
(\beta x)_\Gamma=
\bigl(\xi_{e_1}^*x_{\Gamma/e_1}-
\xi_{e_2}^*x_{\Gamma/e_2}\bigr)\otimes(e_1\wedge e_2).
\]
Here $\xi_e:X_\Gamma\to X_{\Gamma/e}$ glues the flags of $e$.
Let $C^1_{\rm sep}$ be the direct sum of the separating one-edge summands.
For $g\geq2$, choose new flags $c,d$, set $t=(c\,d)$, and let
$\xi:\Mbar_{g-1,F\cup\{c,d\}}\to\Mbar_{g,F}$ glue them. Put
\[
N_{g,F}=H^{15}(\Mbar_{g-1,F\cup\{c,d\}})^{\langle t\rangle},
\quad
\mathscr Q_{g,F}=C^2_{g,F}/\beta(C^1_{\rm sep}),
\quad
\delta(x)=[\beta(0,x)].
\]
Thus $C^1_{g,F}=C^1_{\rm sep}\oplus N_{g,F}$ and
$\delta:N_{g,F}\to\mathscr Q_{g,F}$.
\end{definition}

\begin{proposition}[The compact restriction row]\label{prop:compact-restriction-row}
The maps of Definition~\ref{def:compact-boundary-row} satisfy
\[
\beta\alpha=0,\qquad
\ker\alpha\cong\operatorname{Gr}_{15}^W H_c^{15}(\Mopen_{g,F}),
\qquad
\ker\beta/\operatorname{im}\alpha
\cong\operatorname{Gr}_{15}^W H_c^{16}(\Mopen_{g,F}).
\]
For $g\geq1$, the map $\alpha$ is injective if $15<2g$ when
$|F|=0,1$, or if $15<2g-2+|F|$ when $|F|\geq2$.
\end{proposition}

\begin{proof}
Dualizing the spectral sequence in
Theorem~\ref{thm:cited-ordinary-weight-sequence} by Poincar\'e duality
gives
\[
 E_1^{r,q}=
 \bigoplus_{[\Gamma],\,|E(\Gamma)|=r}
 \left(H^q(X_\Gamma)\otimes\det(\mathbb Q^{E(\Gamma)})\right)^{
 \Aut_F(\Gamma)}
 \Longrightarrow H_c^{q+r}(\Mopen_{g,F}).
\]
Indeed $X_\Gamma$ has dimension $3g-3+|F|-r$; dualizing its ordinary
Gysin term cancels its codimension twist against the dualizing
twists of $X_\Gamma$ and $\Mbar_{g,F}$. Thus this restriction row
has no Tate twist. Labelled \'etale node charts give the same
normal-crossings resolution on the stack: the orientation of a
set of branches is precisely its edge determinant. Taking finite
graph invariants is exact, so the spectral sequences on these charts
descend to the displayed spectral sequence on the stack.

In weight fifteen the first two differentials are exactly $\alpha$
and $\beta$. On a two-edge chart the two composite restrictions
agree, whereas their exterior orientations have opposite signs.
This proves $\beta\alpha=0$. Row cohomology in degrees zero and
one gives the two displayed identifications. Finally
Proposition~\ref{prop:cited-compact-support-bound}, applied with
$k=15$, gives the claimed injectivity inequalities.
\end{proof}

\begin{lemma}[Low-degree symplectic coefficients]
\label{lem:low-degree-symplectic-vanishing}
Let $d\geq1$, $g\geq d+2$, and let $\lambda$ be a nonempty partition
of length at most $g$ with $\lambda_1>d$. Then
\[
H^d(\Mopen_g,\mathbb V_\lambda)=0.
\]
\end{lemma}

\begin{proof}
Let $\Gamma_g$ be the mapping class group of a closed oriented
genus-$g$ surface, let $I_g$ be its Torelli group, and denote the
rational fibre representation of $\mathbb V_\lambda$ by
$\mathbf V_\lambda$. The extension
$1\to I_g\to\Gamma_g\to\operatorname{Sp}_{2g}(\mathbb Z)\to1$ gives the
Lyndon--Hochschild--Serre spectral sequence
\[
 E_2^{a,q}=H^a(\operatorname{Sp}_{2g}(\mathbb Z);
 H^q(I_g;\mathbb Q)\otimes\mathbf V_\lambda)
 \Rightarrow H^{a+q}(\Gamma_g;\mathbf V_\lambda).
\]
For $a+q=d$ one has $q\le d\le g-2$, so by Gaifullin
\cite[Theorems A and B]{gaifullin2026} the homology
$H_q(I_g;\mathbb Q)$ is a finite-dimensional algebraic
$\operatorname{Sp}_{2g}(\mathbb Z)$-representation, the restriction
of a rational representation of $\operatorname{Sp}_{2g}$ defined
over $\mathbb Q$, isomorphic to a sum of irreducibles $\mathbf V_\mu$
with $\ell(\mu)\le g$ and $\mu_1\le q$, the empty partition allowed.
Universal coefficients and self-duality of symplectic
irreducibles give the same finite algebraic decomposition of
$H^q(I_g;\mathbb Q)$, with first parts at most $q$. None equals
$\lambda$, including the empty partition at $q=0$. Zariski density
therefore gives
\[
 (H^q(I_g;\mathbb Q)\otimes\mathbf V_\lambda)^{
 \operatorname{Sp}_{2g}(\mathbb Z)}
 =
 \operatorname{Hom}_{\operatorname{Sp}_{2g}}
 (\mathbf V_\lambda^\vee,H^q(I_g;\mathbb Q))=0.
\]
Complete reducibility and Borel's theorem \cite[Theorem 4.6]{miller2024},
that $H^k(\Gamma,V)=0$ for $0\leq k<g$ when $V$ is a nontrivial
irreducible real algebraic representation of $\operatorname{Sp}_{2g}$
and $\Gamma\subset\operatorname{Sp}_{2g}(\mathbb Q)$ an arithmetic
subgroup, imply the vanishing of $E_2^{a,q}$: rational-to-real scalar
extension is faithful, $\operatorname{Sp}_{2g}(\mathbb Z)$ is an
arithmetic subgroup, and the theorem applies since $0\le a\le d\le g-2<g$. Every term of total degree $d$ is
zero, so the finite filtration on the abutment gives
$H^d(\Gamma_g;\mathbf V_\lambda)=0$, without requiring degeneration.
Contractibility of Teichm\"uller space identifies this group with
$H^d(\Mopen_g,\mathbb V_\lambda)$.
\end{proof}

\begin{lemma}\label{lem:geometric-bases-supported-types}
Let $X$ be a smooth complex Deligne--Mumford stack of finite type,
and let $Z\subset X$ be a smooth closed substack of pure codimension
$c$.
\begin{enumerate}
\item Let $c\geq3$, and let $\mathscr V\subset H^{15}(X)$ be a pure
sub-Hodge structure with Hodge types contained in
$\{(13,2),(2,13)\}$. Then restriction is injective on $\mathscr V$:
\[
\mathscr V\longrightarrow H^{15}(X\setminus Z).
\]
\item If $W_{15-2c}H^{15-2c}(Z)=0$, then restriction
\[
W_{15}H^{15}(X)\longrightarrow W_{15}H^{15}(X\setminus Z)
\]
is injective.
\end{enumerate}
\end{lemma}

\begin{proof}
The localization sequence contains
\[
H^{15-2c}(Z)\otimes\Lmot^c\longrightarrow H^{15}(X)
\longrightarrow H^{15}(X\setminus Z).
\]
(1) The mixed Hodge structure on $H^{15-2c}(Z)$ is effective.
After tensoring with $\Lmot^c$, both Hodge indices are at least
$c$. Strictness of the Hodge and weight filtrations gives the same
bound for every subquotient of the first term. Its image has zero
intersection with $\mathscr V$, since each allowed type of
$\mathscr V$ has an index equal to two.

(2) The preceding term has weight-fifteen part
$W_{15-2c}H^{15-2c}(Z)\otimes\Lmot^c=0$. Taking weight fifteen in
localization, strictness of weights makes restriction injective in
weight fifteen.
\end{proof}

\begin{proposition}[The open locus with twelve markings]
\label{prop:genus-three-twelve-point-vanishing}
Let $U_{12}=\Mopen_{3,12}\setminus\operatorname{Hyp}_{3,12}$, and let
\[
Z_{12}=\{(C,p_1,\ldots,p_{12})\in U_{12}:
p_1+\cdots+p_{12}\sim3K_C\}.
\]
Then $Z_{12}$ is smooth of codimension three in $U_{12}$, and
$U_{12}\setminus Z_{12}$ has the Chow--K\"unneth generation property.
Moreover,
\[
\mathcal O_{3,n}=0\qquad(0\leq n\leq12).
\]
\end{proposition}

\begin{proof}
\emph{The exceptional locus.}
On the nonhyperelliptic locus the canonical model is a smooth plane
quartic and $\omega_C\simeq\mathcal O_C(1)$.  For
$D=\sum p_i$, restriction of quartic equations and $H^1(C,\omega_C^4)=0$
identify the evaluation cokernel with
\[
H^1(C,\omega_C^4(-D))\cong
H^0(C,\mathcal O_C(D)\otimes\omega_C^{-3})^\vee.
\]
The latter degree-zero line bundle has a section exactly when it is
trivial: a nonzero section has an effective divisor of degree zero and
is nowhere vanishing. Thus the locus where evaluation is not surjective
is precisely $Z_{12}$.
For the universal nonhyperelliptic curve $\pi_C$, Riemann--Roch gives
$h^0(C,3K_C)=10$ and $h^1(C,3K_C)=0$. Consequently
$\pi_{C*}\omega_{\pi_C}^3$ is a rank-ten vector bundle. The open locus of
simple divisors in its projectivization, followed by the finite \'etale
cover ordering the zeros, is $Z_{12}$. Scheme-theoretically this is
the fibre of the relative Abel map over the section $3K_C$: in degree
twelve that Abel map is a projective bundle. The separated relative
Picard space makes the condition closed. The base is smooth, so
$Z_{12}$ is smooth of codimension $12-9=3$.

\emph{Chow--K\"unneth generation on the complement.}
Let $\mathcal V$ be the rank-three bundle on $B\mathrm{SL}_3$ and set
$B_{\rm ev}=(\mathbb P\mathcal V)^{12}_{B\mathrm{SL}_3}$.
On the open locus where evaluation is surjective, the map
\[
 \operatorname{Sym}^4\mathcal V^\vee\longrightarrow
 \bigoplus_{r=1}^{12}\eta_r^*\mathcal O_{\mathbb P\mathcal V}(4)
\]
has a rank-three kernel. The open substack of its projectivization where the
quartic is smooth and the marked points distinct is a $\mu_3$-gerbe
over $U_{12}\setminus Z_{12}$. Projective bundles and open restriction
preserve the Chow--K\"unneth generation property, by
Proposition~\ref{prop:cited-chow-kunneth-operations}. The map from the
special-linear presentation to the projective-linear one is a finite
$\mu_3$-gerbe, so Canning--Larson \cite[Lemma 3.6]{canninglarson2022}
(finite gerbes preserve the property) implies
that $U_{12}\setminus Z_{12}$ has the Chow--K\"unneth generation property.

\emph{Lowest weight.}
The smooth hyperelliptic divisor has the same property by
Canning--Larson \cite[Theorem 6.2]{canninglarson2022}, by which
$\mathcal H^{\mathrm{irr}}_{g,n}\subset\overline{\mathcal M}_{g,n}$,
parametrizing smooth or irreducible nodal hyperelliptic curves, has
the Chow--K\"unneth generation property for $g\ge2$ and
$0\le n\le2g+6$, and the odd lowest-weight
vanishing in Proposition~\ref{prop:cited-chow-kunneth-operations},
whose compactification hypothesis holds because the open substacks
under consideration admit smooth proper compactifications obtained by
resolving their boundaries without modifying those substacks, gives
$W_{13}H^{13}(\operatorname{Hyp}_{3,12})=0$ and
$W_{15}H^{15}(U_{12}\setminus Z_{12})=0$.
Lemma~\ref{lem:geometric-bases-supported-types}(2), applied with
$c=1$, injects $\mathcal O_{3,12}$ into $W_{15}H^{15}(U_{12})$.
Proposition~\ref{prop:primitive-degree-fifteen-quotient} and
Theorem~\ref{thm:motivic-types} identify $\mathcal O_{3,12}$ as a pure quotient
with only types $(13,2)$ and $(2,13)$, so
Lemma~\ref{lem:geometric-bases-supported-types}(1), applied with
$c=3$, makes restriction to $U_{12}\setminus Z_{12}$ injective on the
injected quotient. Its target in weight fifteen is zero, so
$\mathcal O_{3,12}=0$.
For $n\le11$, Proposition~\ref{prop:cited-chow-kunneth-bases}
gives the assertion directly.
\end{proof}

\begin{definition}\label{def:genus-three-coefficients}
Set
\[
\begin{split}
\mathscr R_3={}&\{(13),(12,1),(11,2),(11,1,1),(10,3),(10,2,1),\\
&\hspace{12mm}(9,4),(9,3,1),(9,2,2),(8,5),(8,4,1),(8,3,2)\}.
\end{split}
\]
For $\lambda\in\mathscr R_3$, put
$\mathcal Q_\lambda=W_{15}H^2(\Mopen_3,\mathbb V_\lambda)$.
\end{definition}

\begin{proposition}[Reduction to twelve local systems]
\label{prop:genus-three-twelve-coefficient-reduction}
There is a canonical $\Sn_{13}$-equivariant isomorphism
\[
\mathcal O_{3,13}\cong
\bigoplus_{\lambda\in\mathscr R_3}
\mathcal Q_\lambda\otimes V_{\lambda^T}.
\]
For a finite set $F$ and $J\subseteq F$, let $\pi_J$ forget the
markings outside $J$. For every $F$ with $|F|\geq14$, the map
\[
\bigoplus_{\substack{J\subseteq F\\|J|=13}}\mathcal O_{3,J}
\longrightarrow\mathcal O_{3,F},\qquad
(x_J)_J\longmapsto\sum_J\pi_J^*x_J
\]
is surjective.
The sum of the ordinary one-edge Gysin maps is surjective in all
arities if and only if $\mathcal Q_\lambda=0$ for every
$\lambda\in\mathscr R_3$.
\end{proposition}

\begin{proof}
\emph{Nine rows in the ordinary source.}
We use the row bounds of Lemma~\ref{lem:row-bound-calculus}.
By Lemma~\ref{lem:row-bound-calculus}(3), the complete ordinary
source $B^{(1)}_{3,n}\otimes\Pmot$ of Proposition~\ref{prop:h13-input}
has row bound nine in every arity.

Theorems~\ref{thm:genus-one} and \ref{thm:genus-two} give that
bound for compact $H^{15}$ in genera one and two. In genus one
the remaining $\Sonesix$ hook has fifteen rows. For genus three
with at most twelve flags, Proposition~\ref{prop:genus-three-twelve-point-vanishing}
and Proposition~\ref{prop:primitive-degree-fifteen-quotient} give
surjectivity from the source with row bound nine, hence the same bound.
Genus-zero $H^{15}$ is zero by Theorem~\ref{thm:motivic-types}.

\emph{Eight rows at thirteen markings.}
Proposition~\ref{prop:compact-restriction-row} makes
$H^{15}(\Mbar_{3,13})\to C^1_{3,[13]}$ injective since $15<4+13$.
Its nonseparating term is
$H^{15}(\Mbar_{2,15})^{\Sn_2}$ and has row bound eight, by
Lemma~\ref{lem:row-bound-calculus}(1).
For a separating term, Theorem~\ref{thm:cited-low-odd-vanishing}
leaves exactly
\[
 (15,0),(0,15),(13,2),(2,13),(11,4),(4,11).
\]
The first two have bound eight after fixing the node whenever
the odd factor has genus one or two. If its genus is three,
the rational factor has $b\ge2$ external labels, so the odd
factor has $14-b\le12$ flags and the preceding bound applies.
An odd rational factor contributes zero. In the next two
sectors $H^{13}$ has row bound ten before fixing its node, hence nine
afterward. In the last two, $H^{11}$ is elliptic and has ten
rows after fixing its node, irrespective of the degree-four
factor. Induction and graph invariants preserve these bounds.
Thus the entire restriction target, and its compact subspace,
have at least eight rows.

\emph{The primitive quotient and higher markings.}
By Proposition~\ref{prop:primitive-degree-fifteen-quotient},
$\mathcal O_{3,13}$ is a quotient of this compact space. The span of the
images of pullbacks forgetting one marking is zero because
$\mathcal O_{3,12}=0$.
The same proposition gives
\[
 \mathcal O_{3,13}\cong
 \bigoplus_{\lambda\vdash13,\,\ell(\lambda)\le3}
 W_{15}H^2(\Mopen_3,\mathbb V_\lambda)\otimes V_{\lambda^T}.
\]
Since $\ell(\lambda^T)=\lambda_1$, the bound excludes
$\lambda_1\le7$. Writing the remaining parts in decreasing
order gives precisely the twelve partitions in $\mathscr R_3$.

At fourteen markings, every partition of length at most three
has first part at least five. Lemma~\ref{lem:low-degree-symplectic-vanishing}
with $(g,d)=(3,1)$ gives vanishing of its $H^1$ coefficient, so the primitive
quotient is zero. At arities at least fifteen it is zero by
Proposition~\ref{prop:primitive-degree-fifteen-quotient}.
Iterating the one-marking forgetful maps proves the stated
surjection from thirteen-element subsets. Vanishing of the twelve groups
therefore implies vanishing of every $\mathcal O_{3,n}$, including the lower
arities already treated. Conversely, surjectivity of the sum of the Gysin maps
implies vanishing of $\mathcal O_{3,13}$; its direct sum decomposition forces
each coefficient to vanish.
\end{proof}

\begin{definition}\label{def:genus-three-satake-coefficients}
Let $\mathcal A_g$ be the stack of principally polarized abelian
varieties, with coarse space $A_g$ and Satake compactification
$A_g^{\mathrm{Sat}}$. Put
\[
Y=A_3^{\mathrm{Sat}},\quad A=A_3,\quad B=A_2^{\mathrm{Sat}},
\quad Z=A_1^{\mathrm{Sat}},
\]
and denote the inclusions by $k:A\hookrightarrow Y$,
$i:B\hookrightarrow Y$, $z:Z\hookrightarrow B$, and
$v:A_2\hookrightarrow B$. Write $o=Z\setminus A_1$.
Let $\mathcal N=\Mopen_3\setminus\operatorname{Hyp}_3$, let
$U\subset A$ be its coarse Torelli image, and write
$p:\mathcal N\to U$ and $j:U\hookrightarrow A$.

Let $f:\mathcal M_3^{\mathrm{ct}}\to\mathcal A_3$ be compact-type
Torelli, $q:\mathcal A_3\to A$ the coarse map,
$a:\mathcal M_3^{\mathrm{ct}}\hookrightarrow\Mbar_3$ the open
immersion, and $t:\Mbar_3\to Y$ extended Torelli. Use
$\mathbb V_\lambda$ also for the weight-thirteen abelian variation
and its pullbacks. For $\lambda\in\mathscr R_3$, set
\[
\begin{aligned}
G_\lambda&=j_!p_*(\mathbb V_\lambda|_{\mathcal N}),&
C_\lambda&=i^*Rk_*G_\lambda,\\
F_\lambda&=q_*R^1f_*f^*\mathbb V_\lambda,&
E_\lambda&=i^*Rk_*F_\lambda,\\
M_\lambda&=i^*Rt_*Ra_*\mathbb V_\lambda,&
L_\lambda&=\mathcal H^1(C_\lambda)|_{A_1}.
\end{aligned}
\]
Coarse direct image
means exact rational direct image, including finite stabilizer
invariants. Fibre weights on a smooth stack stratum are the weights of
the corresponding geometric variation before this coarse direct image.
\end{definition}

\begin{proposition}[The Torelli correction]
\label{prop:genus-three-torelli-correction}
For every $\lambda\in\mathscr R_3$, one has
\[
H^0(A,F_\lambda)=H^1(A,F_\lambda)=0.
\]
There is a canonical distinguished triangle
\[
C_\lambda\longrightarrow M_\lambda\longrightarrow
E_\lambda[-1]\xrightarrow{+1}.
\]
The natural maps give isomorphisms of mixed Hodge structures
\[
H^2(A,G_\lambda)\cong
H^2(\mathcal M_3^{\mathrm{ct}},\mathbb V_\lambda)
\cong\mathbb H^2(B,C_\lambda),
\]
and restriction induces
\[
W_{15}H^2(\mathcal M_3^{\mathrm{ct}},\mathbb V_\lambda)
\cong\mathcal Q_\lambda.
\]
\end{proposition}

\begin{proof}
\emph{The fibres and their normalization.}
The Torelli morphism extends regularly from $\Mopen_3$ to the second
Voronoi compactification, and its composite with the Satake morphism
is the extended Satake Torelli map \cite[Theorem 3.4]{alexeev2011};
thus $t$ is proper, and its base change over $\mathcal A_3$ is $f$.
The Satake image of a stable
curve is the product of the Jacobians of its positive-genus
normalization components. Thus this base change is exactly the
compact-type locus. Every indecomposable principally polarized
abelian threefold is the Jacobian of a smooth projective curve of
genus three \cite[Corollary 7]{hain2002}; with Torelli this
identifies the coarse indecomposable locus with smooth
curve moduli: the proper quasi-finite coarse map is finite and
birational onto the normal indecomposable locus, hence an isomorphism.
In the framed fibre a nonhyperelliptic curve has two points exchanged
by the central abelian involution; a hyperelliptic curve has one.

Over $E_{\rm att}\times J(C)$ with $C$ smooth of genus two, the framed fibre
is $C$: attach $E_{\rm att}$ at a moving point of $C$, fixing its own attachment
by translation. The Jacobian framing retains that point, rather
than its quotient by the hyperelliptic involution. Over an ordered
product $E_1E_2E_3$, the fibre is
$E_1\cup E_2\cup E_3$ with their origins identified. On the
middle component $E_r$, the two attachments have a difference in
$E_r\setminus\{0\}$; at zero, the common stable limit is the rational
trivalent component with three elliptic tails. These exhaust the
graphs: a stable tree with three genus-one vertices has at most
one rational vertex, necessarily that trivalent vertex. The three
proper attachment maps are a proper bijection from this union to
the reduced fibre and hence a homeomorphism.

Let $\mathcal D_3\subset\mathcal A_3$ be the decomposable locus.
Its normalization is
$\nu_{12}:\mathcal A_1\times\mathcal A_2\to\mathcal D_3$.
Let $\iota_{111}:\mathcal T_{111}=\mathcal A_1^3/\Sn_3
\hookrightarrow\mathcal D_3$ be the triple locus, and let
$s_{111}:\mathcal T'_{111}=\mathcal A_1^3/\Sn_{\{2,3\}}
\to\mathcal T_{111}$ distinguish its first factor.
In framed Siegel coordinates there are exactly three normalization
branches at the triple locus, one per distinguished elliptic factor.
Repeated factors take the corresponding finite permutation quotient.
Write $H_r$ for the standard system of the $r$th elliptic factor,
and $H_{23}$ for that of $\mathcal A_2$. Define
\[
\begin{split}
 \mathscr K_{12}&=\mathbb V_\lambda(H_1\oplus H_{23})\otimes H_{23},\\
 \mathscr K_{111}&=\mathbb V_\lambda(H_1\oplus H_2\oplus H_3)
       \otimes(H_1\oplus H_2\oplus H_3)\otimes\operatorname{sgn}_{\Sn_3},
\end{split}
\]
where the second system is specified on the ordered cover, and
let $\mathscr K'_{111}$ be the restriction of $\mathscr K_{12}$
to $\mathcal T'_{111}$.

The sign comes from the attachment coordinates. Choose on middle
component $r$ the attachment to $r+2$ minus that to $r+1$, cyclically.
A transposition
reverses that difference, acting by $-1$ on first cohomology.
Attach the distinguished elliptic factor to the universal
genus-two compact-type curve on the normalization. At its node,
stable marking inserts the rational component described above.
This proper family gives the three degree-one pullbacks
\[
 P_1(v_1,v_2,v_3)=(v_2,-v_3),\quad
 P_2(v_1,v_2,v_3)=(-v_1,v_3),\quad
 P_3(v_1,v_2,v_3)=(v_1,-v_2).
\]
For example, on branch one the moving coordinate on $E_2$ agrees
with the cyclic difference and that on $E_3$ has the opposite
sign. Cyclic permutation gives the remaining formulas. A
transposition acts by the signed permutation on the source
and the usual branch exchange on the targets, so these are
equivariant maps. Proper base change consequently gives the
exact normalization sequence
\begin{equation}\label{eq:genus-three-generation-matching}
0\longrightarrow R^1f_*f^*\mathbb V_\lambda
\longrightarrow\nu_{12*}\mathscr K_{12}
 \oplus\iota_{111*}\mathscr K_{111}
\longrightarrow\iota_{111*}s_{111*}\mathscr K'_{111}
\longrightarrow0.
\end{equation}
The last map is normalization restriction minus the three $P_i$.
Off the triple locus the first arrow is an isomorphism onto the normalization
term. At a triple point the normalization part maps identically
onto the three branch spaces; its kernel is the graph of the
three $P_i$ on the actual fibre. This verifies exactness, including
finite stabilizers (Set-up~\ref{setup:standing}).

\emph{Degree zero and degree one of the correction.}
Write $\lambda=(a_1,a_2,a_3)$. There is no
$\operatorname{Sp}_2^3$ constituent of $\mathbb V_\lambda$ equal
to one standard factor with the others trivial. Indeed, by the
symplectic branching rule \cite[Corollary 3.3]{yacobi2010},
$\operatorname{Hom}_{\operatorname{Sp}_{2m-2}}
(\mathbf V^{(m-1)}_\mu,\mathbf V^{(m)}_\lambda)$ is zero unless
$\lambda_i\ge\mu_i\ge\lambda_{i+2}$ for $1\le i\le m-1$ (double
interlacing, with $\lambda_{m+1}=0$), and it is then the
representation
$\bigotimes_{i=1}^m\operatorname{Sym}^{x_i-y_i}\mathbb C^2$
of the commuting $\operatorname{Sp}_2$, where
$x_1\ge y_1\ge\cdots\ge x_m\ge y_m$ sorts the entries of
$(\lambda_1,\ldots,\lambda_m,\mu_1,\ldots,\mu_{m-1},0)$.
Thus the $\operatorname{Sp}_4$ weights admitting
$\operatorname{Sp}_2^2$ invariants are $(u,u)$.
Double interlacing requires $a_3\le u\le a_2$, and the remaining
rank-one multiplicity is
$\operatorname{Sym}^{a_1-a_2}\otimes\operatorname{Sym}^{a_3}$.
Every constituent has highest weight at least
$a_1-a_2-a_3=2a_1-13\ge3$, excluding the standard weight one.
Zariski density implies the vanishing of $H^0(\mathcal T'_{111},\mathscr K'_{111})$
and $H^0(\mathcal T_{111},\mathscr K_{111})$. A normalization
invariant would also be invariant after restriction to
$\operatorname{Sp}_2^3$, so it is zero. Sequence
\eqref{eq:genus-three-generation-matching} proves $H^0(A,F_\lambda)=0$.

For any finite algebraic coefficient $\mathscr E$ on $\mathcal A_2$,
Borel's theorem \cite[Theorem 4.6]{miller2024}, that for an arithmetic
subgroup $\Gamma\subset\operatorname{Sp}_{2g}(\mathbb Q)$ and
$0\leq k<g$ one has $H^k(\Gamma,V)=0$ for every nontrivial irreducible
real algebraic representation $V$ of $\operatorname{Sp}_{2g}$, while
for trivial coefficients in this range the cohomology is the
degree-$k$ part of the polynomial algebra on generators of degrees
$2,6,10,\ldots$, gives
$H^1(\mathcal A_2,\mathscr E)=0$: decompose semisimply, use its
nontrivial-coefficient assertion in degree $1<2$, and observe
that the trivial-coefficient algebra has no degree-one generator.
Rational-to-real scalar extension is faithful. On each
normalization branch, K\"unneth therefore places degree-one
cohomology only in the distinguished elliptic factor. Its
restriction $R_i$ to the triple cover is injective, since its
remaining degree-zero map is
$\mathscr E^{\operatorname{Sp}_4}\hookrightarrow
\mathscr E^{\operatorname{Sp}_2^2}$.

The degree-one sequence of \eqref{eq:genus-three-generation-matching}
injects $H^1(A,F_\lambda)$ into the kernel of the matching map.
On the ordered cover this map has equations
$P_i x-R_i b_i=0$. Split $x$ into its three K\"unneth cohomological
directions $x^{[r]}$. For $i\ne r$, the $[r]$ equation says
$P_i x^{[r]}=0$. The two kernels in question are distinct
direct coefficient summands, indexed by $H_i$, and intersect
trivially. Thus every $x^{[r]}=0$, and injectivity of the $R_i$
then gives every $b_i=0$. Exact permutation invariants prove
$H^1(A,F_\lambda)=0$ with the signed matching retained.

\emph{The truncation triangle.}
The central abelian involution acts as $(-1)^{13}=-1$ on
$\mathbb V_\lambda$. On each connected Torelli fibre it is
trivial on $H^0$ and $H^2$: on $C$ it is the hyperelliptic
involution, and on each elliptic parameter curve it is inversion.
Thus coarse invariants vanish in degree zero off $U$ and in degree
two everywhere. The fibres have dimension at most one. On $U$,
coarse degree zero is $p_*\mathbb V_\lambda$; adjunction from
extension by zero identifies the degree-zero sheaf with
$G_\lambda$. Consequently ordinary truncation gives
\begin{equation}\label{eq:genus-three-generation-torelli-truncation}
 G_\lambda\longrightarrow R(qf)_*\mathbb V_\lambda
 \longrightarrow F_\lambda[-1]\xrightarrow{+1}.
\end{equation}
Its degree-two sequence and the two established vanishings give
$H^2(A,G_\lambda)\cong
H^2(\mathcal M_3^{\mathrm{ct}},\mathbb V_\lambda)$.
Since $ta=kqf$, applying $i^*Rk_*$ gives the triangle of the
statement.

\emph{Comparison with the Satake boundary and with smooth curves.}
The coarse nonhyperelliptic locus $U$ is affine: it is the
discriminant-nonzero open in the projective GIT quotient of
plane quartics. A full symplectic level cover is a smooth
affine sixfold finite over $U$. On it the local system shifted
by six is perverse; Artin vanishing
\cite[Theorem 2.0.1]{decataldo2012},
\cite[Theorem 4.1.1 and Corollary 4.1.2]{bbd1982} gives
$H_c^p=0$ for $p<6$. Finite descent yields
$H_c^r(U,p_*\mathbb V_\lambda)=0$ for $r<6$.
Localization on proper $Y$ has adjacent terms $H_c^2(U,-)$
and $H_c^3(U,-)$, hence identifies
$H^2(A,G_\lambda)$ with $\mathbb H^2(B,C_\lambda)$.

Finally the complement of $\Mopen_3$ in $\mathcal M_3^{\mathrm{ct}}$
is a normal-crossings divisor whose normalization is
$\mathcal M_{1,1}\times\mathcal M_{2,1}^{\mathrm{ct}}$.
Its coefficient has no global sections: on the dense smooth
product, monodromy is Zariski dense in
$\operatorname{Sp}_2\times\operatorname{Sp}_4$, containing the
odd central involution. Thus its degree-two support cohomology
vanishes. In degree-three support cohomology the possible
one-branch term is $H^1(-,\mathbb V_\lambda)(-1)$, of weights
at least $13+1+2=16$ by
Theorem~\ref{thm:cited-geometric-weight-bound}; the two-branch
term is $H^0(-,\mathbb V_\lambda)(-2)$, of weights at least
seventeen. An $r$-branch intersection first contributes in support
degree $2r-(r-1)=r+1$, so no higher intersections intervene.
Localization and strictness give the asserted isomorphism on
$W_{15}$. Every comparison above is induced by algebraic
adjunction, proper direct image, or localization, and therefore
respects the geometric mixed Hodge structures.
\end{proof}

\begin{proposition}[Localization along the Satake strata]
\label{prop:genus-three-satake-strata}
For $\lambda\in\mathscr R_3$, one has
\[
\mathcal H^0(C_\lambda)=0,\qquad
\mathbb H_c^2(A_2,v^*C_\lambda)=0.
\]
Every ordinary cohomology sheaf of $C_\lambda$, $M_\lambda$, and
$E_\lambda$, restricted to any of
\[
\Mopen_2^{\mathrm{coarse}},\qquad
(\mathcal A_1^2/\Sn_2)^{\mathrm{coarse}},\qquad A_1,
\]
is the exact coarse direct image of a local system carrying a geometric
mixed Hodge variation on the indicated smooth stack. The same holds
for kernels and cokernels of their cohomology-sheaf maps.
All cohomology groups of the derived cusp stalk $(C_\lambda)_o$ are
mixed Tate. In particular, restriction and extension from the elliptic
stratum give
\[
\mathbb H^2(B,C_\lambda)\hookrightarrow
\mathbb H^2(Z,z^*C_\lambda),
\]
and, for every odd integer $b$ and every $r$,
\[
\operatorname{Gr}_b^W\mathbb H_c^r(A_1,C_\lambda|_{A_1})
\xrightarrow{\ \sim\ }
\operatorname{Gr}_b^W\mathbb H^r(Z,z^*C_\lambda).
\]
\end{proposition}

\begin{proof}
\emph{Degree-zero extension.}
The closure of the hyperelliptic Jacobian divisor contains $B$.
For a smooth genus-two curve, identify two distinct conjugate
non-Weierstrass points. The resulting hyperelliptic genus-three
curve is a limit obtained by colliding two branch points of a
double cover, and its Satake image is the genus-two Jacobian.
These images are dense in $B$.

Choose a connected normal analytic representative $V_b$ near
$b\in B$. Removing a nowhere-dense analytic subset leaves it
connected (Riemann extension on normal spaces
\cite[Theorem 0.2, p.~336]{saeki1992}).
Apply this to the complement of the automorphism-free locus
$U^\circ\subset U$, including the closure of the extra-inertia
locus and $Y\setminus U$. Thus $V_b\cap U^\circ$ is connected.
A section of $G_\lambda$ on $V_b\cap A$ vanishes near a
hyperelliptic point, since its stalk there is zero. That
neighborhood meets $U^\circ$, so local constancy forces the
section to vanish on all of $V_b\cap U^\circ$. Finite
uniformizing covers show that $p_*\mathbb V_\lambda$ has no
section supported on the extra-automorphism locus: its lifted
local-system section vanishes on a dense open. Hence the original
section is zero. Taking germs proves
$\mathcal H^0(C_\lambda)=0$. These complexes have no negative
ordinary degrees; the correction triangle also gives
$\mathcal H^0(M_\lambda)=0$.

\emph{The proper polar model.}
On a labelled \'etale deformation chart of $\Mbar_3$, write $t_e$
for the independent smoothing parameters of all nodes.
The compact-type open is obtained by requiring $t_e\ne0$
for every nonbridge edge. Contracting other edges preserves
a surviving nonbridge cycle, whereas a bridge remains separating.
Bridge parameters are therefore ordinary disks, including zero.
Blow up the noncompact-type divisor in real oriented directions:
$t_e=r_e\exp(i\theta_e)$ for the excluded parameters.
The resulting map $\rho:\Mbar_3^{\log}\to\Mbar_3$ is proper,
and node relabellings and units glue these charts. The variation
extends to a local system $\widetilde{\mathbb V}_\lambda$ on
this space, since small angular-interval charts have
contractible interiors. Consequently
\begin{equation}\label{eq:genus-three-generation-polar}
 Ra_*\mathbb V_\lambda=R\rho_*\widetilde{\mathbb V}_\lambda.
\end{equation}
Over a graph its complex is the full Koszul complex of the
commuting operators $T_e-1$. Each nonbridge contributes its own
exterior generator, even if two coedges coincide.

We verify the hypotheses of Thom's first isotopy lemma
\cite[Proposition 11.1]{mather1970} (properness on a Whitney-stratified
subset, submersivity on each stratum) for $t\rho$ over each
of the three listed smooth stack strata, ordering elliptic
factors when necessary. The retained normalization components
are respectively one genus-two curve, two elliptic curves, and
one elliptic curve; all others are rational. A graph stratum
is a product of distinct attachment configurations on these
curves and rational pointed moduli. Forgetting the attachments
is smooth, and freely varying the retained curves supplies all
base tangent directions. At collisions, rational insertions
give further graph strata with independent node parameters, so
the same surjectivity holds. Allowed contractions are exactly
those preserving the indicated normalization type. They impose
coordinate-vanishing conditions on node parameters and no
equations on the free moduli of retained curves.

The graph strata are thus normal-crossings coordinate
arrangements times smooth pointed-component deformations.
Their coordinate strata are Whitney; after polar blowup
they are products with radial faces and circles, and every
face still maps submersively. Embed the radial orthants in
real coordinate spaces to apply the isotopy lemma. Properness
holds because both $t$ and $\rho$ are proper. In finite
quotient charts average the lifting fields over stabilizers;
the linear lifting and tangency conditions are preserved.
The resulting local trivializations preserve all graph and
face strata. On a contractible base neighborhood the local
system on this product pulls back from the fibre.
Proper base change in \eqref{eq:genus-three-generation-polar}
therefore proves the assertion for every cohomology sheaf of
$M_\lambda$.

For $E_\lambda$, apply the same construction to the normalization
sequence \eqref{eq:genus-three-generation-matching}. The proper
models of its three terms are
\[
 \Mbar_{1,1}\times\Mbar_2\longrightarrow Y,\qquad
 \Mbar_{1,1}^{\,3}\longrightarrow Y,
\]
with the respective tensor coefficients
$\mathscr K_{12},\mathscr K_{111},\mathscr K'_{111}$
defined in the proof of Proposition~\ref{prop:genus-three-torelli-correction}.
Take their noncompact-type polar boundaries before permutation
invariants. Retained curves distribute among the factors in
finitely many ways, each with the same smooth attachment and
coordinate-face description. Their proper direct images are
locally constant on the stack strata. The matching long exact
sequence gives the assertion for $E_\lambda$, and the correction
triangle gives it for $C_\lambda$. Kernels and cokernels of
local-system maps are local systems. Since all original
operations are geometric mixed-Hodge operations, these
systems carry their geometric variations, with the same
assertion for weight subobjects and for the finite stabilizer
invariants taken by coarse direct image (Set-up~\ref{setup:standing}).

\emph{Vanishing on $A_2$.}
The indecomposable genus-two stratum has a smooth finite affine
level cover of dimension three: genus-two curves are double
covers branched at six points, and $\Mopen_{0,6}$ is affine.
The product-elliptic stratum has a smooth finite affine cover
of dimension two. On a smooth affine $d$-fold a local system
shifted by $d$ is perverse; Artin vanishing
\cite[Theorem 2.0.1]{decataldo2012} gives $H_c^p=0$ for $p<d$.
On either stratum $R$, $M_\lambda$
has no cohomology sheaves below degree one and $E_\lambda$ has none below
degree zero.
The compact-support spectral sequences therefore give
\[
 \mathbb H_c^2(R,M_\lambda)=0,\qquad
 \mathbb H_c^0(R,E_\lambda)=0.
\]
The correction triangle gives $\mathbb H_c^2(R,C_\lambda)=0$.
Localization between these two strata yields
$\mathbb H_c^2(A_2,v^*C_\lambda)=0$.

\emph{Mixed Tate cohomology at the cusp.}
For a product of the proper curve spaces just used, its
Satake cusp fibre has only rational normalization components.
A labelled graph stratum is a product
$\prod_v\Mopen_{0,F(v)}$. The normalization sequence for
the limiting standard coefficient on a graph $\Gamma$ gives
\[
 \operatorname{Gr}_0^W=H^1(\Gamma;\mathbb Q),\qquad
 \operatorname{Gr}_1^W=0,\qquad
 \operatorname{Gr}_2^W=H_1(\Gamma;\mathbb Q)(-1).
\]
These are constant on the labelled stratum. Tensor constructions,
duals, and direct summands have finite filtrations by constant
Tate systems. Their full link complex is
\[
 \Psi\mathbb V\longrightarrow
 \bigoplus_{e\ {\rm nonbridge}}\Psi\mathbb V(-1)
 \longrightarrow
 \bigoplus_{\{e,e'\}\ {\rm nonbridge}}\Psi\mathbb V(-2)
 \longrightarrow\cdots,
\]
with alternating logarithms $N_e$. The substitution
$T_e-1=N_e(1+N_e/2!+\cdots)$ is invertible, so this computes
the full torus cochains. Every node is retained independently.
Each $N_e$ has type $(-1,-1)$, and the complex has constant
Tate graded coefficients. Choosing three rational flags as
$0,1,\infty$ trivializes the marked tangent lines on each
labelled stratum. Changes of frames act through the nilpotent
operators on the extensions and trivially on these graded pieces.

Both ordinary and compactly supported cohomology of
$\Mopen_{0,m}$ are mixed Tate. To verify this directly, forget
one point after fixing $0,1,\infty$: the fibre is a punctured
projective line, with constant Tate $H^1$ generated by its
labelled punctures and their sum relation. Leray, induction,
and smooth duality prove the assertion. The coefficient
filtration, finite graph invariants, and localization over
the finite stratification by stable graphs now show that the proper
cusp-fibre hypercohomology is mixed Tate. Apply this to
$\Mbar_3$, $\Mbar_{1,1}\times\Mbar_2$, and
$\Mbar_{1,1}^3$. Proper base change and the full matching
sequence prove it for $(M_\lambda)_o$ and $(E_\lambda)_o$,
and the correction triangle proves it for $(C_\lambda)_o$.

Finally, the localization triangle for $A_2\subset B$ and
the degree-two vanishing proved above give the asserted injection
into $Z$. In the localization sequence for $A_1\subset Z$,
both adjacent cusp cohomology groups have only even weights.
Taking any odd $\operatorname{Gr}_b^W$ gives the stated isomorphism.
\end{proof}

\begin{proposition}[The elliptic localization injection]
\label{prop:genus-three-elliptic-localization}
For each $\lambda\in\mathscr R_3$, the localization maps induce a
canonical injection of pure weight-fifteen Hodge structures
\[
\mathcal Q_\lambda\hookrightarrow
\operatorname{Gr}_{15}^W H_c^1(A_1,L_\lambda).
\]
\end{proposition}

\begin{proof}
Theorem~\ref{thm:cited-geometric-weight-bound} gives weights at least
$13+2=15$ in $H^2(\Mopen_3,\mathbb V_\lambda)$, also after finite
level descent. Thus $\mathcal Q_\lambda$ is pure of weight fifteen.
The two preceding propositions inject it into
$\operatorname{Gr}_{15}^W\mathbb H_c^2(A_1,C_\lambda|_{A_1})$.
Every ordinary cohomology sheaf on this stratum is a coarse
local-system direct image. Such a sheaf has $H_c^0=0$:
on a finite smooth nonproper modular-curve cover a section of
a local system with compact support is zero. In
\[
 E_2^{p,q}=H_c^p(A_1,\mathcal H^q(C_\lambda)|_{A_1})
 \Longrightarrow\mathbb H_c^{p+q}(A_1,C_\lambda|_{A_1}),
\]
the $q=0$ row is zero and the $p=0$ column is zero.
Only $(p,q)=(1,1)$ remains in total degree two. No
differential enters it; the only possible outgoing term has
$q=0$ or negative $q$. This canonically identifies that
hypercohomology with $H_c^1(A_1,L_\lambda)$ and proves the
injection as a mixed-Hodge map.
\end{proof}

\begin{definition}\label{def:genus-three-elliptic-clutching}
Fix a smooth elliptic curve $E_0$, with Satake point $x_E\in A_1$.
Let $X_E=t^{-1}(x_E)$, and let $W_E$ be the fibre over $x_E$ of
the stabilized elliptic-Jacobian map
$\Mbar_{1,4}\to A_1^{\mathrm{Sat}}$. Put
\[
\mathfrak G=\langle(12),(34),(13)(24)\rangle\subset\Sn_4.
\]
Simultaneous clutching of the pairs $\{1,2\}$ and $\{3,4\}$ gives
$\nu:[W_E/\mathfrak G]\to X_E$ and $\widetilde\nu:W_E\to X_E$.
For $\lambda\in\mathscr R_3$, set
\[
K_{\lambda,E}=(Ra_*\mathbb V_\lambda)|_{X_E},\qquad
\delta_{\lambda,E}:\mathbb H^1(X_E,K_{\lambda,E})
\longrightarrow
\mathbb H^1(W_E,\widetilde\nu^*K_{\lambda,E})^{\mathfrak G}.
\]
\end{definition}

\begin{proposition}[Weights in the finite-clutching kernel]
\label{prop:genus-three-finite-clutching-kernel}
The morphism $\nu$ is finite, representable, and surjective. For every
$\lambda\in\mathscr R_3$,
\[
W_{13}\ker\delta_{\lambda,E}=\ker\delta_{\lambda,E}.
\]
\end{proposition}

\begin{proof}
\emph{The finite cover.}
A curve in $X_E$ has one elliptic normalization component
isomorphic to $E_0$, all other components rational, and graph
Betti number two. Choose a spanning tree and normalize at its
two complementary edges. Labelling the four preimages produces
a stable four-pointed genus-one curve in $W_E$: replacing a
node branch by a marking preserves stability. Gluing recovers
the curve, so $\nu$ is surjective. Its fibres are finite, since
one chooses two nodes from a finite set; the group
$\mathfrak G$ removes pair order and endpoint order.
An automorphism of such a partial normalization, allowing
these relabellings, that becomes the identity on the glued
curve fixes every normalized component and every branch.
It is the identity, proving representability. Since $W_E$
is proper and $X_E$ separated, $\nu$ is proper. A proper
representable quasi-finite morphism is finite.

\emph{Degree-zero link weights.}
At any point $x\in X_E$, the compact-type complement in a
labelled deformation chart punctures precisely its nonbridge
parameters. The commuting unipotent monodromies give
\[
 H^0((K_{\lambda,E})_x)=\bigcap_e\ker(T_e-1)
                         =\bigcap_e\ker N_e .
\]
Choose an algebraic smooth local curve through the chart
on which every node parameter vanishes to order one; its
punctured part smooths all nodes. Algebraic base change on
degree zero is the injective map
\[
 \bigcap_e\ker N_e\longrightarrow\ker N_{\rm tot},
 \qquad N_{\rm tot}=\sum_eN_e .
\]
It is restriction of local sections from the product of
punctured disks to the diagonal, and hence is a morphism of
geometric mixed Hodge structures. Bridge operators are zero.
By Schmid \cite[Lemma 6.4 and Theorem 6.16]{schmid1973}, the
one-variable limiting mixed Hodge structure of this polarized
weight-thirteen variation with unipotent monodromy has weight
filtration centered at thirteen, with
$N_{\rm tot}W_b\subset W_{b-2}$ and
$N_{\rm tot}^{\,r}:\operatorname{Gr}^W_{13+r}\xrightarrow{\sim}
\operatorname{Gr}^W_{13-r}(-r)$, and $N_{\rm tot}$ is of type
$(-1,-1)$; hence $\ker N_{\rm tot}\subset W_{13}$. The one-variable logarithmic complex
$\mathbb V_{\lambda,\infty}\xrightarrow{N_{\rm tot}}
\mathbb V_{\lambda,\infty}(-1)$ identifies degree zero with
these invariants with their induced filtration. Strictness
therefore bounds every $H^0((K_{\lambda,E})_x)$ by thirteen,
including its finite stabilizer invariants.

\emph{The adjunction cone.}
Let $\mathscr T_{\lambda,E}$ be the cone in
\[
 K_{\lambda,E}\longrightarrow R\nu_*\nu^*K_{\lambda,E}
 \longrightarrow\mathscr T_{\lambda,E}\xrightarrow{+1}.
\]
Finite proper base change makes the map on each degree-$q$
stalk the injective diagonal
$H^q(K_x)\to\bigoplus_{y\in\nu^{-1}(x)}H^q(K_x)$.
Thus $\mathscr T_{\lambda,E}$ has no negative cohomology sheaves and
\[
 H^0((\mathscr T_{\lambda,E})_x)=
 \operatorname{coker}\left(H^0(K_x)\longrightarrow
 \bigoplus_{y\in\nu^{-1}(x)}H^0(K_x)\right)
\]
has weights at most thirteen. Choose a finite constructible
stratification and a point on each connected stratum.
Evaluation gives an injection of mixed Hodge structures
\[
 \mathbb H^0(X_E,\mathscr T_{\lambda,E})\hookrightarrow
 \bigoplus_s H^0((\mathscr T_{\lambda,E})_{x_s}),
\]
because a section locally constant on a stratum is determined
at one point. The long exact sequence identifies
$\ker\delta_{\lambda,E}$ with an image of this bounded
degree-zero group. Strictness proves the assertion.
\end{proof}

\begin{definition}\label{def:genus-three-collision-curve}
Let $\overline W_E$ be the compactification of $E_0^4/E_0$ by stable
rational tails at collisions, with the elliptic normalization identified
with $E_0$. Thus $W_E=[\overline W_E/\operatorname{Aut}(E_0,0)]$.
For $S\subseteq\{1,2,3,4\}$ with $|S|\geq2$, let $D_S$ be its
collision divisor. Set
\[
\begin{split}
\mathcal B={}&\{13,14,23,24,123,124,134,234\},\\
O_E={}&\overline W_E\setminus\bigcup_{S\in\mathcal B}D_S,
\qquad D_E=D_{12}\cap D_{34}.
\end{split}
\]
Here a string denotes its set of labels. Let
$\widehat G_E=\operatorname{Aut}(E_0,0)\times\mathfrak G$, and let
$\widehat\nu:\overline W_E\to X_E$ be the clutching map.
Restriction to the invariant closed locus $D_E$ defines
\[
r_{D,E}:\mathbb H^1(W_E,\widetilde\nu^*K_{\lambda,E})^{\mathfrak G}
\longrightarrow
\mathbb H^1(D_E,\widehat\nu^*K_{\lambda,E}|_{D_E})^{\widehat G_E}.
\]
\end{definition}

\begin{proposition}[Detection on the proper collision curve]
\label{prop:genus-three-collision-detection}
For every smooth elliptic curve $E_0$ and $\lambda\in\mathscr R_3$,
the curve $D_E$ is proper and isomorphic to $E_0$, and $r_{D,E}$ is
injective. The Torelli correction triangle gives an exact sequence
\[
0\longrightarrow (L_\lambda)_{x_E}
\longrightarrow\mathbb H^1(X_E,K_{\lambda,E})
\xrightarrow{\ \gamma_{\lambda,E}\ }
\mathcal H^0(E_\lambda)_{x_E}.
\]
There is a morphism induced by restriction along the proper family of
middle-elliptic attachments,
\[
\eta_{\lambda,E}:\mathcal H^0(E_\lambda)_{x_E}
\longrightarrow
\mathbb H^1(D_E,\widehat\nu^*K_{\lambda,E}|_{D_E})^{\widehat G_E},
\]
such that
\[
r_{D,E}\delta_{\lambda,E}=
\eta_{\lambda,E}\gamma_{\lambda,E}.
\]
The displayed maps are the geometric maps on the full derived
coefficients and respect their mixed Hodge structures.
\end{proposition}

\begin{proof}
\emph{The collision compactification.}
Fix the stabilized fourth marking at zero. Then
$E_0^4/E_0=E_0^3$, and $\overline W_E$ is its blowup at the
full-collision point followed by the four proper triple-diagonal
transforms. The latter are disjoint after the first blowup:
their tangent directions are the three coordinate axes and
the diagonal direction. This is the wonderful compactification of
the diagonal building set \cite[Theorem 1.3]{li2009}, blown up in
order of decreasing cardinality; pair diagonals are Cartier, so
blowing them up changes nothing.

The identification with the compactification by stable marked curves
follows from its charts. A cluster has a rational component with attaching point
at infinity and coordinates given by rescaled differences,
modulo translation and dilation. Nested clusters repeat this
construction. Conversely, these relative coordinates and node
parameters recover the blowup charts. The full-collision
exceptional surface is $\mathbb P^2$ blown up at the four triple
directions; the triple exceptional fibres are $\mathbb P^1$.
Knudsen's stabilization of an extra section commutes with base
change \cite[Theorems 5.1--5.2]{knudsen2012}; this makes these
rational insertions compatible with families, also when an
extra section meets a node. Translation acts freely on the
stabilized fourth point and preserves the diagonal ideals.
This proves the description on their quotient and includes
every collision.

The eleven divisor classes $[D_S]$ are independent in
$H^2(\overline W_E)$. Project a relation to $H^2(E_0^3)$
using the blowup decomposition. For a symplectic basis
$u_E,v_E$ of $H^1(E_0)$, the six pair classes project to
\[
 u_{E,r}v_{E,r}\quad(1\le r\le3),\qquad
 (u_{E,r}-u_{E,s})(v_{E,r}-v_{E,s})\quad(1\le r<s\le3).
\]
Each off-diagonal K\"unneth component occurs in just its indicated
difference class, so all six coefficients vanish. The five
exceptional classes are independent because each connected
center of codimension at least two contributes a new
$H^0(\text{center})(-1)$ summand. Degree-one localization for
the eight removed divisors therefore gives
\[
 H^1(O_E;\mathbb Q)=H^1(\overline W_E;\mathbb Q)
 =\{(h_1,h_2,h_3,h_4)\in H^1(E_0)^4:\ \sum h_r=0\}.
\]
Indeed the residue map ends in the injective map
$\bigoplus_{S\in\mathcal B}\mathbb Q(-1)\to
H^2(\overline W_E)$, and the blowups preserve $H^1$.

The curve $D_E$ is parameterized by $z\in E_0$: place
the $12$-tail at $z$ and the $34$-tail at zero. When $z=0$
insert a three-pointed central rational component carrying
both tails and the elliptic attachment. This is the unique
additional stable point. Hence $D_E\simeq E_0$ is proper,
lies in $O_E$, and meets only the retained additional divisor
$D_{1234}$. Let
$\jmath=\iota_{E_0}(12)(34)$, where $\iota_{E_0}$ is inversion.
It is central in $\widehat G_E$. On constant $H^1(O_E)$ it
acts by minus the indicated permutation, and its minus
eigenspace is $\{(h,h,-h,-h)\}$. Restriction to
$z\mapsto(z,z,0,0)$ sends this vector to $2h$. Thus
\begin{equation}\label{eq:genus-three-generation-constant-detector}
 H^1(O_E;\mathbb Q)^{\jmath=-1}
 \xrightarrow{\sim}H^1(D_E;\mathbb Q).
\end{equation}

\emph{Stable normal lines and all corner complexes.}
Let $\mathcal T_r$ be the stable tangent line at marking $r$,
and put
\[
 \mathcal L_1=\mathcal T_1\otimes\mathcal T_2,\qquad
 \mathcal L_2=\mathcal T_3\otimes\mathcal T_4,\qquad
 \mathscr P_E=\mathcal L_1^\times|_{O_E}
                 \times_{O_E}\mathcal L_2^\times|_{O_E}.
\]
These are the smoothing lines of the two nodes obtained by pairwise
clutching: the equation
$xy=\tau$ transforms $\tau$ by the product of the derivatives
of the two branch coordinates. Orient their coedges as
$q_1,q_2$. A tail with label set $S$ has coedge
\[
 c_S=(1_S(1)-1_S(2))q_1+(1_S(3)-1_S(4))q_2 .
\]
This follows by closing each pair edge along its unique
path in the original rational tree. Exactly the sets in
$\mathcal B$ have nonzero coedge; the other three tails
are bridges after clutching.

Plumbing an annulus gives the Picard--Lefschetz
operator $N(c)v=\langle c,v\rangle c$ on the standard
coefficient: rotating its parameter makes a positive
Dehn twist, adding the intersection with its core.
The disjoint node operators commute. On $\mathbb V_\lambda$
use their differentiated tensor action; horizontal
symplectic projectors commute with this transport.

The stable and elliptic normal frames are related by
\begin{equation}\label{eq:genus-three-generation-stable-frame}
 \tau_r^{\rm ell}=u_r\tau_r^{\rm st}
     \prod_Ss_S^{m_r(S)},\qquad
 m_r(S)=|S\cap\{2r-1,2r\}|,\quad r=1,2.
\end{equation}
To verify it, at one tail attachment use $zy=s$ and
$y=1/w$ on the tail. Then $z=sw$, so $dz=s\,dw$
at a marked point. Along a tree the chain rule multiplies
these derivatives over its path to $E_0$, with an invertible
regular unit. Multiplying the two derivatives in a pair
gives precisely the displayed exponents, including exponent
two when both markings lie on the tail.
At fixed elliptic frame the tail logarithm is consequently
\[
 N(c_S)-\sum_{r=1}^2m_r(S)N(q_r).
\]

The full normal cochains have a separate exterior generator
for each punctured coordinate and differential
$\sum_eN_e e_e\wedge-$. The equality
$T_e-1=N_e(1+N_e/2!+\cdots)$ identifies them with the
unipotent circle resolution. Logarithmic differentiation of
\eqref{eq:genus-three-generation-stable-frame} makes the
triangular generator change
\[
 e_r=f_r-\sum_Sm_r(S)f_S,\qquad e_S=f_S.
\]
It is invertible in every exterior degree and gives exactly
the corrected tail operators. Restoring units adds
$-d\log u_r$ and the gauge transport
$\exp(-\log(u_r)N(q_r)/(2\pi i))$ in the same flat frame.
Changing a chosen logarithm changes both sides by the same
integral monodromy, so these local maps descend. At a bridge,
restriction of the unpunctured disk is inclusion into its
zero-operator circle complex before the change of frame.
Its correction is accounted for by
$d\iota_r+\iota_r d=N(q_r)$, with $\iota_r$ exterior
contraction. The contractions anticommute, giving the
compatible signs on iterated faces. Thus no bridge disk
is punctured in the compact-type open, and equal coedges
never identify their distinct smoothing coordinates.

Blow up $\overline W_E$ in oriented directions along the
eight removed divisors. On a chart its additional angles
are exactly the nonbridge-tail angles, with the two pair
angles supplied by $\mathcal L_1,\mathcal L_2$.
Equations \eqref{eq:genus-three-generation-polar} and
\eqref{eq:genus-three-generation-stable-frame} identify their
unit-circle bundle with the full pulled-back polar link,
including all nested and disjoint corners and horizontal
point transport. A collar gives a homotopy equivalence with
its interior relative to $D_E$: patch inward radial vector
fields on boundary neighborhoods disjoint from $D_E$,
average over the finite group, and lift by invariant
connections on the two lines. Small positive flow moves
all boundary faces inward and fixes $D_E$. Radial
contraction in each punctured line then gives
\begin{equation}\label{eq:genus-three-generation-link-comparison}
 \mathbb H^*(\overline W_E,\widehat\nu^*K_{\lambda,E})
 \cong H^*(\mathscr P_E,\mathscr V_E)
\end{equation}
as rational groups, with the full transported coefficient
$\mathscr V_E$ and its filtered subsystems, compatibly with
restriction to $D_E$.

\emph{Detection of the full coefficient.}
Both normal lines restrict trivially to $D_E$: their
three-pointed rational tails are fixed, including at the
coincident-attachment point. Thus
$\mathscr P_E|_{D_E}=E_0\times(\mathbb C^*)^2$.
The involution $\jmath$ preserves the complex orientation
of both normal circles. The torus-bundle Leray sequence
and \eqref{eq:genus-three-generation-constant-detector}
therefore give
\[
 H^1(\mathscr P_E;\mathbb Q)^{\jmath=-1}
 \xrightarrow{\sim}
 H^1(\mathscr P_E|_{D_E};\mathbb Q)^{\jmath=-1}.
\]
The vertical $H^1$ has $\jmath=1$ and contributes no
minus eigenspace. Both spaces are connected, so their
constant degree-zero minus eigenspaces vanish.

The normalization filtration on the standard limiting
coefficient has constant graded systems
$I_E,\underline{H^1(E_0)},I_E^\vee(-1)$, where
$I_E=\mathbb Qq_1\oplus\mathbb Qq_2$, of weights zero,
one, and two. Labels fix the graph basis and $E_0$ is fixed.
Point-pushing and meridian transports remain in the
extensions. Pair reversal negates the graph pieces and
elliptic inversion negates the elliptic piece, so $\jmath$
acts by $-1$ on all three. The degree-thirteen symplectic
tensor construction has a finite filtration by constant
quotients with coefficient action $\jmath=-1$; polarization
contractions have even degree and preserve this sign.

For each such constant quotient the preceding displayed map
is an isomorphism on invariant degree one, and invariant
degree zero vanishes on both spaces. In an extension
$0\to\mathscr A\to\mathscr V\to\mathscr B\to0$,
these degree-zero vanishings make the two maps from
$H^1(\mathscr A)^\jmath$ injective. A class in
$H^1(\mathscr P_E,\mathscr V)^\jmath$ restricting to zero
has zero image in the $\mathscr B$ group by induction,
so lifts to $\mathscr A$. Its restricted lift is zero
by that injectivity, and the inductive injectivity statement
then implies that the lift vanishes. This proves injectivity for the full
filtered system without splitting it. Further exact
$\widehat G_E$ invariants and
\eqref{eq:genus-three-generation-link-comparison} prove
injectivity of the actual map $r_{D,E}$.

\emph{The proper attachment and its boundary map.}
The correction triangle, $E_\lambda$ being nonnegative,
and proper base change for $t$ give the exact sequence of the statement.
On the ordered product $\mathcal Z_3=\mathcal A_1^3$
consider the proper universal elliptic curve
$r_0:\mathcal E_0\to\mathcal Z_3$ attaching the other two
factors at zero and at a moving point of its first factor.
The rational insertion at zero is included. Denote its
attachment by $c_0:\mathcal E_0\to\mathcal M_3^{\mathrm{ct}}$
and the product map followed by coarse moduli by
$h_0:\mathcal Z_3\to A$. Then $(qf)c_0=h_0r_0$.
Adjunction gives the restriction morphism
\[
 R(qf)_*\mathbb V_\lambda\longrightarrow
 Rh_{0*}Rr_{0*}c_0^*\mathbb V_\lambda.
\]
The simultaneous central involution acts as $(-1)^{13+j}$
on $\mathbb V_\lambda\otimes H^j(E_0)$, so exact coarse
direct image through the finite product map vanishes in degrees
zero and two. The target is thus a sheaf in degree one.
Negative Ext vanishing applied to
\eqref{eq:genus-three-generation-torelli-truncation}
factors this map uniquely through $F_\lambda[-1]$.
Its degree-one map is the middle-component
restriction in \eqref{eq:genus-three-generation-matching}.

This component restriction retains the matching term.
For the actual fibre $\mathcal T=E_0\cup E_1\cup E_2$
with common origin and normalization maps $\eta_i$,
every rational complex $\mathscr Q$ has the triangle
\[
 \mathscr Q\longrightarrow
 \bigoplus_{i=0}^2R\eta_{i*}\eta_i^*\mathscr Q
 \longrightarrow\mathscr Q|_0^{\oplus2}\xrightarrow{+1}.
\]
Its difference map is $(v_0,v_1,v_2)\mapsto
(v_1-v_0,v_2-v_0)$. The constant-sheaf sequence is
stalkwise $0\to\mathbb Q\to\mathbb Q^3\to\mathbb Q^2\to0$
at the origin, and tensoring proves the derived version.
Restriction to $E_0$ is its canonical first arrow followed
by that component, with the difference term preserved.
The signed cyclic descent above transports the entire triangle.

Compactify the attachment diagram by
\[
 \overline{\mathcal Z}_3=\Mbar_{1,1}^3,\qquad
 \overline{\mathcal P}_0=\Mbar_{1,2}\times\Mbar_{1,1}^2.
\]
The maps $\bar r_0,\bar c_0,\bar h_0$ are proper, and
$t\bar c_0=\bar h_0\bar r_0$. If
$b_0:\mathcal E_0\hookrightarrow\overline{\mathcal P}_0$,
then
$\bar r_0^{-1}(\mathcal Z_3)=
\bar c_0^{-1}(\mathcal M_3^{\mathrm{ct}})=\mathcal E_0$:
a loop on any elliptic factor remains nonseparating after
the separating attachments. There is the canonical algebraic
comparison, defined by adjunction from the identity on the open,
\begin{equation}\label{eq:genus-three-generation-open-comparison}
 \chi:\bar c_0^*Ra_*\mathbb V_\lambda
 \longrightarrow Rb_{0*}c_0^*\mathbb V_\lambda .
\end{equation}
We prove that it is an isomorphism near the component under consideration.

At a point with distinct attachments the target node chart
has coordinates $(t_1,t_2,\zeta_E,z',b_1,b_2)$, where $t_i$
smooth the two self-nodes, $b_i$ the separating attachments,
and $(\zeta_E,z')$ deform the middle elliptic curve and its
attachment difference. The source chart is
$(s_1,s_2,\zeta_E,z')$ and maps to
$(s_1,s_2,\zeta_E,z',0,0)$. At coincident attachments the target
has coordinates $(t_1,t_2,\zeta_E,b',b_1,b_2)$: $b'$ smooths
the new bridge to the central rational component. The
source's stable two-pointed first factor has coordinate
$z'$ smoothing this same bridge, so the map is again
$(s_1,s_2,\zeta_E,z')\mapsto(s_1,s_2,\zeta_E,z',0,0)$.
Normalizing the two ordered separating nodes recovers
the source factors and proves these coordinate
identifications without ramification in $s_1,s_2$.
These two chart types exhaust $D_E$.

The compact-type opens are $(\Delta^*)^2\times\Delta^2$
and $(\Delta^*)^2\times\Delta^4$. Contracting the last
two bridge disks gives a homotopy inverse of their
inclusion with the full local system. To check every
corner, let $I\subset\{1,2\}$ be the vanishing self-node
coordinates and let $V_{\rm loc}$ be the actual fibre.
Its cochains are
\[
 K_I^p=\bigoplus_{\substack{A'\subset I\\|A'|=p}}
 V_{\rm loc}e_{A'},\qquad
 d(v e_{A'})=\sum_{i\in I\setminus A'}(T_i-1)v\,
 e_i\wedge e_{A'}.
\]
In matched frames $\chi$ is identity on every coefficient
and every labelled generator. A generization to $I'\subset I$
keeps $e_{A'}$ if $A'\subset I'$ and kills it otherwise;
this commutes with the differential and with $\chi$.
Both orders of two generizations agree. Moving across
$z'=0$ removes no circle, since it is a bridge disk.
For arbitrary frames $t_i=u_i s_i$, polar angles change
by $\operatorname{Im}\log u_i$ with their actual lifted
transport. A change of logarithm multiplies both sides
by the same $T_i^{n_i}$. Permuting tails permutes the
operators and exterior generators together. Hence the
comparison holds on every overlap and corner for the
full coefficient. Since \eqref{eq:genus-three-generation-open-comparison}
is an algebraic mixed-Hodge morphism and its rational
realization is an isomorphism there, the same holds
in the geometric mixed-Hodge category.

There is a proper map $d_E:D_E\to(\bar h_0\bar r_0)^{-1}(x_E)$ obtained
by taking the stable two-pointed first factor and two
one-pointed nodal rational elliptic factors. At the
coincident point the first factor includes its rational
marked tail. Thus
$\bar c_0d_E=\widehat\nu|_{D_E}$. Restriction along
$d_E$ is the canonical adjunction map on the whole
proper fibre, with every other component and its
matching still in its source.

The composite of adjunction for $\bar c_0$ with
$R\bar c_{0*}\chi$ equals $Ra_*$ of adjunction for
$c_0$, since both are adjoint to the identity on
$c_0^*\mathbb V_\lambda$. Apply proper direct images
and proper base change for $t,\bar c_0,\bar h_0,\bar r_0$,
then restrict along $d_E$. The isomorphism $\chi|_{D_E}$
identifies this map with actual restriction from $X_E$
to $D_E$. Its factorization through $F_\lambda[-1]$
therefore gives $\eta_{\lambda,E}$ and exactly
$r_{D,E}\delta_{\lambda,E}=
\eta_{\lambda,E}\gamma_{\lambda,E}$.
The nodal branch reversals and interchange of the two
nodal factors are the pair symmetries in $\widehat G_E$,
so the maps descend with their stated invariants.
All Hodge comparisons in this last argument are the
algebraic maps just constructed; the nonproper open
comparison was proved on its corner complexes before
any proper base change was used.
\end{proof}

\begin{proposition}[The elliptic coefficient weight bound]
\label{prop:genus-three-elliptic-weight-bound}
For $\lambda\in\mathscr R_3$, one has $W_{13}L_\lambda=L_\lambda$.
Moreover, there is an algebraic mixed Hodge module $N_\lambda$ on
$A_1$ with
\[
\operatorname{rat}(N_\lambda)=L_\lambda[1],\qquad
W_{14}N_\lambda=N_\lambda.
\]
Its weights and rational realization agree with the geometric
coefficient defined above, including at the finite-quotient points.
\end{proposition}

\begin{proof}
\emph{The fibre bound.}
By Proposition~\ref{prop:genus-three-collision-detection}, the
image of $(L_\lambda)_{x_E}$ lies in $\ker\gamma_{\lambda,E}$
and hence restricts to zero on $D_E$. Injectivity of $r_{D,E}$
forces its finite-clutching pullback to vanish. It is therefore
a mixed-Hodge subobject of $\ker\delta_{\lambda,E}$, whose
weights are at most thirteen by
Proposition~\ref{prop:genus-three-finite-clutching-kernel}.
Strictness proves the fibre bound. All maps were constructed
equivariantly before finite elliptic stabilizer invariants;
the same calculation on each uniformizing elliptic chart
gives the geometric variation bound there. The local-system
assertion of Proposition~\ref{prop:genus-three-satake-strata}
then gives $W_{13}L_\lambda=L_\lambda$ with the stipulated
coarse interpretation.

\emph{An algebraic realization.}
After full finite level, the universal abelian scheme on
the smooth six-dimensional compact-type curve space gives
an algebraic first-cohomology Hodge module by proper direct
image. Tensor operations, the polarization, and the
symplectic idempotent construct $\mathbb V_\lambda^H$
inside the algebraic category. Finite descent defines
it on the stack. By \cite[Theorem 3.1]{peterssaito2008} a polarizable
variation of weight $w$ on a smooth $d$-dimensional base is a pure
smooth Hodge module of weight $w+d$ with rational perverse sheaf
$\mathbb V[d]$, and conversely; so its weight is $13+6=19$ and its
rational realization is $\mathbb V_\lambda[6]$. Put
$\mathscr V_\lambda^H=\mathbb V_\lambda^H[-6]$, with
ordinary rational realization $\mathbb V_\lambda$, and form
\[
 C_\lambda^H=i^*Rk_*j_!Rp_*
      (\mathscr V_\lambda^H|_{\mathcal N})
       \quad\text{in }D^b\operatorname{MHM}(B).
\]
These are the algebraic functors defining the
coefficient; rational coarse direct image, exact by
Set-up~\ref{setup:standing}, gives
$\operatorname{rat}(C_\lambda^H)=C_\lambda$.
For $\ell_1:A_1\hookrightarrow B$ define
\[
 N_\lambda={}^{p}\mathcal H^2(\ell_1^*C_\lambda^H).
\]
Every ordinary cohomology sheaf of $\ell_1^*C_\lambda$
is a coarse local-system direct image. On a curve such
a sheaf shifted by $[1]$ is perverse. The
ordinary-to-perverse cohomology spectral sequence has
only the row $ {}^{p}\mathcal H^1(\mathcal H^q)
=\mathcal H^q[1]$. Its index-two term is therefore
$L_\lambda[1]$, proving the required rational realization.

\emph{No punctual constituents.}
At a coarse elliptic orbifold point, pass to a finite
uniformizing disk. Each coefficient sheaf is the invariant
direct image of a local system on that disk. Its monodromy
on the punctured coarse disk has finite order and its
stalk is exactly that monodromy's invariant space. Shifted
by one, it is the middle extension, with no punctual
subquotient. The same description applies to weight
subobjects and graded quotients. At other points the
coefficient is a smooth variation.

A nonzero pure graded piece of $N_\lambda$ of weight $b$
thus restricts to a variation of weight $b-1$ on the
smooth one-dimensional elliptic stack, by the converse clause of
\cite[Theorem 3.1]{peterssaito2008} recalled above.
These are the fibre weights of the geometric complex
$C_\lambda^H$. If $b>14$, the fibre bound makes that
restriction zero. The graded piece would be punctual,
which the disk calculation excludes. Hence
$W_{14}N_\lambda=N_\lambda$.
\end{proof}

\begin{theorem}[Vanishing of the coefficient obstruction]
\label{thm:genus-three-coefficient-vanishing}
For every $\lambda\in\mathscr R_3$
(Definition~\ref{def:genus-three-coefficients}), one has
\[
W_{15}H^2(\Mopen_3,\mathbb V_\lambda)=0.
\]
\end{theorem}

\begin{proof}
The injection of Proposition~\ref{prop:genus-three-elliptic-localization}
places the obstruction inside
$\operatorname{Gr}_{15}^W H_c^1(A_1,L_\lambda)$.  By
Proposition~\ref{prop:genus-three-elliptic-weight-bound}, $N_\lambda$ has
upper derived weight at most fourteen.
For the structure map $s_1:A_1\to\operatorname{Spec}\mathbb C$,
compactly supported direct image preserves such upper weight bounds,
compatibly with the rational constructible functors
\cite[Definition 3.7 and Proposition 3.8]{tsaito2017}; this gives
weights at most fourteen on $\mathcal H^0(s_{1!}N_\lambda)$.
Its rational realization is $H_c^1(A_1,L_\lambda)$, because
$\operatorname{rat}(N_\lambda)=L_\lambda[1]$. Its weight-fifteen
graded piece is therefore zero, and the injection forces
$W_{15}H^2(\Mopen_3,\mathbb V_\lambda)=0$.
\end{proof}

\begin{definition}\label{def:genus-three-source}
Let $n\ge10$. Let $\mathcal G^{(2)}_{3,n}$ be the isomorphism classes of
stable genus-three graphs with two edges, and let
$\mathcal G^{(1;1,2)}_{3,n}$ be those with one separating edge and vertex
genera one and two. Define
\[
\begin{split}
 A_n={}&\bigoplus_{[\Gamma]\in\mathcal G^{(2)}_{3,n}}
 \left(\bigoplus_{v:g(v)=1}K_{F(v)}\right)^{\Aut(\Gamma)}\\
 &\quad\oplus\bigoplus_{[\Gamma]\in\mathcal G^{(1;1,2)}_{3,n}}
 K_{F(v_1)}\otimes\mathbb Q[F(v_2)].
\end{split}
\]
In the second sum, $g(v_i)=i$, and the vector indexed by $j\in F(v_2)$
corresponds to $\psi_j$, including the attaching flag. In the first sum,
automorphisms act on the whole direct sum and may move the decorated
vertex. Choose a rational basis in each graph summand by the hook basis
and the finite invariant equations. Let $a_1,\ldots,a_{N_n}$ be the
resulting basis and let $\rho_n:\Sn_n\to\operatorname{GL}_{N_n}(\mathbb Q)$
be the relabelling representation in this basis. Node flags are transported
by the induced graph isomorphisms.

For a decoration $a$ on $\Gamma$, let $\alpha_a(u)$ be its class on
$X_\Gamma$: it has the factor $\omega_{F(v)}(k,u)$ at its specified
genus-one vertex, a factor $\psi_j$ in the second family, and units on
the other vertices, extended linearly over the invariant decoration.
Define the Gysin map
\[
 \Phi_n:A_n\otimes\Pmot\longrightarrow H^{15}(\Mbar_{3,n}),\qquad
 \Phi_n(a,u)=\frac{\xi_{\Gamma*}\alpha_a(u)}{|\Aut(\Gamma)|}.
\]
The notation on the right suppresses the common Tate factor as above.
Both families have degree $11+2(|E(\Gamma)|+\deg f)=15$, with $f=1$
or $f=\psi_j$, respectively.
\end{definition}

\begin{proposition}[Genus-three boundary generation]
\label{prop:genus-three-generation}
For every $n\ge0$, the sum of the ordinary quotient-normalized one-edge
Gysin maps is surjective:
\[
 \bigoplus_{[\Gamma]\in\mathcal G^{(1)}_{3,n}}
 H^{13}(X_\Gamma)^{\Aut(\Gamma)}\otimes\Lmot
 \longrightarrow H^{15}(\Mbar_{3,n}).
\]
For every $n\ge10$, the map
$\Phi_n:A_n\otimes\Pmot\to H^{15}(\Mbar_{3,n})$ is surjective.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:genus-three-twelve-coefficient-reduction}
and Theorem~\ref{thm:genus-three-coefficient-vanishing} give
surjectivity of the sum of the ordinary one-edge Gysin maps in every arity.

\emph{Degree-thirteen factors.}
For a separating edge its degree-thirteen K\"unneth sectors
are exactly $(13,0),(0,13),(11,2),(2,11)$, by
Theorem~\ref{thm:cited-low-odd-vanishing}.
The nonseparating term is $H^{13}(\Mbar_{2,n+2})$ with
the exchange invariants. In every $H^{13}$ factor,
Theorem~\ref{thm:cited-thirteen-cohomology} gives
generation by Gysin images of an elliptic $H^{11}$ class
tensored with the unit on its complement, including in genus
one. Composing this inner gluing with the outer edge
gives a stable two-edge genus-three graph, decorated
at its elliptic vertex by the hook of
Proposition~\ref{prop:eleven-hook-realizations}.
These graphs index the first family in $A_n$.

\emph{Picard factors.}
In the remaining sectors the $H^{11}$ factor has genus
one, so the other factor has genus two and carries a
Picard class. Proposition~\ref{prop:genus-three-picard-input}
generates $H^2$ by $\kappa_1$, the $\psi_j$, and the boundary
divisors, and its genus-two identity expresses $5\kappa_1$ through
$\sum_j\psi_j$, $\delta_{\rm irr}$, $\delta_0$, and $\delta_1$.
Thus every Picard class is a linear combination of flag $\psi$
classes and boundary divisors. The former give exactly
the second family, including the attaching flag. The
latter compose to graphs in the first family, also for
the irreducible boundary divisor.

\emph{The normalized span.}
Labelled and quotient-normalized pushforwards differ
only by their nonzero graph automorphism orders.
Given an invariant class in an intermediate source,
average any generating preimage over its finite group.
This proves the same spanning assertion with all
automorphisms, including those moving a decorated
vertex. The composed classes are exactly the images under
$\Phi_n$ of the generators in Definition~\ref{def:genus-three-source}.
It is therefore surjective for every $n\ge10$.
\end{proof}

\section{The genus-three rational Gram formula}\label{sec:06-genus-three-formula}

We compute the quotient of the finite-dimensional source $A_n$ that gives
$H^{15}(\Mbar_{3,n})$. Its intersection matrix is determined by
recursions for descendant integrals and integrals containing two cusp classes.
We first evaluate these entries, then identify the radical and compute
the quotient character.

\begin{definition}\label{def:genus-three-polynomial-pullback}
Write $\mathscr P_L=\mathbb Q[\kappa_1,(\psi_i)_{i\in L}]$.
For a partition $L=A\sqcup B$ and distinct new node flags $p,q$, let
\[
 \Delta_{A|B}:\mathscr P_L\longrightarrow
 \mathscr P_{A\cup\{p\}}\otimes\mathscr P_{B\cup\{q\}}
\]
send $\psi_i$ to the same variable on the factor containing $i$ and send
$\kappa_1$ to $\kappa_1\otimes1+1\otimes\kappa_1$. This is the
pullback rule of Theorem~\ref{thm:genus-three-excess-cited} for a
one-edge separating graph, and the same retained-flag rule and sum over
the inverse vertices there define the polynomial pullback for a general
graph contraction. A hook decoration is restricted by iterating $r_T$
of Definition~\ref{def:rational-tail-hook-map}
(Lemma~\ref{lem:cited-eleven-hook-pullback}).
\end{definition}

\begin{definition}\label{def:genus-three-descendants}
For $h\ge0$, $m\ge1$, and integer exponents $d_i$, define
$T_h(d_1,\ldots,d_m)=0$ unless $2h-2+m>0$, every $d_i\ge0$, and
$\sum_i d_i=3h-3+m$. Negative-genus and unstable expressions are zero.
Set
\[
 T_0(0,0,0)=1,\qquad T_1(1)=\frac1{24},\qquad (-1)!!=1.
\]
These base cases take precedence. For other dimension-compatible stable
inputs with a zero exponent, use symmetry and the string recursion
\begin{equation}\label{eq:genus-three-string}
 T_h(0,d_2,\ldots,d_m)
 =\sum_{j=2}^mT_h(d_j-1,(d_i)_{i\ne1,j}).
\end{equation}
If all exponents are positive, use
\begin{equation}\label{eq:genus-three-dvv}
\begin{split}
 &(2d_1+1)!!T_h(d_1,\ldots,d_m)\\
 &\quad=\sum_{j=2}^m
 \frac{(2d_1+2d_j-1)!!}{(2d_j-1)!!}
 T_h(d_1+d_j-1,(d_i)_{i\ne1,j})\\
 &\qquad+\frac12\sum_{\substack{a,b\ge0\\a+b=d_1-2}}
 (2a+1)!!(2b+1)!!\left(
 T_{h-1}(a,b,d_2,\ldots,d_m)\right.\\
 &\hspace{105pt}\left.+
 \sum_{\substack{h_1,h_2\ge0, h_1+h_2=h\\
 I\sqcup J=\{2,\ldots,m\}}}^{\mathrm{stable}}
 T_{h_1}(a,(d_i)_{i\in I})T_{h_2}(b,(d_j)_{j\in J})\right).
\end{split}
\end{equation}
The inner sum runs over ordered partitions and only stable factors.
Each nonzero descendant term on the right-hand side has smaller $2h-2+m$.

For $a\ge0$ and a stable marked pair $(h,m)$, define
\begin{equation}\label{eq:genus-three-kappa-descendants}
 W_h(a;d_1,\ldots,d_m)=
 \sum_{k=0}^a\frac{(-1)^{a-k}}{k!}
 \sum_{\substack{a_1+\cdots+a_k=a\\a_i\ge1}}
 \frac{a!}{a_1!\cdots a_k!}
 T_h(d_1,\ldots,d_m,a_1+1,\ldots,a_k+1).
\end{equation}
There is one empty composition when $a=k=0$ and none when $a>0,k=0$.
Extend $W_h$ linearly to $\mathscr P_{[m]}$ by evaluating the monomial
$\kappa_1^a\prod_i\psi_i^{d_i}$ with this expression.
\end{definition}

\begin{proposition}[Descendant integral identities
{\cite[Theorem 1.2, Proposition 3.1, Lemma 2.2]{liu2009}}]
\label{prop:genus-three-descendants-cited}
For every stable pair $(h,m)$ with $m\ge1$ and nonnegative integers
$a,d_1,\ldots,d_m$, the recursions
\eqref{eq:genus-three-string}--\eqref{eq:genus-three-kappa-descendants}
evaluate the ordinary stack integrals
\[
 T_h(d_1,\ldots,d_m)=\int_{\Mbar_{h,m}}\prod_i\psi_i^{d_i},\qquad
 W_h(a;d_1,\ldots,d_m)=
 \int_{\Mbar_{h,m}}\kappa_1^a\prod_i\psi_i^{d_i}.
\]
\end{proposition}

\begin{definition}\label{def:genus-three-rational-integrals}
For $|L|\ge3$, define a linear functional $Z_L:\mathscr P_L\to\mathbb Q$,
zero outside degree $|L|-3$, with $Z_L(1)=1$ at $|L|=3$.
For larger $L$, select a factor $q$ of a monomial $qf'$.
If $q=\psi_z$, choose distinct $x,y\in L\setminus\{z\}$ and set
\[
 \mathcal A_q=\{A\subset L:z\in A, x,y\notin A,
                  |A|\ge2, |L\setminus A|\ge2\},\qquad c_q(A)=1.
\]
If $q=\kappa_1$, choose distinct $x,y\in L$ and set
\[
 \mathcal A_q=\{A\subset L:x,y\notin A,
                  |A|\ge2, |L\setminus A|\ge2\},\qquad c_q(A)=|A|-1.
\]
For each $A$ write
\(\Delta_{A|L\setminus A}f'=\sum_b f_{A,b}\otimes f_{B,b}\).
The recursion is
\[
 Z_L(qf')=\sum_{A\in\mathcal A_q}c_q(A)
 \sum_b Z_{A\cup\{p\}}(f_{A,b})
        Z_{(L\setminus A)\cup\{q'\}}(f_{B,b}).
\]
Here $p,q'$ are distinct new node flags used by $\Delta$.
Both new label sets have smaller cardinality than $L$.
\end{definition}

\begin{definition}\label{def:genus-three-cusp-recursion}
For $|I|\ge1$, define
$\mathcal C_I:K_I\times K_I\times\mathscr P_I\to\mathbb Q$,
bilinear in its first two arguments and linear in its last.
Set it to zero for $|I|<11$ and outside polynomial degree $|I|-11$.
For $|I|=11$, choose an ordering of $I$ and let $\epsilon_I:K_I\to\mathbb Q$
send its increasing eleven-symbol to one. For constant $f$ put
\[
 \mathcal C_I(k,l;f)=f\epsilon_I(k)\epsilon_I(l).
\]
For $|I|>11$, select a factor $q$ in a monomial $qf'$ and put
\[
\begin{array}{c|c|c}
q&\mathcal T_q&c_q(T)\\ \hline
\psi_i&\{T\subseteq I:i\in T, |T|\ge2\}&1\\
\kappa_1&\{T\subseteq I:|T|\ge2\}&|T|-1.
\end{array}
\]
For $A=I\setminus T$, expand
$\Delta_{A|T}f'=\sum_b f_{1,b}\otimes f_{0,b}$ with new flags $p,q'$.
Define
\begin{equation}\label{eq:genus-three-cusp-recursion}
 \mathcal C_I(k,l;qf')=
 \sum_{T\in\mathcal T_q}c_q(T)\sum_b
 \mathcal C_{A\cup\{p\}}(r_Tk,r_Tl;f_{1,b})
 Z_{T\cup\{q'\}}(f_{0,b}).
\end{equation}
The term $T=I$ is allowed: the elliptic factor has its single node
marking and is stable, and its hook is zero. Every elliptic term on the
right-hand side has $|A|+1<|I|$.
\end{definition}

\begin{proposition}[Vertex evaluation]\label{prop:genus-three-evaluation}
For every stable marked genus-zero space and every $f\in\mathscr P_L$,
\[
 Z_L(f)=\int_{\Mbar_{0,L}}f.
\]
For every $|I|\ge1$, $k,l\in K_I$, $u,v\in S$, and
$f\in\mathscr P_I$,
\[
 \int_{\Mbar_{1,I}}\omega_I(k,u)\omega_I(l,v)f
 =\mathcal C_I(k,l;f)J(u,v).
\]
The recursion values are independent of the selected factors, auxiliary
labels, and orderings. The functional $\mathcal C_I$ is symmetric in $k,l$
and equivariant under relabelling.
\end{proposition}

\begin{proof}
We identify the genus-zero recursion with integration, and then reduce
the paired-cusp integral to rational-tail divisors.

\paragraph{Genus-zero integration.}
In top degree and for $|L|>3$, a monomial has a positive-degree factor
$q$. Proposition~\ref{prop:genus-three-picard-input} gives
$q=\sum_{A\in\mathcal A_q}c_q(A)\delta_{0,A}$ with exactly the
coefficients in Definition~\ref{def:genus-three-rational-integrals}.
The auxiliary labels distinguish the complementary component, so each
divisor is counted once. Both components have labelled ordinary
markings, and the graph has automorphism group one. Its labelled
clutching pushforward of the unit is therefore $\delta_{0,A}$.
The remaining polynomial pulls back to
$\Delta_{A|L\setminus A}f'$ by
Theorem~\ref{thm:genus-three-excess-cited}. The projection formula gives
\[
 \int_{\Mbar_{0,L}}qf'
 =\sum_{A\in\mathcal A_q}c_q(A)\sum_b
 \left(\int_{\Mbar_{0,A\cup\{p\}}}f_{A,b}\right)
 \left(\int_{\Mbar_{0,(L\setminus A)\cup\{q'\}}}f_{B,b}\right).
\]
The two factors have fewer markings than $L$. Together with
$\int_{\Mbar_{0,3}}1=1$ and the degree convention, induction proves
the first assertion for every polynomial.

\paragraph{Paired-cusp integration.}
Let $x\in H^{11}(\Mbar_{1,I})$. The labelled nonseparating
normalization is $\Mbar_{0,I\cup\{h,h'\}}$, whose degree-eleven
cohomology is zero by Proposition~\ref{prop:eleven-hook-realizations}.
The projection formula, with
$\delta_{\mathrm{irr}}=\tfrac12\xi_{\mathrm{irr}*}1$, gives
$\delta_{\mathrm{irr}}x=0$. The genus-one identities in
Proposition~\ref{prop:genus-three-picard-input} give
$qx=\sum_{T\in\mathcal T_q}c_q(T)\delta_{0,T}x$ with exactly the
coefficients in Definition~\ref{def:genus-three-cusp-recursion}.
The rational side distinguishes the two vertices, so these separating
graphs have automorphism group one, including $T=I$.

For $A=I\setminus T$ let
\[
 j_T:\Mbar_{1,A\cup\{p\}}\times\Mbar_{0,T\cup\{q'\}}
       \longrightarrow\Mbar_{1,I}
\]
be the labelled gluing map. Proposition~\ref{prop:eleven-hook-realizations}
identifies its pullback of $\omega_I(k,u)$ with
$\omega_{A\cup\{p\}}(r_Tk,u)\boxtimes1$; the same applies to the
second hook. Select a factor in $f=qf'$ and apply the divisor identity
to the first hook. Projection along each $j_T$, followed by the
polynomial pullback $\Delta_{A|T}$, expresses the integral as
\[
 \sum_{T\in\mathcal T_q}c_q(T)\sum_b
 \left(\int_{\Mbar_{1,A\cup\{p\}}}
 \omega_{A\cup\{p\}}(r_Tk,u)
 \omega_{A\cup\{p\}}(r_Tl,v)f_{1,b}\right)
 \left(\int_{\Mbar_{0,T\cup\{q'\}}}f_{0,b}\right).
\]
All polynomial factors have even cohomological degree, so this formula
preserves the order of the odd classes without a sign change.
The elliptic factor has fewer than $|I|$ markings. If $|I|<11$, its
hook is zero. At $|I|=11$, the ordered identification with
$\Mbar_{1,[11]}$ gives $f\epsilon_I(k)\epsilon_I(l)J(u,v)$.
Induction and the genus-zero formula give exactly
\eqref{eq:genus-three-cusp-recursion}. Degree mismatches vanish on
both sides.

These identifications with integration prove independence of the
recursive choices. Changing the eleven-flag ordering changes both
orientation signs and preserves their product. Relabelling commutes
with pullback, the divisor identities, and integration. Interchanging
the two degree-eleven classes changes the integral by $-1$, while
$J(v,u)=-J(u,v)$. Their rational coefficient is therefore symmetric
in $k,l$.
\end{proof}

\begin{definition}\label{def:genus-three-gram}
On a graph $\Gamma$, evaluate a tensor monomial containing two restricted
hook decorations as follows. Its value is zero if a hook restriction is
zero or the hooks occur on different vertices. If both occur at $v$, put
\[
 \operatorname{Ev}_\Gamma
 \left(k_v,l_v;\bigotimes_w f_w\right)=
 \mathcal C_{F(v)}(k_v,l_v;f_v)
 \prod_{w\ne v}W_{g(w)}(f_w).
\]
Extend linearly, retaining the first hook before the second. Here $W_h(f)$
means the linear polynomial evaluation in
Definition~\ref{def:genus-three-descendants}. In every nonzero term the
other vertices have genus at most two and at least one flag.

For the basis vector $a_r$, let $\Gamma_r$ and $\alpha_r$ be its graph and
formal hook decoration from Definition~\ref{def:genus-three-source}.
For $n\ge10$ define the rational matrix $C_n$ by
\begin{equation}\label{eq:genus-three-gram-entries}
\begin{split}
 (C_n)_{rs}={}&\frac1{|\Aut(\Gamma_r)||\Aut(\Gamma_s)|}
 \sum_{[\Gamma,f,g]\in\mathcal R(\Gamma_r,\Gamma_s)}
 \operatorname{Ev}_\Gamma\left(
 f^*\alpha_r\,g^*\alpha_s\right.\\
 &\left.\hspace{25pt}\cdot
 \prod_{\{h,h'\}\in H(f,g)}(-\psi_h-\psi_{h'})
 \left(\sum_{v\in V(\Gamma)}\kappa_{1,v}\right)^{n-9}
 \right).
\end{split}
\end{equation}
The evaluation acts on the polynomial expansion of the displayed formal
decorations. There is no further $|\Aut(\Gamma)|$ factor in this sum over
isomorphism classes of specified generic structures. Every refinement
here has at most four edges.
\end{definition}

\begin{theorem}[Ampleness of the logarithmic kappa class
{\cite[Theorem 2.2]{cornalba1993}}, {\cite[Theorem 1, specialized to $r=d=0$]{cornalba1995}}]
\label{thm:genus-three-ample-cited}
Let $(h,m)$ be stable, put $\lambda=c_1(\pi_*\omega_\pi)$, and let
$\delta$ be the total boundary divisor with ordinary stack normalization.
Then the logarithmic class $\kappa_1$ descends to an
ample rational divisor on the coarse space $\overline M_{h,m}$.
It is the first Chern class of the fractional line given by the Deligne
pairing of $\omega_\pi(\sum_iD_i)$ with itself and satisfies
\[
 \kappa_1=12\lambda-\delta+\sum_i\psi_i.
\]
\end{theorem}

\begin{proposition}[The Gram identity and its radical]
\label{prop:genus-three-radical}
For every $n\ge10$, the matrix $C_n$ is symmetric and satisfies
\[
 \rho_n(\sigma)^tC_n\rho_n(\sigma)=C_n\quad(\sigma\in\Sn_n),
\]
and for all $a,b\in A_n$ and $u,v\in S$,
\[
 \int_{\Mbar_{3,n}}\Phi_n(a,u)\Phi_n(b,v)\kappa_1^{n-9}
 =C_n(a,b)J(u,v).
\]
As a map of Hodge structures,
\[
 \ker\Phi_n=(\ker C_n)\otimes\Pmot,\qquad
 H^{15}(\Mbar_{3,n})\cong(A_n/\ker C_n)\otimes\Pmot.
\]
\end{proposition}

\begin{proof}
We identify the matrix with the pulled-back intersection form, then
apply Hard Lefschetz to determine its radical.

\paragraph{The intersection entries.}
Lemma~\ref{lem:genus-three-formula-odd-excess} computes the product of
two boundary Gysin images in their displayed order. Under a contraction, the
inverse graph of a genus-one vertex either has a unique genus-one
vertex and rational trees, or consists of rational vertices with first
Betti number one. In the first case the hook pullback is obtained by
iterating Proposition~\ref{prop:eleven-hook-realizations}; in the
second it is zero, since each rational factor has only even cohomology
by Theorem~\ref{thm:cited-genus-zero-cycles}. Thus
Definition~\ref{def:genus-three-polynomial-pullback} gives the actual
coefficient pullbacks. The logarithmic convention and
Theorem~\ref{thm:genus-three-excess-cited} give
\[
 \xi_\Gamma^*\kappa_1^{n-9}
       =\left(\sum_{v\in V(\Gamma)}\kappa_{1,v}\right)^{n-9}.
\]
If the surviving hooks occur at different vertices, each such vertex
carries an odd-degree class multiplied by even-degree decorations.
Its integral is zero. If they occur at the same vertex,
Proposition~\ref{prop:genus-three-evaluation} evaluates that factor as
$\mathcal C_{F(v)}(k_v,l_v;f_v)J(u,v)$. Every other vertex has genus at
most two and at least one flag: total genus is three, and the refinement
is connected with an edge. Its polynomial integral is $W_{g(w)}(f_w)$
by Proposition~\ref{prop:genus-three-descendants-cited}. K\"unneth
integration gives precisely \eqref{eq:genus-three-gram-entries},
including its two input automorphism factors, and proves the asserted
Gram identity.

Every entry is a finite rational expression
(Definitions~\ref{def:genus-three-descendants}--\ref{def:genus-three-gram}).

The ambient intersection form is alternating because its arguments
have degree fifteen. Since $J$ is alternating and nondegenerate, the
Gram identity gives $C_n^t=C_n$. Relabelling preserves $\kappa_1$ and
integration and commutes with $\Phi_n$. Applying the identity after
relabelling both inputs gives
$\rho_n(\sigma)^tC_n\rho_n(\sigma)=C_n$.

\paragraph{Detection of the kernel.}
The coarse space of $\Mbar_{3,n}$ is a projective orbifold of complex
dimension $d=n+6$. Its rational cohomology agrees with that of the
stack: on a finite quotient chart the positive-degree rational
cohomology of each stabilizer vanishes, so the coarse-space map has
no higher rational direct images. By
Theorem~\ref{thm:genus-three-ample-cited}, a positive integral multiple
of this logarithmic $\kappa_1$ is ample and hence K\"ahler. For $n\ge10$
one has $15\le d$, and ordinary Hard Lefschetz for the projective
orbifold $\overline M_{3,n}$ with this K\"ahler class
\cite[Theorem 2.2(1)]{fernandez2006} gives
\[
 \kappa_1^{n-9}:H^{15}(\Mbar_{3,n};\mathbb Q)
        \xrightarrow{\sim}H^{2d-15}(\Mbar_{3,n};\mathbb Q).
\]
That theorem gives the isomorphism after extension to $\mathbb R$;
its map is rational, so it is already an isomorphism over $\mathbb Q$.
Poincar\'e duality makes $\int xy\kappa_1^{n-9}$ nondegenerate on
$H^{15}$.

The map $\Phi_n$ is surjective by
Proposition~\ref{prop:genus-three-generation}. A vector in the radical
of its pulled-back form has image pairing to zero with the whole
target and therefore has zero image. Conversely, each kernel vector
lies in that radical. The pulled-back form is $C_n\otimes J$, whose
radical is $(\ker C_n)\otimes S$ because $J$ is nondegenerate.
Restoring the common Tate factor gives the stated kernel and quotient
as Hodge structures.
\end{proof}

\begin{definition}\label{def:genus-three-character}
Put $\En_{3,n}=A_n/\ker C_n$ for $n\ge10$, and put $\En_{3,n}=0$
for $0\le n\le9$.
For $n\ge10$ with $N_n>0$, put
\[
 Q_n=\sum_{\sigma\in\Sn_n}\rho_n(\sigma)^t\rho_n(\sigma),\qquad
 M_n=Q_n^{-1}C_n^tQ_n^{-1}C_n,
\]
and define, for $\sigma\in\Sn_n$,
\begin{equation}\label{eq:genus-three-character}
 e_{3,n}(\sigma)=\operatorname{tr}\rho_n(\sigma)
 -[z^0]\frac{z\operatorname{tr}\left(
 \rho_n(\sigma)\operatorname{adj}(zI_{N_n}+M_n)\right)}
 {\det(zI_{N_n}+M_n)}.
\end{equation}
The coefficient is the Laurent constant at $z=0$, and
$\operatorname{adj}$ is the classical adjugate. Set $e_{3,n}=0$ when
$N_n=0$ or $0\le n\le9$. For a partition $\mu$ let $m_j(\mu)$ count its
parts equal to $j$, put $z_\mu=\prod_jj^{m_j(\mu)}m_j(\mu)!$ and
$p_\mu=\prod_i p_{\mu_i}$, and let $\chi_\lambda(\mu)$ be the ordinary
character of $V_\lambda$ on that cycle type. Define
\[
 F_3=\sum_{n\ge10}\sum_{\mu\vdash n}
 \frac{e_{3,n}(\mu)}{z_\mu}p_\mu,
 \qquad
 m_{3,n}^{\lambda}=\sum_{\mu\vdash n}
 \frac{\chi_\lambda(\mu)e_{3,n}(\mu)}{z_\mu}.
\]
\end{definition}

\begin{lemma}[Restriction of elliptic degree-eleven classes]
\label{lem:elliptic-eleven-open-restriction}
For every nonempty finite marking set $L$, restriction induces an
$\Sn_L$-equivariant isomorphism
\[
H^{11}(\Mbar_{1,L};\mathbb Q)
\xrightarrow{\ \sim\ }W_{11}H^{11}(\Mopen_{1,L};\mathbb Q).
\]
\end{lemma}

\begin{proof}
We apply the ordinary weight sequence to the full normalized boundary,
keeping every quotient-stack component. On an \'etale normal-crossing
chart of $\Mbar_{1,L}$, its incoming degree-eleven term is the direct
sum over all stable one-edge graphs $\Gamma$ of type $(1,L)$:
\[
 \bigoplus_{[\Gamma]}
 \left(H^9(X_\Gamma;\mathbb Q)\otimes\Lmot\right)^{\Aut_L(\Gamma)}
 \longrightarrow H^{11}(\Mbar_{1,L};\mathbb Q)
 \longrightarrow W_{11}H^{11}(\Mopen_{1,L};\mathbb Q)
 \longrightarrow0.
\]

For a nonseparating graph, the normalization is a genus-zero moduli
stack, so its degree-nine cohomology vanishes by
Theorem~\ref{thm:cited-genus-zero-cycles}. For a separating graph, the
vertex genera are one and zero. K\"unneth decomposes $H^9(X_\Gamma)$
into tensor products whose degrees add to nine. At least one factor
has odd degree at most nine, and that factor vanishes by
Theorem~\ref{thm:cited-low-odd-vanishing}; the genus-zero factor also
has no odd cohomology by the same genus-zero theorem. Thus every
$H^9(X_\Gamma)$ is zero, before taking automorphism invariants.

The normalized boundary and its branch-order local system descend from
the charts by finite quotient groups. Taking invariants is exact over
$\mathbb Q$, and the quotient-stack Gysin maps commute with this
descent. Consequently the displayed source is zero on the stack as
well. The weight sequence therefore identifies restriction with an
isomorphism onto $W_{11}H^{11}(\Mopen_{1,L})$. All constructions commute
with relabelling of $L$, which proves $\Sn_L$-equivariance.
\end{proof}

\begin{proposition}[The genus-three threshold]
\label{prop:genus-three-threshold}
For $0\le n\le8$, nonseparating pullback is injective from
$H^{15}(\Mbar_{3,n})$ into $H^{15}(\Mbar_{2,n+2})$, and the latter
group is zero. Also $H^{15}(\Mbar_{3,9})=0$.
For $n\ge10$, write $\operatorname{Std}_{[n]}=
\ker(\mathbb Q^{[n]}\xrightarrow{\sum}\mathbb Q)$.
Clutching two unmarked elliptic tails to an elliptic component carrying
all ordinary labels, with the tail-exchange quotient, induces an injection
\[
 \left(\bigwedge^{10}\operatorname{Std}_{[n]}
 \oplus\bigwedge^9\operatorname{Std}_{[n]}\right)\otimes\Pmot
 \lhook\joinrel\longrightarrow H^{15}(\Mbar_{3,n}).
\]
\end{proposition}

\begin{proof}
We prove vanishing below arity nine by duality, prove that every boundary
Gysin image vanishes at arity nine, and detect the equal-tail image in
every larger arity.

\paragraph{Arities at most eight.}
The dimension of $\Mbar_{3,n}$ is $n+6$, so the Poincar\'e-dual degree
to fifteen is $2n-3$. For $n=0,1$ this degree is negative. For
$2\le n\le6$ it is one of $1,3,5,7,9$, and
Theorem~\ref{thm:cited-low-odd-vanishing} applies. At $n=7$ it is
eleven, which vanishes in genus three by
Proposition~\ref{prop:eleven-hook-realizations}. At $n=8$ it is
thirteen, which vanishes by Theorem~\ref{thm:cited-thirteen-cohomology}:
the defining sum for $U_{3,[8]}$ is empty. Thus the genus-three source
of the asserted pullback is zero. Its genus-two target is zero by
Theorem~\ref{thm:genus-two}, since $n+2\le10$.

\paragraph{The separating source at arity nine.}
Proposition~\ref{prop:genus-three-generation} gives its complete
ordinary one-edge boundary source. By
Theorem~\ref{thm:cited-low-odd-vanishing}, a degree-thirteen class on
a separating normalization can only have degrees
$(13,0),(11,2),(2,11),(0,13)$. A degree-eleven elliptic factor would
need ten ordinary labels in addition to the attaching flag, so both
mixed sectors are zero. A rational component has no odd cohomology;
if it carries a stable rational tail, the complementary genus-three
factor has at most eight markings and has zero $H^{13}$. On a
genus-one factor there are at most ten markings, so $U_{1,[m]}=0$.
Theorem~\ref{thm:cited-thirteen-cohomology} therefore leaves only
\[
 H^{13}(\Mbar_{2,[9]\cup\{p\}})
       \boxtimes H^0(\Mbar_{1,\{p'\}}).
\]
The same theorem describes the first factor by its unique allocation
of ten labels to an elliptic degree-eleven component. Attaching the
outer unmarked elliptic tail produces the two-edge star with an
elliptic center carrying all nine ordinary labels and two unmarked
elliptic tails. Its center has eleven flags, so its hook is the sign
representation. The graph automorphism group has order two, generated
by exchanging the tails and their central flags. This exchange acts
by $-1$ on the hook and by $+1$ on the unit decorations. If
$\gamma$ is such a decoration and $\tau$ is the exchange, then
\[
 \xi_{\Gamma*}\gamma
   =\xi_{\Gamma*}\tau^*\gamma=-\xi_{\Gamma*}\gamma=0.
\]
Each of the two separating one-edge maps used in this factorization
has graph automorphism group one; their composite is the labelled
$\xi_{\Gamma*}$, twice the normalized star class. Thus its vanishing
also proves that the full separating source maps to zero.

\paragraph{The nonseparating source at arity nine.}
Write $I=[9]\cup\{h,h'\}$. The remaining source is
$H^{13}(\Mbar_{2,I})^{\langle(h\,h')\rangle}$, and its outer Gysin
map is $\tfrac12\xi_{\mathrm{irr}*}$. By
Theorem~\ref{thm:cited-thirteen-cohomology}, the inner elliptic
allocations have size ten or eleven. We may check their labelled
generators before averaging under $(h\,h')$.

If a size-ten allocation omits an ordinary label, gluing $h,h'$ makes
a loop on the decorated elliptic vertex. Reversal of the loop
transposes two of its eleven hook flags. If it omits $h$ or $h'$,
the resulting graph has two parallel edges between its elliptic
vertices; their exchange transposes two of the eleven flags on the
decorated vertex. In each case the graph automorphism group has
order two, the other factor carries the unit, and the displayed
anti-invariance calculation shows that the labelled pushforward vanishes.
The outer factor $1/2$ makes it exactly the normalized two-edge class.

For the size-eleven allocation the elliptic center carries all of
$I$ and an attaching flag $p$, and the unmarked elliptic tail has
flag $p'$. Let
\[
 \eta:\Mbar_{1,I\cup\{p\}}\longrightarrow
          \Mbar_{2,[9]\cup\{p\}},\qquad
 \iota:\Mbar_{2,[9]\cup\{p\}}\times\Mbar_{1,\{p'\}}
          \longrightarrow\Mbar_{3,9}
\]
glue $h,h'$ and attach the tail, respectively. For a degree-eleven
class $s$ at the center, transitivity of labelled Gysin maps writes
the two-edge contribution as
\[
 \frac12\xi_{\Gamma*}(s\boxtimes1)
       =\iota_*\left(\left(\frac12\eta_*s\right)\boxtimes1\right).
\]
The factor $1/2$ on both sides is the loop-reversal normalization;
the outer separating graph has automorphism group one. The class
$\tfrac12\eta_*s$ belongs to
$H^{13}(\Mbar_{2,[9]\cup\{p\}})$, which is the image of the unique
ten-label elliptic allocation already treated. Applying $\iota_*$
therefore gives the equal-tail star class, which vanishes. All one-edge sectors
have now been exhausted, and surjectivity of the sum of their Gysin maps proves
$H^{15}(\Mbar_{3,9})=0$.

\paragraph{The equal-tail source.}
Let $n\ge10$, and choose four distinct new flags $p,q,p',q'$.
Put $L=[n]\cup\{p,q\}$ and let $\tau$ exchange $p,q$ and the two
tail factors in
\[
 \mathcal D_n=
 \left[\Mbar_{1,L}\times\Mbar_{1,\{p'\}}
       \times\Mbar_{1,\{q'\}}\big/\langle\tau\rangle\right].
\]
Let $\zeta_n:\mathcal D_n\to\Mbar_{3,n}$ glue $p$ to $p'$ and
$q$ to $q'$. Thus its degree-eleven source is
$K_L^{\langle(p\,q)\rangle}\otimes S$, with Tate factor $\Lmot^2$.

The tuple presentation identifies $K_L$ with
$\bigwedge^{10}\operatorname{Std}_L$: the symbol
$[b_1,\ldots,b_{11}]$ maps to
\[
 (\mathbf e_{b_1}-\mathbf e_{b_{11}})\wedge\cdots\wedge
 (\mathbf e_{b_{10}}-\mathbf e_{b_{11}}),
\]
where $\mathbf e_b$ is the permutation-basis vector. Exterior
multilinearity gives the alternating tuple relations, and the anchor
symbols map to an exterior basis. Under $\Sn_n\times\langle(p\,q)\rangle$
there is a decomposition
\[
 \operatorname{Std}_L=\operatorname{Std}_{[n]}
 \oplus\mathbb Q\left(\mathbf e_p+\mathbf e_q
                 -\frac2n\sum_{i=1}^n\mathbf e_i\right)
 \oplus\mathbb Q(\mathbf e_p-\mathbf e_q).
\]
The last line is anti-invariant and the other two summands are fixed
by $(p\,q)$. Taking the tenth exterior power and its invariants gives
exactly $\bigwedge^{10}\operatorname{Std}_{[n]}
\oplus\bigwedge^9\operatorname{Std}_{[n]}$.

\paragraph{Detection by self-intersection.}
Restrict the central factor to $\Mopen_{1,L}$, and write
\[
 \widetilde{\mathcal U}_n=\Mopen_{1,L}\times\Mbar_{1,\{p'\}}
                   \times\Mbar_{1,\{q'\}},\qquad
 \mathcal U_n=[\widetilde{\mathcal U}_n/\langle\tau\rangle].
\]
Remove from $\Mbar_{3,n}$ the image under $\zeta_n$ of the locus
where the central factor is singular, obtaining an open substack
$\mathcal V_n$. This removed image is closed because the full
clutching map is proper. It is disjoint from the image of
$\mathcal U_n$: a curve in that image has a unique smooth elliptic
component carrying every ordinary label, and the two separating
nodes cutting off unmarked genus-one subcurves are determined by
the curve. This remains true when either one-pointed tail is nodal.
Consequently $\zeta_n$ restricts to a closed regular embedding
$i:\mathcal U_n\hookrightarrow\mathcal V_n$ of codimension two.
In local deformation coordinates its equations are the smoothing
parameters of these two nodes. The quotient accounts for their
exchange, so there are no additional branches of this embedding.

For $s\in H^{11}(\Mbar_{1,L})^{\langle(p\,q)\rangle}$, let $r(s)$
be its restriction to $\Mopen_{1,L}$. By
Lemma~\ref{lem:elliptic-eleven-open-restriction}, this map is injective
on the weight-eleven source, so $s\ne0$ implies $r(s)\ne0$.
Pulling the self-intersection identity for $i$ back to the ordered
cover gives exactly
\[
 (r(s)\boxtimes1\boxtimes1)
             (\psi_p+\psi_{p'})(\psi_q+\psi_{q'}).
\]
The two normal lines have first Chern classes
$-\psi_p-\psi_{p'}$ and $-\psi_q-\psi_{q'}$; their product has the
displayed positive sign. Its K\"unneth component of degrees $(11,2,2)$ is
\[
 r(s)\boxtimes\psi_{p'}\boxtimes\psi_{q'}.
\]
For $s\ne0$ this is nonzero: $r(s)\ne0$, and each tail cotangent
class has integral $1/24$ by
Proposition~\ref{prop:genus-three-descendants-cited}. The other three
terms have different K\"unneth degrees. Pullback to the ordered cover
is injective, since its trace composed with pullback is multiplication
by two. For the quotient-normalized Gysin map the displayed
self-intersection has coefficient one: the class descends with
pullback $s\boxtimes1\boxtimes1$, while its global pushforward is
$\tfrac12$ of the ordered pushforward. Thus every nonzero invariant
$s$ has nonzero global image. Restoring the codimension-two twist
proves the asserted equivariant injection. Finally,
$\dim\bigwedge^9\operatorname{Std}_{[n]}=\binom{n-1}{9}>0$ and
$S\ne0$, so the injected module is nonzero for every $n\ge10$.
\end{proof}

\begin{theorem}[Genus-three decomposition]
\label{thm:genus-three}
For every integer $n\ge0$ and partition $\lambda\vdash n$, the numbers
$m_{3,n}^{\lambda}$ are
nonnegative integers and there are $\Sn_n$-equivariant isomorphisms
\[
 H^{15}(\Mbar_{3,n};\mathbb Q)
 \cong\bigoplus_{\lambda\vdash n}
 V_\lambda\otimes\Pmot^{\oplus m_{3,n}^{\lambda}},
 \qquad
 \operatorname{ch}_n(\En_{3,n})=[F_3]_n.
\]
The isomorphism is one of pure Hodge structures. For every prime $\ell$
the same multiplicities give an actual
$\Sn_n\times\Gal(\overline{\mathbb Q}/\mathbb Q)$-equivariant isomorphism
\[
 H^{15}_{\mathrm{et}}(\Mbar_{3,n,\overline{\mathbb Q}};\mathbb Q_\ell)
 \cong\bigoplus_{\lambda\vdash n}
 (V_\lambda\otimes\mathbb Q_\ell)\otimes
 \left(\mathbb Q_\ell(-2)\otimes S_\ell\right)^{\oplus m_{3,n}^{\lambda}},
\]
Moreover, $H^{15}(\Mbar_{3,n})\ne0$ if and only if $n\ge10$.
Every displayed multiplicity is determined by the finite graph sum and
terminating recursions in Definitions~\ref{def:genus-three-descendants}--
\ref{def:genus-three-character}.
\end{theorem}

\begin{proof}
We compute the character of the Gram quotient, identify its Hodge
realization, and then apply comparison to the sum of all ordinary
boundary Gysin maps.

\paragraph{The quotient character.}
Fix $n\ge10$ with $N_n>0$. For every nonzero real column $x$,
\[
 x^tQ_nx=\sum_{\sigma\in\Sn_n}
                   \|\rho_n(\sigma)x\|^2>0.
\]
Reindexing the sum gives
$\rho_n(\sigma)^tQ_n\rho_n(\sigma)=Q_n$. Together with the
corresponding identity for $C_n$ from
Proposition~\ref{prop:genus-three-radical}, this implies that
$Q_n^{-1}C_n$ commutes with every $\rho_n(\sigma)$. Its adjoint for
the $Q_n$-inner product is $Q_n^{-1}C_n^t$, so $M_n$ also commutes
with the action and is self-adjoint. Moreover,
\[
 x^tQ_nM_nx=(C_nx)^tQ_n^{-1}(C_nx)\ge0,
 \qquad \ker M_n=\ker C_n.
\]
The real spectral theorem diagonalizes $M_n$ with nonnegative
eigenvalues. Therefore the rational endomorphism
\[
 \Pi_n=[z^0]\,z(zI_{N_n}+M_n)^{-1}
\]
is the projection onto $\ker C_n$. On the zero eigenspace the
displayed function is one, while on an eigenspace with eigenvalue
$\nu>0$ the constant coefficient of $z/(z+\nu)$ is zero. The
projection is rational because the inverse matrix has rational
function entries, and it commutes with the group action.

The Laurent coefficient in \eqref{eq:genus-three-character} is
consequently $\tr(\rho_n(\sigma)\Pi_n)=\tr(\sigma\mid\ker C_n)$.
Subtracting it from the source character proves
that $e_{3,n}$ is the character of $A_n/\ker C_n$. When $N_n=0$
the quotient and the specified character are both zero.

Character orthogonality gives
$\operatorname{mult}(V_\lambda,A_n/\ker C_n)=m^\lambda_{3,n}$
(Definition~\ref{def:genus-three-character}).
These are nonnegative integers, and the Frobenius characteristic is
$\sum_{\mu\vdash n}e_{3,n}(\mu)p_\mu/z_\mu=[F_3]_n$.
Proposition~\ref{prop:genus-three-radical} identifies the corresponding
Specht decomposition tensored with $\Pmot$ with the full Hodge
structure $H^{15}(\Mbar_{3,n})$. For $n\le9$, the definitions give
$e_{3,n}=0$ and $m_{3,n}^{\lambda}=0$, and
Proposition~\ref{prop:genus-three-threshold} gives the same vanishing
for the cohomology. This proves the Hodge assertions in every arity.

\paragraph{The actual Galois realization.}
Use the complete map
$\Phi^{15}_{3,n,\mathrm B}:\mathcal D^{13}_{3,n,\mathrm B}
\to H^{15}(\Mbar_{3,n})$ of
Definition~\ref{def:degree-thirteen-boundary-source}.
It is surjective in every arity by
Proposition~\ref{prop:genus-three-generation}, and its Betti image has
just been identified with $\En_{3,n}\otimes\Pmot$.
The source identifications use the actual forgetful maps realizing
the hooks in Proposition~\ref{prop:eleven-hook-realizations}, the
elliptic separating maps in
Theorem~\ref{thm:cited-thirteen-cohomology}, and the algebraic divisor
classes in the mixed degree-eleven and degree-two sectors. Their
composites with the outer quotient-normalized clutching maps are
defined over $\mathbb Q$. In particular these are the geometric maps
of Proposition~\ref{prop:h13-input}, which commute with comparison
and every Specht projection. Its surjective-image assertion applies
and gives the actual equivariant isomorphism
\[
 H^{15}_{\mathrm{et}}(\Mbar_{3,n,\overline{\mathbb Q}};\mathbb Q_\ell)
 \cong(\En_{3,n}\otimes\mathbb Q_\ell)
                \otimes\mathbb Q_\ell(-2)\otimes S_\ell.
\]
The rational Specht decomposition established above gives exactly
the displayed multiplicities in this isomorphism.

The nonzero injected module of
Proposition~\ref{prop:genus-three-threshold} gives $H^{15}\ne0$ for
$n\ge10$; every multiplicity is determined by the finite formulas above.
\end{proof}

\section{The ordinary Gysin image}\label{sec:07-ordinary-image}

We describe the ordinary degree-fifteen boundary image in genus at least
four as the image of four explicit Gysin maps. The induced map from
the direct sum of their domains is injective: a rooted degree-four
quotient separates the Picard and
parallel-edge contributions, and further restrictions detect the
elliptic degree-thirteen and path contributions.

\begin{definition}\label{def:ordinary-image}
For every stable genus and finite marking set put
\[
\mathcal I_{g,F}=\operatorname{im}\Phi^{15}_{g,F,\mathrm B}
\subset H^{15}(\Mbar_{g,F}).
\]
For $h\geq3$ and $q\in J$, let $\Pi^\circ_{h,J;q}\subset\Pi_{h,J}$
be the divisor multiplicity subspace spanned by $\kappa_1$, every
$\psi_i$, $\delta_{\mathrm{irr}}$, and all stable separating divisors
except those whose genus-zero side contains $q$. Complementary
descriptions of a divisor are identified.
\end{definition}

\begin{definition}\label{def:ordinary-summands}
Let $g\geq4$ and let $F$ be finite. Using distinct auxiliary flags, set
\[
\begin{aligned}
\mathsf D_{g,F}&=\bigoplus_{A\subseteq F}U_{1,A\cup\{p\}},\\
\mathsf W_{g,F}&=\bigoplus_{A\subseteq F}
K_{A\cup\{p\}}\otimes\Pi^\circ_{g-1,(F\setminus A)\cup\{q\};q},\\
\mathsf R_{g,F}&=\bigoplus_{A\subseteq F}
K_{A\cup\{u,v\}}^{\langle(u\,v)\rangle}.
\end{aligned}
\]
Let $\mathsf T_{g,F}$ be the direct sum over stable three-vertex paths
with legs $F$, a distinguished genus-one center carrying $A$, and two
unordered positive-genus leaves of genera $r,s$ with $r+s=g-1$, of
\[
K_{A\cup\{p_1,p_2\}}^{\Aut_F(\Gamma)}.
\]
The leaves carry units. All automorphism invariants are ordinary,
without an edge determinant.

The maps $\Gamma_D,\Theta,J_{\rm path}$ are the Gysin maps that respectively
attach a genus-$(g-1)$ partner carrying the unit class to the genus-one
degree-thirteen class,
attach a Picard-decorated genus-$(g-1)$ partner to a hook class, and
glue the two edges of the path. Let $\Pi_{\rm par}$ be the
quotient-normalized gluing of the two parallel pairs on
\[
[\Mbar_{1,A\cup\{u,v\}}\times
\Mbar_{g-2,(F\setminus A)\cup\{u',v'\}}/\Sn_2],
\]
where $\Sn_2$ exchanges both pairs simultaneously. Put
\[
\Omega_{g,F}=(\Gamma_D,\Theta,J_{\rm path},2\Pi_{\rm par}):
(\mathsf D_{g,F}\oplus\mathsf W_{g,F}\oplus
 \mathsf T_{g,F}\oplus\mathsf R_{g,F})\otimes\Pmot
\longrightarrow H^{15}(\Mbar_{g,F}).
\]
\end{definition}

\begin{definition}\label{def:polito-essential-symbols}
For $h\geq3$ and a finite set $J$, let $\mathcal E^{(4)}_{h,J}$ be the free
rational vector space on Polito's Section~3 essential degree-four symbols,
with realization
\[
 e_{h,J}:\mathcal E^{(4)}_{h,J}\longrightarrow
 H^4(\Mbar_{h,J};\mathbb Q).
\]
The symbols are Mumford monomials, one-edge classes decorated by a
degree-two class on a normalization factor, and pure two-edge graph
classes. Normalize a decoration by
\[
 p\mid\delta_\Gamma=
 \frac{\xi_{\Gamma,*}(p)}{|\operatorname{Aut}\Gamma|}.
\]
The presentation in Section~3 eliminates the $\psi$ and $\kappa_1$ decorations
on genus-zero and genus-one factors and the $\kappa_1$ decorations on
genus-two factors by their divisor relations. To reduce the pure graph
symbols, the presentation uses Keel relations among trees with two
rational vertices; choose the
retained symbols as in that section. Every other pure two-edge graph is
retained. In particular, for $h\geq3$ the Mumford symbols
\[
 \kappa_1^2,\quad\kappa_2,\quad\kappa_1\psi_i,
 \quad\psi_i^2,\quad\psi_i\psi_j\quad(i\ne j)
\]
are retained, as are the distinct nonseparating mixed symbols
\[
 \mathsf N^{\mathrm{irr}}_{h,J}=\frac12\xi_{\mathrm{irr},*}(\psi_u+\psi_v),
 \qquad
 \mathsf X^{\mathrm{irr}}_{i;h,J}=\frac12\xi_{\mathrm{irr},*}(\psi_i).
\]
Here $u,v$ are auxiliary node flags. The nonseparating $\kappa_1$
decoration is eliminated at $h=3$.
Let $\operatorname{pr}_{M}$ project onto the free span of the Mumford symbols, and let
$[m]r$ denote the coefficient of a symbol $m$ in $r\in\mathcal E^{(4)}_{h,J}$.
\end{definition}

\begin{theorem}[Polito {\cite[Section 5.3 and Theorem 10]{polito2003}}]
\label{thm:cited-polito-projected-presentation}
\begin{enumerate}
\item Let $h\geq3$ be an integer and $J$ a nonempty finite marking set.
\begin{enumerate}
\item For $h\geq6$, the map $e_{h,J}$ is injective.

\item For $h=5$, its kernel is spanned by a vector $R$ satisfying
\[
 [\kappa_2]R=-180.
\]

\item For $h=4$, its kernel is spanned by vectors $R_0$ and $R_i$
for $i\in J$, satisfying
\[
 \begin{array}{c|cc}
       & [\kappa_1^2] & [\kappa_2] \\\hline
 R_0   & 45/2 & -240 \\
 R_i   & 5 & -30
 \end{array}
 \qquad
 [\kappa_1\psi_j]R_i=
 \begin{cases}
 -40,&j=i,\\
 -10,&j\ne i.
 \end{cases}
\]

\item For $h=3$, its kernel is spanned by vectors $R_{00},R_{02}$,
$R_i$ for $i\in J$, and $R_{ij}$ for unordered pairs $\{i,j\}\subset J$.
There exist $a\in\mathbb Q$ and $c\in\mathbb Q\setminus\{0\}$ such that
\[
 \begin{array}{c|cc}
          & [\kappa_1^2] & [\kappa_2] \\\hline
 R_{00}   & 1 & 0 \\
 R_{02}   & 0 & 1
 \end{array}
\]
and, for all relevant $i,j$,
\[
 \begin{aligned}
 \operatorname{pr}_{M}(R_i)&=\kappa_1\psi_i+a\psi_i^2
                 -\sum_{j\in J\setminus\{i\}}\psi_i\psi_j,
 & [\mathsf N^{\mathrm{irr}}_{3,J}]R_i&=c,\\
 \operatorname{pr}_{M}(R_{ij})&=\psi_i^2+\psi_j^2-\frac65\psi_i\psi_j.
 \end{aligned}
\]
\end{enumerate}
\item On $\Mbar_{2,\{q\}}$ let
$\gamma_{\mathrm{F}},\gamma_{\mathrm{E}},\gamma_{\mathrm{H},q},
\gamma_{\mathrm{H},\varnothing},\gamma_{\mathrm{G}}$ denote the ordinary
pure two-edge classes with the following graphs: a rational vertex
carrying $q$ and two loops; a rational vertex carrying $q$ joined
by two parallel edges to an elliptic vertex; a looped rational
vertex joined to an elliptic vertex with $q$ on the rational side;
the same graph with $q$ on the elliptic side; and a rational
center carrying $q$ joined to two elliptic leaves.
The classes are normalized by the full finite graph-automorphism groups.
Then these five classes are linearly independent in
$H^4(\Mbar_{2,\{q\}};\mathbb Q)$, and
\[
\psi_q^2=\frac1{120}\gamma_{\mathrm F}
+\frac15\gamma_{\mathrm E}
+\frac{13}{120}\gamma_{\mathrm H,q}
-\frac1{120}\gamma_{\mathrm H,\varnothing}
+\frac75\gamma_{\mathrm G}.
\]
\end{enumerate}
\end{theorem}

\begin{proposition}\label{prop:polito-forgetful-coordinates}
For an integer $h\geq3$ and disjoint finite sets $P,K$ with stable target, let
$f:\Mbar_{h,P\cup K}\to\Mbar_{h,P}$ forget $K$ and stabilize (a composite
of forgetful maps as in Proposition~\ref{prop:external-stable-forgetting}).
In the free-symbol pullback rules of Polito's Section~4.1 and
Proposition~9, the Mumford parts of $f^*\kappa_1$
and $f^*\kappa_2$ are respectively
$\kappa_1-\sum_{j\in K}\psi_j$ and
$\kappa_2-\sum_{j\in K}\psi_j^2$.
Products have the corresponding product Mumford part. Pure boundary
symbols pull back to pure boundary symbols, and mixed symbols to mixed
and pure boundary symbols. The essential reductions of boundary symbols
are linear combinations of boundary symbols. The pullback of $\mathsf N^{\mathrm{irr}}_{h,P}$ has
coefficient one at $\mathsf N^{\mathrm{irr}}_{h,P\cup K}$ and otherwise only pure boundary
terms; the pullback of $\mathsf X^{\mathrm{irr}}_{i;h,P}$ has no $\mathsf N^{\mathrm{irr}}_{h,P\cup K}$ coefficient.
\end{proposition}

\begin{definition}\label{def:rooted-degree-four-quotient}
Let $h\geq3$, $q\in J$, and $B=J\setminus\{q\}$.
For each nonempty $A\subseteq B$, let
\[
j_A:\Mbar_{0,\{q\}\cup A\cup\{x\}}\times
\Mbar_{h,(B\setminus A)\cup\{y\}}\longrightarrow\Mbar_{h,J}
\]
glue $x,y$. Let $\mathcal N_{\rm tail}$ be the sum of
$j_{A*}H^2(\operatorname{dom}j_A)$, and let $\mathcal N_{\rm rr}$
be the span of ordinary two-edge tree classes with exactly two
genus-zero vertices. Put
\[
Q^4_{h,J;q}=H^4(\Mbar_{h,J})/
(\mathcal N_{\rm tail}+\mathcal N_{\rm rr}).
\]
For every $A\subseteq B$, including the empty set, let $\zeta_A$
be the ordinary parallel-edge class with rational vertex carrying
$\{q\}\cup A$ and genus-$(h-1)$ vertex carrying $B\setminus A$.
\end{definition}

\begin{lemma}[Rooted divisor and parallel detection]
\label{lem:rooted-degree-four-detection}
For every $h\geq3$ and rooted finite set $(J,q)$, the rational map
\[
\Pi^\circ_{h,J;q}\oplus\bigoplus_{A\subseteq J\setminus\{q\}}\mathbb Q
\longrightarrow Q^4_{h,J;q},\qquad
(\eta,(c_A))\longmapsto
\left[\psi_q\eta+\sum_Ac_A\zeta_A\right]
\]
is injective and equivariant for permutations fixing $q$.
\end{lemma}

\begin{proof}
\smallskip\noindent\emph{Lifts of the subspaces being divided out.}
In $\mathcal E^{(4)}_{h,J}$ let $\mathscr N$ be spanned by the following
essential boundary symbols: mixed classes on a rational-tail divisor
whose rational side contains $q$, decorated on its positive-genus side;
pure graphs admitting a contraction to such a divisor; and retained
two-edge trees with two rational vertices. Then
\[
 \mathcal N_{\rm tail}+\mathcal N_{\rm rr}\subseteq e_{h,J}(\mathscr N).
\]
Indeed, the degree-two K\"unneth decomposition on $\operatorname{dom}j_A$
has only the two factor summands, since the rational factor has no
$H^1$ by Theorem~\ref{thm:cited-genus-zero-cycles}.
Theorem~\ref{thm:cited-divisor-generation} expresses the class on the
positive-genus factor by divisors. Its $\kappa_1$ and cotangent
decorations give the indicated mixed symbols; its boundary decorations
give pure graphs retaining the rational-tail edge. Divisor classes on
the rational factor give trees with two rational vertices.
Their essential reductions remain in that family.
In particular, $\mathscr N$ has neither Mumford coordinates nor mixed
coordinates on the nonseparating divisor.

\smallskip\noindent\emph{Independent column coordinates.}
Choose a lift of each displayed divisor generator multiplied by $\psi_q$.
The products with $\kappa_1$ and $\psi_i$ are their Mumford symbols, and
$\psi_q\delta_{\mathrm{irr}}$ is
$\mathsf X^{\mathrm{irr}}_{q;h,J}$, with normalization $1/2$.
For a separating divisor, specify its $q$-side as $(d,C)$, where
$q\in C$. The retained cases have $d\geq1$. If $d\geq2$, the product
is the essential external-$q$ mixed symbol on that side. These are
distinct from one another and from every mixed symbol of $\mathscr N$.

If $d=1$, let $x$ be the attaching flag on its elliptic factor.
Proposition~\ref{prop:genus-three-picard-input} gives
\[
 \psi_q=\frac1{12}\delta_{\mathrm{irr}}+
 \sum_{\substack{T\subseteq C\cup\{x\}\\q\in T,\ |T|\geq2}}\delta_{0,T}.
\]
Push this identity along the separating clutching.
The term $T=\{q,x\}$ is the pure tree with rational center carrying
exactly $q$, genus-one leaf carrying $C\setminus\{q\}$, and
genus-$(h-1)$ leaf carrying $J\setminus C$.
Denote its essential symbol by $\gamma_C$.
Its coefficient is one: the leaf genera $1,h-1$ are distinct, and the
graph has trivial automorphism group. The nonseparating term has
coefficient $1/12$ in ordinary graph normalization, since its loop
reversal contributes the same denominator $2$ as
$\delta_{\mathrm{irr}}$ on the elliptic factor.

The symbol $\gamma_C$ lies outside $\mathscr N$. Both its one-edge
contractions put $q$ on a positive-genus component, and it has only one
rational vertex. It occurs in no other elliptic column: to have rational
center carrying exactly $q$, the above expansion must use $T=\{q,x\}$,
which recovers $C$ from the genus-one leaf. The other terms have a
rational endpoint, extra center markings, or a loop.

Finally, each $\zeta_A$ is its retained parallel-graph symbol, normalized
by the simultaneous edge exchange of order two. These distinct symbols
have no separating edge and only one rational vertex. They occur in
neither $\mathscr N$ nor any preceding column.
Thus the chosen lifts are linearly independent modulo $\mathscr N$.
Write $\mathscr V$ for their span. Every vector in
$\mathscr V+\mathscr N$ has zero coordinate at
\[
 \kappa_1^2,\quad \kappa_2,\quad
 \kappa_1\psi_j,\ \psi_j^2\ (j\ne q),\quad
 \psi_i\psi_j\ (i,j\ne q,\ i\ne j),\quad
 \mathsf N^{\mathrm{irr}}_{h,J}.
\]
Its only possible Mumford coordinates are
$\kappa_1\psi_q$ and $\psi_q\psi_i$.

\smallskip\noindent\emph{Exclusion of the relation space.}
We claim
\[
 \ker e_{h,J}\cap(\mathscr V+\mathscr N)=0.
\]
For $h\geq6$ this is Theorem~\ref{thm:cited-polito-projected-presentation}(1).
For $h=5$, the coordinate $[\kappa_2]R=-180$ excludes every nonzero
multiple of its relation.

For $h=4$, suppose
$\alpha R_0+\sum_{i\in J}\beta_iR_i\in\mathscr V+\mathscr N$ and put
$b=\sum_i\beta_i$. The first two missing coordinates give
\[
 \frac{45}{2}\alpha+5b=0,\qquad -240\alpha-30b=0.
\]
The determinant is $525$, so $\alpha=b=0$. For $j\ne q$, the
$\kappa_1\psi_j$ coordinate is
\[
 -40\beta_j-10\sum_{i\ne j}\beta_i=-30\beta_j,
\]
hence $\beta_j=0$. The equality $b=0$ then gives $\beta_q=0$.

For $h=3$, write a relation as a combination of
$R_{00},R_{02},R_i,R_{ij}$. The coordinates
$\kappa_1^2,\kappa_2$ first remove $R_{00},R_{02}$.
Next $\kappa_1\psi_j$, for $j\ne q$, removes $R_j$.
For distinct $i,j\ne q$, the coordinate $\psi_i\psi_j$ is now
$-6/5$ times the coefficient of $R_{ij}$, so all these coefficients
vanish. For each $j\ne q$, the coordinate $\psi_j^2$ then removes
$R_{qj}$. Only a multiple of $R_q$ remains. Its coefficient at
$\mathsf N^{\mathrm{irr}}_{3,J}$ is the nonzero scalar $c$ in
Theorem~\ref{thm:cited-polito-projected-presentation}(1), so it too vanishes.
This argument includes $J=\{q\}$.

These are free-symbol coordinate tests; by
Proposition~\ref{prop:polito-forgetful-coordinates} forgetting adds no
Mumford coordinate from boundary terms and preserves the node coordinate.

\smallskip\noindent\emph{Passage to the cohomological quotient.}
Suppose a linear combination of the proposed column lifts $v$ realizes
to an element of $\mathcal N_{\rm tail}+\mathcal N_{\rm rr}$.
Choose $w\in\mathscr N$ with $e_{h,J}(v)=e_{h,J}(w)$.
Then $v-w\in\ker e_{h,J}\cap(\mathscr V+\mathscr N)$, so $v=w$.
The distinct column coordinates force every coefficient to vanish.
The constructions commute with all relabellings fixing $q$, proving
the asserted equivariance.
\end{proof}

\begin{corollary}\label{cor:ordinary-image-rooted-picard-basis}
Let $h\geq3$ and let $J$ be a finite set containing $q$.
The divisor generators specified in Definition~\ref{def:ordinary-image}
form a basis of $\Pi^\circ_{h,J;q}$.
\end{corollary}
\begin{proof}
They span by definition, and they are a subset of the basis of
$H^2(\Mbar_{h,J};\mathbb Q)$ given by the basis clause of
Theorem~\ref{thm:cited-divisor-generation} for $h\geq3$ (all generators
except the rational-tail divisors $\delta_{0,A}$ with $q\in A$).
\end{proof}

\begin{lemma}\label{lem:ordinary-image-cotangent-restrictions}
Let $b\geq1$, let $I$ be a finite marking set containing $q$, and let
$(b,|I|)$ be stable. For $b\geq2$, the restriction of $\psi_q$ to
$\Mopen_{b,I}$ is nonzero. For $b=1$, let $\mathscr U_I$ be the open in
$\Mbar_{1,I}$ obtained by removing all separating boundary divisors
and all strata of codimension at least two. Then $\psi_q|_{\mathscr U_I}\ne0$.
\end{lemma}
\begin{proof}
\smallskip\noindent\emph{Independence from the boundary classes.}
Choose $k\geq3$ with $b+k\geq6$ and $k\ne b$, and a new marking $z$.
Glue $q$ to a flag $q'$ on a genus-$k$ component carrying $z$:
\[
 \iota:\Mbar_{b,I}\times\Mbar_{k,\{q',z\}}
 \longrightarrow \Mbar_{b+k,(I\setminus\{q\})\cup\{z\}}.
\]
If $b\geq2$, the class $\iota_*(\psi_q\otimes1)$ is an essential
node-cotangent mixed symbol. On the other hand, pushing any boundary
divisor of the first factor gives pure two-edge symbols, whose
essential reductions remain pure.
Theorem~\ref{thm:cited-polito-projected-presentation}(1) is injective in
this target genus, with its nonempty marking set.
It therefore excludes a relation expressing $\psi_q$ as a combination
of boundary divisors on $\Mbar_{b,I}$.

If $b=1$, Proposition~\ref{prop:genus-three-picard-input} instead gives
\[
 \iota_*(\psi_q\otimes1)
 =\frac1{12}\iota_*(\delta_{\mathrm{irr}}\otimes1)
   +\sum_{\substack{T\subseteq I\\q\in T,\ |T|\geq2}}
       \iota_*(\delta_{0,T}\otimes1).
\]
The first term is $1/12$ times the essential bridge-and-loop graph
with a rational looped vertex and a genus-$k$ vertex. Its automorphism
group has order two, exactly the denominator of the elliptic
$\delta_{\mathrm{irr}}$. All other terms are trees. The same injectivity
therefore excludes a relation expressing $\psi_q$ using only
separating divisors on $\Mbar_{1,I}$.

\smallskip\noindent\emph{Restriction to the opens.}
Remove first the strata with at least two nodes.
This has codimension at least two and changes no $H^2$.
The remaining boundary components are disjoint smooth divisors.
The divisor localization sequence says that the kernel on $H^2$
when they are removed is their span of fundamental classes.
Removing all components proves the claim for $b\geq2$; removing just
the separating components proves it for $b=1$.
\end{proof}

\begin{lemma}\label{lem:ordinary-image-elliptic-restrictions}
Let $I$ be a nonempty finite set, and let $\Mbar_{1,I}^{\mathrm{ct}}$
be the locus of curves with tree dual graph. The restriction maps
\[
 H^{11}(\Mbar_{1,I})\longrightarrow H^{11}(\Mopen_{1,I}),
 \qquad
 H^{13}(\Mbar_{1,I})\longrightarrow
 H^{13}(\Mbar_{1,I}^{\mathrm{ct}})
\]
are injective.
\end{lemma}
\begin{proof}
\smallskip\noindent\emph{The supports sequence.}
For a union $\Delta$ of boundary components in a smooth proper stack
$Y$, let $\Delta^{[p]}$ normalize its loci of $p$ distinct local
branches, with branch-order sign local system $\epsilon_p$.
The local Mayer--Vietoris complex of supports and purity in codimension
$p$ give
\[
 E_1^{1-p,t}=
 H^{t-2p}(\Delta^{[p]},\epsilon_p)\otimes\Lmot^p
 \ \Longrightarrow\ H^{t+1-p}_\Delta(Y),\qquad p\geq1.
\]
Indeed, on a chart with ordered branches the term for a $p$-fold
intersection is shifted by $p-1$ in the supports complex and by $2p$
under purity. The alternating complex descends under branch
permutations, giving the displayed local system.
The normalized intersections are finite quotients of products of
smooth proper vertex moduli spaces. Thus each term has weight $t$
and Hodge indices at least $p$ in both coordinates.

The first injectivity is Lemma~\ref{lem:elliptic-eleven-open-restriction}.

\smallskip\noindent\emph{Degree thirteen on compact type.}
Apply the construction with $Y=\Mbar_{1,I}$ and
$\Delta_{\mathrm{ct}}=Y\setminus\Mbar_{1,I}^{\mathrm{ct}}$.
On total supports degree thirteen the terms have $t=12+p$.
For $p\geq2$ their weights are at least fourteen.
For $p=1$, the possible weight-thirteen term is
$H^{11}(\Delta_{\mathrm{ct}}^{[1]})\otimes\Lmot$.
The normalization here is the quotient of
$\Mbar_{0,I\cup\{u,v\}}$ by node exchange, so this term vanishes by
Theorem~\ref{thm:cited-genus-zero-cycles}.
Consequently $H^{13}_{\Delta_{\mathrm{ct}}}(Y)$ has no weight-thirteen part, and its
map to the pure weight-thirteen group $H^{13}(Y)$ is zero.
Localization gives the second injectivity.
\end{proof}

\begin{lemma}[Positive path detection]\label{lem:positive-path-detection}
Let $\Gamma$ be a path of total genus $g$ with legs $F$, elliptic
center, and positive leaves of genera $h_1,h_2\geq1$. Let $A,B_1,B_2$
be the external marking sets of its center and two leaves, with
attaching flags $p_i$ on the center and $q_i$ on leaf $i$. If
$h_1=h_2$, assume $B_1\ne B_2$, so the external labels distinguish the
two leaves. Refine each genus-one leaf into a rational vertex with one
loop, leave every other vertex unchanged, and call the result
$\widetilde\Gamma$. Let $O_\Gamma$ be the open union of strata obtained
by contracting edges of $\widetilde\Gamma$, and put
\[
 Z_\Gamma=Y_0\times Y_1\times Y_2,\qquad
 Y_0=\Mopen_{1,A\cup\{p_1,p_2\}},
\]
where a leaf of genus at least two contributes its smooth moduli space
$Y_i=\Mopen_{h_i,B_i\cup\{q_i\}}$, and a genus-one leaf contributes
$Y_i=\mathscr U_{B_i\cup\{q_i\}}$ from
Lemma~\ref{lem:ordinary-image-cotangent-restrictions}, the smooth or
irreducible one-nodal curves. The restricted clutching map
\[
 i_\Gamma:Z_\Gamma\longrightarrow O_\Gamma
\]
is a closed regular embedding of codimension two. For every
$z\in H^{11}(\Mbar_{1,A\cup\{p_1,p_2\}})$,
\[
 \operatorname{pr}_{11,2,2}i_\Gamma^*i_{\Gamma*}
                 (z|_{Y_0}\otimes1\otimes1)
       =z|_{Y_0}\otimes\psi_{q_1}\otimes\psi_{q_2},
\]
and this map is injective in $z$.
The open $O_\Gamma$ meets no different two-edge tree stratum
and no two-edge tree stratum with a rational vertex.

If instead $h_1=h_2\geq2$ and $B_1=B_2=\emptyset$, so that
$\Aut_F(\Gamma)$ has order two, the same conclusions hold for the
induced map $[Z_\Gamma/\Aut_F(\Gamma)]\to O_\Gamma$, invariant
cohomology being detected on the cover $Z_\Gamma$ by the same
self-intersection formula, without sign from the edge exchange.
\end{lemma}

\begin{proof}
\smallskip\noindent\emph{The labelled support.}
At fixed genus and markings there are finitely many stable graph
types. The types not obtained by contracting $\widetilde\Gamma$
are closed under specialization, so their union is closed.
This proves that $O_\Gamma$ is open. Keeping the two original
bridges in this open permits only the specified irreducible
degenerations of the genus-one leaves. Consequently the
inverse image of $O_\Gamma$ in the labelled path product is exactly
$Z_\Gamma$. The center is distinguished by its two bridges. The leaf
genera, or their different external label sets when both genera are
equal, distinguish the leaves. The bridges are therefore uniquely
recovered from the curve. The proper clutching map restricted to this
open is a closed embedding, and its two independent node smoothing
parameters show that it is regular of codimension two. Loop reversal
on an irreducible leaf belongs to that leaf's moduli factor; it does
not exchange the two bridges.

Every loop must be contracted to obtain a tree from
$\widetilde\Gamma$. To retain two edges one must then retain both
bridges, giving exactly $\Gamma$. In fact $O_\Gamma$ is disjoint from
the closure of every other two-edge tree stratum: a graph in such a
closure would also contract to that tree. This proves the support
assertions.

\smallskip\noindent\emph{The self-intersection.}
The normal classes are $-\psi_{p_i}-\psi_{q_i}$, so the
self-intersection formula gives
\[
 i_\Gamma^*i_{\Gamma*}(z\otimes1\otimes1)
 =(z\otimes1\otimes1)
   (-\psi_{p_1}-\psi_{q_1})(-\psi_{p_2}-\psi_{q_2}),
\]
with $z$ restricted to the smooth center. Only the product of the two leaf
classes has multidegree $(11,2,2)$.
Lemma~\ref{lem:ordinary-image-elliptic-restrictions} makes restriction
on the center injective, and
Lemma~\ref{lem:ordinary-image-cotangent-restrictions} makes each
leaf class nonzero. Tensoring with these two classes is injective.

\smallskip\noindent\emph{Equal unmarked leaves.}
Let $h_1=h_2\geq2$ and $B_1=B_2=\emptyset$.
The pair of bridges is unique, up to the indicated leaf exchange;
a second bridge with the same genus and marking partition would bound
an unmarked stable rational tree with only two exterior flags.
Summing $2g(v)-2+|F(v)|$ on such a tree gives zero, contradicting stability.
The two node-smoothing parameters give regular local equations. The
support assertions hold as before.
The cover $Z_\Gamma\to[Z_\Gamma/\Aut_F(\Gamma)]$ has degree two;
rational push-pull is multiplication by two, so invariant cohomology
is detected on the cover by the same self-intersection formula.
\end{proof}

\begin{lemma}[Minimal elliptic tail detection]
\label{lem:minimal-elliptic-tail-detection}
Let $h\geq2$, let $J=A\sqcup B$ with $A\ne\varnothing$, and let
$W_A\subseteq\Mbar_{h+1,J}$ be the open union of contractions of
graphs obtained by gluing a compact-type genus-one curve on
$A\sqcup\{p\}$ to a smooth curve of genus $h$ on $B\sqcup\{q\}$.
Then the restricted clutching
\[
 j_A^{\mathrm{ct}}:
 \Mbar^{\mathrm{ct}}_{1,A\sqcup\{p\}}
       \times\Mopen_{h,B\sqcup\{q\}}\longrightarrow W_A
\]
is a regular closed embedding of codimension one, and for every
$z\in H^{13}(\Mbar_{1,A\sqcup\{p\}})$,
\[
 \operatorname{pr}_{13,2}(j_A^{\mathrm{ct}})^*
          j_{A*}^{\mathrm{ct}}(z|_{\mathrm{ct}}\otimes1)
       =-z|_{\mathrm{ct}}\otimes\psi_q.
\]
This map is injective in $z$. A genus-one tail with external
marking set $A'$ can meet $W_A$ only if $A'\subseteq A$.
\end{lemma}

\begin{proof}
\smallskip\noindent\emph{The minimal tail support.}
The contraction criterion used in the preceding proof makes
$W_A$ open. An allowed uncontracted graph has one genus-one vertex, one smooth
genus-$h$ vertex carrying every $B$ label, and only rational vertices
on the genus-one side. A separating genus-one side therefore carries
a subset of $A$: it must avoid the genus-$h$ vertex, and contractions
preserve the partition of a retained edge. There cannot be two edges
with the same genus-one side and marking set:
the intervening unmarked rational tree would have only two
external attachments, contradicting stability. This proves both the assertion
about $A'$ and the uniqueness of the attachment of type $A$. It also
identifies the inverse image of $W_A$ with the displayed product:
a contraction retaining an edge of type $(1,A)$ retains that unique
edge; every other edge is on the compact-type genus-one side, and the
partner remains a single smooth vertex; conversely, every point of
the product is in the defining family. The genera distinguish the
two factors, so the restricted clutching map is a regular closed
embedding of codimension one with normal class $-\psi_p-\psi_q$.

\smallskip\noindent\emph{The self-intersection.}
The self-intersection formula gives
\[
 (j_A^{\mathrm{ct}})^*j_{A*}^{\mathrm{ct}}
       (z|_{\mathrm{ct}}\otimes1)
 =-(z|_{\mathrm{ct}}\psi_p)\otimes1
   -z|_{\mathrm{ct}}\otimes\psi_q.
\]
Only the second term has multidegree $(13,2)$. Its first factor
depends injectively on $z$ by
Lemma~\ref{lem:ordinary-image-elliptic-restrictions}; its second
factor is nonzero by
Lemma~\ref{lem:ordinary-image-cotangent-restrictions}, since $h\geq2$.
\end{proof}

\begin{lemma}\label{lem:ordinary-image-path-separation}
Let $g\geq4$ and let $F$ be finite. The map $J_{\rm path}$ of
Definition~\ref{def:ordinary-summands} is injective, and
\[
 \operatorname{im}J_{\rm path}\ \cap\
 \operatorname{im}(\Gamma_D,\Theta,2\Pi_{\rm par})=0.
\]
\end{lemma}
\begin{proof}
\smallskip\noindent\emph{An open isolating one path.}
Fix a path $\Gamma$ with center markings $A$ and leaves
$(r,B_1),(s,B_2)$. Since $r+s=g-1\geq3$, at most one leaf has genus one,
and leaves of equal genus have genus at least two; such leaves are
distinguished by their labels or are both unmarked.
Lemma~\ref{lem:positive-path-detection} therefore applies; we use its
open $O_\Gamma$, product $Z_\Gamma=Y_0\times Y_1\times Y_2$ and
embedding $i_\Gamma$. By its support assertions,
every other path class with positive-genus leaves restricts to zero on $O_\Gamma$.
Theorem~\ref{thm:cited-thirteen-cohomology} expresses each elliptic
$H^{13}$ class by rational-tail Gysin classes. After the outer attachment,
every $\Gamma_D$ class is supported on a two-edge tree with a rational
vertex. Hence $\Gamma_D$ also restricts to zero.
The same holds for $\Pi_{\rm par}$, since a contraction of a graph
whose edges are bridges or self-loops cannot have two parallel edges.

\smallskip\noindent\emph{Separation from the Picard Gysin images.}
A genus-one tail divisor meets $O_\Gamma$ only by cutting off the
genus-one leaf, when one exists. Suppose it is $Y_1$, so that
$Y_2$ has genus $g-2\geq2$. Its restricted normalization is a regular
divisor embedding $k$, through which $i_\Gamma$ factors.
If $\beta$ is its degree-eleven leaf class and
$\eta_{02}\in H^2(Y_0\times Y_2)$ is the restricted partner class,
self-intersection gives, on $Z_\Gamma$,
\[
 i_\Gamma^*k_*(\beta\otimes\eta)=
 -(\psi_{p_1}+\psi_{q_1})
       \operatorname{pr}_1^*\beta\,\operatorname{pr}_{02}^*\eta_{02}.
\]
For a K\"unneth component of $\eta_{02}$ of degrees $(d_0,d_2)$,
where $d_0+d_2=2$, the two terms have respective degrees
\[
 (d_0+2,11,d_2),\qquad(d_0,13,d_2)
\]
in the fixed order $(Y_0,Y_1,Y_2)$.
Their projection to degrees $(11,2,2)$ is zero.
If both leaves have genus at least two, the supports of the Picard Gysin
images are disjoint from the open.

\smallskip\noindent\emph{Recovery of the path coefficient.}
By Lemma~\ref{lem:positive-path-detection}, the $(11,2,2)$ component of
the self-intersection of a center coefficient is injective in that
coefficient; when $|\Aut_F(\Gamma)|=2$ the ordinary map is
$\frac12\xi_{\Gamma*}$ on the invariant coefficient and the lemma
detects it on the cover.

Apply this detector to
$J_{\rm path}(t)+\Gamma_D(d)+\Theta(w)+2\Pi_{\rm par}(\rho)=0$.
The support conditions imply vanishing of the other path contributions,
the elliptic degree-thirteen terms, and the parallel terms; the fixed
K\"unneth projection vanishes on the Picard terms. This injectivity then forces
the $\Gamma$ coefficient of $t$ to vanish. Repeating for all paths gives
$t=0$, proving both assertions.
\end{proof}

\begin{lemma}\label{lem:ordinary-image-tail-parallel-injectivity}
Let $g\geq4$ and let $F$ be finite. The map
\[
 (\Gamma_D,\Theta,2\Pi_{\rm par}):
 (\mathsf D_{g,F}\oplus\mathsf W_{g,F}\oplus\mathsf R_{g,F})
 \otimes\Pmot\longrightarrow H^{15}(\Mbar_{g,F})
\]
is injective.
\end{lemma}
\begin{proof}
(We suppress the common Tate factors.)

\smallskip\noindent\emph{The rooted detectors.}
Put $h=g-1$. For $A\subseteq F$ with $|A|\geq10$, let
\[
 i_A:Y_A=\Mbar_{1,A\cup\{p\}}\times
 \Mbar_{h,(F\setminus A)\cup\{q\}}\longrightarrow\Mbar_{g,F}
\]
be the labelled separating clutching. It is a regular divisor embedding.
Indeed, a node with this genus and marking partition is unique.
Two such genus-one sides would contain the same nonempty marking set,
hence be nested; their intervening region would be an unmarked rational
tree with two exterior flags, excluded by stability.
The normal class is $-\psi_p-\psi_q$.
Define
\[
 d_A:H^{15}(\Mbar_{g,F})\longrightarrow
 H^{11}(\Mbar_{1,A\cup\{p\}})\otimes
 Q^4_{h,(F\setminus A)\cup\{q\};q}
\]
by $i_A^*$, the K\"unneth projection to $(11,4)$, and the quotient on
the second factor.

Let $C\subseteq F$ index another elliptic tail.
Distinct nodes of types $(1,A)$ and $(1,C)$ meet transversely.
After contracting all other edges, the possibilities are the three
paths corresponding to $C\subsetneq A$, $A\subsetneq C$, or
$A\cap C=\emptyset$. Partial overlap without containment is impossible:
separating partitions are compatible, and two genus-one sides cannot
cover a curve of genus at least four.
Further degenerations are already included in these normalization
products.

For $\Theta_C(\alpha\otimes\eta)$, the diagonal self-intersection has
$(11,4)$ part $-\alpha\otimes\psi_q\eta$.
If $C\subsetneq A$, the first factor receives the inner Gysin and has
degree at least thirteen. If $A\cap C=\emptyset$, the degree-eleven
decoration stays on the second factor and the first receives degree
at most two. Both cases disappear under the projection.
If $A\subsetneq C$, the intersection on the partner is the
$q$-containing rational-tail map $j_{C\setminus A}$.
Its surviving class is the pushforward of a degree-two class on that
normalization, hence belongs to $\mathcal N_{\rm tail}$.

For $\Gamma_{D,C}(z)$, with $z$ the elliptic $H^{13}$ class,
the diagonal terms have degrees $(15,0)$ and $(13,2)$.
The cases $C\subsetneq A$ and $A\cap C=\emptyset$ disappear by the
same degree bounds.
If $A\subsetneq C$, only the $(11,2)$ part of the restriction of $z$
to the elliptic factor and rational middle can survive.
Its degree-two rational class is pushed by $j_{C\setminus A}$ and
again belongs to $\mathcal N_{\rm tail}$. Thus
\[
 d_A\Gamma_D=0,\qquad
 d_A\Theta_C=0\ (C\ne A),\qquad
 d_A\Theta_A(\alpha\otimes\eta)=-\alpha\otimes[\psi_q\eta].
\]

\smallskip\noindent\emph{Parallel pullback and its factor.}
On the source of $\Pi_{{\rm par},C}$, the two selected parallel edges
remain nonseparating under every degeneration. A node of type $(1,A)$
must therefore be an additional node in a source factor.
If it separates that factor's two selected flags, it becomes
nonseparating after gluing. Otherwise the genus-one side must be the
side away from the cycle.
When this side lies in the genus-$(g-2)$ factor, the hook remains on
the other side and the $(11,4)$ projection is zero.
The remaining cases have $A\subseteq C$ and the fibre product component
\[
 \Mbar_{1,A\cup\{p\}}\times
 \left[
 \Mbar_{0,(C\setminus A)\cup\{q,u,v\}}\times
 \Mbar_{g-2,(F\setminus C)\cup\{u',v'\}}/\Sn_2
 \right].
\]
The new node is distinct from the two selected nodes, so the
intersection is transverse, of multiplicity one, with no excess line.

Let
\[
 \rho_{C,A}:K_{C\cup\{u,v\}}^{\langle(u\,v)\rangle}
       \longrightarrow K_{A\cup\{p\}}
\]
be the rational-tail map of Definition~\ref{def:rational-tail-hook-map}
that collapses $(C\setminus A)\cup\{u,v\}$ to $p$.
By Proposition~\ref{prop:eleven-hook-realizations} this is the actual
boundary restriction. Base change gives
\[
 d_A\Pi_{{\rm par},C}(\beta)=
 \begin{cases}
 \rho_{C,A}(\beta)\otimes[\zeta_{C\setminus A}],&A\subseteq C,\\
 0,&A\not\subseteq C.
 \end{cases}
\]
Here $\rho_{C,A}$ acts on the hook factor and the common $S$ is understood.
Both the parallel source and the class $\zeta_{C\setminus A}$ divide
the labelled pushforward by the same simultaneous flag exchange of
order two. Thus this formula has coefficient one; the coefficient
two in the map of the lemma remains an explicit factor two.

The map $\rho_{C,C}$ is an isomorphism.
To check the map itself, put
$\mathscr A_I=\ker(\mathbb Q^I\xrightarrow{\sum}\mathbb Q)$.
The tuple presentation identifies
\[
 K_I=\bigwedge^{10}\mathscr A_I.
\]
The alternating eleven-tuple relation verifies this identification,
and the anchored tuples give a basis on both sides.
Identifying $e_u,e_v$ with $e_p$ maps the invariant subspace of
$\mathscr A_{C\cup\{u,v\}}$ isomorphically to
$\mathscr A_{C\cup\{p\}}$. Its kernel is the anti-invariant line
$\mathbb Q(e_u-e_v)$. Taking tenth exterior powers, the invariant part
contains no copy of this line, since its square is zero.
The induced map is therefore an isomorphism.
On tuples it replaces a unique $u$ or $v$ by $p$ and kills a tuple
containing both, exactly as $\rho_{C,C}$ does.
This also shows that the invariant source vanishes for $|C|<10$.

\smallskip\noindent\emph{Elimination of the Picard and parallel terms.}
A linear relation among the images of the three Gysin maps gives, after
applying $d_A$,
\[
 -(\operatorname{id}\otimes(\psi_q\cdot))w_A+
 2\sum_{C\supseteq A}\rho_{C,A}(\beta_C)
                      \otimes[\zeta_{C\setminus A}]=0.
\]
Tensor Lemma~\ref{lem:rooted-degree-four-detection} with
$H^{11}(\Mbar_{1,A\cup\{p\}})$.
Different $C\supseteq A$ give different parallel columns, so $w_A=0$
and every $\rho_{C,A}(\beta_C)=0$.
Taking $A=C$ and using the isomorphism just proved gives $\beta_C=0$.
This covers every nonzero hook summand in the source.
The relation is now $\Gamma_D(d)=0$.

\smallskip\noindent\emph{Simultaneous detection of the elliptic classes.}
Write this last relation as
\[
 \sum_{C\subseteq F}i_{C*}(z_C\otimes1)=0,\qquad
 z_C\in H^{13}(\Mbar_{1,C\cup\{p\}}).
\]
Suppose some $z_C$ is nonzero, and choose $A$ of smallest cardinality
among its nonzero indices.
Definition~\ref{def:low-genus-thirteen-modules} gives $|A|\geq11$.
Let $W_A\subseteq\Mbar_{g,F}$ be the open of
Lemma~\ref{lem:minimal-elliptic-tail-detection} for the partner genus
$h=g-1\geq3$ and the decomposition $F=A\sqcup(F\setminus A)$.
By that lemma, a genus-one tail of type $C$ meets $W_A$ only if
$C\subseteq A$, so minimality of $A$ reduces the restricted relation to
\[
 j^{\mathrm{ct}}_{A*}(z_A|_{\mathrm{ct}}\otimes1)=0\quad\text{in }H^{15}(W_A),
\]
and the $(13,2)$ component of its self-intersection,
$-z_A|_{\mathrm{ct}}\otimes\psi_q$, depends injectively on $z_A$, a contradiction.
\end{proof}

\begin{theorem}[Structure of the ordinary image]\label{thm:ordinary-image}
For every $g\geq4$ and finite $F$, $\Omega_{g,F}$ is injective and its
image is $\mathcal I_{g,F}$. Set $t_g=\lfloor(g-2)/2\rfloor$ and let
$\epsilon_g$ be one for odd $g$ and zero for even $g$. The characteristic
series of its four rational multiplicity summands, over $F=[n]$, are
\[
\begin{aligned}
\sum_n\ch_n(\mathsf D_{g,[n]})&=E\partial U,\\
\sum_n\ch_n(\mathsf W_{g,[n]})&=H(2E+(g-1)E^2),\\
\sum_n\ch_n(\mathsf T_{g,[n]})&=
t_g(H+G)E^2+\epsilon_g(Hh_2[E]+Ge_2[E]),\\
\sum_n\ch_n(\mathsf R_{g,[n]})&=HE.
\end{aligned}
\]
\end{theorem}

\begin{proof}
\smallskip\noindent\emph{Generation by the four Gysin images.}
Proposition~\ref{prop:h13-input} gives the complete one-edge source.
Its mixed K\"unneth terms are $H^{11}$ on a genus-one vertex and
$H^2$ on its genus-$(g-1)$ partner. Divisor generation gives the full
Picard source at that partner.
A divisor omitted from $\Pi^\circ$ is
$\delta_{0,\{q\}\cup B_0}$ for some nonempty $B_0\subseteq F\setminus A$.
Its composite is the two-edge path with genera $1,0,g-1$ and the
hook on its genus-one endpoint. Contracting the edge adjacent to that
endpoint first gives an actual elliptic $H^{13}$ class, followed by
the outer attachment. Thus its image lies in $\operatorname{im}\Gamma_D$.
The retained Picard generators give $\operatorname{im}\Theta$.

The separating $H^{13}$ sectors with a decorated genus-one vertex give
$\Gamma_D$ directly. For every decorated vertex of genus at least two,
Theorem~\ref{thm:cited-thirteen-cohomology} expresses its class as a sum
of images under
elliptic-tail Gysin maps. A separating outer edge then gives a two-edge
tree with one hook-decorated genus-one vertex.
If this vertex is an endpoint and the middle vertex has positive genus,
contracting the other edge first expresses the class in the full
Picard source, hence in $\operatorname{im}(\Gamma_D,\Theta)$.
If the middle vertex is rational, contracting its edge to the
decorated endpoint gives $\Gamma_D$.
If the decorated vertex is the center, a rational leaf can likewise
be contracted first to give $\Gamma_D$; two positive leaves give
$J_{\rm path}$. These exhaust the tree cases.

For a nonseparating outer edge, expand $H^{13}(\Mbar_{g-1,F\cup\{u,v\}})$
by the same theorem. If neither of $u,v$ is on the decorated elliptic
vertex, the resulting loop is on its partner, giving the Picard
decoration $\delta_{\mathrm{irr}}$.
If both are on the elliptic vertex, first glue that loop to obtain
an actual genus-two $H^{13}$ class. Expanding this class by the
genus-two instance of the theorem reduces to the tree cases just listed.
If exactly one of $u,v$ is on the elliptic vertex, the two edges are
parallel, giving $\Pi_{\rm par}$.

Here are the quotient factors in these reductions.
All compositions on labelled products agree by functoriality of Gysin.
A loop is divided by its reversal of order two.
For a path with equal unmarked leaves, the labelled two-edge map
$f_\Gamma$ satisfies $J_{\rm path}=\frac12f_{\Gamma*}$ on the invariant
hook. A labelled one-edge factorization yields $f_{\Gamma*}$, and
one half of that coefficient therefore represents $J_{\rm path}$.
Otherwise a labelled path has trivial label-fixing group.
For the parallel case, the two inner elliptic-tail coordinates
containing exactly one outer node are exchanged by the outer loop flip.
An invariant pair has the form $x+\tau x$, with $\tau$ the flag exchange.
The outer factor $1/2$ makes its composite the labelled parallel
pushforward of $x$. That pushforward vanishes on the anti-invariant part;
on $x^+=(x+\tau x)/2$ it is
\[
 f_{\mathrm{par},*}(x^+)=2\Pi_{\rm par}(x^+).
\]
Thus the remaining parallel source is the ordinary invariant hook,
with precisely the coefficient two used in $\Omega_{g,F}$.

Every map defining $\Omega_{g,F}$ factors through an ordinary one-edge
source by one of these contractions. Conversely, the preceding cases
exhaust that source and place its image in $\operatorname{im}\Omega_{g,F}$.
Consequently
$\operatorname{im}\Omega_{g,F}=\mathcal I_{g,F}$.

\smallskip\noindent\emph{Simultaneous injectivity.}
Lemma~\ref{lem:ordinary-image-path-separation} shows that the path coefficient
vanishes in every linear relation among the four Gysin images.
Lemma~\ref{lem:ordinary-image-tail-parallel-injectivity} then shows that the
remaining three coefficients vanish.
Thus $\Omega_{g,F}$ is injective. The sources are the actual
degree-thirteen, hook, and divisor multiplicity spaces; their maps
are induced by ordinary Gysin pushforwards along algebraic clutching morphisms.
They commute with relabelling, and the two codimension-one twists,
or the single twist on a degree-thirteen source, give the common
factor $\Pmot=\Lmot^2\otimes S$.

\smallskip\noindent\emph{Character operations and the two hook restrictions.}
Summing a tensor product over decompositions of a label set corresponds
to induction from the product of the two symmetric groups, hence to
multiplication of Frobenius series. The unit decoration on an arbitrary
label set has series $E$. Fixing one additional flag corresponds to
$\partial=\partial/\partial p_1$: in the power-sum formula,
differentiation removes a fixed point and replaces its centralizer
factor by that for the remaining cycle type.

With $\mathscr A_a=\mathscr A_{[a]}$ as in the proof of
Lemma~\ref{lem:ordinary-image-tail-parallel-injectivity}, the tuple
identification used there gives the following restrictions of the hook:
\[
 \begin{aligned}
 K_{[a]\cup\{p\}}&\cong
  \bigwedge^{10}\mathscr A_a\oplus\bigwedge^9\mathscr A_a,\\
 \operatorname{Res}^{\Sn_{a+2}}_{\Sn_a\times\Sn_2}
       \mathscr A_{a+2}
   &\cong \mathscr A_a\oplus\mathbf1\oplus\operatorname{sgn}_2.
 \end{aligned}
\]
The second decomposition follows by separating the two augmentation
spaces of the ordinary-label block and the flag block; the remaining
augmentation-zero direction is constant on each block.
Taking its tenth exterior power shows that the plus and minus flag
eigenspaces are
\[
 \begin{array}{c|c|c}
 &\text{representation on }[a]&\text{series over }a\\ \hline
 +&\bigwedge^{10}\mathscr A_a\oplus\bigwedge^9\mathscr A_a&H\\
 -&\bigwedge^9\mathscr A_a\oplus\bigwedge^8\mathscr A_a&G .
 \end{array}
\]
Here $\bigwedge^j\mathscr A_a=V_{(a-j,1^j)}$ when nonzero.
At $a=0$ all the hooks involved vanish; the formulas also vanish below
their stated lower arities.

\smallskip\noindent\emph{The elliptic degree-thirteen summand.}
Definition~\ref{def:low-genus-thirteen-modules} gives the series
\[
 \sum_m\ch_m(U_{1,[m]})
 =Es_{(2,1^{10})}+E_{\geq3}H=U.
\]
Fixing its attaching flag and allocating arbitrary complementary
ordinary labels to the unit partner therefore gives
\[
 \sum_n\ch_n(\mathsf D_{g,[n]})=E\partial U.
\]

\smallskip\noindent\emph{The Picard summand.}
Fix $h\geq3$ and write the partner markings as $B\cup\{q\}$.
By Corollary~\ref{cor:ordinary-image-rooted-picard-basis}, we count the
specified divisors as a basis.
The three classes $\kappa_1,\psi_q,\delta_{\mathrm{irr}}$ give $3E$.
The classes $\psi_i$, for $i\in B$, give $h_1E$.
For a separating divisor, the side containing $q$ distinguishes the
two sides even when the genera agree.
There are $h-1$ choices of positive genera on both sides, each giving
$E^2$. The remaining retained case has genus $h$ on the $q$-side and
a rational opposite side with at least two ordinary labels, giving
$EE_{\geq2}$. Hence
\[
 \sum_{b\geq0}\ch_b(\Pi^\circ_{h,[b]\cup\{q\};q})
 =3E+h_1E+(h-1)E^2+E(E-1-h_1)=2E+hE^2.
\]
Taking $h=g-1$ and multiplying by the one-flag hook gives
\[
 \sum_n\ch_n(\mathsf W_{g,[n]})=H(2E+(g-1)E^2).
\]

\smallskip\noindent\emph{The positive paths.}
There are $t_g$ unordered distinct positive-genus pairs
$r<s$ with $r+s=g-1$. The distinct genera determine an ordering of their
leaves, so their contribution
is $t_g(H+G)E^2$.
Equal genera occur exactly when $\epsilon_g=1$.
Start with ordered leaf label sets and then take invariants under
simultaneous leaf and center-flag exchange.

For a permutation $\sigma$ of the leaf labels, the trace of its
composition with block exchange counts decompositions
$B=B_1\sqcup B_2$ such that $\sigma(B_1)=B_2$ and
$\sigma(B_2)=B_1$. This number is zero unless every cycle is even.
For cycle type $2\mu$ it is $2^{\ell(\mu)}$, since each cycle admits
two alternating assignments.
Writing $z_\mu=\prod_j j^{m_j}m_j!$ for the centralizer order of
cycle type $\mu=(1^{m_1}2^{m_2}\cdots)$, its Frobenius series is
\[
 \sum_\mu\frac{2^{\ell(\mu)}p_{2\mu}}{z_{2\mu}}
 =\sum_\mu\frac{p_{2\mu}}{z_\mu}=\Psi_2(E).
\]
The plus and minus leaf eigenspaces consequently have series
$h_2[E]$ and $e_2[E]$. Pairing these with the corresponding center
eigenspaces gives
\[
 \sum_n\ch_n(\mathsf T_{g,[n]})
 =t_g(H+G)E^2+\epsilon_g\bigl(Hh_2[E]+Ge_2[E]\bigr).
\]

\smallskip\noindent\emph{The parallel summand.}
The simultaneous edge exchange retains the plus two-flag hook, of
series $H$. The partner allows arbitrary labels, so
\[
 \sum_n\ch_n(\mathsf R_{g,[n]})=HE.
\]
\end{proof}

\section{The geometric base cases}\label{sec:08-geometric-bases}
Projectivization parametrizes one-dimensional subspaces.

We prove that the images of the ordinary one-edge Gysin maps span degree-fifteen
cohomology in genus four for every number of markings, and in genus
five through ten markings. The additional cases beyond the
Chow--K\"unneth bounds are controlled by the loci where marked points
fail to impose independent conditions on the equations of a cover.

Let \(\mathcal H_{k,g,n}\) parametrize smooth connected degree-\(k\)
covers of a projective line with \(n\) distinct ordered source markings,
allowing arbitrary ramification, and let \(\beta_n\) forget the cover.
Let \(\mathcal M_{g,n}^{k}\) denote the locus of gonality at most \(k\).
By \cite[Section 8.2, equation (8.2)]{canninglarson2022}, the
forgetful morphism
$\beta_n':\mathcal H_{k,g,n}\setminus\beta_n^{-1}(\mathcal M_{g,n}^{k-1})
\longrightarrow\mathcal M_{g,n}\setminus\mathcal M_{g,n}^{k-1}$
is proper.
We recall the two evaluation constructions in
\cite[Sections 9.2 and 10.3]{canninglarson2022}.

\begin{definition}[Trigonal and tetragonal evaluation data]
\label{def:external-trigonal-evaluation}
\label{def:external-tetragonal-evaluation}
Let \(k\in\{3,4\}\).
For \(k=3\), let \(\pi:\mathcal P\to\mathcal B\) carry the universal globally
generated rank-two degree-\(g+2\) bundle \(\mathcal E\) on the
universal projective line, and set
\[
 \mathscr S=\mathbb P\mathcal E^\vee,\quad \gamma:\mathscr S\to\mathcal P,\quad
 \mathcal L=\mathcal O_{\mathscr S}(3)\otimes\gamma^*\det\mathcal E^\vee,
 \quad \mathcal U=\gamma_*\mathcal L
   =\operatorname{Sym}^3\mathcal E\otimes\det\mathcal E^\vee.
\]
For \(k=4\), let \(\mathcal B\) parametrize globally generated bundles
\(\mathcal E,\mathcal F\) on a projective-line bundle
\(\pi:\mathcal P\to\mathcal B\), of ranks \(3,2\), both of
degree \(g+3\), together with an isomorphism
\(\det\mathcal E\simeq\det\mathcal F\), and set
\[
 \mathscr S=\mathbb P\mathcal E^\vee,\quad \gamma:\mathscr S\to\mathcal P,\quad
 \mathcal L=\mathcal O_{\mathscr S}(2)\otimes\gamma^*\mathcal F^\vee,
 \quad\mathcal U=\gamma_*\mathcal L
       =\operatorname{Sym}^2\mathcal E\otimes\mathcal F^\vee.
\]
For \(k=3\), restrict to \(\mathcal B'\) where \(\mathcal U\) is relatively
globally generated; for \(k=4\), let
\(\mathcal B'=\mathcal B\setminus\operatorname{Supp}R^1\pi_*\mathcal U\).
Put \(\mathcal X=\pi_*\mathcal U|_{\mathcal B'}\).
For \(T_n=\mathscr S\times_{\mathcal B'}\cdots\times_{\mathcal B'}\mathscr S\),
let \(\eta_i:T_n\to\mathscr S\) and \(\epsilon:T_n\to\mathcal B'\)
be the projections, and set
\[
 e_n:\epsilon^*\mathcal X\longrightarrow
       \bigoplus_{i=1}^n\eta_i^*\mathcal L,
 \qquad T_n^{\mathrm{ev}}=\{e_n\text{ is surjective}\},
 \qquad \mathcal Y_n=e_n^{-1}(0).
\]
For \(k=4\), let \(\mathcal H'_{4,g,n}\) be the open substack over \(\mathcal B'\)
parametrizing smooth covers with distinct markings. For an integer \(f\), let
\(\mathcal H^f_{4,g,n}\subset\mathcal H'_{4,g,n}\) be the locus
where \(\mathcal F\simeq\mathcal O(f_1)\oplus\mathcal O(f_2)\),
\(f_1\le f_2\), has \(f_1\ge f\).
\end{definition}

\begin{proposition}[Canning--Larson {\cite[Section 9.2, Lemmas 9.1--9.2; Section 10.3, (10.9) and Lemma 10.11]{canninglarson2022}}]
\label{prop:external-trigonal-evaluation-open}
With the preceding data, for either \(k\), \(\mathcal X\) is a vector bundle, and
\(\mathcal Y_n|_{T_n^{\mathrm{ev}}}=\ker(e_n|_{T_n^{\mathrm{ev}}})\)
is a vector bundle over \(T_n^{\mathrm{ev}}\).
For \(k=3\), \(\mathcal H_{3,g,n}\) is the open of \(\mathcal Y_n\) on which the
zero curve is smooth and the markings are distinct, and
the base \(\mathcal B'\) has the Chow--K\"unneth generation property.
For \(k=4\), \(\mathcal H'_{4,g,n}\subset\mathcal Y_n\) is open, and
the base \(\mathcal B\) has the Chow--K\"unneth generation property.
\end{proposition}

\begin{lemma}\label{lem:geometric-bases-evaluation-opens}
Let $g\geq2$ and $n\geq0$. Let $\mathscr H_3^{\mathrm{ev}}$ be the
open substack of $\mathcal H_{3,g,n}$ lying over $T_n^{\mathrm{ev}}$ in
Definition~\ref{def:external-trigonal-evaluation} with $k=3$, and let
$\mathscr H_4^{\mathrm{ev}}$ be the open substack of $\mathcal H'_{4,g,n}$
lying over $T_n^{\mathrm{ev}}$ there with $k=4$.
Then both stacks have the Chow--K\"unneth generation property.
\end{lemma}

\begin{proof}
Proposition~\ref{prop:external-trigonal-evaluation-open} gives the property
for the respective bases $\mathcal B'$, for $k=4$ by open
restriction from $\mathcal B$. Each factor of $T_n$ is a projective
bundle over the universal projective line. The factors are taken
over $\mathcal B'$, so their points on the projective line vary
independently. Successive projective bundles and open restriction
give the property for $T_n^{\mathrm{ev}}$ by
Proposition~\ref{prop:cited-chow-kunneth-operations}. The kernel of
$e_n$ is a vector bundle there, and its smooth-curve,
distinct-marking locus is open. Another application of that
proposition proves the assertion.

One may perform these constructions on the finite gerbe of lifts
of the target structure group from $\mathrm{PGL}_2$ to
$\mathrm{SL}_2$, where the universal line is the projectivization
of a rank-two bundle. Such a gerbe has the same rational Chow
groups, also after product with any test stack, and the same
rational cohomology. The assertions therefore descend to the
Hurwitz stacks used here.
\end{proof}

For $g=4,5$, Theorem~\ref{thm:motivic-types} and
Proposition~\ref{prop:primitive-degree-fifteen-quotient} show that
$\mathcal O_{g,n}$ is pure and has only types $(13,2)$ and $(2,13)$.
When applying the cycle-class assertion of
Proposition~\ref{prop:cited-chow-kunneth-operations}, the smooth
separated stacks below admit smooth proper compactifications:
their coarse spaces are quasi-projective, and in characteristic
zero one can compactify and resolve while preserving the given
smooth open.

\begin{theorem}[The genus-four base]\label{thm:genus-four-base}
For every $n\geq0$, the complete ordinary one-edge Gysin map
$\Phi^{15}_{4,n,\mathrm B}$ is surjective, and $\mathcal O_{4,n}=0$.
\end{theorem}

\begin{proof}
\smallskip\noindent\emph{Removing the hyperelliptic locus.}
Put $X=\Mopen_{4,12}$, let $Y\subset X$ be its hyperelliptic locus,
and put $X^\circ=X\setminus Y$. The hyperelliptic stack is smooth:
it is a finite gerbe over the quotient of the space of ten distinct
unordered branch points on $\mathbb P^1$, and adding markings gives
an open substack of a fiber power of the universal curve. Thus
\[
\dim X=21,\qquad \dim Y=(10-3)+12=19.
\]
$Y$ is open in the substack $\mathcal H^{\mathrm{irr}}_{4,12}$ of
\cite[Theorem 6.2]{canninglarson2022}, which has the Chow--K\"unneth
generation property since $12\le 2\cdot4+6$; with
Proposition~\ref{prop:cited-chow-kunneth-operations} this gives
$W_{11}H^{11}(Y)=0$.
Lemma~\ref{lem:geometric-bases-supported-types}(2), applied with
$c=2$, gives an injection
\[
\mathcal O_{4,12}\hookrightarrow W_{15}H^{15}(X^\circ).
\]

\smallskip\noindent\emph{Pullback along the proper trigonal morphism.}
Let $\mathscr T=\mathcal H_{3,4,12}$. A hyperelliptic genus-four
curve cannot carry a degree-three map: together with its
degree-two map it would be birational to a curve of bidegree
$(2,3)$ on $\mathbb P^1\times\mathbb P^1$, of arithmetic genus two.
The degree of the map onto its image is one because it divides both two and three.
Consequently $\beta:\mathscr T\to X^\circ$ is proper.

This map is surjective and generically finite. Indeed, the canonical
model of a nonhyperelliptic genus-four curve has degree six in
$\mathbb P^3$. Since $h^0(2K_C)=9<10$, it lies on a quadric.
The quadric is irreducible, since the curve is nondegenerate.
Since $h^0(3K_C)=15$, there is a cubic containing the curve which
is not a multiple of that quadric: the space of cubics has
dimension twenty, and the multiples of the quadric have dimension
four. The complete intersection of the quadric and cubic has degree six and hence is
the curve. A ruling of the quadric cuts out a degree-three pencil;
if the quadric is a cone, smoothness of the complete intersection
implies that the curve avoids its vertex. Conversely, a divisor of a
degree-three pencil spans a line in the canonical model by
Riemann--Roch. The line lies on the quadric, since its intersection
with that quadric contains a length-three divisor. The pencil
therefore comes from a ruling. A general smooth quadric has two
rulings, so $\beta$ has degree two with the ungerbed convention.

The stack $\mathscr T$ is smooth of dimension twenty-one.
Deformations of a finite map
$\alpha:C\to\mathbb P^1$ are controlled by the torsion cokernel
of $T_C\to\alpha^*T_{\mathbb P^1}$; its first cohomology vanishes
and its length for a trigonal curve is $2g+4$. Quotienting by the
three-dimensional target automorphism group gives unmarked
dimension $2g+1$, and distinct markings add twelve dimensions.
For the proper map $\beta$ between smooth stacks of the same
dimension, Poincar\'e duality and the projection formula give
\[
\beta_*\beta^*=2\operatorname{id}.
\]
Thus the pullback embeds $\mathcal O_{4,12}$ in $H^{15}(\mathscr T)$.

\smallskip\noindent\emph{The locus of nonsurjective evaluation.}
For a cover $\alpha:C\to\mathbb P^1$, let $\mathcal E_\alpha$
be its rank-two bundle in
Definition~\ref{def:external-trigonal-evaluation} with $k=3$. Denote its ruled
surface by $\Sigma=\mathbb P(\mathcal E_\alpha^\vee)$ and its
projection by $\gamma_\alpha$. Put
\[
L_\alpha=\mathcal O_\Sigma(3)\otimes
\gamma_\alpha^*\mathcal O_{\mathbb P^1}(-6),
\qquad D=p_1+\cdots+p_{12}.
\]
The curve is a divisor of $L_\alpha$. The canonical bundle of
$\Sigma$ is $\mathcal O_\Sigma(-2)\otimes
\gamma_\alpha^*\mathcal O(4)$, so adjunction gives
\[
\omega_C\simeq
\mathcal O_\Sigma(1)|_C\otimes\alpha^*\mathcal O(-2),
\qquad L_\alpha|_C\simeq\omega_C^{\otimes3}.
\]
Since $H^1(\Sigma,\mathcal O_\Sigma)=0$, the divisor sequence
shows that ambient sections of $L_\alpha$ surject onto
$H^0(C,\omega_C^{\otimes3})$. Also
$H^1(C,\omega_C^{\otimes3})=0$. The cokernel of evaluation at $D$
is therefore
\[
H^1(C,\omega_C^{\otimes3}(-D))
\simeq H^0(C,\mathcal O_C(D)\otimes\omega_C^{-2})^\vee.
\]
The last line bundle has degree zero. It has a section precisely
when it is trivial, and then its space of sections is
one-dimensional. Thus there are exactly two rank strata:
evaluation has rank twelve off the locus
\[
Z=\{(\alpha:C\to\mathbb P^1,p_1,\ldots,p_{12}):D\sim2K_C\},
\]
and rank eleven on $Z$.

Give $Z$ the closed scheme structure obtained by pulling back the
bicanonical section of the relative degree-twelve Picard space
under the Abel map. Over $\mathcal H_{3,4}$ it is the open of the
projective bundle of bicanonical divisors with simple zeros,
followed by the finite \'etale cover ordering those zeros. The
bundle of bicanonical sections has rank
$h^0(C,2K_C)=12-4+1=9$ and vanishing first cohomology.
The degree-twelve Abel map is smooth, since $12>2g-2$.
It follows that $Z$ is smooth and closed, and
\[
\dim Z=9+8=17,\qquad
\operatorname{codim}_{\mathscr T}Z=4.
\]
This locus is the entire complement of the evaluation open.

Lemma~\ref{lem:geometric-bases-evaluation-opens} and
Proposition~\ref{prop:cited-chow-kunneth-operations} give
$W_{15}H^{15}(\mathscr T\setminus Z)=0$.
By Lemma~\ref{lem:geometric-bases-supported-types}(1), applied with
$c=4$, restriction to this open is injective on the image of
$\mathcal O_{4,12}$.
That image is therefore zero. The hyperelliptic localization and
the proper pullback then give $\mathcal O_{4,12}=0$.

\smallskip\noindent\emph{Arbitrary numbers of markings.}
Proposition~\ref{prop:cited-chow-kunneth-bases} gives
$\mathcal O_{4,n}=0$ for $0\leq n\leq11$.
For $n=13,14$, every partition $\lambda\vdash n$ of length at most
four has $\lambda_1\geq4$. Applying
Lemma~\ref{lem:low-degree-symplectic-vanishing} with
$d=15-n\in\{2,1\}$ gives
\[
H^{15-n}(\Mopen_4,\mathbb V_\lambda)=0.
\]
The primitive quotient in
Proposition~\ref{prop:primitive-degree-fifteen-quotient} is thus
zero for these two numbers of markings. Its forgetful span is zero in each case
because the quotient with one fewer marking vanishes. For $n\geq15$, the same
proposition identifies $\mathcal O_{4,n}$ with its forgetful span,
so induction proves vanishing for every $n$.
The right-exact one-edge
sequence of that proposition now proves all the claimed
surjectivities.
\end{proof}

\begin{proposition}[The initial genus-five range]\label{prop:genus-five-initial}
For $0\leq n\leq10$, the complete ordinary one-edge Gysin map
$\Phi^{15}_{5,n,\mathrm B}$ is surjective, and $\mathcal O_{5,n}=0$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:cited-chow-kunneth-bases} proves the assertion for $n\leq7$.
Fix $n\in\{8,9,10\}$.

\smallskip\noindent\emph{The hyperelliptic and trigonal strata.}
Put $X=\Mopen_{5,n}$, let $Y\subset X$ be the hyperelliptic
locus, and put $X^\circ=X\setminus Y$. The branch-divisor
description gives $\dim Y=9+n$, whereas $\dim X=12+n$.
Thus $Y$ is smooth of codimension three, and
Lemma~\ref{lem:geometric-bases-supported-types}(1), applied with
$c=3$, makes restriction injective on $\mathcal O_{5,n}$.

Let $\mathscr D\subset X^\circ$ be the trigonal locus and put
$V=X^\circ\setminus\mathscr D$. We show that $\mathscr D$ is a
smooth divisor and has the Chow--K\"unneth generation property.
A hyperelliptic genus-five curve has no degree-three map, by the
bidegree-$(2,3)$ argument used above. A nonhyperelliptic
genus-five curve has at most one degree-three pencil: two
inequivalent such pencils would give a birational model of
bidegree $(3,3)$, whose arithmetic genus is four. If the joint map
had degree three onto its image, both maps would factor through the same
projective line and would be equivalent.

The map from the unmarked trigonal Hurwitz stack is unramified
as well. For a cover $\alpha:C\to\mathbb P^1$, put
$A=\alpha^*\mathcal O(1)$. Then $h^0(C,A)=2$ and
$h^0(C,K_C-A)=3$. The basepoint-free pencil sequence identifies
the kernel of multiplication
\[
H^0(C,A)\otimes H^0(C,K_C-A)\longrightarrow H^0(C,K_C)
\]
with $H^0(C,K_C-2A)$. The dimensions of the displayed spaces
are six and five, so this kernel is nonzero. Its line bundle has
degree two, and nonhyperellipticity forces its space of sections
to have dimension at most one. Riemann--Roch therefore gives
\[
h^0(C,K_C-2A)=1,\qquad h^0(C,2A)=3.
\]
Deformations of $\alpha$ with $C$ fixed have tangent space
$H^0(C,\alpha^*T_{\mathbb P^1})=H^0(C,2A)$.
The three-dimensional space of target automorphisms maps
injectively to this space, so the tangent space after quotienting
is zero.

Properness follows from the properness of $\beta_n'$ recalled above.
The map is representable, since an automorphism inducing the
identity on the source induces the identity on the target.
Uniqueness of the pencil makes it universally injective.
A proper, universally injective, unramified morphism is a closed
immersion. It identifies the ungerbed Hurwitz stack with the
reduced trigonal locus. The deformation calculation for trigonal
covers above gives smoothness and dimension $2\cdot5+1=11$.
Adding distinct markings is base change along the smooth
configuration space of the universal curve. It follows that
$\mathscr D$ is smooth of dimension $11+n$, hence is a divisor
in $X^\circ$.

Since $n\leq10<5+7$,
\cite[Section 9.2, Lemmas 9.1--9.2]{canninglarson2022} give the
Chow--K\"unneth generation property for $\mathscr D$.
Proposition~\ref{prop:cited-chow-kunneth-operations} then gives
$W_{13}H^{13}(\mathscr D)=0$, and
Lemma~\ref{lem:geometric-bases-supported-types}(2), applied with
$c=1$, makes restriction injective in weight fifteen.
We have obtained an injection
\[
\mathcal O_{5,n}\hookrightarrow W_{15}H^{15}(V).
\]
Denote its image by $\mathscr V_n$.

\smallskip\noindent\emph{Balanced tetragonal evaluation.}
By \cite[Lemma 10.9 and Section 10.5]{canninglarson2022},
\[
 \mathcal H^4_{4,5,n}
   =\mathcal H_{4,5,n}\setminus\beta_n^{-1}(\mathcal M_{5,n}^{3}),
\]
and its forgetful morphism to
$\mathcal M_{5,n}\setminus\mathcal M_{5,n}^{3}$ is proper
and surjective; this gives a proper
surjective morphism
\[
\beta_n:\mathcal H^4_{4,5,n}\longrightarrow V.
\]
For any of its covers $\alpha:C\to\mathbb P^1$, let
$\mathcal E_\alpha,\mathcal F_\alpha$ be the bundles in
Definition~\ref{def:external-tetragonal-evaluation} with $k=4$.
The rank-two bundle $\mathcal F_\alpha$ has degree eight and
both summands have degree at least four. Hence
$\mathcal F_\alpha\simeq\mathcal O(4)^{\oplus2}$.
Write
\[
\Sigma=\mathbb P(\mathcal E_\alpha^\vee),\qquad
\gamma_\alpha:\Sigma\to\mathbb P^1,\qquad
N_\alpha=\mathcal O_\Sigma(1)\otimes
                   \gamma_\alpha^*\mathcal O(-2).
\]
The curve is the common zero locus of two sections of
$N_\alpha^2$, forming a complete intersection, and the bundle defining it is
$W_\alpha=(N_\alpha^2)^{\oplus2}$.
Here $\det\mathcal E_\alpha\simeq\mathcal O(8)$, so
\[
\omega_\Sigma\simeq
\mathcal O_\Sigma(-3)\otimes\gamma_\alpha^*\mathcal O(6).
\]
Adjunction gives $\omega_C\simeq N_\alpha|_C$, and consequently
$W_\alpha|_C\simeq(\omega_C^{\otimes2})^{\oplus2}$.

The restriction of ambient sections is surjective. With $I_C$
the ideal sheaf of $C$ in $\Sigma$, the twisted Koszul sequence is
\[
0\longrightarrow N_\alpha^{-2}\longrightarrow
\mathcal O_\Sigma^{\oplus2}\longrightarrow
I_C\otimes N_\alpha^2\longrightarrow0.
\]
Every direct image of $N_\alpha^{-2}$ under $\gamma_\alpha$
vanishes, since its restriction to a projective-plane fiber is
$\mathcal O_{\mathbb P^2}(-2)$, which has no cohomology.
Together with $H^1(\Sigma,\mathcal O_\Sigma)=0$, the sequence
therefore gives $H^1(\Sigma,I_C\otimes N_\alpha^2)=0$.
It follows that
$H^0(\Sigma,N_\alpha^2)\to H^0(C,\omega_C^{\otimes2})$
is surjective. Applying this to both summands, and using
$H^1(C,\omega_C^{\otimes2})=0$, identifies the cokernel of
evaluation at $D=p_1+\cdots+p_n$ with
\[
H^1(C,W_\alpha|_C(-D))
\simeq
\bigl(H^0(C,\mathcal O_C(D)\otimes\omega_C^{-1})^\vee\bigr)^{\oplus2}.
\]

Define the closed locus
\[
Z_n=\{(C,p_1,\ldots,p_n)\in V:
       h^0(C,\mathcal O_C(D)\otimes\omega_C^{-1})>0\},
\qquad V^{\mathrm{ev}}=V\setminus Z_n.
\]
Closedness follows from upper semicontinuity. The condition is
independent of the choice of tetragonal pencil. Therefore the
restriction
\[
\beta_n^{-1}(V^{\mathrm{ev}})\longrightarrow V^{\mathrm{ev}}
\]
is the base change of the proper surjective map $\beta_n$.
Its source is precisely the open substack of the balanced Hurwitz stack
where evaluation is surjective. The balanced Hurwitz stack is
open in $\mathcal H'_{4,5,n}$, by the displayed equality of
\cite[Lemma 10.9]{canninglarson2022}.
Lemma~\ref{lem:geometric-bases-evaluation-opens} and open
restriction thus give the Chow--K\"unneth generation property for
$\beta_n^{-1}(V^{\mathrm{ev}})$. The morphism is representable by
Deligne--Mumford stacks, as before. Proper descent
in Proposition~\ref{prop:cited-chow-kunneth-operations} gives the
property for $V^{\mathrm{ev}}$, and hence
\[
W_{15}H^{15}(V^{\mathrm{ev}})=0.
\]

\smallskip\noindent\emph{Canonical and residual-divisor strata.}
Put $k=n-8\in\{0,1,2\}$. The line bundle
$\mathcal O_C(D)\otimes\omega_C^{-1}$ has degree $k$.
On a curve of gonality greater than three, a line bundle of
degree at most two has at most one independent section.
Indeed, two independent sections, after removing their common
zeros, would define a map of degree at most two to $\mathbb P^1$.
Thus evaluation has rank $2n$ off $Z_n$, and rank $2n-2$ on
$Z_n$; no further rank drop occurs.

For $n=8$, the degree is zero, so $Z_8$ is exactly the locus
$D\sim K_C$. Over the unmarked open
$\Mopen_5\setminus\mathcal M_5^3$, its unordered divisors form
the projective bundle of canonical sections, of relative
dimension four. Restricting to simple zeros and ordering the
eight zeros gives an open substack followed by a finite \'etale cover. This
identifies $Z_8$, with its relative linear-system scheme
structure, as a smooth closed substack of $V$.

For $n=9,10$, there is a unique effective divisor $R$ of degree
$k$ such that $D\sim K_C+R$. The Abel map
\[
\operatorname{Sym}^k C\longrightarrow\operatorname{Pic}^k C
\]
is a closed immersion: it is proper and universally injective,
and its tangent kernel at $R$ is
$H^0(C,\mathcal O_C(R))/H^0(C,\mathcal O_C)=0$.
These statements hold relatively over the unmarked open as well.
Since $n>2g-2=8$, the degree-$n$ Abel map is smooth, with fibers
the complete linear systems of dimension $n-5=3+k$.
Its inverse image of
$K_C+\operatorname{Sym}^k C$ is the projective bundle of sections
of $\omega_C(R)$ over the relative symmetric power. The direct
image has constant rank $4+k$, since
\[
H^1(C,\omega_C(R))=H^0(C,\mathcal O_C(-R))^\vee=0.
\]
The simple-zero open, with its zeros ordered, identifies with
$Z_n$. In particular, $Z_n$ is smooth and closed, of relative
dimension $k+(3+k)=3+2k$ over the unmarked open.
The dimensions and codimensions are
\[
\begin{array}{c|c|c|c}
n & \text{failure condition} & \dim Z_n & \operatorname{codim}_V Z_n\\
\hline
8 & D\sim K_C & 12+4=16 & 4\\
9 & D\sim K_C+R,\ \deg R=1 & 12+5=17 & 4\\
10 & D\sim K_C+R,\ \deg R=2 & 12+7=19 & 3
\end{array}
\]

\smallskip\noindent\emph{Exclusion by Hodge type.}
For each of the three values of $n$, write
$c=\operatorname{codim}_V Z_n\in\{4,3\}$.
Lemma~\ref{lem:geometric-bases-supported-types}(1), applied with
this $c\geq3$, makes restriction to $V^{\mathrm{ev}}$ injective on
$\mathscr V_n$.
Its target in weight fifteen is zero by proper descent from the
evaluation open, so $\mathscr V_n=0$.
The injections obtained by removing the hyperelliptic and
trigonal strata give $\mathcal O_{5,n}=0$ for $n=8,9,10$.
The right-exact sequence of
Proposition~\ref{prop:primitive-degree-fifteen-quotient} gives
the asserted one-edge surjectivity throughout this range.
\end{proof}

\section{Marking supports in genus five}\label{sec:09-marking-supports}

We identify the open degree-fifteen quotient in genus five with the
direct sum of the images of its eleven-marking pullbacks. Injectivity of the sum of
these maps follows from rational-tail restriction and weighted forgetting. Compact boundary
restriction and the primitive marking quotient then reduce generation
to seven symplectic coefficient groups.

\begin{theorem}[Independence of marking supports]\label{thm:marking-support-independence}
Let $g\geq2$ and $d\geq2$, and suppose $\mathcal O_{g,d-1}=0$.
For every finite set $F$ with $|F|\geq d$, the sum of
forgetful pullbacks is injective:
\[
\bigoplus_{\substack{S\subseteq F\\|S|=d}}\mathcal O_{g,S}
\longrightarrow\mathcal O_{g,F},\qquad
(x_S)_S\longmapsto\sum_S\pi_S^*x_S.
\]
Here $\pi_S$ forgets the markings outside $S$.
\end{theorem}

\begin{proof}
For any marking set $A$, write
\[
r_A:H^{15}(\Mbar_{g,A})\longrightarrow\mathcal O_{g,A}.
\]
By Proposition~\ref{prop:primitive-degree-fifteen-quotient}, this map
is surjective, its kernel is $\mathcal I_{g,A}$, and
$W_{13}H^{13}(\Mopen_{g,A})=0$. Denote the sum in the statement by
$q_F$, and put $n=|F|$.

\emph{Rational-tail restriction.}
For distinct $i,j\in F$ and a new label $u$, put
$F'=(F\setminus\{i,j\})\sqcup\{u\}$. Let
\[
s_{ij}:\Mbar_{g,F'}\longrightarrow\Mbar_{g,F}
\]
attach at $u$ the three-pointed rational curve carrying $i,j$.
Its image is the divisor $D_{ij}$, with normalization
$\Mbar_{g,F'}\times\Mbar_{0,3}=\Mbar_{g,F'}$.
We claim that $r_{F'}s_{ij}^*$ annihilates $\mathcal I_{g,F}$.
It suffices to test the complete one-edge Gysin generators of that
space. Over $\Mopen_{g,F'}$, the image of $s_{ij}$ has just the node
defining $D_{ij}$, so a class supported on any other boundary divisor
pulls back to zero there. For a class $s_{ij*}\eta$ from $D_{ij}$ itself,
the normal class is $-\psi_u$ because $\psi$ vanishes on $\Mbar_{0,3}$, and hence
\[
\left.s_{ij}^*s_{ij*}\eta\right|_{\Mopen_{g,F'}}
=-\psi_u\smile\left.\eta\right|_{\Mopen_{g,F'}}=0.
\]
Indeed, $\eta\in H^{13}(\Mbar_{g,F'})$ restricts into the zero group
$W_{13}H^{13}(\Mopen_{g,F'})$. The labelled rational tail has no flag-exchange
factor. The claim gives a unique map
\[
c_{ij}:\mathcal O_{g,F}\longrightarrow\mathcal O_{g,F'},
\qquad c_{ij}r_F=r_{F'}s_{ij}^*.
\]

For a $d$-element support $S\subset F$, one computes
$c_{ij}\pi_S^*x_S$ by stabilizing the composite $\pi_Ss_{ij}$.
If $S$ avoids $i,j$, the result is $\pi_S^*x_S$ on $F'$, with
support avoiding $u$. If $S$ contains exactly one of them, say $v$,
the result is the pullback from
$(S\setminus\{v\})\sqcup\{u\}$ of $x_S$ relabelled by $v\mapsto u$.
If $S$ contains both, the composite factors through the collision map
with target $\mathcal O_{g,(S\setminus\{i,j\})\sqcup\{u\}}=0$.

\emph{Weighted forgetting.}
Let $\pi_i:\Mbar_{g,F}\to\Mbar_{g,F\setminus\{i\}}$ forget $i$.
The degree-preserving map
\[
z\longmapsto\pi_{i*}(\psi_i\smile z)
\]
sends $\mathcal I_{g,F}$ into $\mathcal I_{g,F\setminus\{i\}}$.
To see this, let $\jmath$ be a normalized one-edge clutching map.
The projection formula gives
\[
\pi_{i*}(\psi_i\smile\jmath_*\eta)
=(\pi_i\jmath)_*(\jmath^*\psi_i\smile\eta).
\]
If the node survives forgetting $i$, this class remains supported on
the boundary. The only node that can disappear is the rational tail
with ordinary labels $i,k$ for some $k$. On its normalization,
$\jmath^*\psi_i=0$, since the cotangent line comes from
$\Mbar_{0,3}$. Thus there is a descended map
\[
T_i:\mathcal O_{g,F}\longrightarrow\mathcal O_{g,F\setminus\{i\}},
\qquad T_ir_F=r_{F\setminus\{i\}}\pi_{i*}(\psi_i\smile-).
\]
Proposition~\ref{prop:external-stable-forgetting} and the projection
formula imply
\begin{equation}\label{eq:marking-supports-diagonal-transfer}
T_i\pi_i^*=(2g+n-3)\operatorname{id}.
\end{equation}

\emph{The mixed transfer identity.}
Fix $k\neq i$, and write
\[
\begin{aligned}
\mathcal X&=\Mbar_{g,F},&
\mathcal Y_i&=\Mbar_{g,F\setminus\{i\}},\\
\mathcal Y_k&=\Mbar_{g,F\setminus\{k\}},&
\mathcal Z&=\Mbar_{g,F\setminus\{i,k\}}.
\end{aligned}
\]
Let $f_k:\mathcal Y_i\to\mathcal Z$ and
$f_i:\mathcal Y_k\to\mathcal Z$ forget the indicated markings.
On all rational cohomology, one has
\begin{equation}\label{eq:marking-supports-cycle-action}
\pi_{i*}\pi_k^*=f_k^*f_{i*}.
\end{equation}
To prove this identity, we compare the corresponding algebraic cycles. Both $f_i,f_k$ are
representable proper flat universal curves. Their fiber product
$\mathcal W=\mathcal Y_i\times_{\mathcal Z}\mathcal Y_k$ has the
expected dimension, and its fundamental cycle represents the
composition of the graph correspondences for $f_{i*}$ and $f_k^*$.
By \cite[Proposition 3.10, diagram (22)]{bae2022}, the induced map
$\tau=(\pi_i,\pi_k):\mathcal X\to\mathcal W$ is proper and
birational, and it satisfies $\tau_*[\mathcal X]=[\mathcal W]$. Flatness excludes components
of excess dimension, and the degree is one over the locus of smooth
curves with distinct markings. Pushing this equality to
$\mathcal Y_i\times\mathcal Y_k$ gives equality of the two
correspondence cycles, and hence of their cycle classes. Acting by
cup product and proper pushforward gives
\eqref{eq:marking-supports-cycle-action} in every degree.

Suppose now that $\mathcal O_{g,n-2}=0$. For
$x_k\in\mathcal O_{g,F\setminus\{k\}}$, choose a compact lift $z_k$.
The psi identity and \eqref{eq:marking-supports-cycle-action} give
\[
\pi_{i*}(\psi_i\smile\pi_k^*z_k)
=f_k^*f_{i*}(\psi_i^{\mathcal Y_k}\smile z_k)
 +\pi_{i*}([D_{ik}]\smile\pi_k^*z_k),
\]
where $\psi_i^{\mathcal Y_k}$ is the cotangent class on $\mathcal Y_k$.
The first term restricts through $\mathcal O_{g,n-2}$ and vanishes.
On $D_{ik}$, both forgetful maps contract the rational component and
are isomorphisms onto their targets, with $i,k$ interchanged.
The second term is therefore the relabelled class, with coefficient one. Writing $(i\,k)$ for
this relabelling, we obtain
\begin{equation}\label{eq:marking-supports-mixed-transfer}
T_i\pi_k^*x_k=(i\,k)x_k\qquad(k\neq i).
\end{equation}

\emph{Independence with $d+1$ markings.}
The case $n=d$ is the identity map. For $n=d+1$, index a putative
relation by the omitted label:
\[
\sum_{i\in F}\pi_i^*x_i=0,
\qquad x_i\in\mathcal O_{g,F\setminus\{i\}}.
\]
Applying $c_{ik}$ and identifying its target with
$\mathcal O_{g,F\setminus\{i\}}$ gives
\[
x_i+(i\,k)x_k=0.
\]
All other terms vanish by the collision calculation, since their
supports contain both $i,k$ and $\mathcal O_{g,d-1}=0$.
Applying $T_i$ to the relation and using
\eqref{eq:marking-supports-diagonal-transfer} and
\eqref{eq:marking-supports-mixed-transfer}, we find
\[
0=(2g+n-3)x_i+\sum_{k\neq i}(i\,k)x_k
  =(2g+n-3-(n-1))x_i=(2g-2)x_i.
\]
Since $g\geq2$, every $x_i$ is zero.

\emph{Independence in larger arities.}
Suppose $n\geq d+2$ and independence is known on $n-1$ markings.
Let $q_F((x_S)_S)=0$, and fix one $d$-element subset $S\subset F$.
Choose distinct $i,j\in F\setminus S$ and apply $c_{ij}$.
The collision calculation expresses the result as a relation among
$d$-element supports in $F'$. In that relation the coefficient at
$S$, which avoids $u$, is exactly $x_S$: a support meeting $i,j$
either vanishes or becomes a support containing $u$. The induction
hypothesis makes every coefficient zero, in particular $x_S$.
This holds for each $S$, and proves the theorem.
\end{proof}

\begin{lemma}\label{lem:marking-supports-row-bounds}
For $0\leq n\leq12$, put
\[
r_n=\begin{cases}
9,&0\leq n\leq10,\\
8,&n=11,\\
7,&n=12.
\end{cases}
\]
Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item For every stable $(g,n)$ with $g\geq1$ and every partition
$\mu\vdash n$ with $\ell(\mu)\leq8$, one has
\[
\operatorname{Hom}_{\Sn_n}(V_\mu,B^{(1)}_{g,n})=0.
\]
\item For every $0\leq n\leq12$ and every partition $\mu\vdash n$
with $\ell(\mu)<r_n$, one has
\[
\operatorname{Hom}_{\Sn_n}
\bigl(V_\mu,H^{15}(\Mbar_{5,n})\bigr)=0.
\]
\item For $h=2,3,4$, every $m$ with $(h,m)$ stable, and every partition
$\mu\vdash m$ with $\ell(\mu)\leq8$, one has
\[
\operatorname{Hom}_{\Sn_m}
\bigl(V_\mu,H^{15}(\Mbar_{h,m})\bigr)=0.
\]
\item For every stable $(g,F)$, the summand of $C^1_{\mathrm{sep}}$ in
Definition~\ref{def:compact-boundary-row} formed by the K\"unneth
sectors with degree pairs $(13,2)$, $(2,13)$, $(11,4)$, $(4,11)$ on the
separating normalizations has row bound nine (Lemma~\ref{lem:row-bound-calculus}).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The source and the lower-genus targets.}
Assertion (i) is Lemma~\ref{lem:row-bound-calculus}(3), and every
ordinary one-edge image in degree fifteen inherits the bound. Consequently
Propositions~\ref{prop:genus-two-gysin-surjectivity}
and~\ref{prop:genus-three-generation}, together with
Theorem~\ref{thm:genus-four-base}, give at least nine rows for
$H^{15}(\Mbar_{h,m})$ for $h=2,3,4$ and every $m$, which is
assertion (iii).
Proposition~\ref{prop:genus-five-initial} gives the same bound for
$h=5$ and $m\leq10$. Theorem~\ref{thm:genus-one} and the primitive
term of Theorem~\ref{thm:motivic-types} give
\[
H^{15}(\Mbar_{1,m})=0\quad(1\leq m\leq12),
\qquad
H^{15}(\Mbar_{1,13})=\mathcal I_{1,[13]}.
\]
In particular the latter group also has at least nine rows.
The genus-zero degree-fifteen group is zero by
Theorem~\ref{thm:motivic-types}.

\emph{The mixed separating sectors.}
Let $(g,F)$ be stable. By
Theorem~\ref{thm:cited-low-odd-vanishing}, the only possible degree
pairs on a separating normalization are
\[
(15,0),\ (0,15),\ (13,2),\ (2,13),\ (11,4),\ (4,11).
\]
In the $(13,2)$ and $(2,13)$ terms,
Theorem~\ref{thm:cited-thirteen-cohomology} and the bound on $U$
give at least nine rows after fixing the node. In the $(11,4)$
and $(4,11)$ terms, Proposition~\ref{prop:eleven-hook-realizations}
places the odd class on an elliptic vertex; fixing its node leaves
at least ten rows. Induction and graph invariants preserve these
bounds regardless of the representation on the even factor. This
proves assertion (iv).

\emph{The complete compact boundary.}
For $n=11,12$, Proposition~\ref{prop:compact-restriction-row} gives
an injection
\[
H^{15}(\Mbar_{5,n})\lhook\joinrel\longrightarrow C^1_{5,[n]},
\]
since $15<2\cdot5-2+n$. The mixed separating terms have at least nine
rows by (iv).

The nonseparating term is
\[
H^{15}(\Mbar_{4,[n]\sqcup\{c,d\}})^{\langle(c\,d)\rangle}.
\]
It has at least eight rows by the nine-row genus-four bound (iii)
and Lemma~\ref{lem:row-bound-calculus}(1). The exchange fixes the single
edge, so its action on the edge determinant in $C^1$ is trivial.

Consider a separating $(15,0)$ term; the $(0,15)$ term is identical
with the vertices interchanged. If the degree-fifteen vertex has
genus $h<5$, it has at most $n+1\leq13$ flags. The lower-genus
results just proved give at least nine rows before fixing its
node, and hence at least eight afterward. This also covers $h=1$,
whose factor vanishes unless it has thirteen flags; the rational
case is zero.

If that vertex has genus five, its rational partner carries $b\geq2$
ordinary markings. The genus-five factor then has $m=n-b+1$ flags.
At $n=11$ one has $m\leq10$, so its nine-row bound leaves eight
rows after fixing the node. Every summand of $C^1_{5,[11]}$ has
therefore at least eight rows, which proves the bound for $n=11$.
At $n=12$ and $b\geq3$, the same argument applies. The remaining
case is $b=2$, $m=11$: the bound just obtained has eight rows before
fixing the node and seven afterward. Hence every summand of
$C^1_{5,[12]}$ has at least seven rows. The boundary injections
prove the remaining cases $n=11,12$ of assertion (ii).
\end{proof}

\begin{proposition}[The seven coefficient reduction]\label{prop:genus-five-support}
For every $0\leq r\leq14$ and every partition $\lambda\vdash r$
of length at most five, one has
\[
\begin{aligned}
W_{15}H^{15-r}(\Mopen_5,\mathbb V_\lambda)&=0
\quad\text{unless }r=11\text{ and }\lambda\in\mathscr R_{11},\\
\mathscr R_{11}&=\{(11),(10,1),(9,2),(9,1,1),(8,3),(8,2,1),(8,1,1,1)\}.
\end{aligned}
\]
Put $\mathcal C_\lambda=W_{15}H^4(\Mopen_5,\mathbb V_\lambda)$.
There is a canonical equivariant isomorphism
\[
\mathcal O_{5,11}\cong
\bigoplus_{\lambda\in\mathscr R_{11}}
\mathcal C_\lambda\otimes V_{\lambda^T}.
\]
For every $n\geq11$, the sum of eleven-marking forgetful
pullbacks gives an isomorphism
\[
\operatorname{Ind}^{\Sn_n}_{\Sn_{11}\times\Sn_{n-11}}[\mathcal O_{5,11}\boxtimes\mathbf1]\xrightarrow{\sim}\mathcal O_{5,n}.
\]
Equivalently, restriction to the smooth locus gives an exact sequence
\[
0\to\mathcal I_{5,[n]}\to H^{15}(\Mbar_{5,n})\to\mathcal O_{5,n}\to0
\]
with $\mathcal O_{5,n}$ the induced module displayed above.
\end{proposition}

\begin{proof}
Throughout we use the primitive quotient of
Proposition~\ref{prop:primitive-degree-fifteen-quotient} with $g=5$:
$\mathcal O_{5,n}/\mathcal F^{15}_{5,n}$ is the direct sum over
$\lambda\vdash n$ with $\ell(\lambda)\leq5$ of
$W_{15}H^{15-n}(\Mopen_5,\mathbb V_\lambda)\otimes V_{\lambda^T}$.

\emph{The first possible support.}
Proposition~\ref{prop:genus-five-initial} gives
$\mathcal O_{5,n}=0$ for $0\leq n\leq10$. For $r\leq10$ the primitive
quotient is therefore zero, and since its Specht factors are all
nonzero, $W_{15}H^{15-r}(\Mopen_5,\mathbb V_\lambda)=0$ for every
$\lambda\vdash r$ of length at most five. Thus
$\mathcal F^{15}_{5,11}=0$, and the primitive quotient identifies
$\mathcal O_{5,11}$ with the full sum of size-eleven coefficients.
It is a quotient of $H^{15}(\Mbar_{5,11})$, so
Lemma~\ref{lem:marking-supports-row-bounds} excludes every
$V_{\lambda^T}$ with $\ell(\lambda^T)=\lambda_1\leq7$, hence
\[
W_{15}H^4(\Mopen_5,\mathbb V_\lambda)=0
\quad\bigl(|\lambda|=11,\ \ell(\lambda)\leq5,\ \lambda_1\leq7\bigr).
\]
For first parts $11,10,9,8$, the remaining parts partition
$0,1,2,3$, respectively. Their $1,1,2,3$ possibilities are
exactly $\mathscr R_{11}$. This proves the first isomorphism.

\emph{No new support at twelve markings.}
The primitive quotient at $n=12$ is a subquotient of
$H^{15}(\Mbar_{5,12})$, so the same lemma gives
\[
W_{15}H^3(\Mopen_5,\mathbb V_\lambda)=0
\quad\bigl(|\lambda|=12,\ \ell(\lambda)\leq5,\ \lambda_1\leq6\bigr).
\]
For the complementary range $\lambda_1\geq7$,
Lemma~\ref{lem:low-degree-symplectic-vanishing}, applied with
$d=3$, $g=5=d+2$, and $\lambda_1>3$, gives the stronger
vanishing of the full group $H^3(\Mopen_5,\mathbb V_\lambda)$.
These two ranges cover every admissible partition of twelve.
Therefore $\mathcal O_{5,12}=\mathcal F^{15}_{5,12}$.

\emph{No new support in higher arities.}
If $\lambda\vdash n$ with $n=13,14$ and $\ell(\lambda)\leq5$, then
$\lambda_1\geq\lceil n/5\rceil=3>15-n$, so the same lemma with
$d=15-n$, for which $5\geq d+2$, gives
$H^{15-n}(\Mopen_5,\mathbb V_\lambda)=0$ for every such $\lambda$.
The primitive quotient therefore vanishes, and
$\mathcal O_{5,n}=\mathcal F^{15}_{5,n}$ at $n=13,14$.
For every $n\geq15$ this equality is the last assertion of
Proposition~\ref{prop:primitive-degree-fifteen-quotient}.
This proves the first assertion.

Iterating these equalities and composing the forgetful maps
gives
\[
\mathcal O_{5,n}
=\sum_{\substack{S\subseteq[n]\\|S|=11}}
\pi_S^*\mathcal O_{5,S}\qquad(n\geq11).
\]
Indeed, at each larger arity every eleven-element subset misses a
label, and forgetting that label followed by forgetting to $S$ is
precisely $\pi_S$.

\emph{The pullback isomorphism and the restriction kernel.}
Theorem~\ref{thm:marking-support-independence}, with $g=5$, $d=11$,
applies because $\mathcal O_{5,10}=0$. It makes the displayed sum
injective, while the preceding argument makes it surjective.
The stabilizer of a fixed eleven-element subset is
$\Sn_{11}\times\Sn_{n-11}$, and its second factor acts trivially
on the corresponding summand. Thus the labelled direct sum is the
induced representation in the statement.

The exact sequence follows, since the kernel of compact restriction
is $\mathcal I_{5,[n]}$ by
Proposition~\ref{prop:primitive-degree-fifteen-quotient}.
\end{proof}

\section{Genus-two compact test classes}\label{sec:10-genus-two-detectors}

We construct cohomological test maps on compact moduli spaces that distinguish
the parallel and Picard Gysin images in the genus-five coefficient calculation
and determine the auxiliary kernel.

\begin{setup}\label{setup:g5-detector-row}
For a finite marking set $F$, choose distinct new flags $a,b,c,d$ and put
\[
I=F\sqcup\{c,d\},\qquad J=I\sqcup\{a,b\},\qquad
t=(c\,d),\qquad s=(a\,c)(b\,d).
\]
Let $\nu_{ab}:\Mbar_{3,J}\to\Mbar_{4,I}$ glue $a,b$, and set
\[
\mathscr D_F=
\{y\in H^{15}(\Mbar_{3,J}):(a\,b)^*y=(c\,d)^*y=y,\ s^*y=-y\},
\qquad
q_F=(1-s^*)\nu_{ab}^*:N_{5,F}\longrightarrow\mathscr D_F.
\]
Use the compact row and quotient $\mathscr Q_{5,F}$ of
Definition~\ref{def:compact-boundary-row}; write $\delta_F$ for its
map $\delta$, $\xi_F:\Mbar_{4,I}\to\Mbar_{5,F}$ for its map $\xi$
gluing $c,d$, and $\beta_{5,F}$ for the compact row map at $(5,F)$.
Order the double-loop determinant as
$\ell_{ab}\wedge\ell_{cd}$. For $\mu\vdash|F|$, put
$M_\mu(V)=\operatorname{Hom}_{\Sn_F}(V_\mu,V)$ and
\[
N_\mu=M_\mu(N_{5,F}),\qquad
\mathscr Q_\mu=M_\mu(\mathscr Q_{5,F}),\qquad
J_\mu=M_\mu(\xi_F^*)(M_\mu(\mathcal I_{5,F})).
\]
Write $\delta_\mu=M_\mu(\delta_F)$. The equality $\beta\alpha=0$
gives $J_\mu\subseteq\ker\delta_\mu$, and hence a map
\[
\overline\delta_\mu:N_\mu/J_\mu\longrightarrow\mathscr Q_\mu.
\]

Throughout, all graph classes and Gysin maps use the ordinary
quotient-stack normalization of Definition~\ref{def:stable-graphs};
the displayed sources include their Tate twists.
All sources and tests commute with relabelling of
$F$; hence every map below is $\Sn_F$-equivariant, and by
Set-up~\ref{setup:standing} every injectivity or kernel statement
passes to the exact functors $M_\mu$ and to invariants under finite
groups of labelled graph automorphisms, such as $\langle t\rangle$.
The group of order eight generated by the pair reversals $(a\,b)$,
$(c\,d)$ and by $s$ projects onto $\mathscr D_F$ by the average with
positive loop reversals and negative pair exchange; this projector
leaves each pairing with a class of $\mathscr D_F$ unchanged and
retains the order $\ell_{ab}\wedge\ell_{cd}$, so the tests below
introduce no additional normalization factor.
\end{setup}

\begin{lemma}\label{lem:g5-double-loop-coordinate}
For every finite $F$, projection to the double-loop coordinate induces
a map $\operatorname{pr}_{\mathrm{dl}}:\mathscr Q_{5,F}\to \mathscr D_F$ satisfying
\[
 \operatorname{pr}_{\mathrm{dl}}\delta_F=q_F.
\]
\end{lemma}
\begin{proof}
Both contractions defining the double-loop coordinate are the two
nonseparating contractions in the compact row. Hence the projection
annihilates the complete separating image in the quotient, and on the
remaining coordinate it is exactly $(1-s^*)\nu_{ab}^*$.
\end{proof}

\begin{definition}\label{def:g5-genus-two-moments}
On $\Mbar_{2,\{q\}}$ let $\gamma_{\mathrm{F}},\gamma_{\mathrm{E}},\gamma_{\mathrm{H},q},\gamma_{\mathrm{H},\varnothing},\gamma_{\mathrm{G}}$ be the five ordinary
pure two-edge classes of
Theorem~\ref{thm:cited-polito-projected-presentation}(2).

For a finite set $B$ disjoint from $q$, put
$Y_B=\Mbar_{2,B\sqcup\{q\}}$, let $\pi_B:Y_B\to \Mbar_{2,\{q\}}$ forget
$B$, and put $\vartheta_B=\prod_{i\in B}\psi_i$.
Let $\mathcal N_B\subseteq H^4(Y_B)$ be the sum of the following spaces:
the images $j_{T*}H^2(\operatorname{dom}j_T)$ for all nonempty
$T\subseteq B$, with
\[
j_T:\Mbar_{0,T\sqcup\{q,x\}}\times \Mbar_{2,(B\setminus T)\sqcup\{y\}}
\longrightarrow Y_B;
\]
the spans of pure two-edge trees with exactly two rational vertices;
the spans of trees with a rational $q$-center and two elliptic leaves;
and $\psi_qH^2(Y_B)$.
For $T\subseteq B$, let $\zeta_T$ be the ordinary parallel class
with rational vertex carrying $q\sqcup T$ and elliptic vertex
carrying $B\setminus T$.
\end{definition}

\begin{proposition}\label{prop:g5-compact-moments}
There exists a rational Hodge morphism
$\Lambda:H^4(\Mbar_{2,\{q\}})\to\mathbb Q(-2)$ with
\[
 (\Lambda(\gamma_{\mathrm{F}}),\Lambda(\gamma_{\mathrm{E}}),\Lambda(\gamma_{\mathrm{H},q}),\Lambda(\gamma_{\mathrm{H},\varnothing}),\Lambda(\gamma_{\mathrm{G}}))
 =(-12,1,0,12,0).
\]
For any such $\Lambda$ and every finite $B$, define
$\Lambda_B(u)=\Lambda(\pi_{B*}(u\vartheta_B))$.
Then
\[
 \Lambda_B(\mathcal N_B)=0,\qquad
 \Lambda_B(\zeta_T)=|T|!(|B\setminus T|+1)!
 \quad(T\subseteq B).
\]
These maps commute with relabelling $B$ and transport of $q$.
\end{proposition}
\begin{proof}
\emph{The one-marked functional.}
Theorem~\ref{thm:cited-polito-projected-presentation}(2) gives independence of
the five pure classes. The prescribed values therefore define a
functional on their Tate span. A rational polarization splits off this
sub-Hodge structure, extending the functional by zero on its orthogonal
complement. The genus-one identities of
Proposition~\ref{prop:genus-three-picard-input}, applied on the two
genus-two divisor normalizations, give
\[
\psi_q\delta_{\rm irr}=\gamma_{\rm F}/6+2\gamma_{\rm E}+\gamma_{\rm H,q},
\qquad
\psi_q\delta_1=\gamma_{\rm H,q}/12+2\gamma_{\rm G}.
\]
The first double-loop coefficient is $8/(2\cdot2\cdot12)=1/6$:
the two loop normalizations each contribute $1/2$, whereas the final
graph has automorphism order eight. The two rational-tail choices
give $2\gamma_{\rm E}$. In the second identity the two unmarked
elliptic leaves give $2\gamma_{\rm G}$. Thus these are identities
with the ordinary graph normalizations. Their images under $\Lambda$
vanish, as does the expression for $\psi_q^2$ displayed in
Theorem~\ref{thm:cited-polito-projected-presentation}(2).
Theorem~\ref{thm:cited-divisor-generation} and
Proposition~\ref{prop:genus-three-picard-input} show that
$\psi_q,\delta_{\rm irr},\delta_1$ generate the one-marked Picard
group. Consequently $\Lambda(\psi_q H^2(\Mbar_{2,\{q\}}))=0$.

\emph{Weighted forgetting.}
For a rational tail carrying $T\ne\varnothing$, the factor
$\vartheta_B$ contains $|T|$ cotangent classes on a rational factor of
dimension $|T|-1$, hence annihilates its full $H^2$ pushforward. The same
dimension argument annihilates every two-rational-vertex tree class. On a
$q$-centered tree, weighted forgetting leaves a multiple of
$\gamma_{\rm G}$, which is annihilated by $\Lambda$. The cotangent identity
under forgetting differs from $\pi_B^*\psi_q$ by the same $q$-containing
tails, so $\Lambda_B(\psi_qH^2)=0$.

The parallel quotient has the same simultaneous edge-exchange stabilizer
before and after forgetting, so no additional factor is introduced.
Finally, on a compact genus-$h$ factor with $n_0$ retained markings,
Proposition~\ref{prop:external-stable-forgetting} gives
\[
\pi_*\!\left(\prod_{r=1}^m\psi_{z_r}\right)
=(2h-2+n_0)_m,
\]
where $(x)_m=x(x+1)\cdots(x+m-1)$. Indeed, each section correction
has its forgotten cotangent on a rigid three-pointed rational tail,
where it vanishes; the remaining factors are removed successively by
the projection formula. Applying this to the two factors of $\zeta_T$ gives
$|T|!(|B\setminus T|+1)!$ times $\gamma_{\rm E}$, proving the claim.
\end{proof}

\begin{definition}\label{def:g5-parallel-source}
For $h\geq3$ and a finite set $L$, put
\[
 \mathcal R^{\mathrm{par}}_h(L)=\bigoplus_{S\subseteq L}
 H^{11}(\Mbar_{1,S\sqcup\{u,v\}})^{\langle(uv)\rangle}(-2).
\]
The partner factor, carrying the unit class, is $\Mbar_{h-2,(L\setminus S)\sqcup\{u',v'\}}$.
Let $p_h:\mathcal R^{\mathrm{par}}_h(L)\to H^{15}(\Mbar_{h,L})$ be twice the ordinary Gysin
map from the quotient by simultaneous exchange $(uv)(u'v')$.
For $h=3$ the two possible odd K\"unneth placements on the equal-genus
product are retained.
Put $\mathcal R^{\mathrm{par}}_F=\mathcal R^{\mathrm{par}}_4(I)^t$, and let $\mathcal R^{\mathrm{par}}_{0,F}$ and $\mathcal R^{\mathrm{par}}_{+,F}$ be its
allocation subspaces with $S\cap\{c,d\}$ empty and nonempty.
Let $\operatorname{Sep}_{h,L}$ be the complete ordinary separating
one-edge Gysin image in $H^{15}(\Mbar_{h,L})$, with full degree-thirteen
coefficients, and put $B_{\mathrm{sep},F}=\operatorname{Sep}_{4,I}^t$.

For $A\subseteq I$ with $|A|\ge10$, put
$H_A=H^{11}(\Mbar_{1,A\sqcup\{p\}})(-2)$.
Let
\[
\rho_A:H^{11}(\Mbar_{1,A\sqcup\{u,v\}})^{(uv)}(-2)\longrightarrow H_A
\]
be rational-tail restriction collapsing $u,v$ to $p$.
For $A\subseteq S$, let $f_{S,A}:H_S\to H_A$ be induced by the
tenth exterior power of the augmentation-space map identifying
every label of $S\setminus A$ with $p$.
For $A\cap\{c,d\}\ne\varnothing$, define
\[
 \iota_A:\Mbar_{1,A\sqcup\{p\}}\times \Mbar_{2,(J\setminus A)\sqcup\{q\}}
 \to \Mbar_{3,J},\qquad
 \mathcal D_A=(1\otimes\Lambda_{J\setminus A})
                 \operatorname{pr}_{11,4}\iota_A^*.
\]
\end{definition}

\begin{proposition}\label{prop:g5-parallel-left-inverse}
For every finite $F$, each $\rho_A$ is an isomorphism. The formulas
\[
 \mathcal L_A(y)=
 \frac{\rho_A^{-1}\left(\mathcal D_A(y)-
 \sum_{i\in I\setminus A}f_{A\sqcup\{i\},A}
                      \mathcal D_{A\sqcup\{i\}}(y)\right)}
 {2(|J\setminus A|+1)!}
\]
define a map
$\mathcal L:\mathscr D_F\to \mathcal R^{\mathrm{par}}_{+,F}$ satisfying
\[
 \mathcal Lq_Fp_4|_{\mathcal R^{\mathrm{par}}_{+,F}}=\mathrm{id},\qquad
 \mathcal Lq_F(B_{\mathrm{sep},F})=0.
\]
Moreover, the map
\[
 e_F:\mathcal R^{\mathrm{par}}_F\to \mathscr Q_{5,F}/\delta_F(B_{\mathrm{sep},F}),\qquad
 r\mapsto[\delta_Fp_4(r)]
\]
has kernel $\mathcal R^{\mathrm{par}}_{0,F}$, and $\mathcal L\operatorname{pr}_{\mathrm{dl}}$
induces a left inverse for its restriction to $\mathcal R^{\mathrm{par}}_{+,F}$.
\end{proposition}
\begin{proof}
\emph{The hook restriction.}
On augmentation spaces the map identifying $u,v$ with $p$ has kernel
$\mathbb Q(e_u-e_v)$ and maps its swap-invariant complement
isomorphically onto the augmentation space on $A\sqcup\{p\}$.
The tenth exterior power decomposes into its invariant part and the
part containing $e_u-e_v$, on which the swap acts negatively.
Proposition~\ref{prop:eleven-hook-realizations} and
Lemma~\ref{lem:cited-eleven-hook-pullback} identify the invariant
restriction with $\rho_A$, proving it is an isomorphism.

\emph{The complete separating image.}
Theorems~\ref{thm:cited-low-odd-vanishing} and
\ref{thm:cited-thirteen-cohomology}, together with
Proposition~\ref{prop:eleven-hook-realizations}, reduce the full
degree-thirteen coefficients of a genus-three separating source to
three types: an elliptic $H^{13}$ tail; an elliptic $H^{11}$ tail
with any Picard coefficient on its partner; and an elliptic
$H^{11}$ center with two unit elliptic leaves. Indeed, the only
odd K\"unneth degrees are thirteen and eleven, and an $H^{13}$
class on any higher-genus factor is generated by elliptic-tail
Gysin classes. An outer flag on the unit side gives a
Picard-decorated tail. An outer positive-genus side attached to
the odd factor gives a centered path; an outer rational side
there gives an elliptic $H^{13}$ tail.
This also retains rational boundaries inside every compact coefficient.

Compare the decorated tail set $S$ with the test set $A$.
If $S=A$, a Picard-decorated tail has $(11,4)$ component
$-z\otimes\psi_q\eta$ from the bridge normal line; an $H^{13}$
tail has elliptic degree thirteen and does not contribute. If $S\subsetneq A$, the
internal separating Gysin raises the elliptic degree to at least
thirteen. If $S$ and $A$ are disjoint, the odd class is on the
second test factor. If $A\subsetneq S$, the second test factor
has a $q$-containing rational tail with its full degree-two
coefficient. These are the nested or disjoint possibilities for
the two genus-one sides in a stable tree. For a centered path,
a cut isolating a unit leaf places the odd class on the other factor; a cut
inside the decorated center leaves a rational $q$-center with
the two unit elliptic leaves. Additional rational subdivisions
give two-rational-vertex trees. The same statements apply after
expanding an elliptic $H^{13}$ coefficient into its rational-tail
Gysin generators.
Thus every surviving degree-four coefficient belongs to
$\mathcal N_{J\setminus A}$. Proposition~\ref{prop:g5-compact-moments}
proves $\mathcal D_A(\operatorname{Sep}_{3,J})=0$.

\emph{The parallel pullback and its moments.}
On a labelled normal-crossings chart, a node normalized in the
compact pullback of $p_h$ is a selected parallel edge or an
internal node of a vertex factor. For a selected edge its
normal class is $-(\psi_x+\psi_y)$, and the other parallel edge
becomes separating; this branch lies in the complete separating
image with its full coefficient. An internal nonseparating node
of the decorated elliptic factor gives genus-zero odd cohomology
and vanishes by Theorem~\ref{thm:cited-genus-zero-cycles}. Such a
node in the unit factor gives $p_{h-1}$ with both new labels on
that factor. An internal separating node can be nonseparating in
the glued curve only when it separates the two attaching flags.
Cutting it turns the two parallel edges into a separating path.
These cases exhaust the compact fiber product; distinct smoothing
parameters give coefficient one and retain all deeper degenerations.
Consequently, modulo $\operatorname{Sep}_{3,J}$,
\[
q_Fp_4(r)=p_3\bigl((1-s^*)H_{a,b}r\bigr),
\]
where $H_{a,b}$ places $a,b$ on the unit factor.
Neither selected parallel edge is a bridge, so a genus-one tail
in the test pullback must split off inside one factor. A cut
in the unit factor places the odd class on the second test factor. A cut in the
decorated factor must leave both attaching flags on its rational
complement; it therefore contributes only for $A\subseteq S$.
Its hook restriction is $f_{S,A}\rho_S$ and its other factor
is $\zeta_{S\setminus A}$. This treats both odd placements when
the two original vertices have genus one. In the exchanged term
the decorated vertex contains neither $c$ nor $d$, so the
necessary containment fails for every old-present $A$.
Base change and Proposition~\ref{prop:g5-compact-moments} now give
\[
\mathcal D_A(q_Fp_4(r_S))=
2|S\setminus A|!(|J\setminus S|+1)!\,f_{S,A}\rho_S(r_S).
\]
The augmentation maps satisfy $f_{T,A}f_{S,T}=f_{S,A}$ for
$A\subseteq T\subseteq S$.
The $|S\setminus A|$ summands in the subtraction have factorial
$d(d-1)!$ when $d=|S\setminus A|$; all proper supersets cancel, leaving
$2(|J\setminus A|+1)!\rho_A(r_A)$. This proves the left-inverse formula.

The factor two here is the factor in $p_h$: the simultaneous
edge-exchange quotient is unchanged by the rational tail cut, and
the bridge defining the cut is uniquely determined by its labelled
side, so it contributes no
further multiplicity.

\emph{Descent and the old-absent kernel.}
A selected separating bridge remains separating after a
nonseparating normalization, so
$\nu_{ab}^*\operatorname{Sep}_{4,I}\subseteq\operatorname{Sep}_{3,J}$.
This and the preceding vanishing prove
$\mathcal Lq_F(B_{\rm sep,F})=0$.
For $r_0\in\mathcal R^{\rm par}_{0,F}$, regard its coefficients
as an element of $\mathcal R^{\rm par}_5(F)$, placing $c,d$ on the
unit factor after pullback. Let $\xi_{cd}$ glue these two flags.
The genus-five instance of the
compact pullback formula gives
$\xi_{cd}^*p_5(r_0)-p_4(r_0)\in B_{\rm sep,F}$.
In the compact restriction row, all other coordinates of
$\alpha(p_5(r_0))$ are separating. Therefore
$\beta\alpha=0$ from Proposition~\ref{prop:compact-restriction-row}
gives $\delta_F(\xi_{cd}^*p_5(r_0))=0$ in $\mathscr Q_{5,F}$,
and hence $e_F(r_0)=0$.
Conversely, if $e_F(r)=0$, Lemma~\ref{lem:g5-double-loop-coordinate}
and the left-inverse formula
force every old-present coordinate of $r$ to vanish, so $r\in
\mathcal R^{\rm par}_{0,F}$.
\end{proof}

\begin{theorem}[Hodge integrals
{\cite[Theorem 1 and Section 0.5]{faberpandharipande2003}}]
\label{thm:cited-lambda-g-integrals}
Let $g\geq1$, $n\geq1$, and $d_i\geq0$ satisfy
$\sum_i d_i=2g+n-3$. With $\lambda_g=c_g(\pi_*\omega_\pi)$, put
\[
b_g=\int_{\Mbar_{g,1}}\lambda_g\psi_1^{2g-2}.
\]
Then
\[
\int_{\Mbar_{g,n}}\lambda_g\prod_{i=1}^n\psi_i^{d_i}
=\binom{2g+n-3}{d_1,\ldots,d_n}b_g,
\qquad
1+\sum_{g\geq1}b_gt^{2g}=\frac{t/2}{\sin(t/2)}.
\]
In particular, $b_1=1/24$ and $b_2=7/5760$.
\end{theorem}

\begin{definition}\label{def:g5-auxiliary-picard-source}
Use the summands and maps of Definition~\ref{def:ordinary-summands}
at $(4,I)$. Define the following sub-sums, over every allocation of $I$:
$\mathcal D_F=\mathsf D_{4,I}\otimes\Pmot$, the elliptic $H^{13}$
tails $H^{13}(\Mbar_{1,A\cup\{p\}})(-1)$ with genus-three unit
partners; $\mathcal T_F=\mathsf T_{4,I}\otimes\Pmot$, the
centered-path source
\[
\bigoplus_{A\sqcup B\sqcup C=I}
H^{11}(\Mbar_{1,A\cup\{p_1,p_2\}})(-2)
\otimes H^0(\Mbar_{1,B\cup\{q_1\}})
\otimes H^0(\Mbar_{2,C\cup\{q_2\}})
\]
of paths with elliptic $H^{11}$ center and unit leaves of genera one
and two; $\mathcal E_F\subseteq\mathsf W_{4,I}\otimes\Pmot$, the
summands whose partner coefficient is a positive separating divisor
of the genus-three partner, which by composition of Gysin maps are
the endpoint paths of genera $(1,h,3-h)$, $h=1,2$, with $H^{11}$ at
the first endpoint; and
$\mathcal V_F\subseteq\mathsf W_{4,I}\otimes\Pmot$, the summands
whose partner coefficient lies in
$\langle\delta_{\mathrm{irr}},\psi_i:i\in I\setminus A\rangle$, the
elliptic $H^{11}$ tails whose genus-three partner is decorated by
$\delta_{\mathrm{irr}}$ or an external $\psi_i$; the attaching
cotangent is excluded from the last family. Let
$\mathscr U_F\subseteq N_{5,F}$ be the $t$-invariant part of
$\Omega_{4,I}(\mathcal D_F\oplus\mathcal T_F\oplus\mathcal E_F\oplus\mathcal V_F)$.
Put $\mathscr Q^{\mathrm{Pic}}_F=\mathscr Q_{5,F}/\delta_F(\mathscr U_F)$.

For $A\subseteq I$ meeting $\{c,d\}$, put $B=I\setminus A$, $k=|B|$,
and choose fresh attaching flags $p,q$. Define
\[
 E_A=\Mbar_{1,A\sqcup\{p\}},\qquad Y_A=\Mbar_{2,B\sqcup\{q,a,b\}},
 \qquad v_A:Y_A\to \Mbar_{3,B\sqcup\{q\}},
\]
\[
 i_A:E_A\times \Mbar_{3,B\sqcup\{q\}}\to \Mbar_{4,I},\qquad
 j_A:E_A\times Y_A\to \Mbar_{3,J}.
\]
The map $v_A$ glues $a,b$, and $i_A,j_A$ glue $p,q$.
On the genus-three partner put
\[
 Z_B=\langle\kappa_1,\psi_q,\delta_{0,T}:T\subseteq B,\ |T|\ge2\rangle.
\]
Define
\[
 \mathcal R^{\mathrm{Pic}}_F=
 \left(\bigoplus_{\substack{A\subseteq I,\ A\cap\{c,d\}\ne\varnothing\\
                             |I\setminus A|\le3}}
 H^{11}(E_A)(-1)\otimes Z_B\right)^t,
 \qquad
 \Phi^{\mathrm{Pic}}_F((z_A\otimes\eta_A)_A)
       =\sum_A i_{A*}(z_A\otimes\eta_A).
\]
For $\theta\in H^{2k+8}(Y_A)$ define
\[
 \mathcal T_A^\theta(y)=
 \left(1\otimes\left[u\mapsto\int_{Y_A}u\theta\right]\right)
       \operatorname{pr}_{11,4}j_A^*y.
\]
The original
divisor $\eta_A$ is on genus three; its tested pullback is $v_A^*\eta_A$.
\end{definition}

\begin{lemma}\label{lem:g5-basic-hodge-moments}
On every pointed genus-two space let $\lambda_i=c_i(\pi_*\omega_\pi)$.
The pullback of $\lambda_1\lambda_2$ to every irreducible or positive separating normalization
is zero, and it pulls back under forgetting markings. Put
\[
 I_0=\int_{\Mbar_{2,\{q\}}}\lambda_1\lambda_2\psi_q=\frac1{2880},\qquad
 \mathcal J_n(d_1,\ldots,d_n)=\int_{\Mbar_{2,[n]}}\lambda_1\lambda_2\prod_i\psi_i^{d_i}.
\]
With omitted exponents zero, the following identities hold in their
indicated ranges:
\[
 \begin{aligned}
 \mathcal J_n(n)&=I_0 &&(n\ge1),\\
 \mathcal J_n(n-1,1)&=(n+1)I_0 &&(n\ge2),\\
 \mathcal J_n(n-2,2)&=\left(\frac{n(n+1)}2-2\right)I_0 &&(n\ge2),\\
 \mathcal J_n(n-2,1,1)&=n(n+1)I_0 &&(n\ge3).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
\emph{Hodge restrictions.}
Write $\mathbb E_h$ for the genus-$h$ Hodge bundle.
The residue sequence on a nonseparating normalization is
$0\to\mathbb E_1\to\nu^*\mathbb E_2\to\mathcal O\to0$; hence
$\nu^*\lambda_1=\lambda:=c_1(\mathbb E_1)$ and $\nu^*\lambda_2=0$. On a positive
separating normalization the Hodge bundle is the direct sum of the two
elliptic Hodge lines. Each line pulls back from $\Mbar_{1,1}$,
so its first Chern class has square zero. Thus
$(\lambda_1\lambda_2)|_{\rm irr}=(\lambda_1\lambda_2)|_{\rm sep}=0$.

\emph{The one-point integral.}
Writing $D_0$ for the rational-tail divisor sum and $D_1$ for the positive
separating divisor sum, Proposition~\ref{prop:genus-three-picard-input}
and Theorem~\ref{thm:genus-three-ample-cited} give
\[
5\kappa_1=5\sum_i\psi_i+\delta_{\rm irr}-5D_0+7D_1,\qquad
\kappa_1=12\lambda_1-\delta_{\rm irr}-D_0-D_1+\sum_i\psi_i.
\]
Subtracting these expressions for $5\kappa_1$ yields
$60\lambda_1=6\delta_{\rm irr}+12D_1$. Hence
$10\lambda_1=\delta_{\rm irr}+2D_1$ and
$\kappa_1=\sum_i\psi_i+2\lambda_1-D_0+D_1$.
Pairing the first identity with $\lambda_2\psi_q$ gives
\[
10I_0=2\left(\int_{\Mbar_{1,\{q,u\}}}\lambda\psi_q\right)
          \left(\int_{\Mbar_{1,\{v\}}}\lambda\right)
       =2(1/24)^2.
\]
The two genus-one integrals are
Theorem~\ref{thm:cited-lambda-g-integrals} with respectively
exponents $(1,0)$ and $(0)$. There is no factor $1/2$ because
$q$ distinguishes the two factors.
Thus $I_0=1/2880$.

\emph{Forgetting recursions.}
Forgetting preserves the Hodge bundle: contracting unstable rational
components does not change regular differentials. Under forgetting
one mark, Proposition~\ref{prop:external-stable-forgetting} gives
$\psi_i=f^*\psi_i+D_{it}$,
$D_{it}^2=-f^*\psi_iD_{it}$, and $\psi_tD_{it}=0$; also
$f_*\psi_t=2g-2+n$. Since $\lambda_1\lambda_2$ pulls back, these
are the string and dilaton recursions. Repeated string gives
$\mathcal J_n(n)=I_0$; one dilaton gives
$\mathcal J_n(n-1,1)=(n+1)I_0$; the base value at $n=2$ and the
string increment $n$ give
$\mathcal J_n(n-2,2)=(n(n+1)/2-2)I_0$; two dilaton steps give
$\mathcal J_n(n-2,1,1)=n(n+1)I_0$.
\end{proof}

\begin{definition}\label{def:g5-node-test}
For the sets in Definition~\ref{def:g5-auxiliary-picard-source}, with
no restriction on $k$, put
\[
 b_k=\frac{4(k+7)}{3(3k^2+15k+14)},\quad
 a_k=-k(k+4)b_k-2(k+2),\quad e_k=b_k+\frac23,
\]
\[
 \theta_{\psi,B}=\lambda_1\lambda_2\psi_q^k\left(
 a_k\psi_q+b_k\sum_{i\in B}\psi_i+\psi_a+\psi_b
 -\frac43D_{ab}+e_k\sum_{i\in B}D_{abi}\right).
\]
Here $D_T=\delta_{0,T}$ on $Y_A$; subscripts list sets of markings.
Put
\[
 \mathcal W_F=\left(\bigoplus_{A\cap\{c,d\}\ne\varnothing}
                   H^{11}(E_A)(-2)\right)^t,\qquad
 \Phi_{\psi,F}((z_A)_A)=\sum_Ai_{A*}(z_A\otimes\psi_q),
\]
and let $\mathcal T^\psi=(\mathcal T_A^{\theta_{\psi,B}})_A$.
\end{definition}

\begin{proposition}\label{prop:g5-node-left-inverse}
For every finite $F$,
\[
 \mathcal T^\psi q_F(\mathscr U_F)=0,\qquad
 \mathcal T^\psi q_F\Phi_{\psi,F}=-\frac1{1080}\mathrm{id}_{\mathcal W_F}.
\]
Consequently $-1080\mathcal T^\psi\operatorname{pr}_{\mathrm{dl}}$
induces a left inverse for
$\mathcal W_F\to \mathscr Q^{\mathrm{Pic}}_F$, $z\mapsto[\delta_F\Phi_{\psi,F}(z)]$.
\end{proposition}
\begin{proof}
\emph{The local moments.}
For rational numbers $\alpha_0,\beta_0,\chi_0,\epsilon_0$, put
\[
L_0=\alpha_0\psi_q+\beta_0\sum_{i\in B}\psi_i+\psi_a+\psi_b
       +\chi_0D_{ab}+\epsilon_0\sum_{i\in B}D_{abi},
\qquad
[D]_0=I_0^{-1}\int_{Y_A}\lambda_1\lambda_2\psi_q^{k+1}D L_0
\]
for a divisor $D$ on $Y_A$, and put
$\Xi=\psi_a+\psi_b-\sum_{\varnothing\ne S\subseteq B}(D_{aS}+D_{bS})$.
Lemma~\ref{lem:g5-basic-hodge-moments} gives
\[
\begin{aligned}
[\psi_q]_0={}&\alpha_0+k(k+4)\beta_0+2(k+4)+\chi_0,\\
[\psi_i]_0={}&(k+4)\alpha_0+
 \bigl((k-\tfrac12)(k+3)(k+4)-2\bigr)\beta_0\\
 &+2(k+3)(k+4)+(k+3)\chi_0+\epsilon_0,\\
[D_{ab}]_0={}&\alpha_0+k(k+3)\beta_0-(k+3)\chi_0+k\epsilon_0,\\
[D_{abi}]_0={}&\beta_0+2+\chi_0-\epsilon_0,\\
[\Xi]_0={}&8\bigl(\alpha_0+k(k+4)\beta_0+2(k+2)\bigr).
\end{aligned}
\]
Here $i\in B$ in the indexed rows. To see the boundary coefficients,
on $D_{ab}$ the two new cotangents vanish and its normal class is
$-\psi_v$ on the genus-two factor. Each $D_{abi}$ restricts there
to $D_{vi}$, contributing one. On $D_{abi}$ the rational factor is
$\Mbar_{0,4}$; its four contributions from $\psi_i,\psi_a+\psi_b,
D_{ab},D_{abi}$ are $\beta_0,2,\chi_0,-\epsilon_0$.
For the last row the contribution of $\psi_a+\psi_b$ is
\[
2(k+4)\alpha_0+2k(k+3)(k+4)\beta_0
 +3(k+3)(k+4)-4+2k\epsilon_0.
\]
The $2k$ tails with $|S|=1$ each contribute
$\alpha_0+(k+3)(k-1)\beta_0+k+3+\epsilon_0$.
The $k(k-1)$ tails with $|S|=2$ each contribute $2\beta_0+1$.
For larger $S$, the degree on the rational factor is below its dimension. Subtraction gives
the row for $\Xi$.

Specialize to $\alpha_0=a_k,\beta_0=b_k,\chi_0=-4/3,
\epsilon_0=e_k$, and denote the resulting bracket by $[D]_\psi$.
The $D_{abi}$ and $\Xi$ rows vanish by the definitions of $e_k,a_k$.
The $D_{ab}$ row reduces to $-4-3\chi_0=0$, and the $\psi_i$ row
reduces to
$-(3k^2+15k+14)b_k/2+2(k+7)/3=0$. The remaining row is
\[
[\psi_q]_\psi=4-\frac43=\frac83.
\]
This also covers $k=0$, when the indexed rows are absent.

\emph{The endpoint boundary.}
Theorem~\ref{thm:cited-nonseparating-divisor-pullbacks} gives
\[
v_A^*\delta_{\rm irr}
=\delta_{\rm irr}^{Y_A}-(\psi_a+\psi_b)
 +\sum_{\text{separating types splitting }a\text{ from }b}\delta_{\rm type}.
\]
The irreducible and positive separating terms are annihilated by
$\lambda_1\lambda_2$. A rational tail containing $q$ and exactly
one new flag has dimension at most $k$, so $\psi_q^{k+1}$ restricts to zero there.
The remaining terms are precisely $-\Xi$, and hence
$[v_A^*\delta_{\rm irr}]_\psi=0$.
For $C\subseteq B$, the rational factor of $D_{abC}$ has
dimension $|C|$. Only $|C|=0,1$ can contribute with the single divisor factor in
$L_\psi=L_0|_{(a_k,b_k,-4/3,e_k)}$, and those are the two zero
boundary rows above. The rational factor of $D_{qabC}$ has
dimension $|C|+1$. If $C\ne B$, $\psi_q^{k+1}$ restricts to zero there; if
$C=B$, every term of $L_\psi$ restricts to that rational factor,
and the total degree is $k+2>k+1$. Thus both families vanish.

\emph{All compact allocations.}
The selected ordinary edges are bridges and remain separating under
degeneration. Thus $\nu_{ab}$ cuts an internal node of one source
factor with transverse coefficient one. Cutting the decorated
elliptic factor gives zero odd cohomology on genus zero. In a common
refinement with $j_A$, an original edge internal to $E_A$ raises its
odd degree from at least eleven to at least thirteen; an odd factor
outside $E_A$ cannot supply its degree eleven. Consequently a surviving
decorated allocation $A'$ contains $A$. An exchanged branch has
both $c,d$ outside its decorated factor, so none survives.
For an endpoint source with $S=A'\setminus A\ne\varnothing$, the
intervening rational factor has markings $S,q$ and its original
attaching flag, and dimension $|S|-1\le k-1$. The restriction of
$\psi_q^k$ to this factor is zero. For $A'=A$, stability excludes an intervening unmarked
rational tree with two attachments, and the bridges coincide.
An $H^{13}$ endpoint then has elliptic degree thirteen and does not contribute. An
$H^{11}$ endpoint contributes $-z_A\otimes\psi_q v_A^*\eta_A$.
The external cotangents and irreducible divisor vanish by the
local rows. The two cuts of an endpoint path give a positive divisor
and either $D_{abC}$ or $D_{qabC}$, whose pairings have already been shown to vanish.

A centered path has an intervening rational factor with markings
$S,q$ and two leaf attachments, of dimension $|S|$. Only $S=B$
can survive $\psi_q^k$. Then the original decorated factor carries
all of $I$. Cutting the genus-two leaf leaves two elliptic leaves,
on which $\lambda_1\lambda_2$ vanishes. Cutting the genus-one leaf
leaves a rigid rational $ab$ leaf and a genus-two leaf. The $q$ and
$B$ cotangents lie on the dimension-$k$ center, the $a,b$ cotangents
are zero, $D_{ab}$ is minus the attaching cotangent on the center,
and $D_{abi}$ restricts to a boundary divisor on the center.
Therefore every term of $L_\psi$ lies on the center, and
$\psi_q^kL_\psi$ has degree $k+1$ there. Thus the remaining
compact centered term vanishes, including $k=0$.

\emph{The node scalar and descent.}
Only the matching tail decorated by the node cotangent class contributes, with value
$-z_A\int_{Y_A}\theta_{\psi,B}\psi_q^2
=-(8/3)I_0z_A=-z_A/1080$.
Nonempty decorated marking sets distinguish the ordinary graph vertices;
the new pair distinguishes a lowered leaf. Their transverse
coefficients are one, and by Set-up~\ref{setup:g5-detector-row} the
order-eight projector onto $\mathscr D_F$ introduces no additional
normalization factor. Lemma~\ref{lem:g5-double-loop-coordinate} gives
the claimed left inverse on the full quotient.
\end{proof}

\begin{definition}\label{def:g5-picard-tests}
Assume $k=|B|\le3$. Let $\mathcal C_B$ have coordinates $x_T$ for
two-element subsets of $B$ and $y_U$ for three-element subsets.
For a vector of these coordinates define
\[
 X=\sum_Tx_T,\quad Y=\sum_Uy_U,\quad
 X_i=\sum_{T\ni i}x_T,\quad Y_i=\sum_{U\ni i}y_U,
\]
\[
 d_H=3k^2+15k+14,\quad m_H=(k^2+7k+14)/2,\quad
 S_H=\frac{6(Y-(k+2)X)}{d_H},
\]
\[
 r_i=\frac{-X-(k+3)X_i+Y_i-(k+4)S_H}{m_H},\qquad
 a_0=-(k+4)S_H-X,
\]
\[
 L_H=a_0\psi_q+\sum_{i\in B}r_i(\psi_i+D_{abi})
           +\sum_Tx_TD_T+\sum_Uy_UD_U,\qquad
 \theta_{H,B}(x,y)=\lambda_1\lambda_2\psi_q^kL_H.
\]
Define a second test by the rational coefficients
\[
 \begin{gathered}
 d_\lambda=21k^2+105k+50,\quad b_\lambda=-28(k+3)/d_\lambda,\quad
 c_\lambda=-19/7-(5k/14)b_\lambda,\quad e_\lambda=b_\lambda+2+c_\lambda,\\
 f_\lambda=56/25,\quad h_\lambda=96/25-(k/2)b_\lambda,\quad
 a_\lambda=-16/5-k(k+4)b_\lambda-2(k+4)-c_\lambda,
 \end{gathered}
\]
\[
 \begin{aligned}
 L_\lambda={}&a_\lambda\psi_q+b_\lambda\sum_{i\in B}\psi_i
                  +\psi_a+\psi_b+c_\lambda D_{ab}
                  +e_\lambda\sum_{i\in B}D_{abi}\\
 &+f_\lambda E_\varnothing+(b_\lambda+f_\lambda)\sum_{i\in B}E_i
                  +h_\lambda(E_a+E_b),\qquad
 \theta_{\lambda,B}=\lambda_2\psi_q^{k+1}L_\lambda.
 \end{aligned}
\]
Here $E_S$ is the genus-one/genus-one separating divisor with one
side carrying $S$; complementary descriptions designate the same
divisor and are counted once. Put
$\eta_B^0=\kappa_1+\sum_{T\subseteq B,\ |T|\ge2}\delta_{0,T}\in Z_B$.
Let $\mathcal K_F\subseteq\mathcal R_F^{\mathrm{Pic}}$ have
each divisor coefficient in $\langle\psi_q,\eta_B^0\rangle$,
and let $\mathcal R_{F,\psi}^{\mathrm{Pic}}$ be the subspace with divisor coefficient in the span of $\psi_q$.
\end{definition}

\begin{proposition}\label{prop:g5-picard-injection}
For every finite $F$, the families
$\mathcal T^H=(\mathcal T_A^{\theta_{H,B}(x,y)})_{A,(x,y)}$
and $\mathcal T^\lambda=(\mathcal T_A^{\theta_{\lambda,B}})_A$
annihilate $q_F(\mathscr U_F)$ and induce maps on $\mathscr Q^{\mathrm{Pic}}_F$.
On the source $\mathcal R_F^{\mathrm{Pic}}$,
\[
 \ker(\mathcal T^Hq_F\Phi_F^{\mathrm{Pic}})=\mathcal K_F.
\]
The family $\mathcal T^\lambda q_F\Phi_F^{\mathrm{Pic}}$ is diagonal
in $A$, is zero on $\mathcal R_{F,\psi}^{\mathrm{Pic}}$, and has
value $z_A/75$ on a coefficient $z_A\otimes\eta_B^0$.
In particular the map
\[
 \mathcal R_F^{\mathrm{Pic}}\longrightarrow \mathscr Q^{\mathrm{Pic}}_F,\qquad
 r\longmapsto[\delta_F\Phi_F^{\mathrm{Pic}}(r)]
\]
is injective.
\end{proposition}
\begin{proof}
\emph{The first family annihilates the auxiliary classes.}
For a divisor $D$ on $Y_A$, put
\[
[D]_H=I_0^{-1}\int_{Y_A}\theta_{H,B}(x,y)\psi_qD.
\]
Summing the defining numerators of $r_i$, using
$\sum_iX_i=2X$, $\sum_iY_i=3Y$, and
$m_H+k(k+4)=d_H/2$, gives $\sum_i r_i=S_H$.
Boundary restriction and Lemma~\ref{lem:g5-basic-hodge-moments} now give
\[
\begin{aligned}
[\psi_q]_H=[D_{ab}]_H&=a_0+(k+4)S_H+X=0,\\
[D_{abi}]_H&=r_i-r_i=0,\\
[\psi_i]_H&=-(k+4)S_H-X-(k+3)X_i+Y_i-m_Hr_i=0.
\end{aligned}
\]
For the last row, a pair divisor not containing $i$ contributes
$(k+3)x_T$, a pair containing $i$ contributes zero, and a triple
containing $i$ contributes $y_U$; the other triple terms vanish by
dimension. The cotangent terms contribute
\[
(k+4)a_0+(k+3)(k+4)S_H
 -\left(\frac{(k+3)(k+4)}2+2\right)r_i,
\]
and the $D_{abi}$ correction adds $r_i$. These are all the terms
in the displayed row.

Use the full irreducible pullback $v_A^*\delta_{\rm irr}$ of
Theorem~\ref{thm:cited-nonseparating-divisor-pullbacks}, as in the
proof of Proposition~\ref{prop:g5-node-left-inverse}. Its irreducible and
positive terms are annihilated by $\lambda_1\lambda_2$, and its
$q$-containing rational tails by $\psi_q^{k+1}$. For the remaining
class $\Xi$ defined there, the cotangent and $D_{abi}$ terms contribute
$8(a_0+(k+4)S_H)$. Each pair correction contributes $8x_T$:
the contribution $2(k+3)x_T$ of $\psi_a+\psi_b$ loses
$2(k-2)x_T$ from disjoint singleton tails and $2x_T$ from
the two tails with subset $T$. Triple corrections contribute zero.
Thus $[\Xi]_H=8(a_0+(k+4)S_H+X)=0$.
For $D_{abC}$ only $|C|\le1$ can contribute; these are the two
zero boundary rows. For $D_{qabC}$ the cotangent power at $q$ vanishes for every
proper $C\subset B$. If $C=B$, all terms of $L_H$, including its
pair and triple divisors, lie on the rational factor of dimension
$k+1$, where $\psi_q^{k+1}L_H$ vanishes.

The common-refinement argument of
Proposition~\ref{prop:g5-node-left-inverse} therefore applies to all
endpoint families. For centered paths the only additional case has
all original markings on the decorated center. The cut giving two
elliptic leaves is annihilated by $\lambda_1\lambda_2$. For the cut giving
a rigid rational $ab$ leaf, each added $D_T,D_U$ has rational side
contained in $B$, so it restricts to the rational center or to zero.
It cannot include the positive-genus leaf. Thus all of $L_H$ lies
on the dimension-$k$ center and $\psi_q^kL_H=0$ there.
It follows that $\mathcal T^Hq_F$ annihilates every summand of
$\mathscr U_F$, and that its Picard evaluation is diagonal in $A$,
with matching value $-I_0z_A[v_A^*\eta_A]_H$.

\emph{The first kernel.}
For a pair $T=\{i,j\}\subseteq B$, restriction to its rigid rational
tail gives
\[
[D_T]_H=a_0+(k+3)(S_H-r_i-r_j)-(k+3)x_T
 +\sum_{\substack{|T'|=2\\T'\cap T=\varnothing}}x_{T'}
 +\sum_{\substack{|U|=3\\U\supset T}}y_U.
\]
The normal class gives $-(k+3)x_T$, disjoint pairs give two rigid
tails, and containing triples give a rigid tail on the contracted
core. All crossing cases are incompatible. On a triple $U$ the
rational factor is $\Mbar_{0,4}$, giving
\[
[D_U]_H=\sum_{i\in U}r_i+\sum_{\substack{T\subset U\\|T|=2}}x_T-y_U.
\]
The terms are its cotangents, boundary points, and normal class.
There are no tail columns for $k=0,1$. For $k=2$, writing $x$
for the only pair parameter gives $S_H=-3x/7$, $r_i=-3x/14$,
$a_0=11x/7$, and $[D_B]_H=-24x/7$. For $k=3$, put
$y=y_B$. Substitution yields
\[
[D_T]_H=\frac{308y+94X-2064x_T}{473},\qquad
[D_B]_H=\frac{28X-40y}{43}.
\]
On the two-dimensional space $X=y=0$ the pair part is
$-48/11$ times the identity. On equal pair parameters
$x_{12}=x_{13}=x_{23}=x$ and triple parameter $y$, the matrix is
\[
\frac1{43}\begin{pmatrix}-162&28\\84&-40\end{pmatrix},
\qquad \det=\frac{96}{43}.
\]
This proves invertibility of the full labelled tail matrix.

Logarithmic dualizing differentials identify $v_A^*\kappa_1$
with the logarithmic $\kappa_1$ on $Y_A$; also
$v_A^*\psi_q=\psi_q$ and $v_A^*\delta_{0,T}=D_T$ for $T\subseteq B$.
The genus-two Picard relation from
Lemma~\ref{lem:g5-basic-hodge-moments} gives
\[
[v_A^*\kappa_1]_H=-\sum_{\substack{T\subseteq B\\|T|\ge2}}[D_T]_H.
\]
Indeed, $\lambda_1^2\lambda_2$ is pulled back from a
codimension-four class on the three-dimensional unmarked genus-two
space, and vanishes. Positive boundary terms vanish as above.
The external and node cotangents vanish, the $q$-tails and $abC$
tails have already been shown to have zero pairing, and the full irreducible-pullback
equation cancels the new cotangents with the one-new-flag tails.
Only the negative sum of the base rational tails remains.
Consequently, for vector coefficients
$z_\kappa\kappa_1+z_\psi\psi_q+\sum_Tz_T\delta_{0,T}$, all first
tests vanish exactly when $z_T=z_\kappa$ for every $T$.
Together with the zero node column this is precisely $\mathcal K_F$.

\emph{The second family and its positive boundary terms.}
Put
\[
m_\lambda=k+4,\qquad
X_\lambda=a_\lambda+k(k+4)b_\lambda+2(k+4)+c_\lambda,\qquad
[D]_\lambda=5760\int_{Y_A}\lambda_2\psi_q^{k+2}L_\lambda D.
\]
Theorem~\ref{thm:cited-lambda-g-integrals} gives coefficient $7$ for
a genus-two factor and coefficient $5760(1/24)^2=10$ for two
genus-one factors. In particular $\lambda_2$ restricts to
$\lambda_1'\lambda_1''$ on a positive normalization; those
contributions must be included. Restriction gives the following table:
\[
\begin{aligned}
[\psi_q]_\lambda={}&7X_\lambda+10f_\lambda,\\
[\psi_i]_\lambda={}&7\bigl[m_\lambda a_\lambda+
 (k-\tfrac12)m_\lambda(m_\lambda-1)b_\lambda
 +2m_\lambda(m_\lambda-1)\\
 &\hspace{25mm}+(m_\lambda-1)c_\lambda+e_\lambda\bigr]
 +10\bigl[(m_\lambda-1)f_\lambda+(b_\lambda+f_\lambda)\bigr],\\
[D_{ab}]_\lambda={}&7\bigl[a_\lambda+k(m_\lambda-1)b_\lambda
 -(m_\lambda-1)c_\lambda+ke_\lambda\bigr]+10f_\lambda,\\
[D_{abi}]_\lambda={}&7(b_\lambda+2+c_\lambda-e_\lambda),\\
[E_\varnothing]_\lambda={}&10\bigl[a_\lambda+k(m_\lambda-1)b_\lambda
 +2(m_\lambda-1)+c_\lambda\\
 &\hspace{25mm}-(m_\lambda-2)f_\lambda
 +k(b_\lambda+f_\lambda)+2h_\lambda\bigr],\\
[E_i]_\lambda={}&10\bigl(b_\lambda-(b_\lambda+f_\lambda)+f_\lambda\bigr),\\
[E_a]_\lambda+[E_b]_\lambda={}&20(1-h_\lambda+f_\lambda).
\end{aligned}
\]
The cotangent entries are the multinomial integrals on the surviving
genus-two factor. The $D_{ab}$ and $D_{abi}$ entries use the rigid
tail and $\Mbar_{0,4}$ normalizations as in the node calculation,
now with the genus-two coefficient $7$. Their positive intersections
and those of the cotangents give the terms with coefficient $10$.
In the $E_\varnothing$ row its normal class contributes
$-10(m_\lambda-1)f_\lambda$. There is also a branch with all
markings on a rational component, contributing $+10f_\lambda$;
together these give $-10(m_\lambda-2)f_\lambda$.
The intersections with $E_i,E_a,E_b$ contribute
$10k(b_\lambda+f_\lambda)$ and $20h_\lambda$.
Each is a product of two marked genus-one Hodge integrals
(counting the self-incidence of the unmarked elliptic side once).

For the full irreducible pullback of
Theorem~\ref{thm:cited-nonseparating-divisor-pullbacks}, retain the
persistent normal, the one-new-flag rational tails, and the positive
splitting branches. To make their signs explicit, the class $\Xi$ from
the node proof has bracket
\[
[\,\Xi\,]_\lambda
=7\bigl(8a_\lambda+8k(k+4)b_\lambda+16k+36\bigr)
 +60f_\lambda+20h_\lambda.
\]
Indeed, the two new cotangents contribute
\[
\begin{aligned}
[\psi_a+\psi_b]_\lambda
={}&7\bigl(2m_\lambda a_\lambda
 +2k m_\lambda(m_\lambda-1)b_\lambda
 +3m_\lambda(m_\lambda-1)+2ke_\lambda\bigr)\\
 &+20(m_\lambda-1)f_\lambda+20h_\lambda.
\end{aligned}
\]
Each of the $2k$ singleton rational tails contributes
$7(a_\lambda+(k-1)(k+3)b_\lambda+k+3+e_\lambda)+10f_\lambda$;
each of the $k(k-1)$ pair tails contributes $7(1+2b_\lambda)$;
larger tails vanish by dimension. Their subtraction gives the
displayed $\Xi$ bracket. The only positive splitting sides
that can receive the remaining divisor degree are $\{a\}$ and
$\{b\}$. Consequently
\[
\begin{aligned}
[v_A^*\delta_{\rm irr}]_\lambda
 &=-[\Xi]_\lambda+[E_a]_\lambda+[E_b]_\lambda\\
 &=-7\bigl(8a_\lambda+8k(k+4)b_\lambda+16k+36\bigr)
   -40f_\lambda-40h_\lambda+20 .
\end{aligned}
\]
Substituting the coefficients gives
\[
\begin{gathered}
X_\lambda=-16/5,\qquad
[\psi_q]_\lambda=[\psi_i]_\lambda=[D_{abi}]_\lambda
 =[E_i]_\lambda=0,\\
[D_{ab}]_\lambda+[E_\varnothing]_\lambda=0,\qquad
[v_A^*\delta_{\rm irr}]_\lambda=0.
\end{gathered}
\]

The complete pullback of an endpoint divisor with elliptic
side marked by $C\subseteq B\sqcup\{q\}$ is $D_{abC}+E_C$.
If $q\in C$, its rational part has dimension at most $k+1$
and its elliptic part has dimension at most $k+2$ with one
Hodge class; both terms are annihilated by $\psi_q^{k+2}$.
If $q\notin C$ and $|C|\ge2$, the side away from $q$ needs
at least two further divisor degrees, while $L_\lambda$ supplies
one. The cases $C=\varnothing,\{i\}$ are the cancellations
in the table. This proves all endpoint vanishings.

\emph{The kappa scalar.}
Restriction to the remaining base rational tails gives
\[
[D_T]_\lambda=
\begin{cases}
7\bigl(-3(k+2)b_\lambda-2\bigr),&|T|=2,\\
21b_\lambda,&|T|=3,\\
0,&|T|\ge4 .
\end{cases}
\]
For a pair, its rigid tail removes its two cotangents.
The remaining genus-two terms and its intersection with
$E_\varnothing$ give
\[
7\bigl(a_\lambda+(k-2)(k+3)b_\lambda+2(k+3)+c_\lambda\bigr)
 +10f_\lambda
=7X_\lambda+10f_\lambda+7\bigl(-3(k+2)b_\lambda-2\bigr).
\]
The node row is zero, giving the first value. For a triple,
only its three rational cotangents have top degree on $\Mbar_{0,4}$,
giving $21b_\lambda$; larger tails vanish by dimension. Apply the full genus-two relation
$\kappa_1=\sum\psi_i+2\lambda_1-D_0+D_1$.
The zero rows just proved remove the old cotangents, node
cotangent and endpoint pairs; the full irreducible equation
removes the one-new-flag terms. Since
$[\lambda_1]_\lambda=2X_\lambda$ by
Lemma~\ref{lem:g5-basic-hodge-moments}, the remaining terms are
\[
[v_A^*\kappa_1]_\lambda
=2([E_\varnothing]_\lambda+[E_a]_\lambda+[E_b]_\lambda)
 +4X_\lambda-\sum_{\substack{T\subseteq B\\|T|\ge2}}[D_T]_\lambda .
\]
The positive rows simplify to
$[E_\varnothing]_\lambda=10(X_\lambda-2-2f_\lambda+2h_\lambda)$
and $[E_a]_\lambda+[E_b]_\lambda=20(1-h_\lambda+f_\lambda)$.
Their sum is $10X_\lambda=-32$.
It follows that
\[
[v_A^*\eta_B^0]_\lambda
=2(-32)+4(-16/5)=-384/5.
\]
Thus its local integral is $-1/75$, and the bridge minus sign
gives $+1/75$ on the coefficient.

The common-refinement argument for the first family applies verbatim,
$\psi_q^{k+1}$ restricting to zero on every intervening rational factor
including the centered one of dimension $k$; so $\mathcal T^\lambda q_F$
annihilates $\mathscr U_F$ and the node column and is diagonal in $A$
with matching value $-z_A\psi_qv_A^*\eta_A$.

\emph{Injectivity of the combined test maps.}
For a class in the common kernel, the first family forces its divisor coefficient to lie in
$\langle\psi_q,\eta_B^0\rangle$. The second, with scalar $1/75$,
forces its $\eta_B^0$ coefficient to vanish. The node test, with
scalar $-1/1080$ by Proposition~\ref{prop:g5-node-left-inverse},
then forces its node coefficient to vanish.
Lemma~\ref{lem:g5-double-loop-coordinate} gives descent through
the complete separating denominator, and the auxiliary
vanishings give descent to $\mathscr Q_F^{\rm Pic}$.
\end{proof}

\begin{definition}\label{def:g5-auxiliary-source}
Use the sets $F,I,J$ of Set-up~\ref{setup:g5-detector-row} and the
four families of Definition~\ref{def:g5-auxiliary-picard-source}.
Let $\mathcal D_F^+$, $\mathcal E_F^+$, $\mathcal V_F^+$ be the
sub-sums of $\mathcal D_F$, $\mathcal E_F$, $\mathcal V_F$ over the
allocations whose decorated vertex's marking set $A$ meets
$\{c,d\}$, and keep the full centered-path source $\mathcal T_F$. Let
\[
\mathcal A_F^{\rm aux}=
(\mathcal D_F^+\oplus\mathcal T_F\oplus
\mathcal E_F^+\oplus\mathcal V_F^+)^{\langle t\rangle},
\qquad
\Phi_F^{\rm aux}:\mathcal A_F^{\rm aux}\longrightarrow N_{5,F}
\]
be the sum of their Gysin maps, the restriction of $\Omega_{4,I}$.

Write $\mathcal T_F=\mathcal T_{0,F}\oplus\mathcal T_{1,F}
\oplus\mathcal T_{2,F}$, where $\mathcal T_{i,F}$ for $i=1,2$
has both $c,d$ on the genus-$i$ unit leaf, and $\mathcal T_{0,F}$
has all other allocations. On $\mathcal T_{1,F}$ define
\[
\sigma_T(A,B\cup\{c,d\},C;z)
=(A,C\cup\{c,d\},B;(p_1\,p_2)^*z),
\]
and let $\mathcal T_{1,F}^\pm$ be its eigenspaces.
For $(A,B,C\cup\{c,d\};w)\in\mathcal T_{2,F}$, glue the
decorated center along $p_1$ to
$\Mbar_{0,B\cup\{c,d,q_1\}}$. This gives a degree-thirteen
class on $\Mbar_{1,A\cup B\cup\{c,d,p_2\}}$; placing it in
the elliptic-tail source with genus-three unit partner marked by $C$
defines $L:\mathcal T_{2,F}\to(\mathcal D_F^+)^{\langle t\rangle}$.
\end{definition}

\begin{proposition}[The auxiliary kernel]\label{prop:g5-auxiliary-kernel}
For every finite $F$, in the coordinate order
$(\mathcal D_F^+,\mathcal T_{0,F},\mathcal T_{1,F},
\mathcal T_{2,F},\mathcal E_F^+,\mathcal V_F^+)$, one has
\[
\ker(q_F\Phi_F^{\rm aux})=
\{(Lw,0,u,w,0,0):u\in\mathcal T_{1,F}^+,\ w\in\mathcal T_{2,F}\}.
\]
The map $q_F\Phi_F^{\rm aux}$ is injective on the direct complement
\[
(\mathcal D_F^+)^{\langle t\rangle}\oplus
\mathcal T_{0,F}^{\langle t\rangle}\oplus\mathcal T_{1,F}^-
\oplus(\mathcal E_F^+)^{\langle t\rangle}
\oplus(\mathcal V_F^+)^{\langle t\rangle}.
\]
Moreover, for a source vector $v$ with $\mathcal V_F^+$ coefficient
$e_A\otimes\delta_{\rm irr}+\sum_{i\in B}d_{A,i}\otimes\psi_i$ at an
old-present allocation $A$, $B=I\setminus A$, the following hold.
\begin{enumerate}
\item[(a)] (External Picard tests.) For each $C\subseteq B$, restrict
$q_F\Phi_F^{\rm aux}(v)$ to the open of the positive path with odd
endpoint carrying $A$, middle vertex carrying
$(B\setminus C)\sqcup\{a\}$, and other endpoint carrying
$C\sqcup\{b\}$, and take the $(11,2,2)$ component of the
self-intersection. The result is
$-(10e_A+\sum_{i\in C}d_{A,i})|_{\Mopen_{1,A\sqcup\{p\}}}\otimes x\otimes y$,
with $x,y$ the nonzero cotangents on the two partial elliptic
factors; the other families of $\mathcal A_F^{\rm aux}$ and the
exchanged terms contribute nothing to these tests, which therefore
recover the $\mathcal V_F^+$ coefficient.
\item[(b)] (Positive support tests.) If the $\mathcal V_F^+$
coefficient of $v$ vanishes, the same tests on the positive paths
obtained by lowering the genus-two unit vertex of an endpoint path
recover each $\mathcal E_F^+$ coefficient with scalar $1$; if
moreover the $\mathcal E_F^+$ coefficient vanishes, lowering the
genus-two leaf of a centered path recovers each $\mathcal T_{0,F}$
coefficient with scalar $1$ and each $\mathcal T_{1,F}^-$ coefficient
with scalar $2$. The elliptic $H^{13}$ tails and all classes
supported on rational strata contribute nothing to these tests.
\end{enumerate}
\end{proposition}
\begin{proof}
Coefficients are recovered in the order
$\mathcal V_F^+,\mathcal E_F^+,\mathcal T_{0,F},\mathcal T_{1,F}^-,\mathcal D_F^+$.

\emph{Restrictions on the selected strata.}
A collection of stable graphs closed under contraction defines an
open substack: its complement is the finite union of the proper
clutching images of the excluded graphs. On charts with labelled nodes,
each selected bridge has its own smoothing parameter and normal
class $-\psi_h-\psi_{h'}$. A uniquely determined set of selected
bridges therefore defines a regular embedding, with the curve
stabilizers retained.

Let $\Gamma$ be a three-elliptic-vertex path in $\Mbar_{3,J}$ with
a specified odd vertex, replace its two unit vertices by rational
vertices with one loop each, and let $V_\Gamma$ be the open union
of the strata obtained by contracting edges of the resulting graph.
The normalization over this
open is
\[
\Mopen_{1,L_0}\times\mathscr U_{L_1}\times\mathscr U_{L_2},
\]
where $L_0,L_1,L_2$ are the respective marking and bridge-flag
sets of the odd vertex and of the two unit vertices, and
$\mathscr U_L$ is the open of
Lemma~\ref{lem:ordinary-image-cotangent-restrictions}, the smooth
or irreducible one-nodal genus-one curves with distinct smooth
markings.

If the odd vertex is the center, this is the situation of
Lemma~\ref{lem:positive-path-detection} with leaf genera $(1,1)$;
in every application below the two unit leaves carry different
external label sets. That lemma makes the normalization a closed
regular embedding of codimension two, gives the self-intersection
with $(11,2,2)$ component
$z|_{\Mopen_{1,L_0}}\otimes\psi_{q_1}\otimes\psi_{q_2}$, injective
in the odd coefficient $z$, and shows that $V_\Gamma$ meets no
other two-edge tree stratum and no two-edge tree stratum with a
rational vertex.

If the odd vertex is an endpoint, the same argument applies with
the roles of the vertices changed. The open meets only the
specified two-edge tree: a tree contraction must contract both
loops and retain both bridges. The bridges are determined by their
labelled sides. Two nested
bridges of the same type would enclose an unmarked rational tree
with two exterior attachments. On such a tree the sum of valences
minus two is zero, whereas stability makes every summand positive.
Thus there is no duplicate bridge.
Lemma~\ref{lem:elliptic-eleven-open-restriction} makes restriction
of the odd coefficient to $\Mopen_{1,L_0}$ injective. The
cotangents on each $\mathscr U_L$ are equal, since
Proposition~\ref{prop:genus-three-picard-input} identifies them
modulo rational-tail divisors with the elliptic Hodge class
$\lambda$, and nonzero by
Lemma~\ref{lem:ordinary-image-cotangent-restrictions}.
It follows that self-intersection on this path is injective on
the odd coefficient in the K\"unneth component of degree eleven
there and degree two on each unit vertex. The coefficient is
$+1$: from each bridge normal factor choose a cotangent on a
different unit vertex. If the odd vertex is an endpoint, choose
the middle cotangent at the first bridge and the other endpoint
cotangent at the second. All other choices have different
multidegrees. Odd decorations on a different vertex are excluded
by parity.

In both cases, by Theorem~\ref{thm:cited-thirteen-cohomology},
elliptic $H^{13}$ is generated by rational-tail Gysin classes, so
its tail sources are supported on trees with a rational vertex and
do not meet these positive-path opens.

\emph{The two kernel families.}
Every selected source edge is a bridge, which remains separating
through compact degenerations. A node normalized by $\nu_{ab}$
must therefore lie inside a source factor. Each such branch lowers
that factor's genus and puts $a,b$ on it, with transverse
coefficient one. Lowering an odd elliptic factor gives zero by
Theorem~\ref{thm:cited-genus-zero-cycles}. The compact factors
in these pullbacks already contain all deeper degenerations.

For $\mathcal T_{1,F}$ let $R_1$ denote the positive branch
obtained by lowering the genus-two leaf. Its leaves carry the
old pair and the new pair respectively. Pair exchange interchanges
these leaves and the two center flags, so on this source
\[
q_F\Phi_F^{\rm aux}=R_1(1-\sigma_T).
\]
The other branch lowers the genus-one leaf to a rational leaf
carrying all four flags, and cancels under $1-s^*$.
Exchanging ordinary bridge Thom classes has positive sign;
no determinant is imposed on these bridges. Thus
$\mathcal T_{1,F}^+$ is contained in the kernel.

For $w\in\mathcal T_{2,F}$ the positive branch has all four flags
on the lowered leaf and cancels. The remaining rational path has
$B\sqcup\{a,b\}$ on its rational leaf and $C\sqcup\{c,d\}$ on
its genus-two leaf, minus its pair exchange. The composite
Gysin defining $Lw$ gives the exchanged path. Composition
preserves complex orientations and the two Tate twists, so
\[
q_F\Phi_F^{\rm aux}(w)=-q_F\Phi_F^{\rm aux}(Lw).
\]
The rational factor in $L$ is stable also for $B=\varnothing$,
since it carries $c,d$ and its node. This is an equality of
compact classes with all $H^{13}$ relations imposed.
Subtracting $(Lw,0,u_+,w,0,0)$ from any source vector therefore
leaves its image unchanged and places it in the displayed complement.

\emph{Recovery of partner divisors.}
Use the path of (a).
Write $p,q$ for the first bridge flags and $u,v$ for the second,
and $x,y$ for the common nonzero cotangents on the middle and
unit endpoint partial elliptic factors.
After gluing $a,b$, the partner divisor is restricted along the
parallel gluing of those two elliptic factors. By
Theorem~\ref{thm:cited-nonseparating-divisor-pullbacks} at the two
persistent nonseparating nodes, its full
irreducible-boundary restriction is
\[
\delta_{\rm irr}^{(1)}+\delta_{\rm irr}^{(2)}
 -\psi_a-\psi_b-\psi_u-\psi_v
=12x+12y-2x-2y=10x+10y.
\]
Both persistent nonseparating nodes contribute their normal
lines, and an additional node on either factor contributes the
corresponding transverse Cartier branch. These are all branches
on the chosen partial product.

Write its coefficient as in (a).
The first bridge normal multiplies this by $-\psi_p-\psi_q$.
Its $(11,2,2)$ component is the class displayed in (a).
The $\psi_p$ term raises the odd degree, and the $x^2$ term
has multidegree $(11,4,0)$.
Only this unexchanged partner-divisor allocation contributes.
An elliptic tail can isolate either endpoint of the path, and
the other endpoint places the odd class in a different K\"unneth summand. An exchanged
odd endpoint has a new flag and no old flag, so cannot carry
$A$. Endpoint-path branches have $a,b$ together on the lowered
unit vertex, while this test splits them. Centered paths have
their odd degree at the middle vertex; rational trees miss the
open. Hence $C=\varnothing$ recovers $10e_A$, and $C=\{i\}$
then recovers $d_{A,i}$. Injectivity of smooth restriction and
the nonzero factors $x,y$ force all coefficients in the $\mathcal V_F^+$ summand to vanish.

\emph{Recovery of the positive paths.}
Lower the unique genus-two unit vertex of an endpoint path.
Its old-present endpoint and the vertex carrying $a,b$ recover
the original path and its marking allocation uniquely.
An exchanged endpoint is old-absent, centered paths place the
odd class on the middle vertex, and classes supported on rational strata restrict to zero on the test open.
The self-intersection just proved recovers every
$\mathcal E_F^+$ coefficient with scalar $1$.

After these coefficients have been shown to vanish, lower the genus-two leaf of a
$\mathcal T_{0,F}$ source. Raising the vertex carrying $a,b$
recovers the source uniquely. If an old flag lies on the
decorated center, no exchanged branch has that center. Otherwise
the old pair is split between the leaves, whereas an exchanged
branch has the old pair together. The same test has scalar $1$
and forces the coefficients in $\mathcal T_{0,F}$ to vanish.
The $\mathcal T_{1,F}^{-}$ targets have the old pair on one
leaf and the new pair on the other, with none on the center.
These allocations exclude the preceding targets and their
exchanges. The formula $R_1(1-\sigma_T)$ gives scalar $2$ and
recovers the entire negative eigenspace.

\emph{Recovery of elliptic degree-thirteen tails.}
Only $\mathcal D_F^+$ remains in a relation. Choose a nonzero
coefficient $z_A$ with $|A|$ minimal, and let
$W_A\subseteq\Mbar_{3,J}$ be the open of
Lemma~\ref{lem:minimal-elliptic-tail-detection} for the partner
genus $h=2$ and the decomposition $J=A\sqcup(J\setminus A)$, with
tail normalization
$\mathcal M^{\rm ct}_{1,A\sqcup\{p\}}\times
\Mopen_{2,(J\setminus A)\sqcup\{q\}}$.
By that lemma, any genus-one tail meeting $W_A$ has its external
labels contained in $A$. Strict subsets have zero coefficients by
minimality; an equal-sized set must be $A$. Exchanged terms contain
a new flag outside $A$. The only remaining $(13,2)$ component is
therefore
\[
-z_A|_{\mathcal M^{\rm ct}_{1,A\sqcup\{p\}}}
 \otimes\psi_q|_{\Mopen_{2,(J\setminus A)\sqcup\{q\}}},
\]
which depends injectively on $z_A$ by the same lemma, a
contradiction.

Nonempty decorated marking sets distinguish odd
endpoints, and the old and new pairs distinguish the relevant
unit leaves. Thus the recovery scalars are exactly $1,1,2$;
node-flip stabilizers remain inside the partial elliptic stacks.
\end{proof}

\begin{lemma}[Multiplicities of the genus-four sources]
\label{lem:genus-four-source-multiplicities}
Let $(F,\mu)$ be one of
$([11],(1^{11}))$, $([11],(2,1^9))$, $([12],(2,2,2,1^6))$,
$([11],(3,1^8))$. Use the sources of
Definitions~\ref{def:g5-auxiliary-source},
\ref{def:g5-auxiliary-picard-source}, and~\ref{def:g5-parallel-source};
the $\kappa_1$, $\psi_q$, and rational-tail columns give the three
summands of the Picard source, and the parallel column is
$M_\mu(\mathcal R^{\mathrm{par}}_{+,F})$. The multiplicities of
$\Pmot$ in these sources, each computed after taking invariants
under exchange of the old flags and applying the functor $M_\mu$,
are as follows; entries marked $-$ are not used.
\[
\begin{array}{c|rrrrrrr|rrr|r}
\mu&\mathcal D_F^+&\mathcal T_{0,F}&\mathcal T_{1,F}^+
 &\mathcal T_{1,F}^-&\mathcal T_{2,F}&\mathcal E_F^+&\mathcal V_F^+
 &\kappa_1&\psi_q&\text{tails}&\mathrm{par}\\\hline
(1^{11})&25&36&-&2&-&36&15&6&6&3&6\\
(2,1^9)&45&102&-&6&-&72&28&12&12&8&12\\
(2,2,2,1^6)&5&16&1&0&1&6&2&0&0&1&0\\
(3,1^8)&25&96&2&4&6&36&13&6&6&5&6
\end{array}
\]
For $\mu=(2,2,2,1^6)$ the rational-tail summand is supported precisely
on $|A\cap F|=10$, $|A\cap\{c,d\}|=1$. For such an allocation,
let $e$ be the unique old flag outside $A$ and write
$\{x,y\}=F\setminus A$. Then its partner coefficient is the line
$\mathbb Q\bigl(\delta_{0,\{e,x\}}-\delta_{0,\{e,y\}}\bigr)$.
For $\mu=(1^{11}),(2,1^9)$ the sources $S_{0,\mu},S_{e,\mu},R_{0,\mu}$
of Definition~\ref{def:g5-selected-separating-sources} have
multiplicities $114,9,6$ and $253,9,6$.

The multiplicity of $\Pmot$ in $N_\mu=M_\mu(N_{5,F})$ is
$179$, $349$, $32$, $205$, respectively. For $\rho=(2,2,2,1^6)$ and
$(3,1^8)$, the cohomological maps of the sources induce an isomorphism
\[
 M_\rho(\mathcal A_F^{\rm aux})\oplus
 M_\rho(\mathcal R_F^{\mathrm{Pic}})\oplus
 M_\rho(\mathcal R^{\mathrm{par}}_{+,F})
 \xrightarrow{\ \sim\ }N_\rho,
\]
whose first summand maps onto $M_\rho(\mathscr U_F)$.
\end{lemma}

\begin{proof}
\emph{The parent tables.}
By Theorems~\ref{thm:genus-four-base} and~\ref{thm:ordinary-image},
the genus-four compact multiplicity series is
\[
 E\partial U+3HE+4HE^2+GE^2.
\]
The multiplicity in $N_\mu$ is the coefficient of $s_\mu h_2$ in
this series: the two loop flags carry ordinary invariants.
The horizontal-two-strip parents of $(1^{11})$ are
$(3,1^{10})$ and $(2,1^{11})$; those of $(2,1^9)$ are
$(4,1^9)$, $(3,2,1^8)$, $(3,1^{10})$, $(2,2,1^9)$.
For $\rho=(2,2,2,1^6)$ the parents are
$(4,2,2,1^6)$, $(3,2,2,2,1^5)$, $(3,2,2,1^7)$, $(2,2,2,2,1^6)$, and for
$\rho=(3,1^8)$ they are $(5,1^8)$, $(4,2,1^7)$, $(4,1^9)$, $(3,3,1^7)$, $(3,2,1^8)$.
The required coefficients are
\[
\begin{array}{c|rrrrr}
 & (4,1^9)&(3,2,1^8)&(3,1^{10})&(2,2,1^9)&(2,1^{11})\\\hline
 E\partial U&12&8&17&9&9\\
 3HE&12&6&18&6&6\\
 4HE^2&40&32&72&36&36\\
 GE^2&30&24&18&9&3\\\hline
 \text{sum}&94&70&125&60&54
\end{array}
\]
The same series is $E\partial U+H(2E+3E^2)+(H+G)E^2+HE$, the four
summands $\mathsf D,\mathsf W,\mathsf T,\mathsf R$ of
Theorem~\ref{thm:ordinary-image} at genus four; grouped in this way,
the coefficients at the parents of the two nine-row partitions are
\[
\begin{array}{c|rrrr}
\theta&\mathsf D&\mathsf W&\mathsf T&\mathsf R\\\hline
(4,2,2,1^6)&1&0&6&0\\
(3,2,2,2,1^5)&0&0&0&0\\
(3,2,2,1^7)&4&9&12&0\\
(2,2,2,2,1^6)&0&0&0&0\\\hline
\text{sum}&5&9&18&0
\end{array}
\qquad
\begin{array}{c|rrrr}
\theta&\mathsf D&\mathsf W&\mathsf T&\mathsf R\\\hline
(5,1^8)&3&0&15&0\\
(4,2,1^7)&2&0&15&0\\
(4,1^9)&12&38&40&4\\
(3,3,1^7)&0&0&6&0\\
(3,2,1^8)&8&28&32&2\\\hline
\text{sum}&25&66&108&6.
\end{array}
\]
The table can be evaluated by the following finite rule. Removing corners gives
\[
 E\partial U=E^2\bigl(s_{(2,1^{10})}+e_{11}+s_{(2,1^9)}\bigr)
       +EE_{\ge2}H+EE_{\ge3}(H+G).
\]
For a contained core $\rho\subseteq\theta$, the coefficient from
$E^2s_\rho$ is $s_{\theta/\rho}(1,1)$, and that from
$EE_{\ge j}s_\rho$ is
\[
 \sum_{v=0}^{|\theta|-|\rho|-j}
 \langle s_{\theta/\rho},h_vh_{|\theta|-|\rho|-v}\rangle.
\]
An empty sum is zero; a single $E$ contributes precisely when the skew diagram is
horizontal. These rules give all the displayed entries by successive
horizontal strips. The lists of partitions are
exhaustive by $\theta_i\ge\rho_i\ge\theta_{i+1}$ and
$|\theta|-|\rho|=2$. In the first table, the second and fourth parents
have four boxes in column two, while every possible core with at most
ten rows acquires at most two additional boxes in that column from its
two complete-function factors. In the second table, the parent
$(3,3,1^7)$ contributes $1+2+3=6$ from the three nine-row cores in
$GE^2$; it is included in the count.
Thus the multiplicities in $N_\mu$ are
$125+54=179$, $94+70+125+60=349$, $5+9+18+0=32$, and
$25+66+108+6=205$.

\emph{The restriction rule.}
For a set with $u$ external labels, $r$ old flags and $v$ node flags,
let $\operatorname{Std}_u$ be the augmentation kernel of the
permutation module on the external labels. The elliptic hook
restricts as
\[
 \bigwedge^{10}\bigl(\operatorname{Std}_u\oplus\mathbb Q^{r+v}\bigr).
\]
This is the exterior-power form of the tuple presentation in
Definition~\ref{def:low-genus-eleven-hook}. When $r=2$, the old
transposition has one negative line among the auxiliary directions,
and invariants omit that line. When $r=1$, its two allocations form
one orbit and the invariant coefficient is one representative.
For induction over the remaining labels, the multiplicity is the
pairing of the corresponding skew Specht character with the unit
or divisor character on those labels.

\emph{The sign and ten-row partitions.}
For the old-present centered hook the auxiliary positive space has
dimension three in either old-pair case. After distributing all
remaining external labels over the two unit leaves, its counts
for a fixed old-pair pattern are
\[
\begin{array}{c|rrrr}
 u&8&9&10&11\\\hline
 (1^{11})&0&3&6&1\\
 (2,1^9)&2&13&12&3.
\end{array}
\]
There are two choices for the other old flag when just one is on
the center, and one choice when both are there. With neither old
flag on the center and with the pair split between the leaves,
the counts for $u=9,10,11$ are $(1,4,1)$ and $(4,6,2)$.
Hence the $\mathcal T_{0,F}$ counts are
$3(3+6+1)+(1+4+1)=36$ and
$3(2+13+12+3)+(4+6+2)=102$.

For clarity, the entry $13$ comes from three sign-nine endpoint
coefficients, each with leaf counts $1+1+2$, and one further
vertical-two-box skew character contributing on the split leaves.
The entry $2$ at $u=8$ comes from the two leaf sizes $(1,2)$ and
$(2,1)$. On $\mathcal T_{1,F}$, the leaf exchange also exchanges
the node flags. Its negative-eigenspace multiplicities at $u=9,10,11$ are
$(0,2,0)$ and $(2,3,1)$, respectively. At $u=9$ for the sign
partition the sign of exchanging the two singleton leaf labels
cancels the sign of exchanging the two exterior node directions;
at $u=10$ the two leaf locations pair off. For the ten-row
partition the split two-label skew character has both signs.
This gives $2$ and $6$ for $\mathcal T_{1,F}^-$.

For an old-present endpoint the auxiliary positive space has
dimension two. For each genus order and each fixed old-pair
pattern the $u=9,10,11$ counts are $(1,4,1)$ and $(4,6,2)$.
There are three such patterns and two genus orders, giving
$36$ and $72$ for $\mathcal E_F^+$.
For the external Picard source, its partner character is
$\mathbf1\oplus\mathbb Q[B]$. The contributions with one and two
old flags on the endpoint are
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{\text{one old flag}}&
   \multicolumn{3}{c}{\text{two old flags}}\\
 u&9&10&11&9&10&11\\\hline
 (1^{11})&1&6&2&1&4&1\\
 (2,1^9)&4&9&4&3&6&2.
\end{array}
\]
For example, at $u=9$ with one old flag the partner consists of
one fixed old flag and two external labels. Its divisor character
is three trivial lines and one sign line for their transposition.
The sign partition uses the latter; the ten-row skew character
uses both. The totals are $15$ and $28$.

The full elliptic $H^{13}$ tail source has character
$E\partial U$. Its two-old-flag invariant coefficients were
computed in the parent tables above:
they are $17+9=26$ and $12+8+17+9=46$.
If neither old flag is on the elliptic factor, the threshold in
Definition~\ref{def:low-genus-thirteen-modules} forces all eleven
external labels onto it. The restriction of
$V_{(2,1^{10})}$ after fixing the node contains each of our two
partitions once. Removing this one old-absent copy leaves $25$
and $45$. We have therefore obtained
\[
\begin{array}{c|rrrrr|r}
 &\mathcal D_F^+&\mathcal T_{0,F}&\mathcal T_{1,F}^-&
   \mathcal E_F^+&\mathcal V_F^+&S_{0,\mu}\\\hline
 (1^{11})&25&36&2&36&15&114\\
 (2,1^9)&45&102&6&72&28&253.
\end{array}
\]

With no old flag on an endpoint, the hook is
$\bigwedge^{10}\operatorname{Std}_u\oplus
\bigwedge^9\operatorname{Std}_u$. For either partition, only
$u=11$ and $u=10$ contribute: once at $u=11$, and once for each
of the two unit placements of the remaining label at $u=10$.
Each of the three selected patterns in $\mathcal S_e$ therefore
contributes three, giving $S_{e,\mu}=\Pmot^9$.
The same restrictions give one copy for each of the two $m=0$
columns and each of the four $m=1$ columns, hence
$R_{0,\mu}=\Pmot^6$.

It remains to count $R_{p,\mu}$. The rooted divisor generators are
independent by Corollary~\ref{cor:ordinary-image-rooted-picard-basis}.
For either one or two old flags on the elliptic endpoint, its
invariant hook is
\[
 \bigwedge^{10}\operatorname{Std}_u
 \oplus2\bigwedge^9\operatorname{Std}_u
 \oplus\bigwedge^8\operatorname{Std}_u.
\]
For a constant partner coefficient the counts at $u=9,10,11$
are $(0,2,1)$ for the sign partition and $(1,3,2)$ for the
ten-row partition. Each of $\kappa_1$ and $\psi_q$ therefore
contributes $6$ and $12$, respectively, after the two old-pair
cases.
For rational-tail coefficients with one old flag on the endpoint,
$u=10$ gives the single divisor on the partner $\{d,i\}$, with
multiplicities $2$ and $3$. At $u=9$ the partner is
$\{d,i,j\}$ and its four divisors are
\[
 D_{di},\ D_{dj},\ D_{ij},\ D_{dij}.
\]
Under $(i\,j)$ they give three trivial lines and one sign line.
The sign partition contributes one and the ten-row partition four.
With both old flags on the endpoint, the partner $\{i,j\}$ has
one invariant tail divisor, contributing zero and one.
Thus the rational-tail counts are $3$ and $8$, and
\[
 R_{p,(1^{11})}=\Pmot^{6+6+3},\qquad
 R_{p,(2,1^9)}=\Pmot^{12+12+8}.
\]
All contributing endpoints have $u\ge9$, so their partners have
at most three flags. The stated restriction on the Picard source
loses no term.
Finally put
$R_{\mathrm{par},\mu}=M_\mu(\mathcal R^{\mathrm{par}}_{+,F})$.
By Proposition~\ref{prop:g5-parallel-left-inverse}, the maps $\rho_A$
identify its coefficients with the old-present single-node elliptic
hook, with a unit partner. The constant-partner count just given
therefore gives
\[
 R_{\mathrm{par},(1^{11})}=\Pmot^6,\qquad
 R_{\mathrm{par},(2,1^9)}=\Pmot^{12}.
\]

\emph{The nine-row partitions.}
Let now $\rho=(2,2,2,1^6)$ or $(3,1^8)$. For the character counts put
\[
 \mathcal H_j=\sum_{r\ge1}s_{(r,1^{j-1})}\quad(8\le j\le11).
\]
Thus $H=\mathcal H_{11}+\mathcal H_{10}$ and
$G=\mathcal H_{10}+\mathcal H_9$.

\emph{Allocations without an old flag.}
An elliptic endpoint with no old flag has only its attaching flag fixed.
On its ordinary labels its one-node hook has at least ten rows.
Every Littlewood--Richardson constituent contains that hook, so neither
of the nine-row partitions under consideration occurs, whatever the
partner coefficient. This excludes all such endpoint-path and Picard
allocations.
The parallel hook has the same property, since $\rho_A$ is an
isomorphism (Proposition~\ref{prop:g5-parallel-left-inverse}).

For the degree-thirteen endpoint, the only possible full flag counts
without an old flag are twelve and thirteen. By
Definition~\ref{def:low-genus-thirteen-modules} and
Theorem~\ref{thm:cited-thirteen-cohomology}, the corresponding characters
are
\[
 \ch(U_{1,[12]})=s_{(2,1^{10})},\qquad
 \ch(U_{1,[13]})=s_{(2,1^{10})}h_1+e_{10}h_3.
\]
Fixing the attaching flag applies $\partial$. All resulting terms
have at least ten rows except $e_9h_3$ in the second expression.
The latter cannot contain $(2,2,2,1^6)$, since the skew diagram above
$(1^9)$ is a vertical three-strip. At $|F|=11$ only the twelve-flag
case is possible. Thus these degree-thirteen allocations also vanish.
Consequently the full auxiliary multiplicity is accounted for by
$\mathcal A_F^{\rm aux}$, and the full parallel multiplicity comes from
allocations with at least one old flag on the decorated vertex.

\emph{Centered paths.}
Two ordered unit allocations are counted by $E^2$. If a hook core is
$\eta\subseteq\rho$, its contribution is $s_{\rho/\eta}(1,1)$.
The complete core calculations are
\[
\begin{array}{c|cc}
\rho &[s_\rho]\mathcal H_9E^2 &[s_\rho]\mathcal H_8E^2\\\hline
(2,2,2,1^6)&0+1=1&0+2=2\\
(3,1^8)&3+2+1=6&6+4+2=12.
\end{array}
\]
For the first row the skew Schur functions are $e_3,e_2$ over the nine-row cores,
and $e_3h_1,e_2h_1$ over the eight-row cores. For the second row
they are $h_2,h_1,1$ and $h_2h_1,h_1^2,h_1$.

If both old flags lie on the center, its augmentation representation
on the ordinary center labels is the standard representation plus
three trivial lines and one $t$-sign line. Invariants exclude the sign
line. The resulting hook character is
$\mathcal H_{11}+3\mathcal H_{10}+3\mathcal H_9+\mathcal H_8$.
The same character occurs when exactly one old flag is on the center
and the other is on a specified leaf. There are two such choices of
leaf; each $t$-orbit is counted once. With the old flags on different
leaves the character is
$\mathcal H_{11}+2\mathcal H_{10}+\mathcal H_9$.
Thus the $\mathcal T_{0,F}$ entries are
$3(3\cdot1+2)+1=16$ and $3(3\cdot6+12)+6=96$.
Both $\mathcal T_{1,F}$ and $\mathcal T_{2,F}$ have multiplicities
one and six, respectively in the two cases.

The node exchange acts by $-1$ on the nine-row center hook.
For $(2,2,2,1^6)$ the sole $\mathcal T_{1,F}$ contribution has ten
ordinary center labels; its complementary pair has the sign character
and its split-leaf allocation changes sign under leaf exchange.
Their product gives $\sigma_T=+1$.
For $(3,1^8)$, center sizes nine, ten, and eleven give respectively
$(1,2)$, $(1,1)$, and $(0,1)$ copies in the positive and negative
eigenspaces of $\sigma_T$. For size nine, the allocations with both
remaining labels on a single leaf form an exchanged pair, whereas the
trivial constituent of the split allocation has leaf-exchange sign
$+1$. For size ten the two possible locations of the remaining label
are exchanged. For size eleven only the center sign remains.
This proves the asserted $\mathcal T_{1,F}^\pm$ counts.

\emph{Endpoint and Picard generators.}
Write $a_0=|A\cap F|$. If exactly one old flag is on the endpoint,
its augmentation representation is
$\operatorname{Std}_{A\cap F}\oplus\mathbb Q^2$.
If both old flags are there, it is
$\operatorname{Std}_{A\cap F}\oplus\mathbb Q^2\oplus\mathbb Q_{\rm sign}$;
taking $t$-invariants again excludes the last line. In either case the
only nine-row term is $s_{(a_0-8,1^8)}$, once.

For $(2,2,2,1^6)$ only $a_0=9,10$ can contribute. At size nine the three
remaining ordinary labels require their sign representation. Neither
allocations to two unit vertices nor the permutation representations
on markings or subsets of three markings contain that sign. At size
ten the complementary pair requires sign. For endpoint paths it must
split between the unit vertices. There are four choices when one old
flag is on the endpoint, and two when both are there, giving six.
For the external cotangents the sign line is $\psi_x-\psi_y$, once
for each of these two old-flag patterns, giving two. The coefficients
$\kappa_1$ and $\psi_q$ are trivial and contribute zero. For rational
tails, $B=\{e,x,y\}$ has precisely the sign line
$\delta_{0,\{e,x\}}-\delta_{0,\{e,y\}}$.
When $B=\{x,y\}$ its only stable subset is fixed and contributes zero.
This proves the one-copy tail assertion; every contributing complement
has size three and hence occurs in $\mathcal R_F^{\mathrm{Pic}}$.
The invariant parallel source has a trivial partner coefficient, so
its multiplicity is zero.

For $(3,1^8)$ the sizes are $a_0=9,10,11$. The complementary skew
is horizontal and requires the trivial representation on the remaining
ordinary labels. Endpoint paths give $4\cdot6+2\cdot6=36$ copies,
using the centered-path core count above. In the non-node Picard
family, one old flag on the endpoint gives $3,3,2$ copies at these
sizes: $\delta_{\mathrm{irr}}$, the cotangent at the other old flag,
and, when present, the sum of the ordinary cotangents. Both old flags
on the endpoint give $2,2,1$ copies. The total is thirteen.
Each of $\kappa_1$ and $\psi_q$ gives one copy for every size and
old-flag pattern, hence six copies. For rational tails the numbers of
orbits of stable subsets of $B$ are
\[
\begin{array}{c|rrr}
\text{old flags on the endpoint}&a_0=9&a_0=10&a_0=11\\\hline
\text{one}&3&1&0\\
\text{both}&1&0&0.
\end{array}
\]
For example, when $B=\{e,x,y\}$ the three orbits are
$\{x,y\}$, the pair $\{e,x\},\{e,y\}$, and $B$.
This gives five tail copies. All these complements have size at most
three. The parallel collapse gives the same count as a single trivial
Picard coefficient, namely six.

\emph{Independence for the nine-row partitions.}
The endpoint, non-node Picard, and remaining Picard generating spaces
have total multiplicities $6+2+1=9$ and $36+13+17=66$.
They surject onto the corresponding $\mathsf W$ multiplicities, which
have exactly these dimensions by the tables. The generating maps are
therefore isomorphisms on these multiplicity spaces. This proves the required
Picard splitting without imposing any additional divisor relation.
The degree-thirteen entries are five and twenty-five, and the other
two ordinary summands have already been counted.
Together they give $N_\rho\cong\Pmot^{32}$ and $\Pmot^{205}$ and
the claimed source decomposition.
\end{proof}

\section{The sign and ten-row coefficients}\label{sec:11-top-coefficients}
We prove that $\mathcal C_{(11)}$ and $\mathcal C_{(10,1)}$ vanish by
proving injectivity of the induced compact boundary map on the residual
quotient. We begin with the compact nonseparating injectivity theorem,
stated for every genus at least five, since
Section~\ref{sec:16-main-proof} uses it in the genus induction.

\begin{theorem}[Compact nonseparating injectivity]
\label{thm:compact-injectivity}
For every $g\geq5$ and finite $F$, with the maps of
Definition~\ref{def:compact-boundary-row}, both maps
\[
\xi^*:H^{15}(\Mbar_{g,F})\longrightarrow N_{g,F},
\qquad
\beta|_{C^1_{\rm sep}}:C^1_{\rm sep}\longrightarrow C^2_{g,F}
\]
are injective. They are equivariant morphisms of pure Hodge structures.
\end{theorem}

\begin{proof}
\emph{Lower-degree inputs.}
By \cite[Theorem 2.10]{arbarello1998}, the map
$\xi^*:H^k(\Mbar_{g,F})\to H^k(\Mbar_{g-1,F\cup\{c,d\}})$ is injective
for $k\leq2g-2$ if $g\leq7$ and for $k\leq g+5$ if $g\geq7$; this gives injectivity
on $H^2$ and $H^4$ for every genus at least three.  We also need injectivity of the
$H^{13}$ pullback in genus at least three.  By
Theorem~\ref{thm:cited-thirteen-cohomology}, $H^{13}$ is the direct sum of
the images of the elliptic-tail Gysin maps with domains
\[
 H^{11}(\Mbar_{1,A\cup\{p\}})\otimes
 H^0(\Mbar_{h-1,A^c\cup\{p'\}})\otimes\Lmot,
\]
with the sum over stable allocations $A$ of the ordinary markings; for
$h\ge2$ these sources map injectively by the same theorem.  Normalize a
nonseparating node in such a source.  If it lies on the elliptic
factor, the resulting factor is a stable genus-zero moduli space, so
Theorem~\ref{thm:cited-genus-zero-cycles} gives
$H^{11}(\Mbar_{0,m})=0$ for every stable $m$; hence this pullback component
is zero.  If it lies
on the unit partner, the resulting source is the corresponding elliptic
tail with the two new flags on a genus-$(h-2)$ partner.  The allocations are
distinct on the labelled cover, and the unit pullback has coefficient one.
Thus nonseparating pullback is injective on $H^{13}$ for every
$h\ge3$.  The same argument applies after taking graph invariants: pullback from a finite
labelled quotient is injective, and the loop flags are fixed as an
unordered pair.

The lower-odd vanishing of
Theorem~\ref{thm:cited-low-odd-vanishing}, together with this description of
the degree-eleven elliptic factors, leaves on a separating normalization only
the six degree pairs
\begin{equation}\label{eq:compact-injectivity-six-pairs}
 (15,0),\ (0,15),\ (13,2),\ (2,13),\ (11,4),\ (4,11).
\end{equation}
There is one odd factor in each pair; in the degree-eleven cases it has
genus one.  Different ordered K\"unneth pairs remain distinct under pullback
because pullback preserves the degree on each vertex factor.

\emph{Loop--bridge detectors.}
Let $\Lambda$ be a separating one-edge graph at $(g,F)$, with vertex genera
$u,v$ and ordinary-label partition $F=A\sqcup B$.  Choose one vertex of
positive genus, lower its genus by one, and add two new flags $c,d$ there,
joined to a loop.  Keep the original separating bridge and order the two
edges as $(e_{\rm loop},e_{\rm br})$.  The resulting two-edge graph
$\Gamma$ is stable, and contracting $e_{\rm loop}$ recovers $\Lambda$ while
contracting $e_{\rm br}$ gives the nonseparating one-edge graph at $(g,F)$.
Consequently, for $z\in C^1_{\rm sep}$, the $\Gamma$-coordinate of
$\beta(z,0)$ is
\begin{equation}\label{eq:compact-injectivity-loop-bridge}
 \xi_{e_{\rm loop}}^*z_\Lambda\otimes
 (e_{\rm loop}\wedge e_{\rm br}),
\end{equation}
because the second contraction contributes the zero nonseparating coordinate.
No other separating source coordinate contributes to this labelled target.
The loop and bridge are distinguished, so they cannot be exchanged by a
graph automorphism.  Reversal of the loop flags fixes the edge determinant
and the clutching pullback.  Hence \eqref{eq:compact-injectivity-loop-bridge}
has coefficient $+1$ also after
passing to $\Aut_F(\Gamma)$-invariants.  If $\Lambda$ has a vertex
exchange symmetry, perform the test on the labelled cover and then take
invariants; for a vector $w\otimes1+1\otimes w$, projection to the unchanged
degree-fifteen factor returns $w$.

We now apply this detector to each term of
\eqref{eq:compact-injectivity-six-pairs}.  For a $(15,0)$ term whose
unit factor has positive genus, put the loop on that unit factor.  The unit
pullback is the identity, so \eqref{eq:compact-injectivity-loop-bridge}
is the coefficient itself.  If the unit
factor is rational, stability gives it at least two ordinary labels.  The
degree-fifteen factor then has $n-b+1<n$ flags, where $b\ge2$ is the number
of labels on the rational tail (the bridge flag is included), and the same
detector uses induction on that smaller marking set.

For a $(13,2)$ term, put the loop on the $H^2$ factor when its genus is at
least three and use the $H^2$ injectivity above.  When that genus is at most
two, the $H^{13}$ factor has genus at least $g-2\ge3$; put the loop there and use
the $H^{13}$ injectivity just established.
The argument is unchanged for a rational
$H^2$ partner.  For a $(11,4)$ term, the $H^{11}$ factor is elliptic and the
other factor has genus $g-1\ge4$; putting the loop on the latter and using
the full $H^4$ pullback detects the coefficient.  Exchanging the two named
factor positions gives the reverse pairs in
\eqref{eq:compact-injectivity-six-pairs}.  Thus every separating
K\"unneth coefficient is detected, including the compact $H^4$ factors.

\emph{The marking induction.}
Fix $g\ge5$ and induct on $n=|F|$.  We first record the base range needed
for the compact boundary map.  For $g=5$, the series $H,G,U$ have least
possible degrees ten, nine, and twelve, respectively
(Notation~\ref{def:common-series}). Hence all four ordinary summands of
Theorem~\ref{thm:ordinary-image} vanish for $n\le8$.
Proposition~\ref{prop:genus-five-initial} then gives
$H^{15}(\Mbar_{5,F})=0$ in that range.
If $(g,n)=(6,n)$ with $n\le5$, or
$(g,n)=(7,n)$ with $n\le3$, the Chow--K\"unneth property in
Proposition~\ref{prop:cited-chow-kunneth-bases} gives
$W_{15}H^{15}(\Mopen_{g,n})=0$.  We check directly that the compact
boundary group is zero in these arities.  A separating boundary divisor with two
positive-genus vertices has strictly smaller vertex genera, and each factor has at most $n+1\le6$ flags;
the established genus-one, genus-two, and genus-three low-arity vanishings
in Theorem~\ref{thm:genus-one},
Proposition~\ref{prop:genus-two-gysin-surjectivity}, and
Proposition~\ref{prop:genus-three-threshold}, together with the ordinary
boundary generation in Theorem~\ref{thm:genus-four-base} and
Proposition~\ref{prop:genus-five-initial}, show that its degree-fifteen
K\"unneth source is zero.  In genera four and five the displayed ordinary
sources have the same minimum elliptic-tail arity, so their surjectivity
also gives compact vanishing for these small numbers of flags.  Indeed, an odd factor of degree at
most nine vanishes by Theorem~\ref{thm:cited-low-odd-vanishing}, while the
elliptic degree-eleven and degree-thirteen sources in
Theorem~\ref{thm:cited-thirteen-cohomology} require at least eleven flags.
For a rational tail, stability gives at least two ordinary labels on that
tail, so the remaining genus-$g$ factor has fewer markings; induction on
the marking number gives the same vanishing.  Thus every one-edge source is
zero.  The localization sequence and
$W_{15}H^{15}(\Mopen_{g,n})=0$ then give
$H^{15}(\Mbar_{g,n})=0$.  In all these initial cases the loop--bridge
detectors above prove the
separating injection simultaneously, starting at the empty
marking set and using the same rational-tail induction.  Hence $\alpha$ is
injective in the exceptional initial ranges.

For all remaining stable $(g,F)$ needed below,
Proposition~\ref{prop:compact-restriction-row} gives injectivity of $\alpha$
whenever $15<2g$ for $|F|\le1$, or $15<2g-2+|F|$ for $|F|\ge2$; for
$g=5$ and $n\ge9$ this is $15<8+n$.

Assume now that $n$ is beyond the initial range and that nonseparating
$H^{15}$ pullback is injective for all smaller marking sets at this genus.
Let $z\in C^1_{\rm sep}$ satisfy $\beta(z,0)=0$.  The loop--bridge tests
above, together with the induction in the rational-unit case, force every
coefficient in \eqref{eq:compact-injectivity-six-pairs} to vanish.
Thus $z=0$, proving injectivity of
$\beta|_{C^1_{\rm sep}}$.

Finally let $x\in H^{15}(\Mbar_{g,F})$ satisfy $\xi^*x=0$.  The nonseparating
coordinate of $\alpha(x)$ is then zero, so $\alpha(x)$ lies in
$C^1_{\rm sep}$.  Since $\beta\alpha=0$ by
Proposition~\ref{prop:compact-restriction-row}, the separating injectivity
just proved gives $\alpha(x)=0$.  Since $\alpha$ is injective (above), $x=0$.

All constructions are defined on labelled covers and commute with relabelling
of $F$.  Pullback along clutching maps and the K\"unneth projections are
morphisms of pure Hodge structures. Tensoring with the determinant lines
preserves this property, so both injections are equivariant morphisms of
pure Hodge structures.
\end{proof}

\begin{proposition}[Residual interface]\label{prop:residual-interface}
Let $(F,\rho)$ be one of
\[
 ([11],(1^{11})),\quad([11],(2,1^9)),\quad
 ([12],(2,2,2,1^6)),\quad([11],(3,1^8)),
\]
with $N_\rho$, $\mathscr Q_\rho$, $J_\rho$, $\delta_\rho$ of
Set-up~\ref{setup:g5-detector-row}.
For $\lambda\in\mathscr R_{11}$ set
\[
 \mathcal B_{\rho,\lambda}=
 \operatorname{Hom}_{\Sn_{11}}
 \left(\operatorname{Res}^{\Sn_{|F|}}_{\Sn_{11}}V_\rho,
 V_{\lambda^T}\right).
\]
\begin{enumerate}
\item The kernel of $\overline\delta_\rho$ is canonically the last
column of the following table, and
the multiplicities of $\Pmot$ are as in its middle columns:
\[
 \begin{array}{c|ccl}
 \rho&J_\rho&N_\rho/J_\rho&\ker\overline\delta_\rho\\\hline
 (1^{11})&\Pmot^{29}&\Pmot^{150}&\mathcal C_{(11)}\\
 (2,1^9)&\Pmot^{37}&\Pmot^{312}&\mathcal C_{(10,1)}\\
 (2,2,2,1^6)&\Pmot^{2}&\Pmot^{30}&
   (\mathcal C_{(9,2)}\otimes\mathcal B_{\rho,(9,2)})
   \oplus(\mathcal C_{(8,3)}\otimes\mathcal B_{\rho,(8,3)})\\
 (3,1^8)&\Pmot^{8}&\Pmot^{197}&\mathcal C_{(9,1,1)}
 \end{array}
\]
Both branching spaces in the third row have dimension one.
\item For the two nine-row partitions put
\[
 \mathcal U_\rho=M_\rho(\mathscr U_F),\qquad
 \mathcal R_\rho=M_\rho(\mathcal R_F^{\mathrm{Pic}})
       \oplus M_\rho(\mathcal R^{\mathrm{par}}_{+,F}),
\]
let $\Phi_\rho:\mathcal R_\rho\to N_\rho$ be the sum of the Picard
and parallel maps, and define the residual map
\[
 \varepsilon_\rho:\mathcal R_\rho\longrightarrow
 \mathscr Q_\rho/\delta_\rho(\mathcal U_\rho),\qquad
 r\longmapsto[\delta_\rho\Phi_\rho(r)].
\]
Then $J_\rho\subseteq\mathcal U_\rho$,
$J_\rho=\ker(\delta_\rho|_{\mathcal U_\rho})$, and
$\delta_\rho(\mathcal U_\rho)\simeq\Pmot^{29}$ and $\Pmot^{174}$ for
$\rho=(2,2,2,1^6)$ and $(3,1^8)$, respectively. Projection to the
residual source induces a canonical isomorphism
$\ker\varepsilon_\rho\cong\ker\overline\delta_\rho$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The canonical kernels.}
For $|F|=11,12$ we have $16<2\cdot5-2+|F|$.
Proposition~\ref{prop:cited-compact-support-bound} and the identities
in Proposition~\ref{prop:compact-restriction-row} give exactness of
\[
 0\longrightarrow H^{15}(\Mbar_{5,F})
 \xrightarrow{\ \alpha\ }C^1_{5,F}
 \xrightarrow{\ \beta_{5,F}\ }C^2_{5,F}.
\]
For $x\in\ker\delta_F$, there is a separating coordinate $z$ with
$\beta_{5,F}(z,x)=0$. Theorem~\ref{thm:compact-injectivity}
makes $z$ unique. Thus projection to the nonseparating coordinate
identifies $\ker\beta_{5,F}$ with $\ker\delta_F$, and under row
exactness this projection is $\xi_F^*$. Quotienting by its ordinary
image gives
\[
 \ker\overline\delta_\rho
 \cong M_\rho\bigl(H^{15}(\Mbar_{5,F})/\mathcal I_{5,F}\bigr).
\]
Proposition~\ref{prop:genus-five-support} identifies the right side.
At arity eleven this is $\mathcal C_{\rho^T}$, which gives the first,
second, and fourth rows of the table.
At arity twelve, removing either corner of $(2,2,2,1^6)$ gives
\[
 (2,2,1^7)=(9,2)^T,\qquad
 (2,2,2,1^5)=(8,3)^T.
\]
Branching is multiplicity free, giving the two indicated lines.

\emph{The sign and ten-row multiplicities.}
Let $\rho=(1^{11})$ or $(2,1^9)$.
By Lemma~\ref{lem:genus-four-source-multiplicities}, the multiplicities
of $\Pmot$ in $N_\rho$ are $179$ and $349$.
By Theorem~\ref{thm:ordinary-image} at genus five, the genus-five
ordinary series is
\[
 E\partial U+3HE+5HE^2+GE^2+Hh_2[E]+Ge_2[E].
\]
Its six terms contribute, respectively,
\[
\begin{array}{c|rrrrrr}
 (1^{11})&1&6&15&3&2&2\\
 (2,1^9)&1&6&15&9&2&4
\end{array}
\]
by the finite Pieri rule in the proof of
Lemma~\ref{lem:genus-four-source-multiplicities}. In the last two columns one uses
$[h_2[E]]_0=1$, $[h_2[E]]_1=h_1$, $[e_2[E]]_0=0$,
$[e_2[E]]_1=h_1$, and $[e_2[E]]_2=h_2+e_2$.
The ordinary image therefore has multiplicities $29$ and $37$.
Its pullback is injective by Theorem~\ref{thm:compact-injectivity},
so these are the multiplicities in $J_\rho$. Subtracting gives $150$
and $312$. Polarizability splits these subobjects of sums of $\Pmot$,
giving the stated, noncanonical, pure-Hodge isomorphisms.

\emph{The nine-row ordinary pullback.}
Let now $\rho=(2,2,2,1^6)$ or $(3,1^8)$.
Apply Theorem~\ref{thm:ordinary-image} at genus five with ordinary
markings $F$. By the old-absent exclusion in the proof of
Lemma~\ref{lem:genus-four-source-multiplicities}, only centered paths
contribute to $M_\rho(\mathcal I_{5,F})$.
Their leaf genera are $(1,3)$ and $(2,2)$.

For the first pair of genera the leaves are distinguished, giving the
coefficients of $(\sum_{r\ge1}s_{(r,1^8)})E^2$, which are the
$\mathcal T_{2,F}$ entries of
Lemma~\ref{lem:genus-four-source-multiplicities}: one for
$(2,2,2,1^6)$ and six for $(3,1^8)$. For the equal-genus leaves,
their exchange acts by $-1$ on the nine-row center hook, so the
allocation coefficient is its anti-invariant part. In the first case
the only contributing skew is $e_2$, and the split-leaf allocation
has the required sign, giving one copy. In the second case the
horizontal skews of sizes two, one, and zero give $1,1,0$ copies:
the first two come from the difference between putting all remaining
labels on either leaf; the empty allocation has no anti-invariant
part. There are therefore two copies. The injectivity in
Theorem~\ref{thm:ordinary-image} gives ordinary multiplicities
$1+1=2$ and $6+2=8$.

Pull back these ordinary paths by $\xi_F$. Their two selected edges
remain bridges under every degeneration, so the nonseparating node
being normalized lies inside a vertex factor and cannot coincide with
either bridge. Independent node-smoothing parameters give transverse
base change with coefficient one on the labelled products.
Normalizing the decorated genus-one factor gives zero by
Proposition~\ref{prop:eleven-hook-realizations}. For leaves $(1,3)$,
normalizing the genus-three leaf gives a centered path in
$\mathcal T_{2,F}$. Normalizing the genus-one leaf gives a rational
leaf carrying $c,d$; its inner Gysin is the class $Lw$ in the
degree-thirteen endpoint. Thus this pullback has coordinates
\[
 (Lw,0,0,w,0,0)
\]
in the coordinate order of Proposition~\ref{prop:g5-auxiliary-kernel}.
For leaves $(2,2)$, either normalization gives a centered path in
$\mathcal T_{1,F}$. On the cover ordering the leaves, the two branches
are exchanged; their quotient has this same support and retains the
ordinary normalization. These exhaust the pullback branches because
the vertex factors are compact. Hence $J_\rho\subseteq\mathcal U_\rho$.
Theorem~\ref{thm:compact-injectivity} preserves the two and
eight ordinary copies under $\xi_F^*$.

\emph{The auxiliary kernel.}
Lemma~\ref{lem:g5-double-loop-coordinate} gives
$M_\rho(q_F)=M_\rho(\operatorname{pr}_{\rm dl})\delta_\rho$.
Proposition~\ref{prop:g5-auxiliary-kernel}, together with the cohomological
source isomorphism of Lemma~\ref{lem:genus-four-source-multiplicities},
therefore gives
\[
 J_\rho\subseteq\ker(\delta_\rho|_{\mathcal U_\rho})
 \subseteq\ker(M_\rho(q_F)|_{\mathcal U_\rho}).
\]
The last kernel is the graph of $L$ on $\mathcal T_{2,F}$ together
with $\mathcal T_{1,F}^+$. Its multiplicities are $1+1=2$ and
$6+2=8$. The outer spaces in the displayed inclusions have the same
dimension, so both inclusions are equalities. Subtracting from the
auxiliary multiplicities thirty-one and one hundred eighty-two of
Lemma~\ref{lem:genus-four-source-multiplicities} gives
the stated images. Subtracting $J_\rho$ from the multiplicities
$32$ and $205$ of $N_\rho$ in the same lemma gives $N_\rho/J_\rho$,
by the same polarizability splitting.

\emph{The residual kernels.}
Finally Lemma~\ref{lem:genus-four-source-multiplicities} gives
\[
 N_\rho/J_\rho=(\mathcal U_\rho/J_\rho)
                  \oplus\Phi_\rho(\mathcal R_\rho),
\]
and $\overline\delta_\rho$ maps the first summand isomorphically onto
$\delta_\rho(\mathcal U_\rho)$. Projecting a kernel element onto its
$\mathcal R_\rho$ coordinate is injective. Conversely, if
$\varepsilon_\rho(r)=0$, there is a unique
$u\in\mathcal U_\rho/J_\rho$ satisfying
$\overline\delta_\rho(u)=-\delta_\rho\Phi_\rho(r)$.
Then $u+\Phi_\rho(r)$ is a kernel element.
\end{proof}

\begin{definition}\label{def:g5-old-absent-endpoints}
Let $F=[11]$, $A\subseteq F$ with $|A|=10$ or $11$, and
$B=F\setminus A$, $m=|B|$. Every source in this definition carries
the full coefficient $H^{11}(\Mbar_{1,A\sqcup\{p\}})(-2)$.
For $C\subseteq B$ let $Z_{A,C}$ be the ordinary path of genera
$(1,2,1)$ with allocations $(A,(B\setminus C)\sqcup\{c,d\},C)$.
Let $V_A(\epsilon,\eta)$ be the elliptic tail with genus-three partner divisor
$\epsilon\delta_{\mathrm{irr}}+\eta(\psi_c+\psi_d)$.
For every ordered partition $B=B_1\sqcup B_2$, form the endpoint
path correction $P_A(\epsilon,\eta)$ with coefficient $\eta$ on $(1,1,2)$
paths with the old flags split between the unit vertices,
$-\eta-2\epsilon$ on $(1,2,1)$ paths with the old flags split, and
$2\eta+2\epsilon$ on $(1,1,2)$ paths with both old flags on the middle
vertex. Both split placements occur with equal coefficients.
All other coefficients are zero. Put
$W_A(\epsilon,\eta)=V_A(\epsilon,\eta)-P_A(\epsilon,\eta)$ as a map into $N_{5,F}$.

On $Y=\Mbar_{2,B\sqcup\{q,a,b,c,d\}}$, write
$D_T=\delta_{0,T}$ for a rational-tail divisor and set
\[
 \Psi=\psi_a+\psi_b-\psi_c-\psi_d,\quad \Delta=D_{ab}-D_{cd}.
\]
If $B=\{i\}$ also set
$\Delta_i=D_{abi}-D_{cdi}$ and
$U_i=D_{ai}+D_{bi}-D_{ci}-D_{di}$.
Let $j_A^0:\Mbar_{1,A\sqcup\{p\}}\times Y\to \Mbar_{3,J}$ glue $p,q$,
and define, for each of these test divisors $v$,
\[
 \mathcal B_{A,v}(y)=
 \left(1\otimes\left[u\mapsto\int_Yu\lambda_1\lambda_2\psi_q^{m+2}v\right]\right)
             \operatorname{pr}_{11,4}(j_A^0)^*y.
\]
\end{definition}

\begin{lemma}\label{lem:g5-endpoint-matrices}
For the maps in Definition~\ref{def:g5-old-absent-endpoints}, the
$\mathcal B_{A,v}q_F$ tests annihilate the image of every elliptic
$H^{13}$ tail. On the selected endpoint sources they are diagonal
in $A$. For $m=0$, their matrix with rows $(\Psi,\Delta)$ and
columns $(Z_{A,\varnothing},W_A(0,1))$ is
\[
 I_0\begin{pmatrix}20&-72\\12&-24\end{pmatrix}.
\]
For $B=\{i\}$, their matrix with rows
$(\Psi,\Delta,\Delta_i,U_i)$ and columns
$(Z_{A,\varnothing},Z_{A,\{i\}},W_A(1,0),W_A(0,1))$ is
\[
 I_0\begin{pmatrix}
 24&-4&-72&-96\\14&-2&-24&-28\\-2&2&0&4\\4&-4&0&-24
 \end{pmatrix}.
\]
Their determinants are $384I_0^2$ and $12288I_0^4$, respectively.
\end{lemma}

\begin{proof}
\emph{The branch coefficients.}
A nonseparating cut of an ordinary tree lowers one vertex and puts
$a,b$ together there. Putting them on different vertices would create
an alternate path across one of its separating edges. The cut is
transverse to the ordinary edges, with coefficient one. Lowering the
decorated elliptic vertex gives zero odd cohomology in genus zero.
For $Z_{A,C}$, lowering the middle vertex gives a positive path fixed
by pair exchange. Lowering the last vertex gives a rational endpoint.
Consequently, for every elliptic coefficient $z$,
\begin{equation}\label{eq:top-coefficients-endpoint-branch}
 q_FZ_{A,C}(z)=j_{A*}^0\bigl(z\otimes(D_{abC}-D_{cdC})\bigr).
\end{equation}
There is one minus sign from the ordered compact loops.

Let $\Sigma_{xy}$ sum the stable genus-two separating divisors
splitting $x,y$, with complementary descriptions counted once.
The full labelled nonseparating divisor pullback is
\[
 \nu_{ab}^*\delta_{\rm irr}
 =\delta_{\rm irr}^{Y}-\psi_a-\psi_b+\Sigma_{ab}.
\]
The negative terms are the normal class of the selected node;
the sum consists of the branches which become nonseparating after
gluing $a,b$. Thus the coefficients of $q_FV_A(0,1)$ and
$q_FV_A(1,0)$ inside $j_{A*}^0$ are, respectively,
\[
 -\Psi,\qquad -\Psi+\Sigma_{ab}-\Sigma_{cd}.
\]

Positive-path coefficients: on a positive
endpoint path let $n_{\mathrm{old}},n_{\mathrm{new}}$ count the old and new
pair flags on the last unit vertex, and put
$j_{\mathrm{old}}=\mathbf1_{n_{\mathrm{old}}>0}$,
$j_{\mathrm{new}}=\mathbf1_{n_{\mathrm{new}}>0}$. The coefficient of
$z\otimes\psi_1\otimes\psi_2$ for $V_A(\epsilon,\eta)$ is
\[
 -2\epsilon(j_{\mathrm{old}}-j_{\mathrm{new}})
       -\eta(n_{\mathrm{old}}-n_{\mathrm{new}}).
\]
Indeed the irreducible divisor contributes
$12-n_T-\mathbf1_{n_T=1}=12-2\mathbf1_{n_T>0}$ for a pair $T$;
when it is split, both persistent Cartier branches contribute a
normal cotangent. The complete table is
\begin{equation}\label{eq:top-coefficients-positive-table}
\begin{array}{cc|c}
 \text{new pair}&\text{old pair}&\text{coefficient}\\\hline
 \text{middle}&\text{middle}&0\\
 \text{middle}&\text{split}&-\eta-2\epsilon\\
 \text{middle}&\text{last}&-2\eta-2\epsilon\\
 \text{last}&\text{middle}&2\eta+2\epsilon\\
 \text{last}&\text{split}&\eta\\
 \text{last}&\text{last}&0
\end{array}
\end{equation}
Both-split coefficients are zero. The three patterns defining
$P_A(\epsilon,\eta)$, together with their pair exchanges, have
exactly this table. Hence $q_FW_A(\epsilon,\eta)$ has zero full
positive endpoint projection, for each allocation of $B$.

\emph{Compact diagonalization.}
In a common refinement with the test bridge, an ordinary source edge
inside the tested elliptic factor raises its least odd degree from
eleven to at least thirteen. Projection to $(11,4)$ annihilates that term.
An odd component outside that factor also cannot contribute. In the
remaining cases the tested set $A$ is contained in the source's
decorated set $A'$. If $A'\setminus A\ne\varnothing$, the refinement
has a rational factor carrying $q$, these extra flags, and one other
attachment. Its dimension is $|A'\setminus A|-1\le m+1$, including
the exchanged sources. The factor $\psi_q^{m+2}$ restricts to zero on this
compact factor. Further refinements pull back this same zero
cotangent power.

When $A'=A$, distinct nested bridges would enclose an unmarked
rational tree with two exterior attachments, which stability
excludes. The test bridge therefore coincides with the source bridge.
Its normal class is $-\psi_p-\psi_q$. An $H^{13}$ tail still has
elliptic degree thirteen and has zero projection. For an $H^{11}$ coefficient
the matching contribution is
\[
 \operatorname{pr}_{11,4}(j_A^0)^*j_{A*}^0(z\otimes u)
       =-z\otimes\psi_qu.
\]
These arguments apply to the tails and every path in the correction,
and prove diagonalization and the asserted $H^{13}$ annihilation.
The use of the self-intersection formula with an odd coefficient follows
directly from the Thom class of the node smoothing line: its Euler
class is $-\psi_p-\psi_q$, and the Thom identity is linear over the
cohomology of the normalization. Thus it has the same normalization
as the excess bundle in Theorem~\ref{thm:genus-three-excess-cited}.

\emph{The compact moments.}
For divisors $u,v$ on $Y$ set
\[
 b_m(u,v)=\int_Y\lambda_1\lambda_2\psi_q^{m+3}uv,
 \qquad R=D_{acd}+D_{bcd}-D_{abc}-D_{abd}.
\]
Positive separating divisors and the irreducible divisor have zero pairing
by Lemma~\ref{lem:g5-basic-hodge-moments}. Rational tails containing
$q$ are annihilated by the displayed power of $\psi_q$. For $m=0$ the
remaining part of $\Sigma_{ab}-\Sigma_{cd}$ is $R$, and
\[
 I_0^{-1}\bigl(b_0(\Psi,\Psi),b_0(\Psi,\Delta)\bigr)=(-68,-20),
 \quad
 I_0^{-1}\bigl(b_0(R,\Psi),b_0(R,\Delta)\bigr)=(-4,-4).
\]
For $m=1$ put
$R_i=D_{acdi}+D_{bcdi}-D_{abci}-D_{abdi}$.
The remaining divisor is $U_i+R+R_i$. The rational factor of each
$R_i$ term has dimension two, and the test supplies just one divisor
there, so its pairings vanish. The needed table is
\[
\begin{array}{c|rrrr}
 I_0^{-1}b_1&\Psi&\Delta&\Delta_i&U_i\\\hline
 \Psi&-92&-24&4&-24\\
 \Delta&-24&-14&2&-4\\
 \Delta_i&4&2&-2&4\\
 U_i&-24&-4&4&-24\\
 R&-4&-4&0&0
\end{array}
\]
By the moments of Lemma~\ref{lem:g5-basic-hodge-moments} and the
stable forgetting identities of
Proposition~\ref{prop:external-stable-forgetting}, for $m=0$ the
repeated and distinct cotangent moments in
$b_0(\Psi,\Psi)$ are $13I_0$ and $30I_0$, giving
$4\cdot13-4\cdot30=-68$. For $m=1$ they are $19I_0$ and $42I_0$,
giving $-92$. A rigid tail contributes its genus-two node cotangent
with a minus sign on self-intersection; distinct tails meet only
when nested or disjoint. In particular
\[
\begin{aligned}
 b_m(D_{ab}-D_{cd},\Psi)&=-4(m+5)I_0,\\
 b_m(D_{ab}-D_{cd},\Delta)&=-2(m+6)I_0,\\
 b_1(\Delta_i,\Psi)&=4I_0,\qquad
 b_1(\Delta_i,\Delta)=2I_0.
\end{aligned}
\]
The last two use the rational factor $\Mbar_{0,4}$, on which
each cotangent and each boundary point has integral one.
The four rigid tails in $U_i$ each give $-6I_0$ against $\Psi$
and on self-intersection, hence both entries $-24I_0$.
Their four disjoint intersections with $\Delta$ give $-4I_0$;
their four nested intersections with $\Delta_i$ give $4I_0$.
The two self-intersections in $\Delta_i^2$ contribute $-I_0$ each.
Each $R$ term has a one-dimensional rational factor: restriction of
$\Psi$ and $\Delta$ gives the entries $-4I_0$, whereas the other
two tests either have incompatible boundary supports or have degree below the dimension of that factor.

The rational-middle branches of $P_A(\epsilon,\eta)$ vanish under
these tests: the power of $\psi_q$ exceeds the rational dimension,
except when all flags are there, in which case the additional test
divisor also lies there and exceeds it. The remaining split-old
branches have coefficient $-R$ for $m=0$ and $-(R+R_i)$ for $m=1$.
After the minus sign from the outer normal class, their test vector is the $R$ row
multiplied by $-\eta-2\epsilon$. Thus the selected $W_A(0,1)$ column
is $(-72,-24)I_0$ for $m=0$. For $m=1$, the two $W$ columns are
\[
 (-72,-24,0,0)I_0,\qquad(-96,-28,4,-24)I_0.
\]
Equation~\eqref{eq:top-coefficients-endpoint-branch} gives the
negative $\Delta$ and $\Delta_i$ rows for the $Z$ columns.
The determinants are
$20(-24)+72\cdot12=384$ and $12288$, in the stated powers of $I_0$;
for the latter, adding twice the third row to the fourth leaves
$(0,0,0,-16)$ and the remaining minor is $-768$.
\end{proof}

\begin{definition}\label{def:g5-selected-separating-sources}
Let $F=[11]$, and retain the ordinary sources and eigenspaces of
Definition~\ref{def:g5-auxiliary-source}.
Let $\mathcal S_e$ be the endpoint-path source with no old flag on
the decorated endpoint, and with either the old flags on different
unit vertices, for both genus orders, or both old flags on the
middle vertex of a $(1,1,2)$ path. Include every marking allocation.
For $\mu=(1^{11})$ or $(2,1^9)$, put
\[
S_{0,\mu}=
M_\mu\!\left(
(\mathcal D_F^+\oplus\mathcal T_{0,F}\oplus\mathcal T_{1,F}^-
 \oplus\mathcal E_F^+\oplus\mathcal V_F^+)^{\langle t\rangle}\right),
\qquad
S_{e,\mu}=M_\mu(\mathcal S_e^{\langle t\rangle}).
\]
Let $R_{0,\mu}$ be the multiplicity source of the two selected
$m=0$ columns and four selected $m=1$ columns of
Lemma~\ref{lem:g5-endpoint-matrices}, over all $A$.
Put $R_{p,\mu}=M_\mu(\mathcal R_F^{\mathrm{Pic}})$.
The sum of the Gysin maps on these four domains is denoted
\[
\Phi_{\mathrm{sep},\mu}:
S_{0,\mu}\oplus S_{e,\mu}\oplus R_{0,\mu}\oplus R_{p,\mu}
\longrightarrow N_\mu.
\]
\end{definition}

\begin{proposition}\label{prop:g5-selected-separating-injection}
For $\mu=(1^{11})$ and $(2,1^9)$ the map
\[
 M_\mu(\delta_F)\Phi_{\mathrm{sep},\mu}:
 S_{0,\mu}\oplus S_{e,\mu}\oplus R_{0,\mu}\oplus R_{p,\mu}
 \longrightarrow M_\mu(\mathscr Q_{5,F})
\]
is injective, and its source maps into $M_\mu(B_{\mathrm{sep},F})$
before applying $\delta_F$. The multiplicities of $\Pmot$ in its
four source summands are
\[
 \begin{array}{c|rrrr}
 \mu&S_{0,\mu}&S_{e,\mu}&R_{0,\mu}&R_{p,\mu}\\\hline
 (1^{11})&114&9&6&15\\
 (2,1^9)&253&9&6&32.
 \end{array}
\]
\end{proposition}

\begin{proof}
\emph{Positive support tests.}
Let $\Gamma$ be one of the resulting genus-three paths with three
elliptic vertices, one decorated by $H^{11}$ and two carrying units,
with $L_0$ the full flag set on the decorated vertex and $L_1,L_2$
those on the unit vertices. Refine each unit vertex to a rational
vertex with a self-loop, leaving
the decorated vertex unchanged; call the resulting graph $\widetilde
\Gamma$. Remove from $\Mbar_{3,J}$ the proper clutching images of
all graphs which are not contractions of $\widetilde\Gamma$.
There are finitely many such graphs. The remaining open
$V_\Gamma$ has precisely the strata whose graphs are contractions
of $\widetilde\Gamma$. The inverse image of this
open in the normalization is
\[
 U_\Gamma=\Mopen_{1,L_0}\times\mathscr U_{L_1}\times\mathscr U_{L_2},
\]
where $\mathscr U_L$ is the open of
Lemma~\ref{lem:ordinary-image-cotangent-restrictions}, the smooth or
irreducible one-nodal genus-one curves with distinct smooth markings.
For a centered decoration this is the situation of
Lemma~\ref{lem:positive-path-detection} with leaf genera $(1,1)$; in
every application below the two unit leaves carry different external
label sets. That lemma makes $i_\Gamma:U_\Gamma\to V_\Gamma$ a closed
regular embedding of codimension two, gives the self-intersection with
$(11,2,2)$ component
$z|_{\Mopen_{1,L_0}}\otimes\psi_{q_1}\otimes\psi_{q_2}$, injective in
the odd coefficient $z$, and shows that $V_\Gamma$ meets no other
two-edge tree stratum and no two-edge tree stratum with a rational
vertex.

For an endpoint decoration the same argument applies with the roles
of the vertices changed. A two-edge tree meeting $V_\Gamma$ must
contract the two loops and retain the two bridges, so it is $\Gamma$.
Each bridge is recovered uniquely from its genus and marking
partition: repeated nested bridges of that type would enclose an
unstable unmarked rational tree with two exterior attachments.
The bridge smoothing parameters therefore give a closed regular
codimension-two embedding $i_\Gamma:U_\Gamma\to V_\Gamma$.
We use the labelled cover if a finite graph quotient is present.
Restriction to $V_\Gamma$, pullback by $i_\Gamma$, and projection
to degree eleven on the decorated vertex and degree two on each
unit give a cohomological test. For an endpoint decoration, the
product of the two normal classes has exactly one term in this
degree, namely
\begin{equation}\label{eq:top-coefficients-positive-self-normal}
 z|_{\Mopen_{1,L_0}}\otimes\psi_1\otimes\psi_2.
\end{equation}
Here $\psi_1$ is at the middle side of the first bridge and
$\psi_2$ at the last side of the second, and the coefficient is $+1$;
for a centered decoration one takes the cotangent on each unit side,
as in Lemma~\ref{lem:positive-path-detection}.
Lemma~\ref{lem:elliptic-eleven-open-restriction} makes
restriction of the odd coefficient to $\Mopen_{1,L_0}$ injective, and
Lemma~\ref{lem:ordinary-image-cotangent-restrictions} makes each
cotangent nonzero on $\mathscr U_{L_i}$, so these maps are injective on
the full elliptic coefficient.
All other two-edge trees, including their further degenerations,
miss this open. This defines cohomological test maps on
the chosen Gysin images.

\emph{External Picard coefficients.}
Fix a decorated endpoint set $A$ meeting $\{c,d\}$ and containing
neither new flag, and put $B=I\setminus A$. For each $C\subseteq B$
use the preceding test on the positive path with allocations
\[
 (A,(B\setminus C)\sqcup\{a\},C\sqcup\{b\}).
\]
By Proposition~\ref{prop:g5-auxiliary-kernel}(a), for a coefficient
$z\otimes(\epsilon\delta_{\rm irr}+\sum_{i\in B}d_i\psi_i)$ in
$\mathcal V_F^+$ the $(11,2,2)$ component of this test is
\[
 -z|_{\Mopen_{1,L_0}}\otimes
       \left(10\epsilon+\sum_{i\in C}d_i\right)x\otimes y,
\]
with $x,y$ the nonzero cotangents on the two partial elliptic
factors; taking $C=\varnothing$ and then $C=\{i\}$ recovers every
coefficient, and the other families of $\mathcal A_F^{\rm aux}$ and
the exchanged terms contribute nothing to these tests.
The tests also annihilate the remaining sources under consideration:
an old-absent path or a tail in $R_{0,\mu}$ cannot isolate the
old-present endpoint. Thus the tests recover the entire
$\mathcal V_F^+$ component in a simultaneous relation.

\emph{Positive paths and endpoint remainders.}
Having removed the external Picard component, take all the tests
\eqref{eq:top-coefficients-positive-self-normal} for the selected
centered and endpoint paths.
Proposition~\ref{prop:g5-auxiliary-kernel}(b) then recovers the
$\mathcal E_F^+$, $\mathcal T_{0,F}$ and $\mathcal T_{1,F}^-$
coefficients in turn.
For an old-split allocation with no old flag on the decoration, the
original has its new pair together and its old pair split; its
exchange has the reverse pattern, so raising the
vertex carrying $a,b$ recovers the original source and all its
marking allocations. For the additional endpoint sources with
both old flags on the middle of a $(1,1,2)$ path, the exchanged
target would instead arise from a $(1,2,1)$ path with both old
flags on its last vertex; that source is not selected. Centered
and endpoint decorations are distinguished by their degree-eleven
vertex; when the undecorated graphs agree, the flag threshold
excludes a second nonzero decoration. These cases exhaust
$\mathcal T_{0,F}$, $\mathcal T_{1,F}^-$, $\mathcal E_F^+$, and
$\mathcal S_e$.

The positive tests annihilate all elliptic $H^{13}$ tails by degree.
They also annihilate $R_{0,\mu}$. The $Z$ outputs have rational
endpoints by \eqref{eq:top-coefficients-endpoint-branch}, and the
entire positive endpoint projection of each $W$ is zero by the
six coefficients in \eqref{eq:top-coefficients-positive-table}.
A centered positive target cannot receive an old-absent endpoint
tail, since the other possible degree-eleven vertex has too few
flags. This checks the added corrections on all positive targets.

Now consider a relation in the $M_\mu(q_F)$ images of
$S_{0,\mu}\oplus S_{e,\mu}\oplus R_{0,\mu}$.
The external Picard tests first force its $\mathcal V_F^+$
coefficient to vanish, and the positive tests force its selected path
coefficients to vanish. The remaining relation involves only elliptic
$H^{13}$ tails and $R_{0,\mu}$. The tests in Lemma~\ref{lem:g5-endpoint-matrices}
annihilate the former and recover every coefficient of the latter,
since both displayed determinants are nonzero. Finally, the map in
Proposition~\ref{prop:g5-auxiliary-kernel} is injective on the
selected $\mathcal D_F^+$ summand, so its remaining coefficient
vanishes. We have proved
\begin{equation}\label{eq:top-coefficients-three-source-injection}
 M_\mu(q_F)(\Phi_{\mathrm{sep},\mu}|_{S_{0,\mu}\oplus
 S_{e,\mu}\oplus R_{0,\mu}})\quad\text{is injective}.
\end{equation}

\emph{The full Picard source.}
Each of the first three sources maps into $M_\mu(\mathscr U_F)$:
the $W$ columns are sums of external Picard tails and endpoint
paths. Pass a relation among all four sources in
$M_\mu(\mathscr Q_{5,F})$ to
\[
 M_\mu\bigl(\mathscr Q_{5,F}/\delta_F(\mathscr U_F)\bigr).
\]
Proposition~\ref{prop:g5-picard-injection} forces the $R_{p,\mu}$
coefficient to vanish. Project the remaining relation to the
double-loop coordinate using Lemma~\ref{lem:g5-double-loop-coordinate}.
Equation~\eqref{eq:top-coefficients-three-source-injection} makes
the other three coefficients zero. This proves the asserted
injection into the full compact quotient.

The Gysin image of every selected source also belongs to $B_{\mathrm{sep},F}$.
An $H^{13}$ tail is the image of a defining one-edge map; a Picard tail has
the defining degree-thirteen coefficient $H^{11}\otimes H^2$.
For a two-edge path, glue one bridge first. Its coefficient then
has degree thirteen, and the remaining bridge is separating.
Transitivity of proper Gysin, with the quotient-stack normalization,
identifies this composition with the path class. The same holds
for each linear combination $W$. This proves the image inclusion
with the full compact coefficients.

\emph{The source multiplicities.}
The multiplicities are those of Lemma~\ref{lem:genus-four-source-multiplicities}.
\end{proof}

\begin{proposition}\label{prop:g5-coefficient-eleven-ten}
Let $F=[11]$ and $\mu=(1^{11})$ or $(2,1^9)$. Then the map
$\overline\delta_\mu:N_\mu/J_\mu\to\mathscr Q_\mu$ of
Proposition~\ref{prop:residual-interface} is injective.
Consequently $\mathcal C_{(11)}=\mathcal C_{(10,1)}=0$.
\end{proposition}

\begin{proof}
Let $R_{\mathrm{par},\mu}=M_\mu(\mathcal R^{\mathrm{par}}_{+,F})\cong\Pmot^6,\Pmot^{12}$
(Lemma~\ref{lem:genus-four-source-multiplicities}) and $p_4$ as in
Definition~\ref{def:g5-parallel-source}.

Suppose that a separating source vector $w$ and a parallel vector
$r$ satisfy
\[
 \delta_\mu\bigl(\Phi_{\mathrm{sep},\mu}(w)+M_\mu(p_4)(r)\bigr)=0.
\]
Pass to
$M_\mu(\mathscr Q_{5,F}/\delta_F(B_{\mathrm{sep},F}))$.
The first term vanishes by the image inclusion in
Proposition~\ref{prop:g5-selected-separating-injection}.
The normalized left inverse of
Proposition~\ref{prop:g5-parallel-left-inverse} gives $r=0$.
The separating injection then gives $w=0$. Thus the combined
source injects into the full compact quotient.

The combined multiplicities are
\[
 114+9+6+15+6=150,\qquad
 253+9+6+32+12=312.
\]
Since $\delta_\mu$ vanishes on $J_\mu$, the induced map to
$N_\mu/J_\mu$ is injective.
Proposition~\ref{prop:residual-interface} shows that
these are precisely the dimensions of the two reduced domains.
The combined Gysin images therefore span these quotients. The reduced maps
$\overline\delta_\mu$ are injective, and their
canonical kernels $\mathcal C_{(11)}$ and $\mathcal C_{(10,1)}$
are zero.
\end{proof}

\section{The nine-row coefficients}\label{sec:12-nine-row-coefficients}

We prove the vanishing of the two coefficients with first part nine
and of $\mathcal C_{(8,3)}$, using the residual interface of
Proposition~\ref{prop:residual-interface}. The Picard test detects
$\mathcal C_{(9,2)}$ and $\mathcal C_{(8,3)}$ simultaneously; the Picard
and parallel tests together detect $\mathcal C_{(9,1,1)}$.

\begin{proposition}\label{prop:g5-coefficient-nine-two}
Let $F=[12]$ and $\tau=(2,2,2,1^6)$. Then
$\mathcal R_\tau=M_\tau(\mathcal R_F^{\mathrm{Pic}})\simeq\Pmot$ is
the single Picard tail copy described in
Lemma~\ref{lem:genus-four-source-multiplicities}; and the residual map
$\varepsilon_\tau:\mathcal R_\tau\to\mathscr Q_\tau/\delta_\tau(\mathcal U_\tau)$
of Proposition~\ref{prop:residual-interface} is injective. Its kernel
being canonically
$(\mathcal C_{(9,2)}\otimes\mathcal B_{\tau,(9,2)})
 \oplus(\mathcal C_{(8,3)}\otimes\mathcal B_{\tau,(8,3)})$
with one-dimensional branching spaces,
$\mathcal C_{(9,2)}=\mathcal C_{(8,3)}=0$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:genus-four-source-multiplicities}, $\mathcal R_\tau$
is the single tail copy, with $|I\setminus A|=3$ and divisor in $Z_B$.
Exactness of $M_\tau$ (Set-up~\ref{setup:standing}) identifies the
residual target with $M_\tau(\mathscr Q_F^{\mathrm{Pic}})$ and
$\varepsilon_\tau$ with $M_\tau$ of the map
$f_F:\mathcal R_F^{\mathrm{Pic}}\to\mathscr Q_F^{\mathrm{Pic}}$ of
Proposition~\ref{prop:g5-picard-injection}. That proposition makes
$f_F$ injective; its hypotheses cover the contributing allocation, whose
endpoint has an old flag and whose partner has three markings besides
its attaching flag. Hence the kernel in the statement is zero.
\end{proof}

\begin{proposition}\label{prop:g5-coefficient-nine-one-one}
Let $F=[11]$ and $\mu=(3,1^8)$, and put $U=\mathcal U_\mu$,
$R_W=M_\mu(\mathcal R_F^{\mathrm{Pic}})$,
$R_{\mathrm{par}}=M_\mu(\mathcal R^{\mathrm{par}}_{+,F})$, so that
$\mathcal R_\mu=R_W\oplus R_{\mathrm{par}}$;
let $\Phi_W=M_\mu(\Phi_F^{\mathrm{Pic}})$ and let
$\Phi_{\mathrm{par}}$ be the restriction of $M_\mu(p_4)$ to
$R_{\mathrm{par}}$. Then the residual map $\varepsilon_\mu$ of
Proposition~\ref{prop:residual-interface} is injective. Its kernel
being canonically $\mathcal C_{(9,1,1)}$, one has
$\mathcal C_{(9,1,1)}=0$. Moreover,
$\operatorname{rank}_{\mathbb Q}\delta_\mu=394$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:genus-four-source-multiplicities},
\[
 N_\mu=U\oplus\Phi_W(R_W)\oplus\Phi_{\mathrm{par}}(R_{\mathrm{par}}),
 \quad U\simeq\Pmot^{182},\quad R_W\simeq\Pmot^{17},\quad
 R_{\mathrm{par}}\simeq\Pmot^6,
\]
all with an old flag on the decorated vertex.
Proposition~\ref{prop:residual-interface}
gives $J_\mu=\ker(\delta_\mu|_U)\simeq\Pmot^8$ and
$\delta_\mu(U)\simeq\Pmot^{174}$, and identifies
the residual kernel with $\mathcal C_{(9,1,1)}$.

\emph{The Picard residual.}
Exactness of $M_\mu$ (Set-up~\ref{setup:standing}) identifies the
residual target with
$M_\mu(\mathscr Q_F^{\mathrm{Pic}})$. Proposition~\ref{prop:g5-picard-injection}
therefore makes the restriction to $R_W$ injective. Its hypotheses
cover every contributing allocation: the endpoint has an old flag
and the partner has at most three markings besides its attaching
flag, as established in the source count.

\emph{Separation of the parallel residual.}
Put $B_\mu=M_\mu(B_{\mathrm{sep},F})$.
Every map defining $U$ is a separating Gysin or a composition of
separating Gysins, and every map defining $\Phi_W$ is a separating
Gysin. Hence
\[
 U+\Phi_W(R_W)\subseteq B_\mu.
\]
The complete degree-thirteen coefficient on a separating parent
contains each of these factorizations. There is consequently a further
quotient map
\[
 \mathscr Q_\mu/\delta_\mu(U)
 \longrightarrow\mathscr Q_\mu/\delta_\mu(B_\mu)
 \cong M_\mu\bigl(
 \mathscr Q_{5,F}/\delta_F(B_{\mathrm{sep},F})\bigr).
\]
The subspace by which we take this last quotient is the image under $\delta_F$ of the
full ordinary separating image in genus four. It is distinct from the
image of the separating term of the compact row already used to define
$\mathscr Q_{5,F}$.

Proposition~\ref{prop:g5-parallel-left-inverse} supplies the left
inverse $\mathcal L\operatorname{pr}_{\rm dl}$ after precisely this
further quotient. Its kernel $\mathcal R^{\rm par}_{0,F}$ has zero
$\mu$-multiplicity (Lemma~\ref{lem:genus-four-source-multiplicities}).
Thus the induced left inverse detects all of $R_{\mathrm{par}}$.

Suppose the residual image of $(w,r)$ is zero. Passing to the further
quotient kills the Picard contribution, and applying the parallel
left inverse gives $r=0$. The Picard injection then gives $w=0$.

Finally $\delta_\mu(U)\cong\Pmot^{174}$ and the residual source is
$\Pmot^{17+6}$. The exact sequence of images therefore gives
\[
 \rank_{\mathbb Q}\delta_\mu
   =2\cdot174+2(17+6)=394.
\]
\end{proof}

\section{The eight-row coefficients}\label{sec:13-eight-row-coefficients}

Proposition~\ref{prop:g5-coefficient-nine-two} already gives
$\mathcal C_{(8,3)}=0$. We prove the vanishing of
$\mathcal C_{(8,2,1)}$ and $\mathcal C_{(8,1,1,1)}$ by support tests
on the double-loop coordinate. The restriction to the separating summand is already
injective, so these tests also prove injectivity of the full compact boundary map.

\begin{lemma}\label{lem:eight-row-coefficients-compact-row-injection}
Let $F$ be finite and let $\rho\vdash|F|$. If $M_\rho(q_F)$ is
injective, then $M_\rho(\beta_{5,F})$ is injective.
\end{lemma}

\begin{proof}
Write $C^1_{5,F}=C^1_{\rm sep}\oplus N_{5,F}$. Let
$\pi:C^2_{5,F}\to\mathscr Q_{5,F}$ be the quotient map and put
$p=\operatorname{pr}_{\mathrm{dl}}\pi$. By
Lemma~\ref{lem:g5-double-loop-coordinate},
\[
 p\beta_{5,F}(z,n)=q_F(n),
\]
since $\pi\beta_{5,F}(z,0)=0$ and
$\pi\beta_{5,F}(0,n)=\delta_F(n)$.
If $(z,n)\in\ker M_\rho(\beta_{5,F})$, injectivity of
$M_\rho(q_F)$ gives $n=0$. Theorem~\ref{thm:compact-injectivity}
gives injectivity on the separating summand. Hence $z=0$ as well.
\end{proof}

\begin{lemma}\label{lem:eight-row-coefficients-nine-row-counts}
Let $L$ be a finite marking set.
\begin{enumerate}
\item[(0)] Let $\mathcal D_L=\mathsf D_{4,L}\otimes\Pmot$ and
$\mathcal T_L=\mathsf T_{4,L}\otimes\Pmot$
(Definition~\ref{def:g5-auxiliary-picard-source} with $L$ for $I$).
Let $\pi_9$ project to the partitions of $|L|$
with exactly nine rows. Then the ordinary clutching
maps induce an isomorphism
\[
 \pi_9(\mathcal D_L\oplus\mathcal T_L)
       \xrightarrow{\ \sim\ }\pi_9H^{15}(\Mbar_{4,L}).
\]
\item[(i)] The constituents of $H^{15}(\Mbar_{4,L})$ have at least
nine rows. Those of $H^{15}(\Mbar_{5,L})$ have at least
nine rows for $|L|\leq10$, and at least eight rows for all $L$.
\item[(ii)] For an integer $m\geq9$ and a partition $\theta\vdash m$
with exactly nine rows, put
$\gamma=(\theta_1-1,\ldots,\theta_9-1)$, omitting zero parts,
and $f_\theta(z)=s_\gamma(1,1,z)$. Then
\[
 M_\theta(H^{15}(\Mbar_{4,[m]}))
 \cong\Pmot^{\oplus\left(f_\theta(1)+
                     \sum_{j\geq3}[z^j]f_\theta(z)\right)}.
\]
In particular this group is zero if $\theta_4\geq2$.
\item[(iii)] One has
\[
 M_{(1^9)}(H^{15}(\Mbar_{5,9}))\cong\Pmot,
 \qquad
 M_{(2,1^8)}(H^{15}(\Mbar_{5,10}))\cong\Pmot^4.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(0) Theorem~\ref{thm:ordinary-image} identifies the ordinary image
with the four summands of Definition~\ref{def:ordinary-summands}.
Theorem~\ref{thm:genus-four-base} identifies that image with compact
cohomology. The characters of $\mathsf W_{4,L}$ and $\mathsf R_{4,L}$
are products of $H$ with sums of complete symmetric functions. Every
term of $H$ has at least ten rows (Notation~\ref{def:common-series}),
and induction cannot decrease the number of rows
(Lemma~\ref{lem:row-bound-calculus}(1)). Thus these two summands have
zero $\pi_9$-projection. The other two summands, with their
realizations and twists restored, are precisely $\mathcal D_L$ and
$\mathcal T_L$. The restriction of the injective map $\Omega_{4,L}$ is
their displayed sum of clutching maps, proving the assertion.

(i) The genus-four bound and the genus-five bound through ten
markings are Lemma~\ref{lem:marking-supports-row-bounds}(iii)
and~(ii). For larger marking sets, the exact sequence in
Proposition~\ref{prop:genus-five-support} adds induced modules
whose seven initial shapes have at least eight rows, and induction
preserves this bound (Lemma~\ref{lem:row-bound-calculus}(1)). This
proves the remaining bound without using any coefficient vanishing.

(ii) The nine-row coefficients of the genus-four character are those of
\[
 \sum_{k\geq1}s_{(k,1^8)}(EE_{\geq3}+E^2).
\]
Here the first term comes from $E\partial U$: only removing
the bottom corner of its ten-row hook contributes. In the path
term only the nine-row part of $G$ contributes. For a fixed
$\theta$, removing the first column of $\theta/(k,1^8)$
identifies it with $\gamma/(k-1)$. In a semistandard tableau
of $\gamma$ on three ordered letters, the first letter occupies
an initial segment of the first row. Summing over that segment
gives
\[
 \sum_{k\geq1}s_{\theta/(k,1^8)}(1,z)=s_\gamma(1,1,z).
\]
The two horizontal strips contributed by $E^2$ count
$f_\theta(1)$; requiring the second strip to have at least
three boxes counts $\sum_{j\geq3}[z^j]f_\theta(z)$.
If $\theta_4\geq2$, then $\gamma$ has a column of height four,
so no such three-letter tableau exists.

(iii) Through ten markings the nine-row genus-five coefficients are
those of
\[
 \sum_{k\geq1}s_{(k,1^8)}(E^2+e_2[E]).
\]
The nine-row part of the $\mathsf D$ term starts in degree twelve,
and the remaining terms have at least ten rows
(Notation~\ref{def:common-series}). At $(1^9)$ the coefficient is
$1$. At $(2,1^8)$ the $E^2$ contribution is $2+1=3$, and
the $e_2[E]$ contribution is $1$. This proves the two counts.
\end{proof}

\begin{lemma}\label{lem:eight-row-coefficients-double-loop-injection}
Let $F=[11]$ and let $\rho=(3,2,1^6)$ or $(4,1^7)$. With the
labelled flags and maps of Set-up~\ref{setup:g5-detector-row},
the map
\[
 M_\rho(q_F):M_\rho(N_{5,F})\longrightarrow M_\rho(\mathscr D_F)
\]
is injective.
\end{lemma}

\begin{proof}
Work on the $\rho$-isotypic subspace of $N_{5,F}$.
Let $x$ belong to this isotypic subspace of $N_{5,F}$ and
suppose $q_F(x)=0$.

\emph{The old flags on the decorated factor.}
By Lemma~\ref{lem:eight-row-coefficients-nine-row-counts}(i),
compact genus-four cohomology has at least nine rows. A
constituent contributing to $M_\rho(N_{5,F})$ differs from
$\rho$ by a horizontal two-strip, since the old flags $c,d$
have ordinary invariants, and such a strip adds at most one
first-column box (Lemma~\ref{lem:row-bound-calculus}(1)); so the
constituent has exactly nine rows.
Lemma~\ref{lem:eight-row-coefficients-nine-row-counts}(0) therefore
gives $x$ a unique preimage
\[
 (z_D,z_T)\in \pi_9(\mathcal D_I\oplus\mathcal T_I),
 \qquad (c\,d)^*(z_D,z_T)=(z_D,z_T).
\]
In each nonzero coordinate of $z_D$, at least one of $c,d$
belongs to the genus-one factor. Indeed its full $H^{13}$
module has row bound ten, and nine after fixing its node
(Lemma~\ref{lem:row-bound-calculus}(2),(1)). If neither old flag
were on this factor,
all these rows would be on $F$ labels, excluding $\rho$ after
induction. Similarly, the eleven-row hook on a path center
has at least nine rows after its two nodes are fixed. Thus
every nonzero coordinate of $z_T$ has an old flag on its
center. The forbidden allocations form submodules under
$\Sn_F\times\langle(c\,d)\rangle$ in the full direct sum of
sources. Their $\rho$-projections vanish coordinate by
coordinate, including for the preimage under $\pi_9$.

\emph{The transverse pullback.}
As in the proof of Proposition~\ref{prop:g5-auxiliary-kernel},
$\nu_{ab}^*$ of an ordinary tree class is the sum over positive-genus
vertices of the branch lowering that vertex and placing $a,b$ on it,
with coefficient one.

For $\mathcal T_I$, pulling back on the elliptic center is
zero by genus-zero odd vanishing. Pullback on the genus-one
leaf gives a path with leaf genera $(0,2)$; pullback on the
genus-two leaf gives a path with leaf genera $(1,1)$ and
$a,b$ on the lowered leaf. For $\mathcal D_I$, pullback on
the elliptic $H^{13}$ factor is zero for the same reason,
and pullback on its partner gives an elliptic $H^{13}$ tail
with a genus-two partner carrying $a,b$. These are all the
terms. The original leaf genera distinguish the path leaves;
in each resulting positive path, the external labels $a,b$
distinguish the two elliptic leaves. Thus all these graph
groups are trivial. The output is invariant under $(a\,b)$,
with no extra factor from this labelled pullback.

\emph{Eliminating the positive paths.}
Write $r(x)=\nu_{ab}^*x$. By
Lemma~\ref{lem:g5-double-loop-coordinate}, the double-loop
equation is the cohomological equality
\begin{equation}\label{eq:eight-row-coefficients-double-loop}
 q_F(x)=r(x)-s^*r(x)=0.
\end{equation}
Choose a coordinate of $z_T$ and lower its genus-two leaf.
Its positive target path $\Gamma$ has neither $a$ nor $b$
on the center, and its coefficient is the unchanged center
class. Raising the leaf carrying $a,b$ uniquely recovers
the original source and its allocation. Every other positive
path in $r(x)$ has different recovered data. Every positive
path in $s^*r(x)$ has at least one of $a,b$ on its center,
by the old-flag condition, and so is also different.

Theorem~\ref{thm:cited-thirteen-cohomology} in genus one
expresses each $H^{13}$ coefficient as a sum of rational-tail
Gysin classes. Thus every $\mathcal D_I$ term, after its outer
attachment, is supported on a two-edge tree with a rational
vertex. Apply Lemma~\ref{lem:positive-path-detection} to $\Gamma$,
with leaf genera $(1,1)$ and the leaves distinguished by the
external labels $a,b$, and let $O_\Gamma$ be its open. Such terms,
and the rational paths in the pullback, restrict to zero on
$O_\Gamma$ by that lemma.
Restriction of \eqref{eq:eight-row-coefficients-double-loop}
to $O_\Gamma$ and its $(11,2,2)$ self-intersection consequently
forces the selected coefficient to vanish. Applying this
argument to every labelled path gives $z_T=0$.

\emph{Eliminating the elliptic tails.}
Write $z_A$ for the remaining $H^{13}$ coefficient with
elliptic external label set $A\subseteq I$. If some $z_A$
is nonzero, choose one with $|A|$ minimal. It contains an
old flag and neither $a$ nor $b$. In $r(x)$ it gives a tail
with genus-two partner on $J\setminus A$. Apply
Lemma~\ref{lem:minimal-elliptic-tail-detection} with partner genus
$h=2$ and $J=A\sqcup(J\setminus A)$, with its open
$W_A\subseteq\Mbar_{3,J}$: a tail of
type $A'$ can meet $W_A$ only for $A'\subseteq A$.
The proper subsets have zero coefficient by minimality.
Every tail in $s^*r(x)$ contains $a$ or $b$ on its elliptic
side, so none meets $W_A$. The $(13,2)$ self-intersection
of the restriction of \eqref{eq:eight-row-coefficients-double-loop}
is therefore
\[
 -z_A|_{\mathrm{ct}}\otimes\psi_q=0.
\]
The same lemma makes this map injective, a contradiction.
Hence $z_D=0$ as well. Hence $x=0$.
\end{proof}

\begin{lemma}\label{lem:eight-row-coefficients-small-genus-three}
The following multiplicities are direct sums of the indicated
numbers of copies of $\Pmot$:
\[
 \begin{array}{c|c|r}
 |L|&\theta&M_\theta(H^{15}(\Mbar_{3,L}))\\\hline
 10&(2,1^8)&1\\
 11&(3,1^8)&2\\
 11&(2,2,1^7)&2\\
 12&(3,2,1^7)&4
 \end{array}
\]
\end{lemma}

\begin{proof}
\emph{The nine-row ordinary source.}
Proposition~\ref{prop:genus-three-generation} supplies ordinary
generation. The complete ordinary source has row bound nine by
Lemma~\ref{lem:row-bound-calculus}(3), and so has its compact image
$H^{15}(\Mbar_{3,L})$ by Lemma~\ref{lem:marking-supports-row-bounds}(iii).
We identify the nine-row coordinates of the source.
On a separating source the degree-thirteen factor
has at least nine rows after fixing its node; the mixed
$H^{11}\otimes H^2$ sectors have at least ten. On the
nonseparating normalization use the independent elliptic-tail
coordinates of Theorem~\ref{thm:cited-thirteen-cohomology}
in genus two. If neither loop flag lies on the inner elliptic
factor, at least ten rows remain. If one does, fixing it
and the inner node leaves at least nine. If both do, write
the hook as the tenth exterior power of the standard
representation and restrict its three distinguished flags: on $a$ external flags
the restricted standard representation is
$\operatorname{Std}_{[a]}\oplus\operatorname{Std}_{[3]}\oplus\mathbb Q$,
and external exterior degree eight is
paired with $\operatorname{sgn}_3\oplus\operatorname{Std}_{[3]}$.
Taking invariants under a transposition eliminates the sign summand and gives a
one-dimensional fixed space in $\operatorname{Std}_{[3]}$; this is the
nine-row two-loop-flag coordinate.

For the nine-row part, the hook on a center with $a$ external
flags contributes $V_{(a-8,1^8)}$, and exchange of its two
attaching flags acts by minus one. The surviving separating
coordinates are elliptic $H^{13}$ tails with genus-two
partners, and the independent inner elliptic-tail coordinates
in higher-genus $H^{13}$ factors. In the latter coordinates
the outer node must lie on the inner elliptic factor.
They therefore recover a centered path together with its
chosen inner leaf. The nonseparating coordinates divide
into the one-loop-flag and two-loop-flag cases just described.

\emph{Eliminating the redundant factorizations.}
Use the face maps of Definition~\ref{def:low-genus-ordinary-row};
their composites with ordinary Gysin are zero by the
normal-crossings row. A parallel-edge graph has selected-edge
stabilizer of order one and target loop group of order two.
Its two signed faces add to twice the transfer of one labelled
clutching. Projection to one of the two inner coordinates
recovers twice the original hook. Thus these faces eliminate the
entire one-loop-flag part.

Next take a bridge with a loop on its decorated elliptic
vertex. Contracting the bridge is the identity on the
two-loop-flag invariant coordinate: its source and target
loop groups both have order two. The other face is minus
one half of the labelled loop Gysin into a separating
coordinate, since its target group is trivial. This is
the graph of a specified map out of the independent
two-loop-flag coordinate, and eliminates that coordinate
without imposing a relation on the remaining separating
part.

A centered path with leaf genera zero and two has trivial
stabilizers. Its faces identify its independent higher-genus
coordinate with its rational-tail Gysin image in the
elliptic $H^{13}$ source. For two elliptic leaves distinguished
by external labels, the faces similarly identify the two
independent inner-tail factorizations. Each resulting
coordinate recovers the center labels, the inner leaf
labels, and the outer leaf labels, so no different path
uses that coordinate. If both elliptic leaves are unmarked,
their exchange acts by minus one on the local nine-row
hook. The two oriented faces add with coefficient two
and kill the sole factorization; the ordinary invariant
path source is zero in exactly this case.

These eliminations leave the elliptic $H^{13}$ tail
source and the ordinary paths with elliptic center and
two elliptic leaves. On the four partitions in the
statement the elliptic $H^{13}$ source is zero. Its nine-row
coefficients are those of
\[
 \sum_{k\geq1}s_{(k,1^8)}EE_{\geq3},
\]
which starts in degree twelve with $s_{(1^9)}h_3$ and has
zero coefficient at $(3,2,1^7)$. The positive-path source
is injective by Lemma~\ref{lem:positive-path-detection}, applied
with leaf genera $(1,1)$: its nonzero nine-row coordinates have
externally distinguished leaves, and the opens $O_\Gamma$ of that
lemma isolate the coefficients. Thus this quotient maps isomorphically
onto the compact components in question. All further
face relations, including those from double-loop graphs,
map to zero in this quotient and impose no further relation.

\emph{Counting the ordinary paths.}
Because exchange of the node flags acts by minus one,
the ordinary unordered leaves contribute $e_2[E]$.
Their nine-row coefficients are therefore those of
\[
 \sum_{k\geq1}s_{(k,1^8)}e_2[E].
\]
In complementary degrees zero through three, $e_2[E]$
has components $0,h_1,h_1^2,h_3+h_1h_2$.
The contributions in increasing order of the hook length
$k$ are respectively $1$, $1+1$, $1+1$, and $1+2+1$
for the four partitions displayed. These give $1,2,2,4$.
\end{proof}

\begin{proposition}\label{prop:g5-coefficient-eight-two-one}
Let $F=[11]$ and $\mu=(3,2,1^6)$.
The map $M_\mu(q_F)$ is injective with source $\Pmot^{26}$.
The map $M_\mu(\beta_{5,F})$ is injective with source $\Pmot^{59}$.
Consequently
\[
 M_\mu(H^{15}(\Mbar_{5,F}))=0.
\]
\end{proposition}

\begin{proof}
\emph{The nonseparating map and its source.}
Lemma~\ref{lem:eight-row-coefficients-double-loop-injection}
proves injectivity on this $\mu$. The horizontal two-strip rule for
the ordinary invariants of the two old flags
(Lemma~\ref{lem:row-bound-calculus}(1)) and the nine-row bound of
Lemma~\ref{lem:eight-row-coefficients-nine-row-counts}(i) leave precisely
\[
 \theta_1=(4,2,1^7),\qquad
 \theta_2=(3,3,1^7),\qquad
 \theta_3=(3,2,2,1^6)
\]
as partitions of thirteen contributing to $N_{5,F}$, each
once. The polynomials of
Lemma~\ref{lem:eight-row-coefficients-nine-row-counts}(ii) are
\[
 \begin{array}{c|c|r}
 \theta&f_\theta(z)&f_\theta(1)+\sum_{j\geq3}[z^j]f_\theta(z)\\\hline
 \theta_1&3+6z+4z^2+2z^3&17\\
 \theta_2&1+2z+3z^2&6\\
 \theta_3&2z+z^2&3
 \end{array}
\]
Thus $M_\mu(N_{5,F})\cong\Pmot^{26}$.

\emph{The entire separating source.}
By Lemma~\ref{lem:marking-supports-row-bounds}(iv), the mixed
K\"unneth sectors $(13,2)$, $(2,13)$, $(11,4)$, $(4,11)$ of
$C^1_{\rm sep}$ have row bound nine and contribute nothing to
$M_\mu$, and a genus-zero degree-fifteen factor
vanishes by Theorem~\ref{thm:cited-genus-zero-cycles}. Thus
only degree-fifteen factors with unit partners contribute.
A genus-one factor has at most twelve flags and vanishes
by Theorems~\ref{thm:genus-one} and~\ref{thm:motivic-types}.
For genera two, three, and four, the compact factor has
at least nine rows by Lemma~\ref{lem:marking-supports-row-bounds}(iii).
The same bound holds for a genus-five factor here, since
its rational partner leaves at most ten flags
(Lemma~\ref{lem:eight-row-coefficients-nine-row-counts}(i)).

Let $b$ be the number of external labels on the unit
partner. Fixing the node on the decorated factor and
then inducing with $h_b$ requires exactly the following
one-corner and horizontal-strip possibilities
(Lemma~\ref{lem:row-bound-calculus}(1)). The last
two columns give the compact multiplicities in genera
three and four:
\[
 \begin{array}{c|c|c|rr}
 b&\text{external shape}&\text{full decorated shape}&g=3&g=4\\\hline
 0&(3,2,1^6)&(3,2,1^7)&4&8\\
 1&(3,1^7)&(3,1^8)&2&6\\
 1&(2,2,1^6)&(2,2,1^7)&2&3\\
 2&(2,1^7)&(2,1^8)&1&3
 \end{array}
\]
Every branching and Pieri coefficient is one. Indeed an
eight-row external shape must be obtained by removing the
bottom singleton of a nine-row decorated shape; interlacing
with $\mu$ gives precisely the four rows of the table.
The genus-three entries were proved in the preceding
lemma. For genus four the respective polynomials
$f_\theta(z)$ are $2+4z+2z^2$, $3+2z+z^2$, $1+2z$,
and $2+z$, giving the displayed entries.

All four genus-two entries are zero. In degrees at most
eleven Theorem~\ref{thm:genus-two} has no nine-row
constituent; in degree twelve its only possible nine-row
term comes from $EGE_{\geq3}$ and is $s_{(1^9)}h_3$.
It has zero coefficient at $(3,2,1^7)$. Thus positive
partners contribute $\Pmot^9$ with decorated genus three
and $\Pmot^{20}$ with decorated genus four. For a rational
partner stability requires $b\geq2$, leaving only the
last row of the table. Its full decorated genus-five
shape is $(2,1^8)$ on ten flags, contributing $\Pmot^4$
by Lemma~\ref{lem:eight-row-coefficients-nine-row-counts}(iii).
Consequently the complete source, including all label
allocations, is
\[
 M_\mu(C^1_{5,F})
 \cong\Pmot^{26}\oplus\Pmot^{20}\oplus\Pmot^9\oplus\Pmot^4
 \cong\Pmot^{59}.
\]

\emph{The full compact map.}
Injectivity of $M_\mu(q_F)$ and
Lemma~\ref{lem:eight-row-coefficients-compact-row-injection} give
injectivity of $M_\mu(\beta_{5,F})$ on the source just counted.
Since $15<19$, Proposition~\ref{prop:compact-restriction-row}
makes $\alpha$ injective. The identity $\beta\alpha=0$ therefore
gives $M_\mu(H^{15}(\Mbar_{5,F}))=0$.
\end{proof}

\begin{proposition}\label{prop:g5-coefficient-eight-one-one-one}
Let $F=[11]$ and $\mu=(4,1^7)$.
The map $M_\mu(q_F)$ is injective with source $\Pmot^{35}$,
and $M_\mu(\beta_{5,F})$ is injective. Consequently
\[
 M_\mu(H^{15}(\Mbar_{5,F}))=0.
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:eight-row-coefficients-double-loop-injection}
gives injectivity of $M_\mu(q_F)$. A horizontal two-strip above
$\mu$ (Lemma~\ref{lem:row-bound-calculus}(1)), with exactly one new
row by the nine-row bound of
Lemma~\ref{lem:eight-row-coefficients-nine-row-counts}(i), leaves the
two genus-four shapes
\[
 (5,1^8),\qquad (4,2,1^7),
\]
each with coefficient one. Their polynomials in
Lemma~\ref{lem:eight-row-coefficients-nine-row-counts}(ii) are
$5+4z+3z^2+2z^3+z^4$ and $3+6z+4z^2+2z^3$.
The corresponding multiplicities are $18$ and $17$, so
$M_\mu(N_{5,F})\cong\Pmot^{35}$.

Lemma~\ref{lem:eight-row-coefficients-compact-row-injection} now
gives injectivity of $M_\mu(\beta_{5,F})$ and, as in the proof of
Proposition~\ref{prop:g5-coefficient-eight-two-one},
$M_\mu(H^{15}(\Mbar_{5,F}))=0$.
\end{proof}

\begin{theorem}[Vanishing of the genus-five coefficients]
\label{thm:genus-five-coefficient-vanishings}
For every $\lambda\in\mathscr R_{11}$ one has $\mathcal C_\lambda=0$.
\end{theorem}

\begin{proof}
For $\lambda=(11)$ and $\lambda=(10,1)$ this is
Proposition~\ref{prop:g5-coefficient-eleven-ten}.
Proposition~\ref{prop:g5-coefficient-nine-two} proves
$\mathcal C_{(9,2)}=\mathcal C_{(8,3)}=0$, and
Proposition~\ref{prop:g5-coefficient-nine-one-one} proves $\mathcal C_{(9,1,1)}=0$.
For the two remaining coefficients, the
ordinary genus-five image has at least nine rows by
Theorem~\ref{thm:ordinary-image}. At eleven markings,
Proposition~\ref{prop:genus-five-support} therefore identifies
the compact multiplicities at $(3,2,1^6)$ and $(4,1^7)$ with
$\mathcal C_{(8,2,1)}$ and $\mathcal C_{(8,1,1,1)}$, respectively.
Propositions~\ref{prop:g5-coefficient-eight-two-one} and
\ref{prop:g5-coefficient-eight-one-one-one} make both multiplicities
zero.
\end{proof}

\begin{corollary}[The genus-five base]\label{thm:genus-five-base}
For every $n\geq0$, the complete ordinary one-edge Gysin map
$\Phi^{15}_{5,n,\mathrm B}$ is surjective, and $\mathcal O_{5,n}=0$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:genus-five-initial} proves the assertion
for $0\leq n\leq10$. For $n\geq11$, the support
isomorphism in Proposition~\ref{prop:genus-five-support}
expresses $\mathcal O_{5,n}$ as the induction of the seven
eleven-marking coefficients.
Theorem~\ref{thm:genus-five-coefficient-vanishings}
makes all seven coefficients zero. Thus $\mathcal O_{5,n}=0$.
The exact sequence of the same support proposition then
identifies the image of the complete ordinary one-edge
map with all of $H^{15}(\Mbar_{5,n})$.
\end{proof}

\section{Ordinary lifting}\label{sec:15-ordinary-lifting}

We recover ordinary boundary classes from their nonseparating restrictions.
The two ingredients are descent for rooted divisor classes and detection
of parallel classes modulo the complete separating image.

\begin{definition}\label{def:rooted-picard-quotient}
For $h\geq2$ and $q\in J$, set
\[
\mathcal B_{h,J;q}
=\operatorname{span}_{\mathbb Q}
\{\delta_{0,A}:q\in A\subseteq J,\ |A|\geq2\},
\qquad
\overline{\mathcal P}_{h,J;q}
=H^2(\Mbar_{h,J})/\mathcal B_{h,J;q}.
\]
Only stable divisors are included. For $h\ge3$ the quotient map
restricts to an isomorphism
$\Pi^\circ_{h,J;q}\otimes\Lmot\xrightarrow{\sim}\overline{\mathcal P}_{h,J;q}$,
by the basis clause of Theorem~\ref{thm:cited-divisor-generation} and
Corollary~\ref{cor:ordinary-image-rooted-picard-basis}.
\end{definition}

\begin{lemma}[Rooted Picard descent]\label{lem:rooted-picard-descent}
For $h\geq4$, nonseparating pullback gives an injection
\[
\xi_{cd}^*:\overline{\mathcal P}_{h,J;q}\longrightarrow
\overline{\mathcal P}_{h-1,J\cup\{c,d\};q}^{\langle(c\,d)\rangle}.
\]
For $h\geq5$, choose further distinct flags $a,b$, let $\nu_{ab}$
glue $a,b$, and put $s=(a\,c)(b\,d)$. The sequence
\[
0\longrightarrow\overline{\mathcal P}_{h,J;q}
\xrightarrow{\ \xi_{cd}^*\ }
\overline{\mathcal P}_{h-1,J\cup\{c,d\};q}^{\langle(c\,d)\rangle}
\xrightarrow{\ (1-s^*)\nu_{ab}^*\ }
\overline{\mathcal P}_{h-2,J\cup\{a,b,c,d\};q}
\]
is exact at its first two nonzero terms.
\end{lemma}

\begin{proof}
All genera in the first comparison are at least three; the same holds
for all three genera in the second.

\smallskip\noindent\emph{One-loop injectivity.}
By Theorem~\ref{thm:cited-nonseparating-divisor-pullbacks},
$\xi_{cd}^*\delta_{0,A}=\delta_{0,A}$ for every omitted rational-root
tail, so the quotient map is well-defined. The coefficients of
$\kappa_1$, of $\psi_i$ for $i\in J$, and of $\delta_{\mathrm{irr}}$
are preserved. If a class pulls back to zero, these coefficients vanish.

Distinguish the side carrying $q$ in each remaining source divisor. This
side has positive genus. If its other side has positive genus, normalize
there; the $q$-side remains positive. If the other side is rational,
normalize on the $q$-side, whose genus decreases from $h$ to $h-1$.
In either case the result is a stable retained target divisor. Gluing
$c,d$ recovers the unique source divisor, so distinct source coefficients
cannot cancel. The image is fixed by $(c\,d)$.

\smallskip\noindent\emph{Reduction to separating divisors.}
Assume $h\ge5$. Gluing the two pairs commutes, so the displayed maps
compose to zero, also after passing to the rooted quotients. Let $\eta$
be in the kernel of the second map, and write
\[
 \eta=\lambda\kappa_1+\sum_{i\in J}\mu_i\psi_i
       +\varepsilon(\psi_c+\psi_d)
       +\gamma\delta_{\mathrm{irr}}+\eta_{\mathrm{sep}},
\]
where $\eta_{\mathrm{sep}}$ is a linear combination of the retained separating divisor classes.
The coefficient of $\psi_c$ in $(1-s^*)\nu_{ab}^*\eta$ is
$\varepsilon+\gamma$: the new cotangent coefficients in the pullback
of $\delta_{\mathrm{irr}}$ are both $-1$. Thus
$\varepsilon=-\gamma$. Subtract the pullback of
$\lambda\kappa_1+\sum_{i\in J}\mu_i\psi_i+
\gamma\delta_{\mathrm{irr}}$ from genus $h$. The remainder is a pure
separating combination and still satisfies the exchange equation.

A retained divisor separating $c$ from $d$ has a retained pullback
obtained by the choice of vertex used above. This term places $a,b$
together and keeps $c,d$ apart. Every exchanged pullback places $c,d$
together. The target term uniquely recovers its source by gluing $a,b$,
and its coefficient is one. Hence every coefficient separating $c,d$
vanishes.

\smallskip\noindent\emph{Reconstruction of the divisor orbits.}
Put $m=h-1$. Each remaining source divisor is uniquely specified by its
side containing $c,d$ and has the form
\[
 D_{r,A}=\delta_{r,A\cup\{c,d\}},\qquad A\subseteq J.
\]
Its stable indices are $0\le r\le m-1$, together with $r=m$ exactly
when $|J\setminus A|\ge2$. The omitted indices are precisely
\[
 r=0,\ q\in A,\qquad\text{or}\qquad r=m,\ q\notin A.
\]
For $0\le r\le m-1$, normalizing the side without $c,d$ gives the
opposite-pair target with sides
$(r,A\cup\{c,d\})$ and $(m-1-r,(J\setminus A)\cup\{a,b\})$.
This target is omitted exactly when
$r=0,q\in A$ or $r=m-1,q\notin A$. These are exactly the cases in
which one member of the involution
\[
 (r,A)\longleftrightarrow(m-1-r,J\setminus A)
\]
is omitted. When both members are retained, the exchange equation equates
their coefficients. When just one is retained, it imposes no condition
on that coefficient. The other pullback terms put all four labels on
one side and are fixed individually by $s$; they give no further equations.

For each orbit with retained coefficient $f$, take
$f\delta_{r+1,A}$ in genus $h$, using either representative when both
are retained. Its two sides have positive genus, and its pullback is
\[
 f\bigl(D_{r,A}+D_{m-1-r,J\setminus A}\bigr).
\]
If one summand is omitted, this realizes the required single coefficient
in the quotient. The choice of representative does not matter, by
complementarity in genus $h$. Since $q\in J$, these involution orbits
have no fixed point. Finally, a retained $D_{m,A}$ lifts through
$\delta_{0,J\setminus A}$; its rational side excludes $q$.
All formulas count complementary divisors once; the unmarked equal-genus
exception is absent because the root is retained.
\end{proof}

\begin{definition}\label{def:relative-parallel-source}
For $h\ge3$ and finite $L$, let $\mathcal R^{\mathrm{par}}_h(L)$ and
$p_h:\mathcal R^{\mathrm{par}}_h(L)\to H^{15}(\Mbar_{h,L})$ be as in
Definition~\ref{def:g5-parallel-source}; thus
$\mathcal R^{\mathrm{par}}_h(L)=\mathsf R_{h,L}\otimes\Pmot$ and
$p_h=2\Pi_{\rm par}$ in the notation of
Definition~\ref{def:ordinary-summands}. For $h\geq5$ and distinct
$x,y\notin L$, let
\[
H_{xy}:\mathcal R_h^{\mathrm{par}}(L)
\longrightarrow\mathcal R_{h-1}^{\mathrm{par}}(L\sqcup\{x,y\})
\]
place both new markings on the unit partner, acting identically on
the displayed elliptic coefficient.
For $g\geq5$, choose $a,b,c,d\notin F$, set $I=F\sqcup\{c,d\}$,
$I^{(4)}=I\sqcup\{a,b\}$, $t=(c\,d)$, and $s=(a\,c)(b\,d)$, write
$\xi=\xi_{cd}$, let $\nu_{ab}:\Mbar_{g-2,I^{(4)}}\to\Mbar_{g-1,I}$
glue $a,b$, put $\mathfrak q=(1-s^*)\nu_{ab}^*$, and put
\[
\mathcal R^{\mathrm{rel}}_{g,F}
=\mathcal R_{g-1}^{\mathrm{par}}(I)^{\langle t\rangle},
\qquad
\mathcal S_{g,F}=\operatorname{Sep}_{g-1,I}^{\langle t\rangle}.
\]
Let $\mathcal R^{\mathrm{rel},0}_{g,F}$ be the allocation subspace
with neither $c$ nor $d$ on the decorated elliptic vertex.
Define
\[
e^{\mathrm{rel}}_{g,F}:
\mathcal R^{\mathrm{rel}}_{g,F}
\longrightarrow\mathscr Q_{g,F}/\delta(\mathcal S_{g,F}),
\qquad
r\longmapsto[\delta(p_{g-1}(r))].
\]
This is Definition~\ref{def:g5-parallel-source} with $4$ replaced by
$g-1$: for $g=5$ these are $\mathcal R^{\mathrm{par}}_F$,
$B_{\mathrm{sep},F}$, $\mathcal R^{\mathrm{par}}_{0,F}$ of that
definition and the map $e_F$ of
Proposition~\ref{prop:g5-parallel-left-inverse}.
\end{definition}

\begin{lemma}\label{lem:ordinary-lifting-separating-coordinates}
Let $h\ge4$ and let $L$ be a finite marking set.
\begin{enumerate}
\item The complete separating image is
\[
 \operatorname{Sep}_{h,L}
 =\Omega_{h,L}\left(
  (\mathsf D_{h,L}\oplus\mathsf W_{h,L}\oplus\mathsf T_{h,L})
  \otimes\Pmot\right),
\]
\item The map
\[
 \mathcal R_h^{\mathrm{par}}(L)\longrightarrow
 H^{15}(\Mbar_{h,L})/\operatorname{Sep}_{h,L},
 \qquad r\longmapsto[p_h(r)]
\]
is injective.
\end{enumerate}
\end{lemma}
\begin{proof}
The K\"unneth decomposition in Proposition~\ref{prop:h13-input}
consists of $H^{13}\otimes H^0$ and $H^{11}\otimes H^2$, with both
placements. For the latter, the odd factor has genus one. The full
degree-two partner splits as the retained subspace
$\Pi^\circ\otimes\Lmot$ and the span of the rational divisors containing
its attaching flag. This is a direct splitting by the basis clause of
Theorem~\ref{thm:cited-divisor-generation}. The first summand
is exactly the coefficient used in $\mathsf W$. A divisor in the second
summand composes with the elliptic factor to give a
degree-thirteen elliptic Gysin class, hence a $\mathsf D$ coordinate.

An $H^{13}$ coefficient of genus one itself gives $\mathsf D$.
For higher genus, Theorem~\ref{thm:cited-thirteen-cohomology} expresses
the entire coefficient by elliptic $H^{11}$ tails with a positive-genus
unit partner. If the outer attaching flag lies on that partner, the
composition is an endpoint-decorated path, hence a boundary decoration
in the full Picard partner just considered. If the flag lies on the
elliptic factor, two positive leaves give $\mathsf T$, while a rational
outer leaf composes into $\mathsf D$. These exhaust the placements of
the outer flag.

Conversely, the maps realizing $\mathsf D$ and $\mathsf W$ are separating Gysin maps, and a
path class is obtained by composing two separating Gysin maps. The same statement
holds for interchangeable leaves after rational transfer from the ordered
cover. The map $p_h$ is the $\mathsf R\otimes\Pmot$ part of
$\Omega_{h,L}$. Its injectivity modulo the first three summands now
follows from Theorem~\ref{thm:ordinary-image}.
\end{proof}

\begin{proposition}[Relative parallel detection]
\label{prop:relative-parallel-detection}
For $h\geq5$, finite $L$, and distinct new markings $x,y$,
nonseparating pullback satisfies
\[
[\xi_{xy}^*p_h(r)]
=[p_{h-1}(H_{xy}r)]
\quad\hbox{in}\quad
H^{15}(\Mbar_{h-1,L\sqcup\{x,y\}})
  /\operatorname{Sep}_{h-1,L\sqcup\{x,y\}}.
\]
For every $g\geq5$ and finite $F$,
\[
\ker e^{\mathrm{rel}}_{g,F}
=\mathcal R^{\mathrm{rel},0}_{g,F}.
\]
\end{proposition}

\begin{proof}
\smallskip\noindent\emph{Cohomological excess and the four branches.}
Let $A,B$ be stable graphs of the same type and let
$\eta\in H^*(X_B;\mathbb Q)$ be invariant under $\Aut(B)$.
For a common refinement $(\Gamma,f_A,f_B)$, also write $f_A$ and $f_B$
for the induced maps from $X_\Gamma$ to the two vertex products.
The geometric fibre product and excess bundle in
Theorem~\ref{thm:genus-three-excess-cited} give the identity
\begin{equation}\label{eq:ordinary-lifting-odd-pullback}
 \xi_A^*[B,\eta]=\frac1{|\Aut(B)|}
 \sum_{[\Gamma,f_A,f_B]\in\mathcal R(A,B)}
 (f_A)_*\left(f_B^*\eta
   \prod_{\{u_0,v_0\}\in H(f_A,f_B)}
       (-\psi_{u_0}-\psi_{v_0})\right).
\end{equation}
To justify this identity for arbitrary cohomology classes $\eta$, choose an
\'etale atlas with the selected nodes ordered. On this atlas, Gysin pushforward is multiplication by
their Thom classes, followed by extension from a tubular neighborhood.
On each component of the fibre product, transverse branches retain their
Thom classes and common branches contribute the Euler class of the excess
bundle. Its summands are the smoothing lines
$L_{u_0}^{\vee}\otimes L_{v_0}^{\vee}$, whose first Chern classes are
$-\psi_{u_0}-\psi_{v_0}$. This construction gives base change for the
Gysin maps themselves and is compatible with descent on the atlas.
Thom and Euler classes have even degree, so the argument applies to odd
$\eta$ with its coefficient order unchanged. Rational transfer gives
$1/|\Aut(B)|$. The target is the labelled $X_A$, and the common
refinements have fixed target identifications, so there is no further
$1/|\Aut(A)|$ or $1/|\Aut(\Gamma)|$ factor.

Apply \eqref{eq:ordinary-lifting-odd-pullback} with $A$ the one-loop
graph and $B$ the parallel graph, first on the cover ordering its two
edges. The normalized node is one of the following.
\begin{enumerate}
\item A selected edge. The remaining edge becomes separating.
The excess class is $-(\psi_x+\psi_y)$, multiplying the pulled-back
degree-eleven coefficient. The result is an ordinary separating Gysin
with a degree-thirteen coefficient. Both selected edges and both
assignments of $x,y$ are included.
\item A nonseparating node inside the elliptic factor. The coefficient
pulls back to $H^{11}$ in genus zero and vanishes by
Theorem~\ref{thm:cited-genus-zero-cycles}.
\item A nonseparating node inside the genus-$(h-2)$ unit factor. That
factor becomes genus $h-3$ and receives $x,y$. Its smoothing parameter
is independent of the selected-edge parameters, so the labelled
coefficient is one. The simultaneous edge-exchange group is the same
order-two group in both genera. Since $p_h$ and $p_{h-1}$ are both
$2\Pi_{\rm par}$, this branch is exactly $p_{h-1}(H_{xy}r)$.
\item A separating node inside a vertex. It is nonseparating in the
glued curve precisely when the two old attaching flags lie on opposite
sides. After normalization, the selected edges form a three-vertex path
and are both separating. Its class is in the complete separating image.
This includes every stable genus split, every marking allocation, and
the full compact restriction of the odd coefficient.
\end{enumerate}
A node is either selected or internal to one of the two compact vertex
factors, and an internal node is separating or nonseparating. Thus the
list is exhaustive.

The same base-change argument on a separating one-edge source gives
\begin{equation}\label{eq:ordinary-lifting-separating-pullback}
 \xi_{xy}^*\operatorname{Sep}_{h,L}
 \subseteq\operatorname{Sep}_{h-1,L\sqcup\{x,y\}}.
\end{equation}
Indeed, its selected edge is a bridge and stays separating in every
degeneration of its connected vertex factors. It cannot be the normalized
nonseparating node. Base change along it is transverse, and the remaining
bridge carries the full pulled-back degree-thirteen coefficient, which
proves \eqref{eq:ordinary-lifting-separating-pullback}.

For $g=5$ the second assertion is the last assertion of
Proposition~\ref{prop:g5-parallel-left-inverse}, by the identification
in Definition~\ref{def:relative-parallel-source}.

\smallskip\noindent\emph{The quotient detector.}
Fix $g\ge6$, with $I^{(4)}$, $s$, $\nu_{ab}$ of
Definition~\ref{def:relative-parallel-source}.
Project $C^2_{g,F}$ onto the graph with one genus-$(g-2)$
vertex and two loops. On its labelled cover, trivialize the determinant
by $e_{ab}\wedge e_{cd}$, and call this coefficient projection
$\operatorname{pr}_{\mathrm{dl}}$. Each individual pair reversal is
positive, while the exchange $s$ is negative. The definition of $\beta$
in Definition~\ref{def:compact-boundary-row} gives
\[
 \operatorname{pr}_{\mathrm{dl}}\beta(0,u)
   =(1-s^*)\nu_{ab}^*u\qquad(u\in N_{g,F}).
\]
Both contractions of this graph are nonseparating. Consequently
$\operatorname{pr}_{\mathrm{dl}}\beta(C^1_{\rm sep})=0$, with the
entire compact separating source included.
By \eqref{eq:ordinary-lifting-separating-pullback}, the image of
$\operatorname{pr}_{\mathrm{dl}}\beta(0,\mathcal S_{g,F})$ is contained
in $\operatorname{Sep}_{g-2,I^{(4)}}$. Hence the map
\[
 \begin{aligned}
 \mathcal D_{g,F}:\mathscr Q_{g,F}/\delta(\mathcal S_{g,F})
 &\longrightarrow
 H^{15}(\Mbar_{g-2,I^{(4)}})/\operatorname{Sep}_{g-2,I^{(4)}},\\
 [v]&\longmapsto[\operatorname{pr}_{\mathrm{dl}}v]
 \end{aligned}
\]
is well-defined, where $v$ is a representative in $C^2_{g,F}$.

The first assertion, applied with $h=g-1$, and relabelling equivariance give
\[
 \mathcal D_{g,F}e^{\mathrm{rel}}_{g,F}(r)
 =\left[p_{g-2}\bigl((1-s^*)H_{ab}r\bigr)\right].
\]
Lemma~\ref{lem:ordinary-lifting-separating-coordinates} makes $p_{g-2}$
injective in this quotient because $g-2\ge4$.
Split $\mathcal R^{\mathrm{rel}}_{g,F}$ into
$\mathcal R^{\mathrm{rel},0}_{g,F}$ and the allocation subspace
$\mathcal R^{\mathrm{rel},+}_{g,F}$ whose elliptic marking set meets
$\{c,d\}$. On the first subspace all four labels lie on the unit partner
after $H_{ab}$, so $s^*H_{ab}=H_{ab}$. On the second, the image of
$H_{ab}$ has elliptic marking set meeting $\{c,d\}$ and avoiding
$\{a,b\}$, while the image of $s^*H_{ab}$ meets $\{a,b\}$ and avoids
$\{c,d\}$. These are disjoint supports in the labelled direct sum.
Projection onto the former support recovers $H_{ab}r$, and $H_{ab}$
is the identity on each displayed coefficient. Thus
$(1-s^*)H_{ab}$ is injective on $\mathcal R^{\mathrm{rel},+}_{g,F}$.
Taking $t$-invariants pairs the one-$c,d$ allocations or takes invariants
within the two-$c,d$ allocations; it never identifies the two supports
just distinguished. It follows that
$\ker e^{\mathrm{rel}}_{g,F}\subseteq\mathcal R^{\mathrm{rel},0}_{g,F}$.

\smallskip\noindent\emph{Lifts of the remaining allocations.}
For $r_0\in\mathcal R^{\mathrm{rel},0}_{g,F}$, let
$\widetilde r_0\in\mathcal R_g^{\mathrm{par}}(F)$ be its identical
elliptic coefficients, so $H_{cd}\widetilde r_0=r_0$, and put
$z=p_g(\widetilde r_0)$. The first assertion in genus $g$ gives
\[
 \xi_{cd}^*z-p_{g-1}(r_0)\in\mathcal S_{g,F}.
\]
The difference is $t$-invariant since both terms are. Write
$\alpha(z)=(v_{\rm sep},\xi_{cd}^*z)$ in the full compact row.
Proposition~\ref{prop:compact-restriction-row} yields
$\beta\alpha(z)=0$, whence
$\delta(\xi_{cd}^*z)=[-\beta(v_{\rm sep},0)]=0$.
Hence $e^{\mathrm{rel}}_{g,F}(r_0)=0$.
\end{proof}

\begin{theorem}[Ordinary lifting]\label{thm:ordinary-lifting}
For every $g\geq6$ and finite $F$, nonseparating pullback preserves
the ordinary image, and the sequence
\[
0\longrightarrow\mathcal I_{g,F}\xrightarrow{\xi^*}
\mathcal I_{g-1,F\cup\{c,d\}}^{\langle t\rangle}
\xrightarrow{\delta}\mathscr Q_{g,F}
\]
is exact at the first two nonzero terms.
\end{theorem}

\begin{proof}
\smallskip\noindent\emph{The four image subspaces.}
For every $h\ge4$ and finite $L$, define the subspaces of
$H^{15}(\Mbar_{h,L})$
\[
\begin{aligned}
 D_h(L)&=\Gamma_D(\mathsf D_{h,L}\otimes\Pmot),&
 W_h(L)&=\Theta(\mathsf W_{h,L}\otimes\Pmot),\\
 T_h(L)&=J_{\rm path}(\mathsf T_{h,L}\otimes\Pmot),&
 R_h(L)&=p_h(\mathcal R_h^{\mathrm{par}}(L)).
\end{aligned}
\]
The domains and maps here are those of
Definition~\ref{def:ordinary-summands}. In particular, for an elliptic
allocation $A\subseteq L$, the degree-two partner coefficient in
$W_h(L)$ lies in
\[
 \Pi^\circ_{h-1,(L\setminus A)\cup\{q\};q}\otimes\Lmot
 \subset H^2(\Mbar_{h-1,(L\setminus A)\cup\{q\}})
\]
(Definition~\ref{def:rooted-picard-quotient}).
An omitted rational
divisor containing $q$ is excluded from the domain of $\Theta$. Gluing
its rational component to the elliptic factor first gives an
$H^{13}$ class on the resulting genus-one component; its remaining
attachment is the $\Gamma_D$ map.

Theorem~\ref{thm:ordinary-image} and
Lemma~\ref{lem:ordinary-lifting-separating-coordinates} now give
\[
 \begin{aligned}
 \mathcal I_{h,L}&=D_h(L)\oplus W_h(L)\oplus T_h(L)\oplus R_h(L),\\
 \operatorname{Sep}_{h,L}&=D_h(L)\oplus W_h(L)\oplus T_h(L).
 \end{aligned}
\]
All subsequent coordinate projections are projections in this cohomological
direct sum, with the cohomology coefficients and their Tate factors
retained.

\smallskip\noindent\emph{Pullback preserves the ordinary image.}
Let $h\ge5$ and let $v,w$ be new flags. For the graphs defining
$D_h,W_h,T_h$, every selected edge is a bridge. A selected bridge,
or a separating node inside a vertex of this tree, cannot be the
normalized nonseparating node. Formula
\eqref{eq:ordinary-lifting-odd-pullback} therefore gives transverse base
change along the selected edges. The possible internal nonseparating
normalizations give the following complete list.

On $D_h$, the pair $v,w$ lies on the unit partner and the elliptic
$H^{13}$ coefficient is unchanged. The other possible branch pulls that
coefficient to genus zero and vanishes. On $W_h$, the pair lies on the
Picard partner, and its coefficient is the nonseparating $H^2$
pullback. Its retained projection is the map on
$\overline{\mathcal P}$; every omitted rational-root term is a
$D_{h-1}$ correction by the preceding composition. Normalization of the
elliptic $H^{11}$ factor again vanishes. Both vanishings follow from
Theorem~\ref{thm:cited-genus-zero-cycles}.

On a path in $T_h$, normalization of a unit leaf of genus at least two
lowers its genus by one and puts $v,w$ there, leaving the elliptic
coefficient unchanged. A genus-one unit leaf becomes rational; composing
it into the center gives an $H^{13}$ elliptic coefficient in $D_{h-1}$.
Normalization of the decorated genus-one center vanishes. Every surviving
branch has coefficient one on the ordered cover. If the two leaves
upstairs are identical, the two branches are exchanged by the graph
involution; division by its order gives one copy of the invariant
coefficient. If they are distinct, each branch occurs once.

Finally, Proposition~\ref{prop:relative-parallel-detection} gives the
$R_h$ pullback modulo the full separating image. Consequently the
pullbacks have the triangular form
\[
\begin{aligned}
 D_h&\longrightarrow D_{h-1},&
 W_h&\longrightarrow W_{h-1}+D_{h-1},\\
 T_h&\longrightarrow T_{h-1}+D_{h-1},&
 R_h&\longrightarrow R_{h-1}+\operatorname{Sep}_{h-1},
\end{aligned}
\]
with marking sets as above.

\smallskip\noindent\emph{Parallel lifts and the two-loop equation.}
$\delta\circ\xi_{cd}^*=0$ on $\mathcal I_{g,F}$
(Proposition~\ref{prop:compact-restriction-row}, as at the end of the
proof of Proposition~\ref{prop:relative-parallel-detection}).

Let $x^{(0)}\in\mathcal I_{g-1,I}^{\langle t\rangle}$ satisfy
$\delta(x^{(0)})=0$. Its parallel coefficient
$\varrho\in\mathcal R^{\mathrm{rel}}_{g,F}$ satisfies
$e^{\mathrm{rel}}_{g,F}(\varrho)=0$ because all other coordinates lie in
$\mathcal S_{g,F}$. Proposition~\ref{prop:relative-parallel-detection}
therefore places $\varrho$ in $\mathcal R^{\mathrm{rel},0}_{g,F}$.
Let $\widetilde\varrho\in\mathcal R_g^{\mathrm{par}}(F)$ have those same
coefficients and set $z_R=p_g(\widetilde\varrho)$.
Its pullback has parallel coefficient $\varrho$ and separating
corrections. Thus
\[
 \begin{gathered}
 x^{(1)}=x^{(0)}-\xi_{cd}^*z_R,\qquad \delta(x^{(1)})=0,\\
 x^{(1)}\in
 (D_{g-1}(I)\oplus W_{g-1}(I)\oplus T_{g-1}(I))^{\langle t\rangle}.
 \end{gathered}
\]
The two-loop projection annihilates $\beta(C^1_{\rm sep})$, as in
the proof of Proposition~\ref{prop:relative-parallel-detection}.
Its value on $\beta(0,x^{(1)})$ is $\mathfrak q(x^{(1)})$.
Hence $\mathfrak q(x^{(1)})=0$. Each further subtraction below is a
pullback and preserves both kernel conditions.

\smallskip\noindent\emph{Picard lifts.}
Project $\mathfrak q(x^{(1)})$ to $W_{g-2}(I^{(4)})$; only
the $W$ coordinate of $x^{(1)}$ contributes. If its elliptic allocation
$A\subseteq I$ meets $\{c,d\}$, the $\nu_{ab}^*$ image meets
$\{c,d\}$ and avoids $\{a,b\}$ on the elliptic factor, while its
exchanged image has the opposite support. On this allocation the
coefficient map is the identity on $H^{11}$ tensored with rooted
Picard pullback from partner genus $g-2\ge4$. It is injective by
Lemma~\ref{lem:rooted-picard-descent}. The disjoint supports force all
such $W$ coefficients to vanish. Rational tensor products and the
finite $t$-invariants preserve this injection.

For $A\subseteq F$, put $M_A=(F\setminus A)\cup\{q\}$. The elliptic
coefficient is unchanged by all four flags, and the $W$ equation is
exactly the equalizer of Lemma~\ref{lem:rooted-picard-descent} with
higher partner genus $g-1\ge5$ and root $q$. Choose the unique retained
representative of each lifted divisor coefficient and apply $\Theta$ in
genus $g$. Their sum is a class $z_W\in W_g(F)$. The pullback
$\xi_{cd}^*z_W$ has all the required $W$ coefficients, no $T$
coefficient, and its full rational-root $D$ corrections. Thus
$x^{(2)}=x^{(1)}-\xi_{cd}^*z_W$ lies in $D+T$ and still satisfies
$\mathfrak q(x^{(2)})=0$.

\smallskip\noindent\emph{Path lifts.}
Put $k=g-2\ge4$. A path in $T_{g-1}(I)$ has positive leaf genera
summing to $k$. If $c,d$ are not together on one unit leaf, normalize
a leaf of genus at least two. This gives a nonzero $T_{g-2}$ term
with $a,b$ on that leaf and with the original placement of $c,d$.
No exchanged term has this support, since every exchanged $T$ term
has $c,d$ on a single unit leaf. Gluing $a,b$ uniquely recovers the
source path, so no other source coefficient cancels it. These allocations
therefore vanish in the $T$ coordinate of $x^{(2)}$.

Distinguish the leaf carrying $c,d$ in each remaining path. Write its
center markings as $A$, its distinguished leaf as
$(r,B\cup\{c,d\})$, and its other leaf as $(k-r,C)$, where
$F=A\sqcup B\sqcup C$ and $1\le r\le k-1$. Write
\[
 z_{r,A,B,C}\in H^{11}(\Mbar_{1,A\cup\{p_1,p_2\}})(-2)
\]
for its coefficient, with $p_1$ attaching to the distinguished leaf.
That leaf is distinguished by its labels, so this source has no
leaf-exchange automorphism. For $1\le r\le k-2$, normalize the other
leaf. Comparing the target with its exchanged target gives exactly
\[
 z_{r,A,B,C}=(p_1\,p_2)^*z_{k-1-r,A,C,B}.
\]
The other $T$ targets put all four flags on one leaf and are individually
fixed by $s$. At $r=k-1$, normalization of the other, genus-one leaf
is a $D$ term and gives no additional $T$ equation.

For each two-element orbit of the displayed equation, take the genus-$g$
path with center $A$ and ordered leaves $(r+1,B)$ and $(k-r,C)$,
with coefficient $z_{r,A,B,C}$. Both leaf genera are at least two;
its two normalization branches give exactly the prescribed orbit.
Changing the orbit representative exchanges the attaching flags and
leaves the ordinary class unchanged. A fixed orbit occurs precisely for
$B=C=\varnothing$ and $2r=k-1$. Its coefficient is invariant under
$(p_1\,p_2)$, exactly the ordinary automorphism condition on the
two equal unmarked leaves upstairs. The quotient pullback has coefficient
one by the transfer calculation above.

For each remaining $r=k-1$ coordinate, use the genus-$g$ path with
leaves $(k,B)$ and $(1,C)$. Normalizing the first leaf gives the required
$T$ coefficient. Normalizing the genus-one leaf gives a rational leaf
with markings $C\cup\{c,d\}$; composing its Gysin with the center
produces a $D$ correction, which is retained. Summing these path
classes gives $z_T\in T_g(F)$. Thus
$x^{(3)}=x^{(2)}-\xi_{cd}^*z_T$ has only $D$ coordinates and
$\mathfrak q(x^{(3)})=0$.

\smallskip\noindent\emph{Elliptic-tail lifts and exactness.}
On $D_{g-1}(I)$, the map $\nu_{ab}^*$ preserves each elliptic
$H^{13}$ coefficient and places $a,b$ on its unit partner. The
allocations meeting $\{c,d\}$ and their exchanged allocations have
disjoint supports in the $D_{g-2}(I^{(4)})$ direct sum.
Thus $\mathfrak q(x^{(3)})=0$ forces all those coefficients to vanish.
The remaining allocations are contained in $F$ and are exactly the
pullbacks of the corresponding genus-$g$ elliptic tails. Let $z_D$
be their $\Gamma_D$ image. Adding the four pullbacks gives
\[
 x^{(0)}=\xi_{cd}^*(z_R+z_W+z_T+z_D).
\]
Every separating correction was included in the pullback being
subtracted. This proves the required kernel inclusion; the converse was
established by $\beta\alpha=0$ above.

\smallskip\noindent\emph{Injectivity.}
Suppose $z\in\mathcal I_{g,F}$ has $\xi_{cd}^*z=0$. The parallel
projection of this pullback is the unchanged coefficient placed by
$H_{cd}$, so its injectivity and the direct ordinary decomposition force
the $R$ coefficient of $z$ to vanish. The $W$ projection is then the
rooted Picard pullback at each elliptic allocation, which is injective
by Lemma~\ref{lem:rooted-picard-descent}; hence the $W$ coefficient
vanishes. A path in the higher genus has leaf genera summing to $g-1\ge5$, so
at least one leaf has genus at least two. Normalizing it gives a
$T$ target that uniquely determines the original path by gluing $c,d$,
with unchanged coefficient. Equal unmarked leaves are detected with
coefficient one on their invariant subspace. Therefore the $T$ coefficient
also vanishes. Finally the $D$ pullback is the identity on its coefficients
in distinct allocations, so $z=0$.
\end{proof}

\section{Proof of the main theorem}\label{sec:16-main-proof}

\begin{theorem}[Uniform high-genus character]\label{thm:uniform-high-genus}
Use the series of Definition~\ref{def:common-series}.
For $g\geq4$, let $t_g=\lfloor(g-2)/2\rfloor$ and let $\epsilon_g$ be $1$
for odd $g$ and $0$ for even $g$. Then
\[
B_g=E\frac{\partial U}{\partial p_1}+H(3E+(g-1)E^2)
 +t_g(H+G)E^2+\epsilon_g(Hh_2[E]+Ge_2[E]).
\]
The degree-$n$ part is $\ch(\En_{g,n})$,
which is nonzero exactly for $n\geq9$, with the stated realizations in cohomology.
The full ordinary Gysin map is surjective and
$W_{15}H^{15}(\Mopen_{g,n})=0$ for all $g\geq4$ and $n\geq0$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:genus-four-base} and
Corollary~\ref{thm:genus-five-base} give surjectivity of the complete ordinary
one-edge Gysin map and vanishing of the open weight piece in those two
genera.

\emph{Induction in the genus.}
Assume $g\geq6$ and that the complete ordinary map is surjective in genus
$g-1$ for every finite marking set.  Let $F$ be finite, choose new flags
$c,d$, and let
\[
\xi:\Mbar_{g-1,F\cup\{c,d\}}\longrightarrow\Mbar_{g,F}
\]
be the nonseparating clutching map.  For $z\in H^{15}(\Mbar_{g,F})$ put
$x=\xi^*z$.  Then $x$ is fixed by $t=(c\,d)$ and, by the induction
hypothesis, belongs to
$\mathcal I_{g-1,F\cup\{c,d\}}^{\langle t\rangle}$.

Since $\beta\alpha(z)=0$ (Proposition~\ref{prop:compact-restriction-row})
and the remaining coordinates of $\alpha(z)$ lie in $C^1_{\rm sep}$,
$\delta(x)=[\beta(0,x)]=0$ in $\mathscr Q_{g,F}$.
Theorem~\ref{thm:ordinary-lifting} therefore gives $y\in\mathcal I_{g,F}$
with $\xi^*y=x$.  Theorem~\ref{thm:compact-injectivity} implies $y=z$.
Thus $\mathcal I_{g,F}=H^{15}(\Mbar_{g,F})$, completing the induction.

Proposition~\ref{prop:primitive-degree-fifteen-quotient}
identifies the cokernel of the complete ordinary map with
$W_{15}H^{15}(\Mopen_{g,F})$.  Hence the established surjectivity gives
the asserted vanishing for every $g\geq4$.

\emph{Character and realizations.}
Adding the four characteristic series displayed in
Theorem~\ref{thm:ordinary-image} gives the displayed formula for $B_g$.
Since the ordinary
image is the full compact cohomology group, Proposition~\ref{prop:h13-input} gives
\[
H^{15}(\Mbar_{g,n})\cong\En_{g,n}\otimes\Pmot
\]
as pure Hodge structures and, for every prime $\ell$,
\[
H^{15}_{\mathrm{et}}(\Mbar_{g,n,\overline{\mathbb Q}};\mathbb Q_\ell)
\cong(\En_{g,n}\otimes_{\mathbb Q}\mathbb Q_\ell)\otimes\Pmot_\ell,
\]
as a $\Sn_n\times\Gal(\overline{\mathbb Q}/\mathbb Q)$-representation before semisimplification.
Here $\Pmot_\ell$ denotes the $\ell$-adic realization of
$\Pmot$ supplied by that proposition.

It remains to check the first nonzero arity.  The series $H$ starts in
degree ten, $G$ in degree nine, and $U$ in degree twelve, so
$E\partial U$ starts in degree eleven.  Thus $B_g$ has no term of degree
less than nine.  In degree nine, $G$ contributes $e_9$, while the constant
term of $h_2[E]$ is one and that of $e_2[E]$ is zero; consequently the
degree-nine part is $t_g e_9\neq0$.  For $n\geq9$, the product
$t_g e_9h_{n-9}$ is a nonzero Schur-positive summand.  Every other term is
Schur-positive (the derivative and products encode restriction and
induction, and $h_2[E],e_2[E]$ encode symmetric and exterior squares), so
there can be no cancellation.
\end{proof}

\begin{theorem}[Degree-fifteen determination]\label{thm:main}
This is Theorem~\ref{thm:introduction-degree-fifteen}.
For every stable $(g,n)$, there are $\Sn_n$-equivariant isomorphisms
of pure Hodge structures and compatible $\ell$-adic realizations before semisimplification
\[
H^{15}(\Mbar_{g,n})\cong
\bigoplus_{\lambda\vdash n}V_\lambda\otimes\Pmot^{\oplus [s_\lambda]F_g}
\;\oplus\;\delta_{g,1}\Khook_n\otimes\Sonesix,
\]
where $F_0=0$ and $F_1,F_2,F_3,F_g$ for $g\geq4$ are specified in
Theorems~\ref{thm:genus-one}, \ref{thm:genus-two},
\ref{thm:genus-three}, and~\ref{thm:uniform-high-genus}, respectively.
The cohomology group is nonzero precisely in the following cases:
\[
g=0:\ \varnothing;\quad g=1:\ n\geq13;\quad g=2:\ n\geq11;\quad
g=3:\ n\geq10;\quad g\geq4:\ n\geq9.
\]
\end{theorem}

\begin{proof}
Theorem~\ref{thm:motivic-types} reduces every stable arity to the
$\Pmot$-multiplicity module $\En_{g,n}$ and, only in genus one, the
primitive summand $\Khook_n\otimes\Sonesix$; in genus zero it gives
$F_0=0$.  The four theorems named in the statement give
$\ch_n(\En_{g,n})=[F_g]_n$, so $[s_\lambda]F_g$ is the $V_\lambda$
multiplicity of $\Pmot$, and their nonzero thresholds $n\geq13$, $11$,
$10$, $9$ make the five displayed cases exhaustive.  The same four
theorems give the realizations before semisimplification; for
$g\geq4$ this is the $\ell$-adic splitting displayed in the proof of
Theorem~\ref{thm:uniform-high-genus}.
\end{proof}

\begin{corollary}[Hodge numbers]\label{cor:expert-questions}
Let $(g,n)$ be stable and let $e_{g,n}=\dim\En_{g,n}$. The only possibly nonzero
Hodge numbers in degree fifteen are
\[
h^{13,2}=h^{2,13}=e_{g,n},\qquad
h^{15,0}=h^{0,15}=\delta_{g,1}\binom{n-1}{14},
\]
where the binomial coefficient is zero for $n<15$. In particular,
$\dim H^{15}(\Mbar_{g,n})=2e_{g,n}+2\delta_{g,1}\binom{n-1}{14}$.
\end{corollary}

\begin{proof}
The motivic pieces have Hodge types $(13,2)$ and $(2,13)$ for $\Pmot$,
and $(15,0)$ and $(0,15)$ for $\Sonesix$, by
Notation~\ref{def:motivic-pieces}.  The $\Pmot$-multiplicity space has
dimension $e_{g,n}$, while the only possible $\Sonesix$ summand is
$\Khook_n=V_{(n-14,1^{14})}$.  The hook-length formula gives
\[
\dim V_{(n-14,1^{14})}=\binom{n-1}{14}
\]
for $n\geq15$, and it is zero otherwise.  The Hodge numbers follow.
\end{proof}

\section{Geometric coniveau and the generalized Hodge conjecture}
\label{sec:17-geometric-coniveau}

Payne asks whether the generalized Hodge conjecture holds for
$H^{15}(\Mbar_{g,n})$~\cite[Problem 6.2]{payne2026}.
We prove it by determining the geometric coniveau filtration.

Throughout this section, cohomology is rational singular cohomology
over $\mathbb C$. For a smooth proper Deligne--Mumford stack $X$ of
pure dimension with projective coarse moduli space, define
\[
 N^rH^k(X)=
 \sum_{\substack{Z\subseteq X\text{ closed algebraic}\\
                 \operatorname{codim}_X Z\ge r}}
 \ker\bigl(H^k(X)\longrightarrow H^k(X\setminus Z)\bigr),
 \qquad r\ge0.
\]
Codimension is required to be at least $r$ on every irreducible
component of $Z$; the empty support is allowed. Finite unions of
supports preserve this condition. Since $H^k(X)$ is finite-dimensional,
the subspace $N^rH^k(X)$ itself is supported on a single such $Z$.
Write $N_H^rH^k(X)$ for the largest rational sub-Hodge structure whose
Hodge types $(p,q)$ satisfy $p,q\ge r$.
The generalized Hodge conjecture in degree $k$ is the equality
$N^rH^k(X)=N_H^rH^k(X)$ for every $r\ge0$.

\begin{lemma}[Support and Hodge coniveau]
\label{lem:coniveau-support-properties}
Let $X$ and $Y$ be smooth proper Deligne--Mumford stacks of pure
dimension with projective coarse moduli spaces.
\begin{enumerate}[beginpenalty=10000]
\item One has $N^rH^k(X)\subseteq N_H^rH^k(X)$.
\item Suppose that $f:Y\to X$ is proper and
$\dim Y=\dim X-c$, with $c\ge0$. Then
\[
 f_*\bigl(N^rH^k(Y)\otimes\Lmot^c\bigr)
 \subseteq N^{r+c}H^{k+2c}(X).
\]
\item If $D$ is a rational algebraic divisor on $Y$, then its cycle
class restricts to zero on $Y\setminus|D|$. In particular, for any
smooth proper Deligne--Mumford stack $T$ and any $\alpha\in H^j(T)$, the class
$\alpha\boxtimes[D]$ is supported on $T\times|D|$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion, localization identifies the kernel associated
with a closed subset $Z$ with the image of $H_Z^k(X)\to H^k(X)$.
Choose a filtration by closed subsets
$Z=Z_0\supset Z_1\supset\cdots\supset Z_m=\varnothing$ such that
each stratum $S_i=Z_i\setminus Z_{i+1}$ is smooth of pure codimension
$c_i\ge r$ in $X$ and has smooth coarse moduli space. Such a filtration
exists by noetherian induction (smooth locus of the top-dimensional
components, over the smooth locus of the coarse space). Purity gives
\[
 H^k_{S_i}(X\setminus Z_{i+1})
 \cong H^{k-2c_i}(S_i)\otimes\Lmot^{c_i}.
\]
The localization sequences for successive supports therefore express
$H_Z^k(X)$ as successive extensions of subquotients of these groups.
For each $S_i$, the coarse-space map induces an isomorphism on rational
cohomology compatible with mixed Hodge structures. Its coarse space is a
smooth locally closed algebraic subvariety of the projective coarse
space of $X$, and ordinary cohomology of a smooth algebraic variety has nonnegative
Hodge indices~\cite[Sections 3.1--3.2]{deligne1971}.
Consequently the displayed groups have Hodge indices at least $c_i$,
hence at least $r$. This property is preserved by subquotients and
extensions in the category of mixed Hodge structures, and therefore
by the image in $H^k(X)$. We use localization, purity, and their
compatibility with rational cohomology for Deligne--Mumford stacks
as in~\cite[Theorem 4.1.1 and Proposition 4.2.6]{tubach2025}.
Each kernel is a rational sub-Hodge structure, and summing proves
the first assertion.

For the second assertion, suppose that $\alpha$ restricts to zero
outside a closed subset $Z\subseteq Y$ of codimension at least $r$.
Properness makes $f(Z)$ closed, and
\[
 \dim f(Z)\le\dim Z\le\dim Y-r=\dim X-c-r.
\]
Proper pushforward commutes with restriction to the open complement
of $f(Z)$; see~\cite[Proposition 4.2.5]{tubach2025}.
The restriction of $\alpha$ to its inverse image is zero,
so $f_*\alpha$ is supported on $f(Z)$. Linearity proves the assertion.

For the third assertion, write $D$ as a rational linear combination
of irreducible divisors. Compatibility of the cycle class map with
open restriction shows that $[D]$ restricts to zero off their union.
Pullback to the product and cup product with $\alpha$ give the stated
support.
\end{proof}

\begin{proposition}[Codimension-two support for the ordinary image]
\label{prop:coniveau-ordinary-support}
For every stable pair $(g,n)$,
\[
 \mathcal I_{g,[n]}\subseteq N^2H^{15}(\Mbar_{g,n})
\]
(Definition~\ref{def:ordinary-image}).
There is a closed algebraic subset
$Z_{g,n}\subseteq\partial\Mbar_{g,n}$ of codimension at least two
supporting the entire subspace $\mathcal I_{g,[n]}$.
It may be chosen invariant under $\Sn_n$.
\end{proposition}

\begin{proof}
Put $X=\Mbar_{g,n}$ and $d=3g-3+n$. We use the complete ordinary
one-edge Gysin map of Proposition~\ref{prop:h13-input}.
For a one-edge graph $\Gamma$, its labelled normalization
$Y=X_\Gamma$ is smooth and proper of dimension $d-1$, and its
clutching map $\xi_\Gamma:Y\to X$ is proper. We show that
\[
 H^{13}(Y)=N^1H^{13}(Y).
\]

First, Theorem~\ref{thm:cited-thirteen-cohomology} expresses every
degree-thirteen class on a single moduli factor as a sum of
boundary Gysin images of degree-eleven classes. Such a class is
supported on the boundary of that factor. This proves the displayed
equality when $\Gamma$ is nonseparating, since then
$Y=\Mbar_{g-1,[n]\sqcup\{p,q\}}$.

If $\Gamma$ is separating, write $Y=Y_1\times Y_2$ for its two
moduli factors. Theorem~\ref{thm:cited-low-odd-vanishing} and the
K\"unneth formula give exactly the four summands
\[
\begin{split}
 H^{13}(Y)={}&
 H^{13}(Y_1)\otimes H^0(Y_2)
 \;\oplus\;H^0(Y_1)\otimes H^{13}(Y_2)\\
 &\oplus\;H^{11}(Y_1)\otimes H^2(Y_2)
 \;\oplus\;H^2(Y_1)\otimes H^{11}(Y_2).
\end{split}
\]
For the first two summands, the degree-thirteen presentation just
used gives a divisor support in one factor, hence a divisor support
in $Y$. The other placement is identical.

For the last two summands, Theorem~\ref{thm:cited-divisor-generation}
represents every degree-two class by a rational algebraic divisor.
If $\alpha\in H^{11}(Y_1)$ and $D$ is such a divisor on $Y_2$, then
$\alpha\boxtimes[D]$ is supported on $Y_1\times|D|$ by
Lemma~\ref{lem:coniveau-support-properties}(3), of codimension
at least one in $Y$. Interchanging the factors treats the fourth summand.

Lemma~\ref{lem:coniveau-support-properties}(2), with $c=1$, now
places every ordinary Gysin image in $N^2H^{15}(X)$. The finite
graph-automorphism quotients (Definition~\ref{def:stable-graphs}) do not
change this conclusion.
Summing over the finitely many one-edge graphs proves the inclusion.

Choose a finite basis of the ordinary image and the supports just
constructed for its basis elements. Their union is closed, has
codimension at least two, and is contained in the boundary because
every outer map is a boundary clutching map. Taking the union of
its finitely many $\Sn_n$-translates gives $Z_{g,n}$ with the stated
invariance. For a zero ordinary image, take $Z_{g,n}=\varnothing$.
\end{proof}

\begin{theorem}[The degree-fifteen coniveau filtration]
\label{thm:degree-fifteen-coniveau}
This is Theorem~\ref{thm:introduction-coniveau}.
Let $(g,n)$ be stable, put $X=\Mbar_{g,n}$, and denote by
$H^{15}(X)_{\Pmot}$ its canonical $\Pmot$-isotypic rational
sub-Hodge structure. Then, as $\Sn_n$-stable subspaces of $H^{15}(X)$,
\[
 N^1H^{15}(X)=N^2H^{15}(X)=H^{15}(X)_{\Pmot},
 \qquad N^rH^{15}(X)=0\quad(r\ge3).
\]
Moreover,
\[
 H^{15}(X)_{\Pmot}\cong\En_{g,n}\otimes\Lmot^2\Soneone.
\]
In particular, for $g\ge2$ all of $H^{15}(X)$ is supported on an
algebraic subset of codimension at least two contained in the boundary.
For $g\ge2$ with $H^{15}(X)\ne0$, its geometric coniveau is exactly two.
\end{theorem}

\begin{proof}
The ordinary image $\mathcal I_{g,[n]}$ is $H^{15}(X)_{\Pmot}$ in
genus one by Theorem~\ref{thm:genus-one}, and for $g\ge2$ it is the
whole group (Proposition~\ref{prop:genus-two-gysin-surjectivity},
Proposition~\ref{prop:genus-three-generation},
Theorem~\ref{thm:uniform-high-genus}), which is entirely
$\Pmot$-isotypic by Theorem~\ref{thm:motivic-types}; in genus zero
it vanishes, so $\mathcal I_{g,[n]}=H^{15}(X)_{\Pmot}$, which lies in
$N^2H^{15}(X)$ by Proposition~\ref{prop:coniveau-ordinary-support}.

By Theorem~\ref{thm:motivic-types} and Notation~\ref{def:motivic-pieces},
the only simple Hodge constituents are
$\Pmot$, with types $(13,2),(2,13)$, and, in genus one, $\Sonesix$,
with types $(15,0),(0,15)$. Their isotypic subspaces are canonical
(semisimplicity).
Any sub-Hodge structure of positive Hodge coniveau has zero projection
onto the $\Sonesix$-isotypic subspace: its Hodge types have both indices
positive, whereas that subspace has only the two types just listed.
The entire $\Pmot$-isotypic subspace has Hodge coniveau at least two, and none
of the Hodge types in degree fifteen has both indices at least three.
Consequently
\[
 N_H^1H^{15}(X)=N_H^2H^{15}(X)=H^{15}(X)_{\Pmot},
 \qquad N_H^rH^{15}(X)=0\quad(r\ge3).
\]
Combining the support inclusion with
Lemma~\ref{lem:coniveau-support-properties}(1) gives
\[
 H^{15}(X)_{\Pmot}\subseteq N^2H^{15}(X)
 \subseteq N^1H^{15}(X)
 \subseteq N_H^1H^{15}(X)=H^{15}(X)_{\Pmot}.
\]
The same lemma gives $N^rH^{15}(X)=0$ for $r\ge3$.
The multiplicity identification is Theorem~\ref{thm:motivic-types}, and
Proposition~\ref{prop:coniveau-ordinary-support} supplies the common
boundary support. This proves all assertions.
\end{proof}

\begin{corollary}[Generalized Hodge conjecture in degree fifteen]
\label{cor:degree-fifteen-ghc}
This is Theorem~\ref{thm:introduction-ghc}.
For every stable pair $(g,n)$, the generalized Hodge conjecture holds
for $H^{15}(\Mbar_{g,n})$. In particular, Problem 6.2
of~\cite{payne2026} has an affirmative answer.
\end{corollary}

\begin{proof}
The preceding theorem proves $N^rH^{15}(X)=N_H^rH^{15}(X)$ for
$r\ge1$, and both filtrations equal $H^{15}(X)$ at $r=0$.
\end{proof}

\appendix
\clearpage
\section{Use of generative AI}\label{app:ai}
\begin{center}
by Guoxiong Gao\footnote{School of Mathematical Sciences, Peking
University, Beijing 100871, China. Email:
\texttt{samggx@stu.pku.edu.cn}}, Shurui Liu\footnote{Department of Mathematics, Stanford University, Palo Alto, California, 94305, United States. Email: \texttt{srliu@stanford.edu}}, and Zeming Sun\footnote{Beijing
International Center for Mathematical Research, Peking University,
Beijing 100871, China. Email: \texttt{zeming@kurims.kyoto-u.ac.jp}}
\end{center}

The results of this paper were obtained using Pharos. Pharos is an automated mathematical reasoning system that inherits selected design principles from Rethlas~\cite{Ju26} and Danus~\cite{Liu26}, especially the fact graph and multi-agent architecture, while substantially redesigning and extending the remaining system components. Qizheng Yin supplied the problem: for which stable pairs $(g,n)$ is $H^{15}(\overline{\mathcal{M}}_{g,n})$ nonzero, and what is its explicit $\mathfrak{S}_n$-equivariant decomposition as a Hodge structure and an $\ell$-adic Galois representation? Working fully autonomously and without human intervention, Pharos answered the question as posed and produced the main body of the paper. Shurui Liu and Zeming Sun participated in checking the correctness of the paper. No step of the proof relies on a numerical computation or on the system's internal acceptance decision.

In the run reported here, agents of every role ran on GPT-6 Astra,
with the main agent at effort level ``ultra'', three workers at
``xhigh'' and six at ``max'', and the verifier at ``xhigh''. It took 76 hours and 24 minutes
from the creation of the project to the acceptance of the target, and
a further 12 hours and 7 minutes to write and check its own manuscript.
Its
token usage is recorded in Table~\ref{tab:tokens}; in all, the run
consumed approximately 5.4 times the weekly usage limit of a \$200
ChatGPT Pro subscription.
The final fact graph contains 667 facts verified by the system's verifier. The global memory contains 710 conclusions, 276 identified
obstacles, 137 directions, 500 proof attempts, 281 plans, 66
counterexamples, 44 recorded dead ends, and 1342 verification records,
of which 379 are rejections.
Table~\ref{tab:closure} records how the 667 facts divide: 214 lie in
the supporting closure of the final target facts, computed from the
dependencies recorded with each fact, and the remaining 453 lie outside
it.

\begin{table}[ht]
\centering\small
\begin{tabular}{lrrrr}
\hline
& Sessions & Input (M) & of which cached (M) & Output (M)\\
\hline
Main agent & 3 & 579.3 & 563.4 & 1.8\\
Workers & 1610 & 4842.1 & 4602.0 & 21.4\\
Verifier & 1593 & 1323.9 & 1200.8 & 11.7\\
Helper agents & 333 & 658.0 & 601.1 & 4.8\\
Manuscript and reports & 36 & 115.5 & 106.2 & 0.8\\
Total & 3575 & 7518.8 & 7073.5 & 40.5\\
\hline
\end{tabular}
\vspace{6pt}
\caption{Token usage of the run, in millions of tokens.}
\label{tab:tokens}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{lrr}
\hline
& Count & Share of all facts\\
\hline
Main-theorem closure & 214 & 32.1\%\\
Outside the closure & 453 & 67.9\%\\
Total & 667 & 100\%\\
\hline
\end{tabular}
\vspace{6pt}
\caption{Distribution of facts in the fact graph.}
\label{tab:closure}
\end{table}

Table~\ref{tab:main-facts} lists facts underlying the main results.
After computing the genus-one character and the ordinary Gysin image,
Pharos established the genus-five base and compact injectivity for
induction. It then completed the genus-three and Schur-positive genus-two
formulas, the uniform high-genus formula, and the decomposition for all
stable pairs.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llp{0.47\textwidth}r@{}}
\hline
Fact & Corresponding theorem & Mathematical content & Time\\
\hline
A & Theorem~\ref{thm:genus-one} & Equivariant character in genus one. & T+3:03\\
B & Theorem~\ref{thm:ordinary-image} & Character of the ordinary Gysin image, $g\geq4$. & T+23:45\\
C & Corollary~\ref{thm:genus-five-base} & Ordinary Gysin generation in genus five. & T+74:56\\
D & Theorem~\ref{thm:compact-injectivity} & Nonseparating pullback injectivity, $g\geq6$. & T+75:53\\
E & Theorem~\ref{thm:genus-three} & Finite Gram formula in genus three. & T+75:57\\
F & Theorem~\ref{thm:genus-two} & Schur-positive character in genus two. & T+76:00\\
G & Theorem~\ref{thm:uniform-high-genus} & Uniform character for every $g\geq4$. & T+76:12\\
H & Theorem~\ref{thm:main} & Decomposition and nonvanishing for all stable $(g,n)$. & T+76:24\\
\hline
\end{tabular}
\vspace{6pt}
\caption{Selected facts and their acceptance times, in hours and minutes
from project creation.}
\label{tab:main-facts}
\end{table}

Table~\ref{tab:research-writing} records the research and writing timeline.
Parallel exploration led from image calculations to the genus-five
reduction and the final assembly. During writing, proof gaps identified
in reviews led the main agent to expand V1 into V2; a further audit led
to V3, separating shared detectors, coefficient proofs, and the inputs
to descent.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lp{0.66\textwidth}r@{}}
\hline
Stage & Description & Time\\
\hline
\multicolumn{3}{@{}l}{\emph{Research}}\\
Image & The ordinary Gysin image and its character are determined (B). & T+23:45\\
Reduction & Genus-five generation is reduced to seven coefficient vanishings (inputs to C, G). & T+42:56\\
Coefficients & All seven vanishings needed for the genus-five base are established (inputs to C, G). & T+71:05\\
Assembly & The genus formulas give decomposition and nonvanishing for every stable pair (H). & T+76:24\\
\hline
\multicolumn{3}{@{}l}{\emph{Writing}}\\
V1 & Seven sections organize the low-genus formulas, genus-three Gram formula, and high-genus induction. & T+83:22\\
V2 & Ten sections separate genus-three generation from its formula, and the ordinary image and base cases from high-genus descent. & T+84:38\\
V3 & Sixteen sections separate shared detectors and genus-five coefficient proofs, then compact restriction, ordinary lifting, and final assembly. & T+85:09\\
Review & The assembled manuscript passes the system's final review. & T+88:32\\
\hline
\end{tabular}
\vspace{6pt}
\caption{Research and writing milestones, timed from project creation.
Letters refer to facts in Table~\ref{tab:main-facts}.}
\label{tab:research-writing}
\end{table}





\section{The problem as posed}\label{app:ai-problem}

The following is the full supplied problem, including its original
background and bibliographic conventions.

\begin{quote}
\begin{Verbatim}[breaklines,breakanywhere,fontsize=\footnotesize]
# The Odd Cohomology of $\overline{\mathcal{M}}_{g,n}$: Known Results and the Problem for Degree 15

---

## 1. Setup

### 1.1 The moduli space $\overline{\mathcal{M}}_{g,n}$

For integers $g \geq 0$, $n \geq 0$ with $2g - 2 + n > 0$, the **Deligne--Mumford compactification** $\overline{\mathcal{M}}_{g,n}$ is the moduli stack of **stable curves**: connected, at-worst-nodal algebraic curves of arithmetic genus $g$ equipped with $n$ distinct ordered marked points, satisfying the stability condition that the automorphism group is finite. It is a smooth proper Deligne--Mumford stack over $\operatorname{Spec} \mathbb{Z}$ of dimension
$$\dim \overline{\mathcal{M}}_{g,n} = 3g - 3 + n.$$

The **boundary** $\partial \mathcal{M}_{g,n} := \overline{\mathcal{M}}_{g,n} \setminus \mathcal{M}_{g,n}$ is a normal crossing divisor. Its irreducible components are images of **gluing maps**:

- **Non-separating:** $\xi \colon \overline{\mathcal{M}}_{g-1, n+2} \to \overline{\mathcal{M}}_{g,n}$, identifying two new marked points to form a node.
- **Separating:** $\vartheta \colon \overline{\mathcal{M}}_{g_1, S \cup p} \times \overline{\mathcal{M}}_{g_2, S^c \cup p'} \to \overline{\mathcal{M}}_{g,n}$, for a partition $\{1,\ldots,n\} = S \sqcup S^c$ and $g_1 + g_2 = g$, gluing at the points $p$ and $p'$.

### 1.2 Motivic structures on cohomology

The rational singular cohomology $H^k(\overline{\mathcal{M}}_{g,n}) := H^k((\overline{\mathcal{M}}_{g,n})_{\mathbb{C}}, \mathbb{Q})$ is a finite-dimensional $\mathbb{Q}$-vector space. Because $\overline{\mathcal{M}}_{g,n}$ is smooth and proper over $\mathbb{Q}$, each $H^k(\overline{\mathcal{M}}_{g,n})$ carries two compatible structures:

1. A **pure Hodge structure** of weight $k$: a decomposition $H^k \otimes \mathbb{C} = \bigoplus_{p+q=k} H^{p,q}$ with $\overline{H^{p,q}} = H^{q,p}$.
2. A continuous **$\ell$-adic Galois representation**: an action of $\operatorname{Gal}(\overline{\mathbb{Q}}|\mathbb{Q})$ on $H^k_{\text{\'et}}((\overline{\mathcal{M}}_{g,n})_{\overline{\mathbb{Q}}}, \mathbb{Q}_\ell)$, pure of weight $k$.

Both are encoded by saying $H^k(\overline{\mathcal{M}}_{g,n})$ is a **pure motive** of weight $k$. The symmetric group $\mathfrak{S}_n$ acts on $\overline{\mathcal{M}}_{g,n}$ by permuting marked points, making $H^k(\overline{\mathcal{M}}_{g,n})$ an $\mathfrak{S}_n$-equivariant motive.

### 1.3 The Tate motive

The **Tate motive** $\mathsf{L} := H^2(\mathbb{P}^1)$ is a 1-dimensional pure motive of weight 2 and Hodge type $(1,1)$. Each Frobenius $\operatorname{Frob}_p$ acts on $\mathsf{L}_{\mathbb{Q}_\ell}$ by multiplication by $p$. We say $H^k(\overline{\mathcal{M}}_{g,n})$ is **pure Hodge--Tate** if it is isomorphic to a direct sum of copies of $\mathsf{L}^{k/2}$ (possible only when $k$ is even).

### 1.4 Cusp form motives

For each even integer $w \geq 2$, let $S_w(\operatorname{SL}_2(\mathbb{Z}))$ denote the space of cuspidal modular forms of weight $w$ for $\operatorname{SL}_2(\mathbb{Z})$. The ring of modular forms for $\operatorname{SL}_2(\mathbb{Z})$ is $\mathbb{C}[E_4, E_6]$, and the space of cusp forms is the principal ideal $S_w = \Delta \cdot M_{w-12}$, where $\Delta$ is the Ramanujan discriminant of weight 12 and $M_k$ is the space of modular forms of weight $k$. In particular:
$$\dim S_w(\operatorname{SL}_2(\mathbb{Z})) = \begin{cases} \lfloor w/12 \rfloor & \text{if } w \equiv 2 \pmod{12}, \\ \lfloor w/12 \rfloor - 1 & \text{if } w \not\equiv 2 \pmod{12} \text{ and } w \geq 12, \\ 0 & \text{if } w < 12. \end{cases}$$

(More precisely, $\dim S_w = 0$ for $w < 12$ and $w = 14$; $\dim S_w = 1$ for $w = 12, 16, 18, 20, 22, 26$.)

To each normalized Hecke eigenform $f \in S_w(\operatorname{SL}_2(\mathbb{Z}))$, Deligne [Del71] attaches a 2-dimensional pure motive $\mathsf{S}_w(f)$ of weight $w - 1$ and Hodge type $\{(w-1, 0), (0, w-1)\}$. When $\dim S_w = 1$, we write $\mathsf{S}_w$ for the unique such motive.

| Weight $w$ | $\dim S_w$ | Motivic weight $w - 1$ | Hodge type |
|---|---|---|---|
| 12 | 1 | 11 | $(11,0) + (0,11)$ |
| 14 | 0 | --- | --- |
| 16 | 1 | 15 | $(15,0) + (0,15)$ |
| 18 | 1 | 17 | $(17,0) + (0,17)$ |
| 20 | 1 | 19 | $(19,0) + (0,19)$ |

The motive $\mathsf{S}_{12}$ has Betti and $\ell$-adic realizations equal to $H^{11}(\overline{\mathcal{M}}_{1,11})$ [CLP23].

### 1.5 Gysin pushforward

If $\iota \colon D \hookrightarrow X$ is a codimension-$c$ closed embedding of smooth Deligne--Mumford stacks, the **Gysin pushforward** is:
$$\iota_* \colon H^k(D) \to H^{k+2c}(X),$$
a morphism of pure Hodge structures that shifts weight by $2c$ (i.e., tensors with $\mathsf{L}^c$).

### 1.6 Specht modules and hook representations

For a partition $\lambda$ of $n$, the **Specht module** $V_\lambda$ is the corresponding irreducible $\mathbb{Q}$-representation of $\mathfrak{S}_n$. The **hook representation**
$$K_n^m := V_{n-m+1, 1^{m-1}}$$
has dimension $\binom{n-1}{m-1}$ and is generated by elements $k_P$ indexed by ordered subsets $P \subset \{1,\ldots,n\}$ of size $m$, with relations:
$$k_{\sigma(P)} = \operatorname{sign}(\sigma) k_P, \qquad \sum_{j=0}^{m} (-1)^j k_{\{a_0, \ldots, \hat{a}_j, \ldots, a_m\}} = 0.$$

For subgroups $\mathfrak{S}_m \times \mathfrak{S}_{n-m} \subset \mathfrak{S}_n$ and representations $U$ of $\mathfrak{S}_m$, $W$ of $\mathfrak{S}_{n-m}$, the **induced representation** is:
$$\operatorname{Ind}^{\mathfrak{S}_n}_{\mathfrak{S}_m \times \mathfrak{S}_{n-m}}(U \boxtimes W) := \mathbb{Q}[\mathfrak{S}_n] \otimes_{\mathbb{Q}[\mathfrak{S}_m \times \mathfrak{S}_{n-m}]} (U \otimes W).$$

---

## 2. Known Results: Odd Cohomology of $\overline{\mathcal{M}}_{g,n}$

### 2.1 Vanishing for $k = 1, 3, 5$

**Theorem (Arbarello--Cornalba [AC98]).** For all $g, n$ with $2g - 2 + n > 0$:
$$H^k(\overline{\mathcal{M}}_{g,n}) = 0 \quad \text{for } k = 1, 3, 5.$$

Arbarello and Cornalba introduced an inductive method based on excision of the boundary and pullback to its normalization. They applied it to establish the vanishing for $k \in \{1, 3, 5\}$.

### 2.2 Vanishing for $k = 7, 9$

**Theorem (Bergstr\"om--Faber--Payne [BFP22]).** For all $g, n$ with $2g - 2 + n > 0$:
$$H^k(\overline{\mathcal{M}}_{g,n}) = 0 \quad \text{for } k = 7, 9.$$

The same inductive method of Arbarello--Cornalba was used, after establishing the additional base cases needed for the induction via point counting over finite fields.

### 2.3 Even degree cohomology for $k \leq 12$

**Theorem 1.2 (Canning--Larson--Payne [CLP23]).** For any even $k \leq 12$, $H^k(\overline{\mathcal{M}}_{g,n})$ is pure Hodge--Tate for all $g, n$.

### 2.4 Degree $k = 11$

**Theorem 1.1 (Canning--Larson--Payne [CLP23]).** The cohomology group $H^{11}(\overline{\mathcal{M}}_{g,n})$ is nonzero if and only if $g = 1$ and $n \geq 11$.

For $g = 1$ and $n \geq 11$, there is an $\mathfrak{S}_n$-equivariant isomorphism of Hodge structures (or $\ell$-adic Galois representations):
$$H^{11}(\overline{\mathcal{M}}_{1,n}) \cong K_n^{11} \otimes_{\mathbb{Q}} \mathsf{S}_{12},$$
where $K_n^{11} = V_{n-10, 1^{10}}$ is the hook Specht module of dimension $\binom{n-1}{10}$, and $\mathsf{S}_{12}$ is the motive associated to the Ramanujan $\Delta$-function.

The proof uses: (i) Getzler's generating functions [Get98] to compute $H^{11}(\overline{\mathcal{M}}_{1,n})$ and identify the $\mathfrak{S}_n$-action; (ii) the Arbarello--Cornalba induction to reduce to the genus 1 case; (iii) the weight spectral sequence to prove vanishing for $g = 2$.

### 2.5 Degree $k = 13$

**Theorem 1.7 (Canning--Larson--Payne--Willwacher [CLPW]).** The cohomology group $H^{13}(\overline{\mathcal{M}}_{g,n})$ is spanned by Gysin pushforward maps $\iota_{A*}$ from boundary divisors of the form $\overline{\mathcal{M}}_{1, A \cup p} \times \overline{\mathcal{M}}_{g-1, A^c \cup p'}$, for $A \subset \{1, \ldots, n\}$. If $g \geq 2$, then $\bigoplus_A \iota_{A*}$ is also injective, and there is an $\mathfrak{S}_n$-equivariant isomorphism of Hodge structures:
$$H^{13}(\overline{\mathcal{M}}_{g,n}) \cong \left(\bigoplus_{m=10}^{n} \operatorname{Ind}^{\mathfrak{S}_n}_{\mathfrak{S}_m \times \mathfrak{S}_{n-m}} \left((\operatorname{Res}^{\mathfrak{S}_{m+1}}_{\mathfrak{S}_m} K^{11}_{m+1}) \boxtimes \mathbf{1}\right)\right) \otimes_{\mathbb{Q}} \mathsf{L}\mathsf{S}_{12}.$$

In particular, $H^{13}(\overline{\mathcal{M}}_{g,n})$ is a direct sum of copies of $\mathsf{L}\mathsf{S}_{12} := \mathsf{L} \otimes \mathsf{S}_{12}$.

For $g = 0$: $H^{13}(\overline{\mathcal{M}}_{0,n}) = 0$. For $g = 1$: the kernel of $\bigoplus_A \iota_{A*}$ and the resulting presentation of $H^{13}(\overline{\mathcal{M}}_{1,n})$ are described in [CLPW, Section 4.4 and Corollary 4.9]. For $n < 10$ and any $g$: $H^{13}(\overline{\mathcal{M}}_{g,n}) = 0$. For $g \geq 2$: $\dim H^{13}(\overline{\mathcal{M}}_{g,n}) = 2\sum_{m=10}^{n} \binom{n}{m}\binom{m}{10}$.

### 2.6 Nonvanishing of higher odd cohomology

**Theorem 1.5 (Canning--Larson--Payne [CLP23]).** Let $g_1, \ldots, g_k$ be distinct positive integers, and $g = 1 + g_1 + \cdots + g_k$. Then:
$$H^{11+2k}(\overline{\mathcal{M}}_{g,n}) \neq 0 \quad \text{for } n \geq 11 - k.$$

In particular:
- $H^{13}(\overline{\mathcal{M}}_{g,n}) \neq 0$ for $g \geq 2$ and $n \geq 10$.
- $H^{15}(\overline{\mathcal{M}}_{g,n}) \neq 0$ for $g = 1 + g_1 + g_2$ (with $g_1 \neq g_2$, $g_1, g_2 \geq 1$) and $n \geq 9$.
- $H^{17}(\overline{\mathcal{M}}_{g,n}) \neq 0$ for $g = 1 + g_1 + g_2 + g_3$ (with $g_i$ distinct, $g_i \geq 1$) and $n \geq 8$.

The proof uses the push-pull formula (self-intersection formula) along codimension-$k$ gluing maps $\overline{\mathcal{M}}_{1,11} \times \overline{\mathcal{M}}_{g_1,1} \times \cdots \times \overline{\mathcal{M}}_{g_k,1} \to \overline{\mathcal{M}}_{g, 11-k}$ to show the Gysin pushforward of $\alpha \otimes 1 \otimes \cdots \otimes 1$ is nonzero, where $\alpha \in H^{11,0}(\overline{\mathcal{M}}_{1,11})$.

### 2.7 Tate type for open moduli spaces

**Theorem 1.5 (Canning--Larson--Payne--Willwacher [CLPW]).** The rational cohomology of $\mathcal{M}_{g,n}$ is of Tate type if and only if $g = 0$ or $3g + 2n < 25$.

### 2.8 Weight 13 Euler characteristics

**Corollary 1.8 ([CLPW]).** The weight 13 Euler characteristics of $\mathcal{M}_{12}$ and $\mathcal{M}_{8,1}$ are:
$$\chi_{13}(\mathcal{M}_{12}) = -6, \qquad \chi_{13}(\mathcal{M}_{8,1}) = -2.$$

These nonzero values are used to show non-polynomiality of the point counts $N_{g,n}(q)$ in cases where the weight 11 Euler characteristic vanishes.

---

## 3. Summary

| Degree $k$ (odd) | $H^k(\overline{\mathcal{M}}_{g,n})$ | Status | Reference |
|---|---|---|---|
| 1 | $= 0$ for all $g, n$ | Proved | [AC98] |
| 3 | $= 0$ for all $g, n$ | Proved | [AC98] |
| 5 | $= 0$ for all $g, n$ | Proved | [AC98] |
| 7 | $= 0$ for all $g, n$ | Proved | [BFP22] |
| 9 | $= 0$ for all $g, n$ | Proved | [BFP22] |
| 11 | $\neq 0$ iff $g = 1, n \geq 11$; all copies of $\mathsf{S}_{12}$ | Fully computed | [CLP23] |
| 13 | All copies of $\mathsf{L}\mathsf{S}_{12}$; explicit $\mathfrak{S}_n$-structure | Fully computed | [CLPW] |
| **15** | **Nonzero for some $(g,n)$ with $g \geq 3$** | **Partial (nonvanishing only)** | [CLP23, Thm 1.5] |
| 17 | Nonzero for some $(g,n)$ with $g \geq 4$ | Open | [CLP23, Thm 1.5] |

---

## 4. The Problem

**Problem.** Determine the cohomology group $H^{15}(\overline{\mathcal{M}}_{g,n})$ for all $g \geq 0$ and $n \geq 0$ (with $2g - 2 + n > 0$), as an $\mathfrak{S}_n$-equivariant pure motive of weight 15.

More precisely:

**(A)** For which $(g, n)$ is $H^{15}(\overline{\mathcal{M}}_{g,n})$ nonzero?

**(B)** Give an explicit decomposition of $H^{15}(\overline{\mathcal{M}}_{g,n})$ into simple motivic pieces, together with their $\mathfrak{S}_n$-equivariant multiplicity spaces.

Note that $H^{15}$ is the first odd-degree cohomology group of $\overline{\mathcal{M}}_{g,n}$ for which neither a full computation nor a complete vanishing result is known, and for which multiple independent types of motives (of different Hodge types) are expected to contribute simultaneously.

The computation of $H^{15}$ depends on the computation of $H^{13}(\overline{\mathcal{M}}_{g,n})$, because Gysin pushforwards from codimension-1 boundary divisors map $H^{13}$ into $H^{15}$.

---

## References

- **[AC98]** E. Arbarello and M. Cornalba, *Calculating cohomology groups of moduli spaces of curves via algebraic geometry*, Inst. Hautes \'Etudes Sci. Publ. Math. (1998) **88** (1999), 97--127. MR 1733327.
- **[BFP22]** J. Bergstr\"om, C. Faber, and S. Payne, *Polynomial point counts and odd cohomology vanishing on moduli spaces of stable curves*, Preprint, 2022, arXiv:2206.07759.
- **[CLP23]** S. Canning, H. Larson, and S. Payne, *The eleventh cohomology group of $\overline{\mathcal{M}}_{g,n}$*, Forum of Mathematics, Sigma **11** (2023), e62, 1--18.
- **[CLPW]** S. Canning, H. Larson, S. Payne, and T. Willwacher, *Moduli spaces of curves with polynomial point counts*, arXiv:2410.19913v2, 2026.
- **[Del71]** P. Deligne, *Formes modulaires et repr\'esentations $\ell$-adiques*, S\'eminaire Bourbaki 1968/69, exp. 355, Lecture Notes in Math. **179**, Springer, 1971, 139--172.
- **[Get98]** E. Getzler, *The semi-classical approximation for modular operads*, Comm. Math. Phys. **194**(2) (1998), 481--492. MR 1627677.
\end{Verbatim}
\end{quote}


\clearpage
\begin{thebibliography}{99}
\bibitem[AB12]{alexeev2011}
V.~Alexeev and A.~Brunyate,
\emph{Extending the Torelli map to toroidal compactifications of Siegel space},
Invent. Math. \textbf{188} (2012), no.~1, 175--196.
\url{https://doi.org/10.1007/s00222-011-0347-2}.
Preprint version cited: \url{https://arxiv.org/abs/1102.3425v3}.

\bibitem[AC98]{arbarello1998} E.~Arbarello and M.~Cornalba,
\emph{Calculating cohomology groups of moduli spaces of curves via
algebraic geometry}, Publ. Math. IHES \textbf{88} (1998), 97--127.

\bibitem[BBD82]{bbd1982}
A.~A.~Be\u{\i}linson, J.~Bernstein, and P.~Deligne,
\emph{Faisceaux pervers},
in \emph{Analyse et topologie sur les espaces singuliers, I},
Ast\'erisque \textbf{100} (1982), 5--171.
\url{https://publications.ias.edu/sites/default/files/Faisceaux%20pervers.pdf}.

\bibitem[BF23]{bergstromfaber2023} J.~Bergstr\"om and C.~Faber,
\emph{Cohomology of moduli spaces via a result of Chenevier and Lannes},
\'Epijournal G\'eom. Alg\'ebrique \textbf{7} (2023), Art.~20, 14 pp.
\url{https://doi.org/10.46298/epiga.2023.10307}.

\bibitem[BFP22]{bergstrom2024} J.~Bergstr\"om, C.~Faber, and S.~Payne,
\emph{Polynomial point counts and odd cohomology vanishing on moduli spaces
of stable curves}, Ann. of Math. (2) \textbf{199} (2024), 1323--1365;
arXiv:2206.07759v2.

\bibitem[BIKL26]{BIKL26} A.~Bradford, A.~Iribar L\'opez,
A.~Kretschmer, and H.~Larson,
\emph{The fifteenth cohomology group of moduli spaces of stable curves},
arXiv:2610.14377v1 (2026).
\url{https://arxiv.org/abs/2610.14377v1}.

\bibitem[BS22]{bae2022} Y.~Bae and J.~Schmitt,
\emph{Chow rings of stacks of prestable curves I},
arXiv:2012.09887v3, \url{https://doi.org/10.1017/fms.2022.21}.

\bibitem[CF06]{consani2006} C.~Consani and C.~Faber,
\emph{On the cusp form motives in genus 1 and level 1},
Adv. Stud. Pure Math. \textbf{45} (2006), 297--314.

\bibitem[CL22]{canninglarson2022} S.~Canning and H.~Larson,
\emph{On the Chow and cohomology rings of moduli spaces of stable curves},
arXiv:2208.02357v2.

\bibitem[CLP23]{canning2023} S.~Canning, H.~Larson, and S.~Payne,
\emph{The eleventh cohomology group of $\Mbar_{g,n}$},
Forum Math. Sigma 11 (2023), e62.

\bibitem[CLP24]{canning2024a} S.~Canning, H.~Larson, and S.~Payne,
\emph{Extensions of tautological rings and motivic structures in the
cohomology of $\Mbar_{g,n}$}, Forum Math. Pi \textbf{12} (2024), e23;
arXiv:2307.08830v3.

\bibitem[CLPW]{canning2026} S.~Canning, H.~Larson, S.~Payne, and T.~Willwacher,
\emph{Moduli spaces of curves with polynomial point counts},
arXiv:2410.19913v2 (2026), to appear in Acta Mathematica.

\bibitem[CLPW24]{canning2024b} S.~Canning, H.~Larson, S.~Payne, and T.~Willwacher,
\emph{The motivic structures $\Lmot\Soneone$ and $\Sonesix$ in the
cohomology of moduli spaces of curves}, arXiv:2411.12652v1 (2024).

\bibitem[CLPW25]{canning2025}
S.~Canning, H.~Larson, S.~Payne, and T.~Willwacher,
\emph{FA-modules of holomorphic forms on $\Mbar_{g,n}$},
arXiv:2509.08774v1 (2025).
\url{https://arxiv.org/abs/2509.08774v1}.

\bibitem[Cor93]{cornalba1993} M.~Cornalba,
\emph{On the projectivity of the moduli spaces of curves},
J. Reine Angew. Math. \textbf{443} (1993), 11--20.

\bibitem[Cor95]{cornalba1995} M.~Cornalba,
\emph{A simple proof of the projectivity of Kontsevich's space of maps},
(1995), \url{https://mate.unipv.it/~cornalba/papers/IstLomb_95.pdf}.

\bibitem[dC12]{decataldo2012}
M.~A.~A.~de~Cataldo,
\emph{The perverse filtration and the Lefschetz hyperplane theorem, II},
J. Algebraic Geom. \textbf{21} (2012), no.~2, 305--345.
\url{https://doi.org/10.1090/S1056-3911-2011-00566-3}.
Author's published offprint:
\url{https://www.math.stonybrook.edu/~mde/MyPublishedPapers/PFII-JAG.pdf}.

\bibitem[Del71]{deligne1971} P.~Deligne,
\emph{Th\'eorie de Hodge. II}, Publ. Math. IHES \textbf{40} (1971), 5--57.

\bibitem[Fer06]{fernandez2006} J.~Fern\'andez,
\emph{Hodge structures for orbifold cohomology},
arXiv:math/0311026v2 (2006).

\bibitem[FP03]{faberpandharipande2003}
C.~Faber and R.~Pandharipande,
\emph{Hodge integrals, partition matrices, and the $\lambda_g$ conjecture},
Ann. of Math. (2) \textbf{157} (2003), no.~1, 97--124;
arXiv:math/9908052v3.

\bibitem[Gai26]{gaifullin2026} A.~Gaifullin,
\emph{Finite generation, algebraicity, and representation stability
for homology of Torelli groups}, arXiv:2606.13517v1 (2026).

\bibitem[Getzler98]{getzler1998} E.~Getzler,
\emph{The semi-classical approximation for modular operads},
Comm. Math. Phys. 194 (1998), 481--492.

\bibitem[GP03]{graberpandharipande2003}
T.~Graber and R.~Pandharipande,
\emph{Constructions of nontautological classes on moduli spaces of curves},
Michigan Math. J. \textbf{51} (2003), no.~1, 93--109;
arXiv:math/0104057.
\url{https://doi.org/10.1307/mmj/1049832895}.

\bibitem[Hai02]{hain2002}
R.~Hain,
\emph{The rational cohomology ring of the moduli space of abelian 3-folds},
Math. Res. Lett. \textbf{9} (2002), no.~4, 473--491.
\url{https://archive.intlpress.com/site/pub/files/_fulltext/journals/mrl/2002/0009/0004/MRL-2002-0009-0004-a007.pdf}.
Preprint version: \url{https://arxiv.org/abs/math/0203057v2}.

\bibitem[Ju$^+$26]{Ju26}
H.~Ju, G.~Gao, J.~Jiang, B.~Wu, Z.~Sun, S.~Liu, L.~Chen,
Yutong Wang, Yuefeng Wang, Z.~Wang, W.~He, P.~Wu, L.~Xiao,
R.~Liu, B.~Dai, and B.~Dong,
\emph{Automated conjecture resolution with formal verification},
arXiv:2604.03789v2 (2026),
\url{https://arxiv.org/abs/2604.03789v2}.

\bibitem[Kee92]{keel1992} S.~Keel,
\emph{Intersection theory of moduli space of stable $n$-pointed curves
of genus zero}, Trans. Amer. Math. Soc. \textbf{330} (1992), 545--574.

\bibitem[Knu12]{knudsen2012}
F.~F.~Knudsen,
\emph{A closer look at the stacks of stable pointed curves},
J. Pure Appl. Algebra \textbf{216} (2012), no.~11, 2377--2385.
\url{https://doi.org/10.1016/j.jpaa.2012.03.021}.
Preprint version cited: \url{https://arxiv.org/abs/1106.1588v2}.

\bibitem[Li09]{li2009}
L.~Li,
\emph{Wonderful compactification of an arrangement of subvarieties},
Michigan Math. J. \textbf{58} (2009), no.~2, 535--563.
\url{https://doi.org/10.1307/mmj/1250169076}.
Preprint version cited: \url{https://arxiv.org/abs/math/0611412v2}.

\bibitem[Liu$^+$26]{Liu26}
J.~Liu, G.~Gao, Z.~Sun, B.~Wu, S.~Liu, J.~Jiang, H.~Ju,
L.~Chen, R.~Cheng, X.~Zhang, and B.~Dong,
\emph{Danus: Orchestrating mathematical reasoning agents with fact-graph
memory},
arXiv:2607.06447v2 (2026),
\url{https://arxiv.org/abs/2607.06447v2}.

\bibitem[LiuXu09]{liu2009} K.~Liu and H.~Xu,
\emph{Recursion formulae of higher Weil--Petersson volumes},
arXiv:0708.0565v2 (2009).

\bibitem[Mat70]{mather1970}
J.~Mather,
\emph{Notes on topological stability},
Harvard University, July 1970, Proposition~11.1 and Corollary~10.3.
\url{https://webhomes.maths.ed.ac.uk/~v1ranick/surgery/mather.pdf}.
Published in Bull. Amer. Math. Soc. (N.S.) \textbf{49} (2012), no.~4,
475--506, \url{https://doi.org/10.1090/S0273-0979-2012-01383-6}.

\bibitem[MPPRW24]{miller2024} J.~Miller, P.~Patzt, D.~Petersen,
and O.~Randal-Williams,
\emph{Uniform twisted homological stability}, arXiv:2402.00354v4.

\bibitem[Pay26]{payne2026} S.~Payne,
\emph{On the Hodge and Tate conjectures for moduli spaces of curves},
arXiv:2605.20453v1 (2026).
\url{https://arxiv.org/abs/2605.20453v1}.

\bibitem[Pet13]{petersen2013} D.~Petersen,
\emph{Cohomology of local systems on loci of $d$-elliptic abelian surfaces},
Michigan Math. J. \textbf{62} (2013), 705--720.

\bibitem[Pet15]{petersen2015} D.~Petersen,
\emph{Cohomology of local systems on the moduli of principally polarized
abelian surfaces}, Pacific J. Math. \textbf{275} (2015), 39--61.

\bibitem[Pik95]{pikaart1995}
M.~Pikaart,
\emph{An orbifold partition of $\overline M_g^n$},
in \emph{The Moduli Space of Curves} (Texel Island, 1994),
Progr. Math. \textbf{129}, Birkh\"auser, Boston, 1995, 467--482;
arXiv:alg-geom/9503019.
\url{https://doi.org/10.1007/978-1-4612-4264-2_17}.

\bibitem[Pol03]{polito2003} M.~Polito,
\emph{The fourth tautological group of $\Mbar_{g,n}$ and relations
with the cohomology}, Rend. Lincei Mat. Appl. (9)
\textbf{14} (2003), no.~2, 137--168; arXiv:math/0005129v1.

\bibitem[PS12]{peterssaito2008}
C.~Peters and M.~Saito,
\emph{Lowest weights in cohomology of variations of Hodge structure},
Nagoya Math. J. \textbf{206} (2012), 1--24.
\url{https://doi.org/10.1215/00277630-1548466}.
Preprint \emph{Lowest weights in cohomology of variations of Hodge structure (II)},
\url{https://arxiv.org/abs/0812.2132v1}.

\bibitem[Rib77]{ribet1977} K.~A.~Ribet,
\emph{Galois representations attached to eigenforms with Nebentypus},
in Modular Functions of One Variable V, Lecture Notes in Math.
\textbf{601}, Springer, 1977, 17--52.

\bibitem[Sae92]{saeki1992}
A.~Saeki,
\emph{Extension of local direct product structures of normal complex spaces},
Hokkaido Math. J. \textbf{21} (1992), no.~2, 335--347.
\url{https://www.math.sci.hokudai.ac.jp/hmj/page/21-2/pdf/HMJ_21_2_1992_335-347.pdf}.

\bibitem[Sai90]{saito1990} M.~Saito,
\emph{Mixed Hodge Modules}, Publ. Res. Inst. Math. Sci.
\textbf{26} (1990), 221--333.

\bibitem[Sch73]{schmid1973}
W.~Schmid,
\emph{Variation of Hodge structure: the singularities of the period mapping},
Invent. Math. \textbf{22} (1973), 211--319.
\url{https://doi.org/10.1007/BF01389674}.

\bibitem[SchmittvanZelm18]{schmitt2018} J.~Schmitt and J.~van Zelm,
\emph{Intersections of loci of admissible covers with tautological classes},
arXiv:1808.05817v1 (2018).

\bibitem[TS20]{tsaito2017}
T.~Saito,
\emph{On the mixed Hodge structures of the intersection cohomology stalks
of complex hypersurfaces},
Publ. Res. Inst. Math. Sci. \textbf{56} (2020), no.~1, 55--82.
\url{https://doi.org/10.4171/PRIMS/56-1-4}.
Preprint version cited: \url{https://arxiv.org/abs/1602.02976v2}.

\bibitem[Tub25]{tubach2025} S.~Tubach,
\emph{Mixed Hodge modules on stacks},
Forum Math. Sigma \textbf{13} (2025), e175, 1--29.
\url{https://doi.org/10.1017/fms.2025.10122}.

\bibitem[Yac10]{yacobi2010}
O.~Yacobi,
\emph{An analysis of the multiplicity spaces in branching of symplectic groups},
Selecta Math. (N.S.) \textbf{16} (2010), no.~4, 819--855.
\url{https://doi.org/10.1007/s00029-010-0033-z}.
Preprint version cited: \url{https://arxiv.org/abs/0907.3247v2}.

\end{thebibliography}
\end{document}